\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A proof of the lex-plus-powers Betti conjecture in characteristic zero and characteristic p greater than the largest degree},
  pdfauthor={Carlos Gonzalez},
  pdfsubject={Graded Betti numbers and regular sequences}
}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newcommand{\kbar}{\kappa}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Dcurv}{D_{\mathrm{curv}}}
\newcommand{\dChow}{d_{\mathrm{Chow}}}
\newcommand{\II}{\mathcal I}
\newcommand{\jb}{\mathfrak j_b}
\newcommand{\OO}{\mathcal O}
\title{A proof of the lex-plus-powers Betti conjecture\\
in characteristic zero and characteristic \(p>\max_i d_i\)}
\author{Carlos Gonz\'alez\\[-2pt]\small\textit{Project initiator and coordinator}}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{quote}\small
\noindent\textbf{Contributions and AI disclosure.} Carlos Gonz\'alez initiated and coordinated this independent project. All newly proposed mathematical arguments and the manuscript text were generated by ChatGPT. Previously published results and methods are attributed to their sources. No claim is made that the coordinator personally developed the proofs. OpenAI is cited as the author of two earlier preprints; no affiliation or endorsement is claimed.

\noindent Claude (Anthropic) was used for adversarial examination and AI-based verification of the mathematical arguments. This does not constitute independent human peer review.
\end{quote}

\begin{abstract}
We present a proof of the lex-plus-powers Betti conjecture for
homogeneous regular sequences of degrees
\(2\le d_1\le\cdots\le d_r\) over fields of characteristic
\(p>d_r\), and in characteristic zero with no upper bound on the degrees.
The same lex-plus-powers ideal realizes the prescribed Hilbert function
and dominates all graded Betti numbers simultaneously.
The maximal-length case is reduced to the
existence of triangular relations among commuting linear forms
with central division-algebra coefficients. A descending induction
preserves a finite standard graded presentation and the exclusion
of low-degree curves after arbitrary algebraically closed extensions.
In the nonzero case of the induction, primary \'etale comparisons and a classwise
finite-exponent localized \(K\)-theory comparison yield integral
Euler divisibility. A determinant correction and an ordinary
Picard-kernel calculation identify the relevant virtual rank,
forcing the fixed central simple algebra to be division. The
resulting triangular presentation gives one monomial model
containing the prescribed pure powers and dominating all graded
Betti numbers. The pure-powers theorem, reduction to a fixed
Artinian section, and a two-prime specialization complete the
argument.
\end{abstract}



\clearpage

\section{Introduction}

Let \(S\) be a standard polynomial ring over a field \(k\). For a
finitely generated graded \(S\)-module \(M\), write
\[
 \beta^S_{a,b}(M)=\dim_k\Tor^S_a(M,k)_b,\qquad
 H_M(T)=\sum_{q\in\mathbb Z}\dim_k(M_q)T^q .
\]
All Betti numbers below are computed over the ambient polynomial ring.

\begin{theorem}[Positive-characteristic lex-plus-powers Betti bound]\label{thm:betti}
Let \(k\) have characteristic \(p>0\), let \(R=k[x_1,\ldots,x_n]\),
and let \(J\subseteq R\) be a homogeneous ideal containing a homogeneous
regular sequence \(f_1,\ldots,f_r\) of degrees
\(2\le d_1\le\cdots\le d_r<p\), where \(1\le r\le n\).
There is a lex-plus-powers ideal \(L\) containing \(x_i^{d_i}\) for
\(1\le i\le r\) such that
\[
 H_{R/J}(T)=H_{R/L}(T),\qquad
 \beta^R_{a,b}(R/J)\le\beta^R_{a,b}(R/L)\quad\text{for all }a,b.
\]
\end{theorem}

The lexicographic order is \(x_1>\cdots>x_n\), and the same ideal \(L\)
must serve for every bidegree. Put \(P=(x_1^{d_1},\ldots,x_r^{d_r})\).
By a lex-plus-powers ideal we mean a monomial ideal containing \(P\)
whose monomials outside \(P\), in each degree, are an initial segment
in descending lexicographic order among the monomials outside \(P\).
The specified powers need not be minimal generators. This is equivalent
to expressing \(L=P+L'\) with \(L'\) an ordinary lex ideal.
Indeed, for each degree take the largest ordinary lex segment contained
in \(L\). It contains precisely the required monomials outside \(P\)
and possibly additional monomials of \(P\). These segments form an ideal:
the lexicographically greatest degree-\(q\) divisor of a degree-\(q+1\)
monomial is obtained by deleting its last variable. This operation
preserves weak lex order at fixed degree and sends \(x_i m\), for
\(\deg m=q\), to a monomial at least \(m\). If \(m\) lies in the chosen
segment at degree \(q\), all degree-\(q+1\) monomials at least \(x_i m\)
therefore have a degree-\(q\) divisor in that segment and belong to \(L\).
The converse follows immediately by removing the monomials of \(P\)
from a lex segment. For fixed powers, variable order and Hilbert
function, the number of monomials outside \(P\) required in each degree
is fixed, hence \(L\) is unique if it exists.

\begin{corollary}[Characteristic-zero consequence]\label{cor:zero}
The conclusion of Theorem~\ref{thm:betti} holds in characteristic zero
under the same hypotheses on the homogeneous regular sequence,
without the upper bound on the degrees.
\end{corollary}
The proof of Theorem~\ref{thm:betti} is completed in
Section~\ref{sec:shorter-sequences}. The specialization implication
giving Corollary~\ref{cor:zero} is proved in Section~\ref{sec:char-zero},
independently of the triangular-data existence argument.

The Hilbert-function consequence in the stated degree range is the
corresponding Eisenbud--Green--Harris assertion \cite{egh}; it is a
consequence of the Betti bound, not a premise. The monomial
pure-powers case has been established by Mermin and Murai \cite{mm}.
For background and other degree ranges see
\cite{fr,cs,cds}. The division-coefficient construction adapts the
mechanisms of \cite{dc}, while the homological transfer has an
antecedent in \cite{art}. The principal conclusions of neither
preprint are used as premises of the construction. In particular,
the characteristic-zero conclusion already appears in \cite[Cor.~1.2]{art};
we make no claim to priority in positive characteristic.

\paragraph{Reductions and scope.}
For a field extension \(K/k\), flatness preserves a homogeneous regular
sequence and each graded dimension, and tensoring the variable Koszul
complex gives
\[
 K\otimes_k\Tor^R_a(R/J,k)_b
 \simeq\Tor^{K[x]}_a(K[x]/JK[x],K)_b .
\]
This concerns extensions within a fixed characteristic, not arbitrary
changes of characteristic. If a monomial model is obtained after
extension, its exponent set defines the corresponding monomial ideal
over \(k\). If \(J=R\), take \(L=R\). In one variable every homogeneous
ideal is monomial and is lex-plus-powers when it contains the given
power.

The construction in the next section addresses the maximal-length case
\(r=n\), \(n\ge2\). We extend the field of definition to an algebraic
closure \(\kbar\). The sequence remains regular by faithful flatness;
its quotient remains a nonzero finite-dimensional graded algebra.
The order of the degrees may be imposed from the start: in the
maximal-length case the homogeneous sequence is a system of
parameters of the Cohen--Macaulay polynomial ring, and its permuted
sequences remain regular, by localization at the homogeneous maximal
ideal and the graded support criterion. Every subsequent coefficient
field contains \(\kbar\).

The triangular-data theorem (Theorem~\ref{prop:triangular-data}) supplies
from these hypotheses alone the complete inductive datum \(\II_0\)
defined below. The base is \(\II_n\), and the induction goes from
\(\II_i\) to \(\II_{i-1}\), not in the opposite direction. It does not
use an ideal \(J\) containing the sequence. The later comparison in
the nonzero case is required only for each specified effective
class and its pullbacks; no additive or multiplicative universal
choice of descent is asserted. The passage from \(\II_0\) to the Betti
bound, the reduction of shorter sequences and the specialization
argument are treated separately.

\paragraph{Notation and scope.}
The symbols reused in separate constructions have local scope.
In Sections~3 and 7, \(D_h\) denotes a smooth linear section,
and \(D_0\) in the curve construction of Section~3.3 denotes the
initial curve. In Sections~4--5, \(D\) is a primary homotopy
target and \(D_b\) its localized-theory instance. In
Sections~9--10, \(D\) is the determinant correction line;
the \(D_j=p_j^b\) in the curve construction are sections,
whereas the \(D_j\) of Section~11 are formal symbols representing
the corresponding sections. The final division algebra in Section~12 is written
\(\Delta\), of dimension \(\nu\), and its coordinate-polynomial
ring is \(P_y\), distinct from the pure-power ideal \(P\) of
the introduction. We write \(\mathfrak J\) for the ideal of
the original coordinate ring in the transfer of Section~12
and \(\mathfrak t\) for the ideal of the evaluated coordinates
in that section. The \(B\) of Sections~8--10 is the product
of Jacobians, not the kernels \(B_r\) of Section~4 or the
rank-deficiency locus of Section~3. The row multipliers
\(B_{jl}\) carry two indices. Similarly the cone \(Y\) of
Section~3, auxiliary schemes \(Y_S\) of Section~6 and product
\(Y=Z\times X\) of Section~9 are distinct. The codimension
parameter \(c\) in Section~3 is unrelated to row coefficients
\(c_i\) and the classifier maps \(c_P\). The torus \(T\) in
Section~4 is separate from the algebra denoted \(T\)
and the parameter scheme \(T'\) in the algebraic
construction, and from the transport matrices \(T_g\).
The base field \(\Omega\) is never the infinite-loop-space
functor \(\Omega^\infty\). All projective spaces are denoted
by \(\mathbb P\); \(P_r\), \(P_{\rm geom}\) and other
torsor symbols refer to the coverings defined at their
respective occurrences; \(P_0(u)\) in Section~7 is an integral
polynomial, not the level-zero torus \(P_0\) of Section~4.

\section{Initial division algebra and inductive data}

Throughout this section \(n\ge2\) and \(f_1,\ldots,f_n\) are the fixed
maximal regular sequence over \(\kbar\), ordered as above. We follow
the division-coefficient, apolar and finite-extension strategies of
\cite[Sections~3.2--3.4]{dc}, with arguments over the present field.

\subsection{Starting algebra and geometric exclusion}

Set
\[
 \begin{aligned}
 \Dcurv&=(\max_j d_j)^2,\qquad q_2=\binom{n+1}{2},\\
 \dChow&=\binom{n-1+\Dcurv}{\Dcurv}^{\!2},\qquad
 m_0=\dChow+\lfloor\log_2\Dcurv\rfloor+2 .
 \end{aligned}
\]
Choose an even integer \(v_0\ge q_2\) and a list of linear forms
\(L_1,\ldots,L_{v_0}\in\kbar[x]_1\) containing all \(x_i\) and
\(x_i+x_j\) for \(i<j\). Extra entries may be repetitions.
Since \(p>2\), their squares span the space of quadratics, by
\(2x_ix_j=(x_i+x_j)^2-x_i^2-x_j^2\).

\paragraph{The coefficient division algebra.}
Let \(T\) be the \(\kbar\)-vector space with basis \(E_\gamma\) for
\(\gamma\in\mathbb Z^{m_0v_0}\), with multiplication
\[
 E_\gamma E_\delta=(-1)^{B(\gamma,\delta)}E_{\gamma+\delta},
 \qquad B(\gamma,\delta)=\sum_{\rho=1}^{m_0}
                  \sum_{j>k}\gamma_{\rho j}\delta_{\rho k}.
\]
Bilinearity gives
\(B(\gamma,\delta)+B(\gamma+\delta,\epsilon)
=B(\delta,\epsilon)+B(\gamma,\delta+\epsilon)\), proving associativity.
The unit is \(E_0\), and \(E_\gamma\) has two-sided inverse
\((-1)^{B(\gamma,\gamma)}E_{-\gamma}\).
For \(y_{\rho j}=E_{e_{\rho j}}\), distinct generators in the same row
anticommute and generators in different rows commute. The ordered
Laurent monomials are exactly the basis elements \(E_\gamma\):
reordering the words using these relations therefore proves the
corresponding presentation, with no further relations.
With the translation-invariant lexicographic order on the exponent
lattice, the greatest term of a product of two nonzero finite sums
has exponent equal to the sum of their greatest exponents. The pair
of leading terms is the only pair with this exponent, so its
coefficient is nonzero. Thus \(T\) is a domain.

The elements \(Y_{\rho j}=y_{\rho j}^2\) are central, with their Laurent
monomials linearly independent. Write
\[
 C=\kbar[Y_{\rho j}^{\pm1}],\qquad k_0=\operatorname{Frac}(C).
\]
Unique decomposition of each exponent into an even vector and a
parity vector gives a free \(C\)-basis \(E_\epsilon\) of \(T\), where
\(\epsilon\in\{0,1\}^{m_0v_0}\). The central localization
\(\Delta_0=T\otimes_C k_0\) is a finite-dimensional domain. Left and
right multiplication by any nonzero element are injective
endomorphisms of a finite-dimensional \(k_0\)-space, hence surjective.
The resulting one-sided inverses coincide, proving that \(\Delta_0\)
is a division algebra.

Conjugation by \(y_{\rho j}\) is diagonal on the parity basis, with
eigenvalue \((-1)^{\sum_{k\ne j}\epsilon_{\rho k}}\).
For a central parity vector, in each row put
\(s_\rho=\sum_j\epsilon_{\rho j}\) in \(\mathbb F_2\).
The fixed-vector equations are
\(\epsilon_{\rho j}=s_\rho\) for every \(j\). Summing gives
\(s_\rho=v_0s_\rho=0\) because \(v_0\) is even. All parities vanish.
Since \(p\ne2\), the same diagonal calculation excludes every nonzero
noncentral basis coefficient of a central sum. The centre is exactly
\(k_0\). Consequently \(\Delta_0\) is a central division algebra of
degree \(e_0=2^{m_0v_0/2}\), which is prime to \(p\).

\paragraph{Commuting linear forms and the formal algebra.}
In \(\Delta_0[x]\), with the variables \(x_i\) central, put
\[
 S_\rho=\sum_j y_{\rho j}L_j,\qquad
 q_\rho=S_\rho^2=\sum_jY_{\rho j}L_j^2 .
\]
Mixed terms in each square cancel. Distinct \(S_\rho\) commute
because different rows commute. The \(q_2\times v_0\) coefficient
matrix of the \(L_j^2\) has rank \(q_2\).
Complete its rows to an invertible matrix over \(\kbar\). Its action
on the parameter vector \((Y_{\rho1},\ldots,Y_{\rho v_0})\) in each
row changes independent parameters by an invertible linear
transformation. Hence the \(m_0 q_2\) coefficients of all the
quadratics \(q_\rho\) are jointly algebraically independent over
\(\kbar\). In every field extension of the parameter field the
images of these coefficients remain algebraically independent over
the image of this same original field \(\kbar\), by injectivity of
the extension homomorphism. No independence over a larger field
containing some of the parameters is asserted.

Distinguish the formal variables \(z_\rho\) from the evaluated forms.
Define
\[
 A_0=k_0[x_1,\ldots,x_n,z_1,\ldots,z_{m_0}]
      /(z_\rho^2-q_\rho:1\le\rho\le m_0).
\]
All generators have degree one. Division by each successive monic
quadratic gives a free module over \(k_0[x]\) with squarefree
monomial basis \(z^\epsilon\) for \(\epsilon\in\{0,1\}^{m_0}\).
This argument needs no domain assumption on the intermediate rings.
There is an inclusion \(k_0[x]\subseteq A_0\), and a graded unital
evaluation \(A_0\to\Delta_0[x]\) fixing the \(x_i\) and sending
\(z_\rho\) to \(S_\rho\). The images commute and satisfy the defining
relations, so this is a well-defined morphism of algebras; global
injectivity of evaluation is unnecessary.

\begin{lemma}[Exclusion of small curves]\label{lem:curve}
For every algebraically closed extension \(\Omega/k_0\),
\(\Proj(A_0\otimes_{k_0}\Omega)\) contains no integral closed curve
of degree at most \(\Dcurv\), measured by \(\OO(1)\).
This exclusion persists under finite degree-preserving morphisms
of standard graded algebras, without assuming that those morphisms
are injective.
\end{lemma}

\begin{proof}
First note a fact about finite graded morphisms \(A\to A'\).
The quotient of \(A'\) by the extension of \(A_+\) is
finite-dimensional over the common coefficient field. Thus the
standard opens of \(\Proj A'\) defined by the images of the old
degree-one generators cover \(\Proj A'\). On such an open, defined
by a generator \(x\), dividing each homogeneous module generator
of the localized extension by the appropriate power of \(x\)
gives a finite degree-zero algebra over the degree-zero algebra of
\(A[x^{-1}]\). These affine maps give a finite morphism
\(\Proj A'\to\Proj A\); the trivializations by \(x\) identify the
pullback of \(\OO(1)\) with \(\OO(1)\). This holds even with a kernel.

Suppose that an integral curve \(T'\) of degree at most \(\Dcurv\)
exists over \(\Omega\). Its reduced image \(C'\) in
\(\mathbb P^{n-1}_\Omega\) is an integral curve: finiteness forbids
collapse to a point, and the morphism from the reduced source
factors through the reduced image. With
\(K_C=\Omega(C')\), \(K_T=\Omega(T')\), \(d=\deg C'>0\), the
degree formula for a finite morphism of integral proper curves
\cite[Tag~0AYZ]{stacks} gives
\[
 \deg T'=[K_T:K_C]\,d .
\]
It counts total field degree, including inseparable degree. In
particular \(d\le\Dcurv\).

\medskip\noindent
\emph{The Chow equation in positive characteristic.}
For the classical multidegree and field-of-definition statements over
perfect fields, see \cite[Sects.~3.16--3.18]{kollarChow}. We give
the curve-specific multiplicity and embedded descent arguments explicitly.
Write \(N_C=n-1\). On the smooth locus of \(C'\), linear forms
separate value and first derivative. Indeed, on \(x_j\ne0\) the
ratios \(x_i/x_j\) generate the cotangent space of the embedded
curve, so one of them has nonzero differential and the sections
\(x_j,x_i\) generate the first jet. The locus of singular points
is finite, since \(\Omega\) is perfect. In the affine space of
linear forms of dimension \(n\), the incidence of simultaneous
vanishing of value and first derivative at a moving smooth point
has dimension at most \(1+n-2=n-1\). Its image has proper closure.
Avoid also the finitely many hyperplanes of forms vanishing at
singular points. The resulting nonempty open parametrizes
hyperplane sections consisting of \(d\) distinct smooth points.
The length equals \(d\) by the degree of the hyperplane line
bundle \cite[Tag~0AYY]{stacks}. This argument also applies to the
generic hyperplane and after extending its function field: the
generic cut is finite \'etale of degree \(d\), irrespective of
whether \(p\) divides \(d\).

Consider the incidence of a point of \(C'\) together with two
hyperplanes containing it. Over \(C'\) it is a product of two
projective bundles of relative dimension \(N_C-1\).
It is integral of dimension \(2N_C-1\), and its image in the
product of the two dual projective spaces is closed and irreducible
by properness. Over the generic first hyperplane the fibre of
the image is a union of \(d\) hyperplanes in the second dual
projective space. Thus the reduced image is a hypersurface.
Pull it back off the zero vectors in the two affine spaces of
hyperplane coefficients \(A,B\), then take its closure. This is an
irreducible codimension-one closed subset, invariant under separate
scalar multiplication of \(A,B\). Its prime ideal in the polynomial
UFD has an irreducible bihomogeneous generator \(F(A,B)\),
determined up to a nonzero scalar.

We justify its bidegree with multiplicities, not just its zero
set. Choose \(x_j\) not identically zero on \(C'\). The generic
first hyperplane cut avoids \(x_j=0\); avoiding those finitely
many points is another nonempty open condition.
Over \(K_A=\Omega(A_1,\ldots,A_n)\), its finite \'etale cut splits
over a finite Galois extension \(K'/K_A\) into distinct points
\(c_1,\ldots,c_d\). Normalize each by \(x_j(c_\nu)=1\) and put
\[
 l_\nu(B)=\sum_i B_i x_i(c_\nu),\qquad
 g(B)=\prod_{\nu=1}^d l_\nu(B).
\]
The linears are distinct and pairwise nonassociated by the
normalization. Galois permutes them, so \(g\in K_A[B]\).
The ideal generated by \(F\) remains prime over \(K_A\), by
localization of the prime ideal, and it is not the unit ideal
since the generic fibre is nonempty. The product \(g\) vanishes
on this hypersurface after passing to an algebraic closure,
so it belongs to the prime ideal \((F)\) over \(K_A\)
(by faithful flatness and the Nullstellensatz, first a power
belongs to it). Conversely \(F\) vanishes on each hyperplane
\(l_\nu=0\) and hence is divisible by every \(l_\nu\) over \(K'\).
It follows that \(F\) and the squarefree product \(g\) are
associated over \(K'\). The second degree of \(F\) is \(d\);
by symmetry its first degree is \(d\). This proves the
multiplicity-one assertion without a separability assumption on
a Gauss map and without a characteristic-zero hypothesis.

\medskip\noindent
\emph{A field of definition with bounded transcendence degree.}
Normalize a nonzero coefficient of \(F\) to one. Let \(E\) be
the field generated by the normalized coefficients over
\(\kbar\), and \(F_C\) its relative algebraic closure in \(\Omega\).
This is algebraically closed (every root of a polynomial over
\(F_C\) in \(\Omega\) is algebraic over \(E\)). There are
\(\binom{N_C+d}{d}^2\) possible coefficients, giving the sharper bound
\[
 \trdeg_{\kbar}F_C=\trdeg_{\kbar}E
       \le \binom{N_C+d}{d}^{\!2}-1\le \dChow-1 .
\]
The curve is defined over \(F_C\) as an embedded reduced subscheme.
To see this, a point \(z\) lies on \(C'\) exactly when
\(F(A,B)=0\) for every pair of hyperplanes through \(z\).
If \(z\notin C'\), choose a hyperplane through \(z\) which does
not contain \(C'\), then a second through \(z\) avoiding the
finite first cut. Such a choice exists over the infinite field
\(\Omega\), proving the converse. On \(z_j=1\), substitute
\(A_j=-\sum_{i\ne j}A_i z_i\) and
\(B_j=-\sum_{i\ne j}B_i z_i\) into \(F\). The condition is
equivalent to vanishing of every resulting coefficient in the
remaining \(A,B\)-variables, polynomial equations over \(F_C\).
Taking their radicals in the coordinate charts gives compatible
closed subschemes (compatibility follows from the intrinsic
condition and the Nullstellensatz over \(F_C\)). They glue to a
reduced closed scheme \(C_0'\subset\mathbb P^{n-1}_{F_C}\).
It is geometrically reduced because \(F_C\) is perfect
\cite[Tag~020I]{stacks}; its base extension to \(\Omega\) has
exactly the points of \(C'\) and equals \(C'\) as a reduced
scheme. Irreducibility and dimension one descend by field
extension. This produces the actual embedded integral curve
over \(F_C\), with the restricted hyperplane bundle.

\medskip\noindent
\emph{Extraction of jointly independent quadratic blocks.}
Let \(a_\rho\) be the \(q_2\)-tuple of coefficients of \(q_\rho\),
and \(a=(a_1,\ldots,a_{m_0})\).
The independence over \(\kbar\) proved above implies
\[
 \trdeg_{F_C}F_C(a)
   =\trdeg_\kbar F_C(a)-\trdeg_\kbar F_C
   \ge m_0q_2-\dChow.
\]
We deliberately use the weaker integer budget \(\dChow\) in this
inequality, preserving the initial numerical choices. This holds
even if \(C'\) depends on all the parameters. Let
\(K_\rho=F_C(a_1,\ldots,a_\rho)\), \(K_0=F_C\), and
\(\tau_\rho=\trdeg_{K_{\rho-1}}K_\rho\).
Then \(0\le\tau_\rho\le q_2\), and
\(\sum_\rho(q_2-\tau_\rho)\le\dChow\).
At most \(\dChow\) rows fail to contribute their full \(q_2\)
independent parameters. Retain the indices \(\mathcal R\) with
\(\tau_\rho=q_2\), of cardinal \(s_C\ge m_0-\dChow\).
For each retained row its entire tuple is independent over the
preceding field, hence over the smaller field of the preceding
retained rows. This proves joint independence of all the retained
coefficients over \(F_C\), not merely separate independence.

\medskip\noindent
\emph{Simple, disjoint zero divisors.}
Over \(F_C\), choose \(x_j\) not identically zero on \(C_0'\);
put \(G=C_0'\setminus(\operatorname{Sing}C_0'\cup V(x_j))\).
The complement is finite. The space \(V\) of quadratic polynomials
has dimension \(q_2\). At every point some \(x_i^2\) is nonzero,
and on \(G\) the sections \(x_i^2,x_ix_k\), in a chart \(x_i\ne0\)
with a suitable \(k\), separate value and first derivative.
Thus vanishing of both imposes two independent linear conditions.
The incidence over \(G\) of this double vanishing in \(V\) is
a vector bundle of rank \(q_2-2\), so the closure of its image
has dimension at most \(q_2-1\). Likewise, the incidence of
two quadratics both vanishing at a moving point of \(G\) has
rank \(2q_2-2\) over \(G\), so the closure of its image in
\(V\times V\) is proper. At each excluded point the vanishing
of a value imposes one nontrivial linear condition.

These bad incidence closures are defined over \(F_C\) and
contain the respective incidence images after any extension:
the incidence morphisms factor through their closed reduced
image closures, since their source schemes (vector bundles over
a smooth integral curve) are reduced, and the factorizations
base change. Excluding their pullbacks for all single rows and
pairs of rows gives a nonempty open in \(V^{s_C}\); each condition
is a dense open, and the product is irreducible. The retained
tuple belongs to this open over \(\Omega\) by joint algebraic
independence. Accordingly each retained \(q_\rho\) is nonzero
on \(C'\), has only simple zeros in \(G_\Omega\), and has no zero
in common with another retained quadratic. Its zero set is
nonempty: a nowhere zero quadratic section would put the
projective curve in the affine chart \(D_+(q_\rho)\), making
it both affine and proper, hence finite
\cite[Tag~01WN]{stacks}, a contradiction. Equivalently, its
zero divisor has positive degree \(2d\).

\medskip\noindent
\emph{The degree obstruction.}
Put \(u_\rho=q_\rho/x_j^2\in K_C^\times\).
For each \(\rho\in\mathcal R\) choose a zero \(c_\rho\) of
\(q_\rho\). These are smooth points where \(x_j\) is a unit
after trivializing the line bundle. Their local rings are
discrete valuation rings, and
\[
 \operatorname{ord}_{c_\rho}u_\sigma
     =\begin{cases}1&\sigma=\rho,\\0&\sigma\ne\rho.\end{cases}
\]
It follows from parity of valuations that the classes of the
\(u_\rho\) in \(K_C^\times/(K_C^\times)^2\) are independent.

For clarity, over any field of characteristic different from
two, adjoining square roots of \(s\) independent square
classes gives degree \(2^s\). Inductively the products of the
first \(j\) roots with exponents zero or one form a basis, with
the \(2^j\) independent sign automorphisms. If the next element
were a square in this extension, a square root would be a
simultaneous eigenvector for all sign automorphisms, with
eigenvalues \(\pm1\), since its square lies in the base field.
The basis monomials have distinct characters, so the root would
be a base-field multiple of one basis monomial. Squaring would
contradict square-class independence. This proves the next
degree is two, and completes the induction.

The elements \(z_\rho/x_j\) on the original curve \(T'\) give
actual roots of \(u_\rho\) in \(K_T\) by the defining equations
of \(A_0\). Hence
\[
 [K_T:K_C]\ \ge\ 2^{s_C}\ \ge\ 2^{m_0-\dChow}
       =2^{\lfloor\log_2\Dcurv\rfloor+2}>\Dcurv.
\]
This contradicts \(\deg T'=[K_T:K_C]d\le\Dcurv\).
The argument applied to an arbitrary algebraically closed extension.

Finally, under any subsequent finite standard graded extension, its
finite projective morphism and the pullback of \(\OO(1)\) give the
same total degree formula on each integral curve. A curve of degree
at most \(\Dcurv\) would yield a curve of no greater degree in the
old projective scheme. Finiteness and the grading survive field
extension, proving persistence in the required universal form.
\end{proof}

\subsection{Inductive invariant and apolarity}

\begin{definition}[Inductive datum \(\II_i\)]
For \(n\ge i\ge0\), an inductive datum consists of the following simultaneous
data, relative to the fixed regular sequence.
\begin{enumerate}[label=(\roman*),leftmargin=*]
 \item A field \(k_0\supseteq\kbar\), with the sequence obtained
       by extension of scalars and with its fixed degree order.
 \item A central division algebra \(\Delta_0/k_0\) of degree
       \(e_0\) prime to \(p\).
 \item A finite-dimensional space \(U\) of formal degree-one
       generators, of dimension \(a\ge3\).
 \item A standard graded commutative algebra \(A=\Sym U/Q\),
       with \(Q\) generated in degrees one and two.
 \item A graded inclusion \(k_0[x]\subseteq A\) over which
       \(A\) is finite as a module.
 \item For every algebraically closed extension \(\Omega/k_0\),
       \(\Proj(A\otimes_{k_0}\Omega)\) contains no integral closed
       curve of degree at most \(\Dcurv\) with respect to \(\OO(1)\).
 \item A graded unital evaluation \(\ev:A\to\Delta_0[x]\)
       fixing the central variables \(x_i\) and taking the formal
       generators to pairwise commuting linear forms.
 \item For each \(j>i\), elements \(t_j\in A_1\) and homogeneous
       multipliers \(B_{jl},C_{jk}\) such that, in \(A\),
       \begin{equation}\tag{1}\label{eq:rows}
       t_j^{d_j}=c_j f_j+\sum_{l<j}B_{jl}f_l
                   +\sum_{k>j}C_{jk}t_k,\qquad c_j\in k_0^\times ,
       \end{equation}
       where the degrees of the multipliers are \(d_j-d_l\)
       and \(d_j-1\), respectively.
 \item All these conditions hold over the same \(k_0\), in the
       same presentation and evaluation. At a transition the old
       relations are transported by the map of presentations.
\end{enumerate}
\end{definition}

The \(k_0[x]\) inclusion concerns the specified polynomial
subalgebra, not an identification with the whole centre of a
larger algebra. The evaluation is not required to be injective
on \(A\), nor is \(A\) assumed reduced, integral or
Cohen--Macaulay. The space of presentation generators can be
redundant. Lifts of the central variables and the \(t_j\) in
\(U\) can be chosen arbitrarily; changing a lift by a relation
in \(Q_1\) changes the relevant expressions only by \(Q\).
When extending scalars in the geometric arguments, the scalar
extension of \(\Delta_0\) is used only as a central simple algebra;
it need not stay division.

The algebra constructed in Section~2.1, with no old rows,
satisfies \(\II_n\). Indeed, its degree \(2^{m_0v_0/2}\) is prime
to \(p\); the generator space has dimension \(n+m_0\ge3\);
the monic relations yield a finite inclusion, and the evaluation
and geometric exclusion were proved above. Regularity persists
by extension of fields. No inductive step is needed for this base.

Now fix \(1\le i\le n\) and an arbitrary inductive datum \(\II_i\).
Put \(b=d_i\), \(S_b=\Sym^b U\), and let
\[
 \mathfrak j=(Q,f_1,\ldots,f_i,t_{i+1},\ldots,t_n)
     \ \subseteq\Sym U,\qquad \jb=(\mathfrak j)_b .
\]
This ideal is generated in degrees at most \(b\). Its degree-\(b\)
part has no projective basepoint over any algebraically closed
extension of \(k_0\). In fact a projective point annihilating
\(\jb\) annihilates each homogeneous generator of \(\mathfrak j\):
multiply a generator of lower degree by a suitable power of
a nonzero coordinate. The point then satisfies \(Q\), the first
\(i\) forms and the old \(t_j=0\). Using the identities
\eqref{eq:rows} in increasing order of \(j\) forces the vanishing
of the remaining \(f_j\), because the \(c_j\) are nonzero.
The maximal regular sequence has finite-dimensional quotient,
so all \(x_i\) vanish at the point. Finiteness over \(k_0[x]\)
precludes such a projective point, as in the proof of
Lemma~\ref{lem:curve}. This proves the assertion.

As \(b! \ne0\) in \(k_0\), polarization identifies
\(S_b^\vee\) with the homogeneous forms of degree \(b\) on \(U\)
by \(\lambda\mapsto w_\lambda(u)=\lambda(u^b)\).
Let \(W\) be the image under this identification of the
annihilator of \(\jb\).
For \(q\in Q_r\), \(r=1,2\), the associated constant-coefficient
operator satisfies
\[
 q(\partial)w_\lambda(u)=
 b(b-1)\cdots(b-r+1)\lambda(q u^{b-r})=0 .
\]
Indeed \(q u^{b-r}\in\jb\), and the differentiation formula
holds termwise in a basis. All these identities commute with
field extension. The forms \(w\) are functions on \(U\);
the scheme \(\Proj A\) lies instead in \(\mathbb P(U^\vee)\).

\begin{lemma}[Simple-factor condition]\label{lem:simple}
For every algebraically closed extension \(\Omega/k_0\),
each nonzero member of \(W_\Omega\) has an irreducible factor
of multiplicity one.
\end{lemma}

\begin{proof}
Work over \(\Omega\). Suppose that all irreducible factors of
a nonzero \(w\in W_\Omega\) have multiplicity at least two.
Write \(w=P^r B\) for an exact irreducible factor power, so
\(P\nmid B\) and \(2\le r\le b<p\). For a linear relation \(q\in Q_1\),
divide the differential identity by \(P^{r-1}\) and reduce modulo
\(P\). For a quadratic relation \(q\in Q_2\), use
\[
 \partial_j\partial_k(P^r B)
 =r(r-1)P^{r-2}B P_jP_k
 +rP^{r-1}(B P_{jk}+P_jB_k+P_k B_j)+P^r B_{jk},
\]
where subscripts denote derivatives. Divide by \(P^{r-2}\)
and reduce modulo \(P\). All divisions here are by actual polynomial
factors. In the domain \(\Omega[U]/(P)\), cancellation of \(B\)
and of the nonzero scalars \(r,r(r-1)\) yields \(q(\nabla P)=0\)
for every linear or quadratic relation. Since \(\deg P<p\),
not all its derivatives vanish. Its smooth locus is nonempty
and the projective Gauss map there has image in \(\Proj A_\Omega\).

Suppose the Gauss map is nonconstant. Put \(m=\deg P\) and
\(Z_P=V(P)\subseteq\mathbb P(U_\Omega)\).
We can choose an integral plane section meeting two smooth
points with distinct Gauss values. If \(a=3\), the hypersurface
is already an integral plane curve. If \(a>3\), the incidence
of two distinct smooth points and a projective plane containing
their joining line is irreducible: it is a Grassmann bundle over
the complement of the diagonal in the product of the smooth
locus with itself. The condition of distinct Gauss values is a
nonempty open there. Successive geometric Bertini hyperplane
sections for the very ample embedding of the integral hypersurface
\cite[Tag~0G4F]{stacks} give integral plane sections meeting the
smooth locus densely. More explicitly, at each step the variety is an integral
projective hypersurface of dimension at least two in a linear
space. For Tag~0G4F, the full hyperplane system is basepoint-free;
two general successive hyperplanes meet it properly in a
nonempty locus of codimension two (by the projective dimension
theorem and avoidance of the finitely many components). A third
hyperplane can be chosen not to contain a component of that
intersection. These verify the codimension-two and base-locus
hypotheses of the cited geometric Bertini theorem. The field is
algebraically closed and the parameter space is the full
projective dual space. The general section is therefore
geometrically irreducible. The hyperplane system also separates
tangent directions on the smooth open, so a general section
is generically smooth there by transversality. As a hypersurface in a linear
space it has no embedded components, so is reduced. In the
Grassmannian of planes the locus of integral nonzero restrictions
is open: in local coordinates reducible ternary forms of fixed
degree form a closed locus by multiplication of projective
spaces of forms. On this integral-curve locus, meeting the smooth
locus is equivalent to the intersection of the plane with
\(Z_P^{\rm sing}\) having dimension at most zero (including the
empty intersection). The incidence of points in \(Z_P^{\rm sing}\)
on the universal plane is projective over the Grassmannian, so the
upper semicontinuity of its fibre dimension shows that this condition
is open. The nonempty open of such plane cuts meeting
the smooth locus pulls back to a nonempty open in the above
incidence. The two nonempty opens meet by irreducibility,
which gives the simultaneous choice. This avoids assuming that
an arbitrary cut through preselected points is general.

On the normalization \(\widetilde C\) of the chosen integral
plane curve, the partial derivatives define sections of a
line bundle of degree \(m(m-1)\). After removing their common
base divisor they give a nonconstant morphism of proper curves
onto the reduced image \(\Gamma\subseteq\Proj A_\Omega\). This
morphism is finite. The degree formula gives
\[
 [\Omega(\widetilde C):\Omega(\Gamma)]\deg\Gamma\le m(m-1)
 \le\Dcurv .
\]
The degree is again total, not just separable. The curve
\(\Gamma\) contradicts the preceding datum's curve exclusion.
If the Gauss map is constant with value \([v']\), Euler's identity
for \(P\) instead gives \(v'\cdot u=0\) on the smooth locus of
\(Z_P\), and hence on all of \(Z_P\). The irreducible \(P\)
must then divide a nonzero linear form, so is linear.
Thus under our repeated-factor assumption every irreducible
factor of \(w\) is linear.

Write \(w=c'\prod_\nu L_\nu^{r_\nu}\), with \(v_\nu=\nabla L_\nu\);
we already know \(q(v_\nu)=0\) for all generators of \(Q\).
On \(w\ne0\) put \(V'=\nabla w/w\). For a quadratic relation
the product rule gives
\[
 q(V')=\frac{q(\partial)w}{w}
                 +\sum_\nu r_\nu\frac{q(v_\nu)}{L_\nu^2}=0,
\]
by differentiating the rational functions \((\partial_j w)/w\).
The linear relations follow directly from the first derivatives.
Euler's identity for \(w\) shows \(\nabla w\ne0\) on this open.
If its projective direction varies there, the line joining two
points with distinct values gives a nonconstant rational map
to an integral image curve in \(\Proj A_\Omega\).
The restrictions of the partial derivatives to the line have
degree \(b-1\); removal of their common base divisor gives
a morphism of degree at most \(b-1\) with respect to the
hyperplane bundle. Its image has degree at most \(b-1\), again
contradicting the exclusion property.

Thus the gradient direction is constant. Choose coordinates
in which only one partial derivative can be nonzero.
The others vanish as polynomials by density. Since \(b<p\),
no positive exponent of any variable with derivative zero is
possible in a monomial of \(w\). Hence \(w\) is a nonzero scalar
times the \(b\)-th power of a linear form. Under the polarization
isomorphism its functional is a scalar times evaluation at the
corresponding projective point of \(\mathbb P(U^\vee)\).
Annihilation of \(\jb\) would make that point a basepoint,
contradicting what was proved above.
\end{proof}

For later use the simple-factor condition on a linear system over
an algebraically closed field is stable under algebraically closed
extension. Indeed the projective locus of nonzero degree-\(b\)
forms all of whose irreducible factors have multiplicity at least
two is the finite union, over tuples
\(\sum_\nu m_\nu r_\nu=b\) with \(m_\nu\ge1,r_\nu\ge2\),
of the images of products of projective spaces of degree-\(m_\nu\)
forms under \((P_\nu)\mapsto\prod_\nu P_\nu^{r_\nu}\).
These images are closed by properness and describe the locus
over every algebraically closed extension. If its intersection
with the projectivized linear system is nonempty after extension,
it was already nonempty over the original algebraically closed
field. This establishes the assertion without choosing irreducible
factors compatibly across fields.

\subsection{Nonredundancy and the cases of the induction}

Using the chosen lifts, put
\[
 V_b=Q_b+\sum_{l<i} f_l\Sym^{b-d_l} U
            +\sum_{j>i} t_j\Sym^{b-1} U,\qquad
 \jb=V_b+k_0 f_i .
\]
In fact \(f_i\notin V_b\). Otherwise the ideal of \(A\) generated
by the \(n-1\) elements \(f_l\) for \(l<i\) and \(t_j\) for \(j>i\)
would contain \(f_i\). Over an algebraic closure its projective
zero set would be empty by the basepoint argument in Section~2.2;
hence its quotient is finite-dimensional, by homogeneity and the
Nullstellensatz (and this property descends by scalar extension).
The homogeneous maximal ideal \(A_+\) has height \(n\):
\(A\) is finite integral over \(k_0[x]\), with this subring
embedded, and \(A/(x)\) is a finite-dimensional connected graded
algebra whose only prime is its positive ideal. Going-up for
the chain ending at \((x)\) gives height at least \(n\) for
\(A_+\); the dimension of \(A\) is \(n\) by integrality.
The generalized principal ideal theorem
\cite[Tag~00KD]{stacks} rules out the generation of an
\(A_+\)-primary-radical ideal by \(n-1\) elements. This proves
\(\jb=V_b\oplus k_0f_i\).

If \(W=0\), then \(\jb=S_b\). Pure powers span \(S_b\), since
\[
 b!\,u_1\cdots u_b=
 \sum_{I\subseteq\{1,\ldots,b\}}(-1)^{b-|I|}
                  \left(\sum_{j\in I}u_j\right)^b .
\]
Thus some \(u\in U\) satisfies \(u^b\notin V_b\). Write
\(u^b=c_i f_i+v_i\), with \(c_i\in k_0^\times\), \(v_i\in V_b\).
Expanding \(v_i\) by the definition of \(V_b\) and passing to
\(A\) gives \eqref{eq:rows} for \(j=i\), with \(t_i\) the
image of \(u\) and multipliers in the prescribed degrees.
All other components of the inductive datum remain unchanged. This
proves \(\II_i\Rightarrow\II_{i-1}\) in the zero case.

For the nonzero case \(W\ne0\), set \(s=\dim W\) and choose
the following parameters before making any further construction:
\[
 \begin{split}
 h&=\max\bigl(\{2\}\cup\{
       v_\ell(e_0)s(\ell^{v_\ell(b)}-1):\ell\mid e_0,\
                                      \ell\ {\rm prime}\}\bigr),\\
 M&=\max\{2h+4s+10,\dim S_b\},\qquad N=Ma,\\
 d&=N-s,\qquad c=M-2s+1,\qquad \kappa_0=M+2h+4 .
 \end{split}
\]
Here \(v_\ell\) is the usual prime valuation. In particular,
\(1\le s\le\dim S_b-1\), \(p\nmid e_0b\), and when \(e_0=1\)
the maximum defining \(h\) is \(2\).
No assumption is made on whether \(p\) divides \(M,s,h\).
The valuations determine \(h\) before the choice of any module in
the index argument.

Define \(\alpha:\jb\to k_0\) by \(\alpha(f_i)=1\) and
\(\alpha(V_b)=0\), and extend it linearly to \(S_b\).
On \(U^M\), consider \(\sigma((u_m))=\sum_m u_m^b\).
For \(w\in W\) let \(F_w((u_m))=\sum_m w(u_m)\).
Writing \(Y\) for the closed affine scheme cut out by these
equations and \(X=\Proj k_0[Y]\), the image of
\(\sigma|_Y\) factors scheme-theoretically through \(\jb\):
the linear equations for \(S_b/\jb\) pull back to precisely
the defining equations \(F_w\).
Consequently \(F_\alpha=\alpha\circ\sigma|_Y\) is independent
of the chosen extension of \(\alpha\).
Over any algebraically closed extension of \(k_0\), choose a basis
of \(S_b\) made of pure powers and express \(f_i\) in that basis.
Absorb each coefficient into a \(b\)-th root multiplying the
corresponding linear form, and append zero blocks to obtain
\(M\) blocks. The resulting nonzero tuple has
\(\sigma((u_m))=f_i\), and so belongs to \(Y\) with \(F_\alpha=1\).
In particular \(D_+(F_\alpha)\subseteq X\) is nonempty, even
before any integrality assertion. Its density will follow from
the geometric analysis of \(Y\) and \(X\) in the next section.

The data just obtained include the simple-factor condition for
every geometric member of \(W\) from Lemma~\ref{lem:simple}.
No division algebra for the new inductive datum has yet been obtained, and
no property of \(\II_{i-1}\) in the nonzero case is assumed.
The remaining construction starts from this exact scheme and
these parameters.

\section{Geometry of homogeneous parameter spaces}

We now study the geometry of the actual homogeneous system constructed
in Section~2.3. The corresponding complex parameter-space construction
and connectivity range have their antecedents in
\cite[Lemma~4.1 and Theorem~4.2]{dc}. We separate the elementary
geometric properties from the subsequent prime-to-characteristic
\'etale cohomology comparison.

Let \(k'\) be an algebraically closed field, let \(b\ge2\) be
invertible in \(k'\), let \(U\) have dimension \(a\ge2\) over \(k'\),
and let \(W\subseteq\Sym^b(U^\vee)\) be a space of dimension \(s\ge1\).
Assume, for the later cohomological argument, that every nonzero
member of \(W\) has an irreducible factor of multiplicity one. This
condition is preserved under algebraically closed extension, as
explained after Lemma~\ref{lem:simple}. It is supplied by that lemma
in the nonzero case of the induction. In the geometric lemma below
only the homogeneity, the invertibility of \(b\), and the numerical
bounds are used; the simple-factor condition is not needed there.

For \(h\ge0\) and \(M\ge2h+4s+10\), set
\[
 N=Ma,\qquad d=N-s,\qquad c=M-2s+1,\qquad
 \kappa_0=M+2h+4.
\]
Write \(\boldsymbol u=(u_1,\ldots,u_M)\in U^M\).
For a basis \(w_1,\ldots,w_s\) of \(W\), put
\[
 F_i(\boldsymbol u)=\sum_{m=1}^M w_i(u_m)\quad(1\le i\le s),
 \qquad
 R_Y=k'[U^M]/(F_1,\ldots,F_s),
\]
where \(k'[U^M]\) denotes the polynomial coordinate ring of \(U^M\).
Define
\[
 Y=\Spec R_Y,\qquad X=\Proj R_Y,\qquad X^\circ=X_{\rm sm}.
\]
In particular, \(Y\) and \(X\) are the schemes defined by the
displayed equations, without taking a radical. The definitions do
not depend on the chosen basis of \(W\). In the application to
Section~2.3, the field is an algebraic closure of the old centre
\(k_0\), and these schemes are the scalar extensions of the schemes
already constructed there.

\subsection{The cone and its linear sections}

\begin{lemma}\label{lem:geom}
The scheme \(Y\) is an integral normal complete intersection of
dimension \(d\), and its singular locus has dimension at most \(d-c\).
The projective scheme \(X\) is integral, normal and Cohen--Macaulay
of dimension \(d-1\); its singular locus has codimension at least
\(c\). Its smooth open \(X^\circ\) is nonempty and connected.

For each \(0\le j\le h\) there is a projective linear subspace
\(L_j\simeq\mathbb P^j_{k'}\) of \(\mathbb P^{N-1}_{k'}\) contained
in \(X^\circ\). A general linear subspace \(\mathbb P^{h+s}_{k'}\)
of the ambient projective space intersects \(X\) in a nonempty smooth
scheme \(D_h\) of pure dimension \(h\) contained in \(X^\circ\).
Scheme-theoretically \(D_h\) is a complete intersection of \(s\)
equations of degree \(b\) in that \(\mathbb P^{h+s}\). Its immersion
in \(X\), given by \(d-1-h\) linear equations, is regular. In both
descriptions the Koszul complex of the indicated equations resolves
its structure sheaf on the corresponding ambient scheme.
\end{lemma}

\begin{proof}
\emph{The deficient-rank locus.}
Consider the closed incidence in \(U^M\times\mathbb P(W)\)
defined by
\[
             \nabla w(u_m)=0\quad\text{for all }1\le m\le M,
             \qquad [w]\in\mathbb P(W).
\]
Here the gradient is the coordinate expression for the differential
of \(w\) on \(U\); its vanishing is intrinsic. For every nonzero
\(w\), one of its partial derivatives is a nonzero polynomial,
because
\[
           \sum_{\nu=1}^a z_\nu\partial_\nu w=bw .
\]
Thus its critical locus in \(U\) has dimension at most \(a-1\).
The same argument applies over the residue field of a point of
\(\mathbb P(W)\). The incidence has fibre dimension at most
\(M(a-1)\) over \(\mathbb P(W)\). For each irreducible component, take the reduced closure of its
image and use the generic fibre over that closure. Additivity of
transcendence degrees in the corresponding tower of function fields,
and dimension equal to transcendence degree for finite type integral
schemes over a field (\cite[Lemma~10.116.1, Tag~00P0]{stacks}),
give total dimension at most
\[
               s-1+M(a-1)=d-c .
\]
Projection from the projective parameter space \(\mathbb P(W)\)
is proper. Its image \(B\subseteq U^M\) is closed, with
\(\dim B\le d-c\).

On geometric points \(B\) is precisely the locus where the
Jacobian matrix of the \(F_i\) has rank less than \(s\): a nonzero
linear combination of its rows is zero if and only if the
\emph{same} nonzero polynomial \(w\in W\) has vanishing differential
at each of the \(M\) blocks. The subset \(B\) need not itself lie
in \(Y\).

\medskip\noindent
\emph{The original coordinate ring is a domain.}
By the height theorem \cite[Tag~00KD]{stacks}, every irreducible
component of the scheme \(Y\) has dimension at least \(N-s=d\).
Since \(c\ge2\), no such component is contained in \(B\). On the
open set where the Jacobian has full rank, inverting a nonzero
\(s\times s\) minor gives a standard smooth presentation of
relative dimension \(N-s\) (one may adjoin an inverse and its
defining equation to obtain a polynomial presentation).
The full-rank open is dense in each component, and the original
scheme is smooth of dimension \(d\) there
\cite[Tag~00T7]{stacks}. Hence each component has dimension exactly
\(d\), and the ideal of the \(F_i\) has height \(s\).

Every irreducible component contains the vertex. To see this,
give a component \(C\) its reduced structure. The closure of
the image of \(\mathbb G_m\times C\) under scalar multiplication
is irreducible and contains \(C\), so must be \(C\) itself.
For each closed point \(u\in C\), the map \(t\mapsto tu\) from
\(\mathbb A^1\) sends the punctured line into \(C\), and therefore
sends \(0\) into \(C\) as well.

Localize the polynomial ring at its homogeneous maximal ideal
\(\mathfrak m\). This is a regular local ring of dimension \(N\).
As all components contain the vertex, the localized quotient
has dimension \(d=N-s\). The Cohen--Macaulay regular-sequence
criterion \cite[Tag~02JN]{stacks} gives that \(F_1,\ldots,F_s\)
is a regular sequence in this localization. Regularity also holds
in the graded polynomial ring: at every step the kernel of
multiplication by the next \(F_i\) on the quotient by its
predecessors is a finite graded module. If nonzero, its homogeneous
proper annihilator is contained in \(\mathfrak m\), so its support
contains \(\mathfrak m\); its localization there cannot vanish.
This contradicts local regularity. The final ideal is proper
because the equations are homogeneous of positive degree.
We have proved the complete-intersection assertion for \(R_Y\),
not only for its reduction.

The quotient is Cohen--Macaulay, hence satisfies \(S_1\) and \(S_2\).
It satisfies \(R_0\) because the full-rank smooth open is dense
in each component. The reducedness criterion
\cite[Tag~031R]{stacks} now shows that \(R_Y\) is reduced.
At every closed point of \(Y\cap B\) the tangent space has
dimension greater than \(d\); such a point is not smooth.
Conversely full rank implies smoothness. Since \(k'\) is
perfect and the full-rank and smooth loci are open, this
identifies the singular locus as \(Y\cap B\) on underlying
closed sets. Its dimension is at most \(d-c\).
Equidimensionality and the dimension formula for varieties
over a field give codimension at least \(c\ge2\), so \(R_Y\)
satisfies \(R_1\). Together with \(S_2\), Serre's normality
criterion \cite[Tag~031S]{stacks} proves normality.
In a Noetherian normal scheme the irreducible components
are pairwise disjoint, since each local ring is a domain.
All components of \(Y\) contain its vertex, so there is only one.
This proves integrality.

\medskip\noindent
\emph{The punctured cone and projective geometry.}
Let \(z\) be one of the degree-one coordinates. On its standard
chart, writing \(R_Y[z^{-1}]_0\) for the degree-zero part,
\[
       R_Y[z^{-1}]
              \simeq R_Y[z^{-1}]_0[z,z^{-1}]
\]
as graded rings. Thus the complement of the vertex in \(Y\)
is the complement of the zero section in the tautological
line bundle \(\mathcal O_X(-1)\), and on each standard chart
it is a product with \(\mathbb G_m\).
The chart rings are domains. They are normal since a domain
whose Laurent polynomial extension is normal is normal
(an element of the fraction field integral over the original
ring lies in the extension and hence in its constant part).
They are Cohen--Macaulay, since the Laurent polynomial
extension is Cohen--Macaulay and quotienting by the regular
element \(z-1\) recovers the chart ring.
The dimension is \(d-1\), and smoothness is detected on the
products with \(\mathbb G_m\): at closed points over \(k'\)
the tangent dimension and the local dimension both increase by
one. Consequently the projective singular locus has dimension
at most \(d-c-1\) if nonempty, and codimension at least \(c\).

The numerical hypotheses give \(d>c\) and \(d>1\).
There are nonvertex points of full Jacobian rank.
The smooth open \(X^\circ\) is therefore nonempty, and is
connected because it is an open subset of an integral scheme.
The vertex of \(Y\) is singular: \(b\ge2\) makes the Jacobian
there zero, whereas \(s\ge1\) and \(d=N-s<N\).
It follows that
\[
          Y_{\rm sm}=\mathcal O_X(-1)^\times|_{X^\circ},
\]
where the superscript means removal of the zero section.
This is an identification of the actual smooth schemes.

\medskip\noindent
\emph{Linear subspaces in the smooth open.}
Fix \(0\le j\le h\), put \(q=j+s\), and choose \(\zeta\in k'\)
with \(\zeta^b=-1\); such a scalar exists because \(k'\) is
algebraically closed. The numerical bound gives \(2q\le M\).
Consider \(q\) independently varying linear maps
\(A_t:k'^{j+1}\to U\). They define the linear map
\[
 v\longmapsto
 (A_1v,\zeta A_1v,\ldots,A_qv,\zeta A_qv,0,\ldots,0)\in U^M .
\]
For every \(w\in W\) its image satisfies \(F_w=0\) as a polynomial
identity, by \(1+\zeta^b=0\). Thus the map factors
scheme-theoretically through \(Y\).

Let \(P\) denote the affine space of the tuples \((A_t)\), of
dimension \(qa(j+1)\). For fixed \([v]\in\mathbb P^j\) and
\([w]\in\mathbb P(W)\), the deficiency condition on the displayed
image is exactly
\[
                   \nabla w(A_t v)=0\quad(1\le t\le q).
\]
Indeed, the second block of each pair has differential multiplied
by \(\zeta^{b-1}\), and the zero blocks have zero differential.
For every nonzero representative \(v\), evaluation
\(A_t\mapsto A_tv\) is a surjective linear map onto \(U\).
The critical locus of \(w\) in \(U\) is proper, so for each
\(t\) the condition loses at least one dimension in its own
parameter space. Because these parameter blocks are independent,
the fibre of the bad incidence has dimension at most
\(qa(j+1)-q\). Adding the dimension \(j+s-1=q-1\) of the
two projective parameters gives
\[
                    \dim(\text{bad incidence})\le\dim P-1.
\]
The two projective parameter spaces make the projection of
this closed incidence proper, so its image is a proper closed
subset of \(P\). Choose a tuple outside that subset. For all
nonzero \(v\) the image then has full rank. In particular,
the linear map has trivial kernel, because a zero image would
have deficient rank. Its projectivization is a linear closed
immersion \(L_j\simeq\mathbb P^j\) with image in \(X^\circ\).
The hyperplane line restricts to the usual \(\mathcal O(1)\).
This construction is made independently for each \(j\);
no compatibility or group invariance of the \(L_j\) is needed.

\medskip\noindent
\emph{A smooth complete intersection of dimension \(h\).}
Write \(n_X=d-1\) and \(k_{\rm lin}=n_X-h\).
Our numerical assumptions give \(0<k_{\rm lin}\le N\) and
\(c>h\). Parametrize ordered \(k_{\rm lin}\)-tuples of linear
forms in the \(N\) ambient coordinates by an affine space \(T\)
of dimension \(k_{\rm lin}N\). The nonempty open of independent
tuples cuts out linear subspaces of dimension
\(N-1-k_{\rm lin}=h+s\).

For a fixed singular point of \(X\), containment in the common
zero locus imposes \(k_{\rm lin}\) independent linear conditions.
The incidence over the singular locus has dimension at most
\[
  \dim T-k_{\rm lin} + n_X-c=\dim T+h-c<\dim T .
\]
Its projection is closed by properness of the singular locus.
If the singular locus is empty this condition is unnecessary.

At a fixed smooth point \(x\) of \(X\), among tuples containing
\(x\), the differential of each linear form gives an arbitrary
element of the \(n_X\)-dimensional cotangent space of \(X\) at
\(x\), after a local trivialization of \(\mathcal O_X(1)\).
Surjectivity follows by restricting the affine linear coordinate
functions in an ambient standard chart to \(X\).
The condition that the \(k_{\rm lin}\) differentials be
dependent has codimension \(n_X-k_{\rm lin}+1=h+1\)
in the space of \(n_X\times k_{\rm lin}\) matrices.
For completeness, matrices of rank \(r\) have dimension
\(r(n_X-r)+rk_{\rm lin}\), by the choice of their image and then
a surjective map onto it. Among ranks below \(k_{\rm lin}\),
this expression is largest at \(r=k_{\rm lin}-1\),
giving the asserted codimension.

Thus the incidence of nontransversal tuples over the smooth
locus has dimension at most
\[
     \dim T-k_{\rm lin}-(h+1)+n_X=\dim T-1.
\]
The closure of its image in \(T\) has dimension at most
\(\dim T-1\), by the dimension of images of finite-type
morphisms. Here we use the closure, not an assertion of
properness over the open smooth locus. Excluding this closure,
the incidence over the singular locus, and the dependent tuples
leaves a nonempty open of \(T\). The conditions are invariant
under change of basis of the tuple, so describe a nonempty open
of the Grassmannian of the resulting linear subspaces
(the independent-tuple map to the Grassmannian is a locally
trivial frame bundle).
Choose the subspace there. The projective dimension theorem
gives nonempty intersection since
\(n_X+(h+s)-(N-1)=h\). At every point of the intersection, the
\(k_{\rm lin}\) differentials are independent in the smooth
cotangent space. The scheme-theoretic intersection \(D_h\)
is smooth of pure dimension \(h\).

In the ambient \(\mathbb P^{h+s}\) it is defined by the
restrictions of the original \(s\) equations \(F_i\).
Its homogeneous polynomial ring has \(h+s+1\) variables; the
quotient by these equations has dimension \(h+1\).
Indeed the punctured affine cone has dimension \(h+1\), and
no irreducible component can consist only of the vertex by
the height theorem, since \(h+1\ge1\). The argument at the
homogeneous maximal ideal used above, followed by the graded
support argument, shows that the restricted equations form
a regular sequence. Thus \(D_h\) is a complete intersection
of the indicated degrees and its degree-\(b\) Koszul complex
on \(\mathbb P^{h+s}\) resolves \(\mathcal O_{D_h}\).

On \(X\), the \(k_{\rm lin}\) linear equations defining that
same section are part of a regular system of local parameters
at points of \(D_h\), by transversality in the smooth locus.
Their Koszul complex is a locally free resolution on all
of \(X\): on the section the regular-sequence criterion applies
and off the section at least one equation is a unit after
trivialization, so the Koszul complex is contractible.
This remains true on the singular part of \(X\), which is
disjoint from the section. We have obtained both Koszul
descriptions without assuming \(X\) itself smooth.
\end{proof}

All these arguments work over every algebraically closed
extension of the coefficient field. In the application to a
smaller \(k_0\), the defining equations and the scheme structures
are the original ones of Section~2.3. The complete-intersection
assertion descends by faithful flatness, by testing the successive
multiplication kernels after field extension. The geometric
integrality and normality follow from the preceding proof over
every algebraically closed extension; no division assertion
about \(\Delta_0\) over the algebraic closure is used.
The projective subspaces and section of Lemma~\ref{lem:geom}
need only be chosen after extension to an algebraically closed
field. They need not be nested.

\paragraph{The nonvanishing open and the scalar action.}
For the geometric system of Section~2.3, \(F_\alpha\) is a
homogeneous form on the cone. The tuple constructed there,
with \(F_\alpha=1\), proves that its projective nonvanishing
open is nonempty. Only now, by geometric integrality, does it
follow that this open is dense, and that
\[
                    D_+(F_\alpha)\cap X^\circ
\]
is nonempty and dense. In particular \(F_\alpha\) is generically
nonzero; it stays so on any geometrically integral product
projecting dominantly to \(X\). This does not require the chosen
\(L_j\) or \(D_h\) to lie in the nonvanishing open.

The blockwise scalar group \(\mu_b^M\) acts linearly on \(U^M\),
preserving every \(F_i\) and the map
\(\boldsymbol u\mapsto\sum_m u_m^b\). It preserves the schemes
\(Y,X\), their smooth loci, and the nonvanishing open in the
application. Its action on the tautological line is genuine:
on the fibre above a projective point, it is the restriction
of the linear map on the ambient vector space to that
one-dimensional subspace. The dual action on \(\mathcal O_X(1)\)
is likewise a linearization. This gives the actual ambient
linear representation required later, rather than only a
projective action. No faithfulness in the projective linear
group is needed. The construction is defined over the old
coefficient field as a group-scheme action, and it restricts to
the subsequent groups once their homomorphisms into the scalar
group have been constructed. We do not assume the existence
of those torsors or their descent data at this stage.

The conclusions of Lemma~\ref{lem:geom} supply the geometric
hypotheses for the subsequent comparison: the smooth cone is the
tautological punctured line, the chosen planes have the ambient
hyperplane class, and the two scheme-theoretic Koszul resolutions
hold even on the singular ambient \(X\). These facts alone assert
no \'etale cohomology range; that comparison must be established
separately.

\subsection{The prime-to-characteristic cohomological range}

Write \(p=\operatorname{char}(k')\), allowing \(p=0\) in this section.
All cohomology in this subsection is on the small \'etale site.
For a prime \(\ell\ne p\) and \(v\ge1\), put
\(\Lambda_v=\mathbb Z/\ell^v\), and write \(\Lambda=\Lambda_1\).
Twists are denoted by \(\Lambda_v(m)\). Direct images \(Rf_*\)
are ordinary ones, in contrast to \(Rf_!\).
We retain the parameters and simple-factor hypothesis of Section~3.

\begin{lemma}[Cohomological range]\label{lem:etale-range}
For every \(\ell\ne p\), \(v\ge1\), \(m\in\mathbb Z\), and
\(0\le i\le\kappa_0=M+2h+4\), the inclusion
\(X^\circ\hookrightarrow\mathbb P^{N-1}_{k'}\) induces an isomorphism
\[
 H^i(\mathbb P^{N-1}_{k'},\Lambda_v(m))
 \longrightarrow H^i(X^\circ,\Lambda_v(m)).
\]
There is no requirement that \(\ell\nmid b\).
\end{lemma}

\begin{proof}
We first use the coefficient field \(\Lambda\).
We estimate the cohomology of the smooth cone rather than
invoke a Lefschetz theorem for a singular complete intersection.

\medskip
\noindent\textbf{Product and localization facts.}
The precise ordinary product theorem used here is
\cite[Lemma~59.97.8, Tag~0F1N]{stacks}.
Let \(K\) be a field and \(n>0\) invertible in \(K\).
Let \(T,S,V\) be finite type \(K\)-schemes with \(g:V\to S\).
For the projections \(a:T\times S\to T\), \(q:T\times S\to S\),
\(e:T\times V\to V\), and \(j=1_T\times g\), and complexes
\(E\) on \(T\), \(B\) on \(V\) of \(\mathbb Z/n\)-modules,
the canonical map
\[
 a^*E\otimes^{\mathbf L}q^*Rg_*B
 \longrightarrow Rj_*(j^*a^*E\otimes^{\mathbf L}e^*B)
\]
is an isomorphism. Products are over \(K\), and the inverse
images on these sites are exact. In particular over \(K=k'\),
for a product projection \(\pi:T\times V\to T\),
\begin{equation}\label{eq:constant-product}
 \underline{R\Gamma(V,\Lambda)}
 \xrightarrow{\sim} R\pi_*\Lambda .
\end{equation}
The underline denotes the constant complex. The map is induced
by pulling back the counit from \(V\); it respects units.
The absolute derived external-product formula over a separably
closed field for finite type schemes is Tag~0F1P, using the
constant-complex projection formula Tag~0F12.
For two arbitrary families on a common base, their relative
product map is the adjoint of the tensor of their two counits
(Tag~0F1E), but invertibility is not automatic.

We record the strictly local consequence for later use.
For separated finite type \(k'\)-schemes \(T,V\) and a geometric
point \(\bar x\) of \(T\), restriction induces
\[
 H^d(V,\Lambda)\xrightarrow{\sim}
 H^d(V\times_{k'}\Spec\OO^{\rm sh}_{T,\bar x},\Lambda)
\]
in every degree. Indeed, the projection is quasi-compact and
quasi-separated, so the strictly local stalk theorem
\cite[Theorem~59.53.1, Tag~03Q9]{stacks} computes the right
side as the stalk of \(R^d\pi_*\Lambda\). One may also take
the filtered colimit over affine pointed \'{e}tale neighborhoods
\(T'\) of \(\bar x\). These are of finite type over \(k'\).
The absolute product formula over the coefficient field sends
\(z\) from \(H^d(V,\Lambda)\) to \(1\otimes z\) in
\(\bigoplus_{a+b=d} H^a(T',\Lambda)\otimes H^b(V,\Lambda)\).
Restrict an injective resolution of \(\Lambda_T\) to each
neighborhood; this computes its cohomology
\cite[Tags~03F3, 03FA]{stacks}. Exactness of filtered colimits
identifies the colimit of those neighborhood cohomologies with
the cohomology of the stalk of the resolution, namely \(\Lambda\)
in degree zero and zero above degree zero. The colimit of the
product maps therefore gives the stated restriction isomorphism.
In particular no finite-type product theorem is applied directly
to the strict henselization.

We also use the localization triangle for an open immersion \(j\)
and complementary closed immersion \(i\),
\[
 j_!j^*B\longrightarrow B\longrightarrow i_*i^*B
 \longrightarrow j_!j^*B[1],
\]
where the four sheaf functors in the display are exact
\cite[Tag~0GKL]{stacks}. Ordinary direct images commute with
\'etale localization: restriction to a site object preserves
injective resolutions (Tag~03F3). For morphisms of finite type
schemes over \(k'\), direct images of finite constructible
coefficients have constructible cohomology
\cite[Th.~24.3]{milne}; see also \cite[Th.~1.1, finiteness theorems]{SGA45} and \cite[Th.~1.9]{illusie};
boundedness follows from finite cohomological dimension
\cite[Lemma~59.96.2, Tag~0F10]{stacks}.
In particular the cohomology of a finite type \(k'\)-scheme
with invertible finite constant coefficients is finite.
Affine-space acyclicity for such coefficients follows also
from the affine-line computation (Tag~03RR) and absolute
products.

\medskip
\noindent\textbf{Step 1: a homogeneous family and its stalk at zero.}
For a nonzero homogeneous polynomial \(f\) of degree \(b\)
on affine space \(\mathbb A^r\) put, on \(\mathbb A^1_t\),
\[
 A_f=Rf_*\Lambda,\qquad
 C_f=\operatorname{cofib}(\Lambda\longrightarrow A_f).
\]
Both complexes are bounded. Over \(\mathbb G_{m,t}\) the cover
\(t=u^b\) is finite \'etale since \(b\) is invertible in \(k'\).
The pulled-back family is \(F\times\mathbb G_{m,u}\) with
\(F=f^{-1}(1)\), by \((z,u)\mapsto(uz,u)\). By \'etale
locality and \eqref{eq:constant-product}, the pullback of \(A_f\)
is the constant complex \(R\Gamma(F,\Lambda)\), compatibly with
the unit. The cohomology sheaves of \(A_f\) and \(C_f\) on
\(\mathbb G_m\) are finite local systems trivialized by this cover.

Let \(j:\mathbb G_m\hookrightarrow\mathbb A^1_t\),
\(i_0:\{0\}\hookrightarrow\mathbb A^1_t\),
\(R_0=\OO_{\mathbb A^1,0}^{\rm sh}\) and
\(K_0=\operatorname{Frac}R_0\).
For any finite local system \(L\) trivialized by \(t=u^b\)
we claim that the actual restriction map
\begin{equation}\label{eq:punctured-trait}
 R\Gamma(\mathbb G_m,L)\longrightarrow
 R\Gamma(\Spec K_0,L|_{K_0})
\end{equation}
is an isomorphism. The ring \(R_0\) is a strictly henselian
DVR with residue field \(k'\) and uniformizer \(t\).
Its extension \(R_0[u]/(u^b-t)\) is a DVR with uniformizer
\(u\) by Tag~09EV, is henselian as a finite local algebra over
\(R_0\), and has residue field \(k'\). Its fraction field \(K_b\)
has degree \(b\) over \(K_0\) by Eisenstein. The two covers
of \(\mathbb G_{m,t}\) and \(\Spec K_0\) are connected torsors
for \(G=\mu_b(k')\), and their square is cartesian.

On the covering spaces the pulled-back coefficient is the
same constant finite vector space. For \(\Lambda\) itself,
the cohomology of \(\mathbb G_{m,u}\) is \(\Lambda\) in
degree zero, \(\Lambda(-1)\) in degree one, and zero above
degree one (Tag~03RR). For \(K_b\) use the Galois cohomology
interpretation (Tag~03QU). Its absolute Galois group is inertia,
as the residue field is algebraically closed. The wild subgroup
is pro-\(p\) (trivial for \(p=0\)) and the tame quotient is
\(\prod_{q\ne p}\mathbb Z_q(1)\), over all primes if \(p=0\).
Indeed, all prime-to-\(p\) roots of unity are already present
and adjoining roots of the uniformizer of those orders gives
the totally ramified tame extensions (Tags~0BUA, 09EV).
Invariants for a pro-group of order prime to \(\ell\) on discrete
\(\ell\)-torsion modules are exact: a lift of an invariant
element is fixed by an open normal subgroup, and averaging
over the finite quotient gives an invariant lift.
Hochschild--Serre removes the wild part and the prime-to-\(\ell\)
part of the tame quotient. For constant \(\Lambda\) the remaining
calculation is \(H^*(\mathbb Z_\ell,\Lambda)\).

Continuous cochains with finite discrete coefficients factor
through finite quotients by compactness, so this is the
filtered colimit of the cohomologies of \(C_{\ell^j}\), \(j\ge1\).
In the standard periodic resolution for \(C_n=\langle g\rangle\),
the differentials are \(g-1\) in odd degree and the norm
\(N_g=1+g+\cdots+g^{n-1}\) in even positive degree.
For the quotient \(C_{\ell n}\to C_n\), the group-ring
map preserves the odd differential and sends the norm to
\(\ell N_g\). Multiplying the ring map in degree \(d\) by
\(\ell^{\lfloor d/2\rfloor}\) gives a chain map lifting the
identity on the trivial module: the odd differential uses
equal powers in consecutive degrees and the even differential
uses the extra factor \(\ell\).
Precomposition computes inflation by comparison of resolutions.
With trivial \(\Lambda\)-coefficients all cochain differentials
are zero, and inflation is the identity in degrees zero
and one and zero in degrees at least two. The colimit is
thus \(\Lambda\) in degrees zero and one and zero above.

The Kummer sequence (Tag~03PK) identifies
\(H^1(\mathbb G_{m,u},\mu_\ell)\) with the group generated
by the class of \(u\), since the Laurent polynomial ring
has zero Picard group and units \(k'^* u^{\mathbb Z}\).
Likewise \(H^1(K_b,\mu_\ell)=K_b^*/K_b^{*\ell}\) is generated
by \(u\), since units of the strictly henselian DVR are
\(\ell\)-divisible by Hensel's lemma.
Restriction carries \(u\) to \(u\) and preserves the unit
in degree zero. It gives isomorphisms in all degrees, also
with any constant finite vector space.
In degree \(j\) of the two \v{C}ech nerves the schemes are
disjoint unions of \(|G|^j\) copies of the respective covers.
Restriction is compatible with every face and degeneracy,
including the coefficient action. The first-quadrant
\v{C}ech-to-cohomology spectral sequences (Tag~03OW) therefore
prove \eqref{eq:punctured-trait}; their filtrations in each
total degree are finite. There is no averaging by \(b\) or
replacement by ordinary \(G\)-invariants, even if \(\ell\mid b\).

By the strictly local stalk theorem (Tag~03Q9) for the
quasi-compact separated open immersion \(j\), the stalk of
\(Rj_*L\) at zero is \(R\Gamma(\Spec K_0,L|_{K_0})\).
The global-sections map to that stalk is
\eqref{eq:punctured-trait}, by the neighborhood restriction
description. Localization for \(Rj_*L\) gives
\[
 j_!L\longrightarrow Rj_*L\longrightarrow i_{0*}i_0^*Rj_*L
 \longrightarrow j_!L[1].
\]
Taking global sections, the second map is an isomorphism
and hence \(R\Gamma(\mathbb A^1,j_!L)=0\).
By the finite truncation filtration and exactness of \(j_!\),
the same vanishing holds for \(j_!j^*B\) whenever \(B\) is
bounded and the cohomology sheaves of \(j^*B\) are local
systems of the indicated kind. Localization now identifies
\(R\Gamma(\mathbb A^1,B)\) with \(i_0^*B\).
Taking \(B=C_f\), its global sections are the cofiber of
\(R\Gamma(\mathbb A^1,\Lambda)\to R\Gamma(\mathbb A^r,\Lambda)\),
zero by affine acyclicity and the unit. Thus \(i_0^*C_f=0\).
This calculates the stalk of an ordinary, generally nonproper
direct image without identifying it with cohomology of the
special fiber.

Write \(\widetilde R\Gamma(V,\Lambda)=
\operatorname{cofib}(\Lambda\to R\Gamma(V,\Lambda))\).
If \(F=f^{-1}(1)\) is nonempty and its reduced cohomology
vanishes through \(t_f\ge0\), the Kummer trivialization and
the stalk at zero give
\begin{equation}\label{eq:cf-bound}
 C_f\in D^{\ge t_f+1}(\mathbb A^1,\Lambda).
\end{equation}
Negative degree vanishing follows from injectivity of the
degree-zero unit on a nonempty scheme.

\medskip
\noindent\textbf{Step 2: two families and the inclusive endpoint.}
Let \(f,g\) be nonzero homogeneous polynomials of degree \(b\)
in disjoint variables. Use \(g'=1-g\) as the second map to
\(\mathbb A^1_t\), with \(A'_g,C'_g\) pulled back from
\(A_g,C_g\) by \(t\mapsto1-t\).
The fiber product is \(Z=\{f+g=1\}\) with map \(z=f:Z\to\mathbb A^1\).
The canonical relative product map is
\begin{equation}\label{eq:sum-product}
 A_f\otimes^{\mathbf L}A'_g\longrightarrow Rz_*\Lambda .
\end{equation}
On \(t\ne0\) use the \'etale Kummer cover that trivializes
\(f\). Write \(V_1\) for the new base, \(F=f^{-1}(1)\),
and \(g_1:B_1\to V_1\) for the other family. The product
is \(F\times B_1\), with \(q:F\times V_1\to V_1\)
and \(j=1_F\times g_1\).
Put \(P=R\Gamma(F,\Lambda)\), \(A=Rg_{1*}\Lambda\).
The product theorem with the constant factor \(F\) gives
\(q^*A\simeq Rj_*\Lambda\).
Apply it a second time with \(T=V_1\), \(S=\Spec k'\),
\(V=F\), and with \(A\) on \(T\), to obtain the composite
\[
 \underline P\otimes^{\mathbf L} A
 \xrightarrow{\sim} Rq_*q^*A
 \xrightarrow{\sim} Rq_*Rj_*\Lambda .
\]
Both applications involve finite type \(k'\)-schemes.
By adjunction the composite uses exactly the tensor of the
counits for the two families (Tag~0F1E); it is the pulled-back
map \eqref{eq:sum-product}, not just an abstract isomorphism.
Over \(t\ne1\) trivialize the second family instead.
These covers jointly cover the base in the \'etale topology.
Consequently \eqref{eq:sum-product} is invertible without
a general relative product theorem for two nonproper families.

The square obtained by tensoring the two units has iterated
cofiber \(C_f\otimes^{\mathbf L}C'_g\), by exactness of derived
tensor in both variables. Derived global sections preserve
finite cofibers (equivalently, use the total mapping cone
of the square of complexes). The first three corners
after taking sections are \(\Lambda\), with their unit
maps isomorphisms by affine acyclicity. Their homotopy
pushout is \(\Lambda\), and the induced map to the last
corner \(R\Gamma(Z,\Lambda)\) is the unit by
\eqref{eq:sum-product}. Consequently
\begin{equation}\label{eq:sum-cofiber}
 \widetilde R\Gamma(Z,\Lambda)\simeq
 R\Gamma(\mathbb A^1,C_f\otimes^{\mathbf L}C'_g).
\end{equation}
There is no additional shift.

If the two reduced cohomologies vanish through \(t_f,t_g\ge0\),
\eqref{eq:cf-bound} puts the tensor in degrees
\(\ge t_f+t_g+2\), as can be checked on stalks over
the coefficient field. It has zero stalk complex at
zero and one. Over \(V_0=\mathbb A^1\setminus\{0,1\}\)
its cohomology sheaves are finite local systems by the common
refinement of the two trivializing covers. Each cohomology
sheaf on \(\mathbb A^1\) is therefore \(j_{0!}E\) with
\(j_0:V_0\hookrightarrow\mathbb A^1\), as the canonical
extension-by-zero map is a stalkwise isomorphism.
Such a sheaf has no global sections: the germ at zero
of a section is zero, so it vanishes on an \'etale
neighborhood of zero. The open image of this neighborhood
meets \(V_0\). A section of a local system on connected \(V_0\)
is determined by its value at one geometric point. Hence the
section is zero everywhere.

In the hypercohomology spectral sequence for
\eqref{eq:sum-cofiber} the column index is nonnegative
and the row index is at least \(t_f+t_g+2\). At total
degree \(t_f+t_g+2\) the sole possible entry is the
degree-zero global sections of the first row, just proved
zero. Boundedness gives convergence. We obtain
\begin{equation}\label{eq:sum-bound}
 \widetilde H^i(\{f+g=1\},\Lambda)=0
 \qquad (i\le t_f+t_g+2).
\end{equation}
The endpoint is included. This fiber is nonempty (take
\(f=1\) and the other variables zero), and connected by
the degree-zero vanishing. The sum is again homogeneous
nonzero of degree \(b\); a simple factor of a partial
sum is not needed to repeat the procedure.

\medskip
\noindent\textbf{Step 3: single fibers and the incidence variety.}
For nonzero \(w\in W\), the fiber \(w(u)=1\) is smooth
by Euler's identity: the radial derivative is \(b\ne0\).
Projection along rays maps it onto \(D_+(w)\subset\mathbb P(U)\).
In a standard affine chart with radial coordinate \(z\)
the equation is \(z^b=1/w_j\), with \(w_j\) the
dehomogenized form. This defines a finite \'etale
\(\mu_b\)-torsor. Choose an irreducible divisor of
multiplicity one in the zero locus of \(w\).
In a chart containing its generic point, the corresponding
DVR of \(\mathbb P(U)\) has valuation \(v(w_j)=1\).
The equation \(T^b-w_j=0\) for \(z^{-1}\) is Eisenstein,
so the generic algebra is a field, for composite \(b\) as
well as prime \(b\). The cover of the smooth integral
base is normal, and each connected component dominates
the base because the map is open and finite. Its generic
field forces one component. Hence \(w=1\) is integral.
The proof holds over every algebraically closed extension
by the simple-factor hypothesis.

Iterating \eqref{eq:sum-bound} in the \(M\) disjoint
blocks starting at \(t_f=0\), we have with \(A_0=2M-2\)
\begin{equation}\label{eq:fiber-bound}
 H_w=\{\textstyle\sum_j w(u_j)=1\},\qquad
 \widetilde H^i(H_w,\Lambda)=0\quad(i\le A_0).
\end{equation}
Each \(H_w\) is nonempty, connected, and smooth of pure
dimension \(N-1\), by the radial derivative, for every
nonzero geometric \(w\) over an algebraically closed field.

Set \(U_0=\mathbb A^N\setminus Y\), \(B_0=W\setminus\{0\}\)
and
\[
 \mathcal H=\{(\boldsymbol u,w):\textstyle\sum_j w(u_j)=1\}.
\]
The projection \(\pi:\mathcal H\to U_0\) is locally a product
with \(\mathbb A^{s-1}\): on \(F_i\ne0\) solve linearly for
the \(i\)-th coefficient of \(w\).
By \eqref{eq:constant-product} and affine acyclicity the unit
\(\Lambda\to R\pi_*\Lambda\) is an isomorphism locally
and hence globally. Thus \(\pi^*\) identifies their
ordinary cohomology. The scheme \(\mathcal H\) is smooth of
pure dimension \(N+s-1\).
The projection \(q:\mathcal H\to B_0\) is separated, of finite
type and smooth of pure relative dimension \(N-1\) by the
relative radial Jacobian computation. It is compactifiable
by taking the closure of \(\mathcal H\) in
\(\mathbb P^N_{B_0}\), since it is closed in its affine chart.

\medskip
\noindent\textbf{Step 4: compact supports and the trace row.}
Write \(v_0=2N-2\). The geometric stalks of \(R^vq_!\Lambda\)
are \(H_c^v(H_w,\Lambda)\) by base change with compact
supports \cite[Lemma~63.12.2, Tag~0GK0]{stacks}, applicable
to this separated finite type morphism over a quasi-compact
quasi-separated base, with torsion coefficients.
Duality on the smooth connected fibers
\cite[Th.~24.1]{milne} and \eqref{eq:fiber-bound} show
vanishing for \(v>v_0\) and \(v_0-A_0\le v<v_0\).
The top row is identified by the trace morphism
\[
 R^{v_0}q_!\Lambda(N-1)\longrightarrow\Lambda.
\]
The relative trace theorem
\cite[Exp.~XVIII, Th.~2.9, Var.~2 and Rem.~2.10.1]{SGA4}
applies: \(q\) is compactifiable, smooth (thus flat of
finite presentation), satisfies the fiber dimension condition
with its whole source as the open in that theorem, and the
coefficient order is invertible. Trace commutes with base
change and is an isomorphism on each fiber, which has
one irreducible component of multiplicity one by smoothness
and connectedness. Thus the trace is an isomorphism of sheaves
and the top row is \(\Lambda(-(N-1))\), not merely a local
system of rank one.

The compact-support composition spectral sequence is
\[
 E_2^{u,v}=H_c^u(B_0,R^vq_!\Lambda)
 \quad\Longrightarrow\quad H_c^{u+v}(\mathcal H,\Lambda).
\]
Columns satisfy \(0\le u\le2s\) and rows \(0\le v\le v_0\).
For the bound \(2\dim\) for torsion cohomology over an
algebraically closed field see \cite[Th.~15.1]{milne};
for compactly supported cohomology use extension by zero
on a proper compactification (and reduction and finite
stratification if needed).
A differential \(d_r\), \(r\ge2\), entering the top row
would have source above it. A nonzero differential leaving
it would have \(v_0-r+1\le v_0-A_0-1\), thus
\(r\ge A_0+2=2M>2s\), impossible by the column bound.
All lower nonzero rows have total degree at most
\(v_0+2s-A_0-1\). With the top row permanent and at most
one contributing term in each indicated degree, convergence gives
\[
 H_c^{v_0+2s-i}(\mathcal H,\Lambda)
 \simeq H_c^{2s-i}(B_0,\Lambda(-(N-1)))
 \qquad(0\le i\le A_0).
\]
When \(2s-i<0\), both groups are zero.
Duality on the smooth \(\mathcal H\) of dimension \(N+s-1\)
and \(B_0\) of dimension \(s\), and the isomorphism via
\(\pi^*\), give equality of dimensions of their corresponding
ordinary cohomology groups for \(U_0\) and \(B_0\) in
degrees \(0\) through \(A_0\). We only claim dimensions here.
By the Gysin sequence for \(0\subset\mathbb A^s\)
\cite[Th.~16.1 and Cor.~16.2]{milne} and affine acyclicity,
\begin{equation}\label{eq:complement}
 \dim_\Lambda H^i(U_0,\Lambda)=
 \begin{cases}
 1 & i=0\text{ or }i=2s-1,\\
 0 & \text{otherwise}
 \end{cases}
 \quad(0\le i\le A_0).
\end{equation}

\medskip
\noindent\textbf{Step 5: from the complement to the smooth cone.}
Recall \(d=N-s\). For \(0\le i\le\kappa_0\) both
\(2d-i\) and \(2d-i+1\) are between zero and \(2N-1\):
indeed \(s\ge1\), \(N\ge2M\), and
\(\kappa_0\le2M-4s-6\). The compactly supported cohomology
of \(\mathbb A^N\) in these degrees vanishes, by duality
and affine acyclicity. The localization sequence for its
closed \(Y\) and open complement \(U_0\) gives
\[
 H_c^{2d-i}(Y,\Lambda)\simeq
 H_c^{2d-i+1}(U_0,\Lambda).
\]
Duality on smooth \(U_0\) identifies the dimension on
the right with \(\dim H^{2s+i-1}(U_0,\Lambda)\).
These indices are positive and in the range of
\eqref{eq:complement}, because
\[
 A_0-(2s+\kappa_0-1)=M-2h-2s-5\ge2s+5.
\]
The index equals \(2s-1\) exactly for \(i=0\). Hence
\(H_c^{2d-i}(Y,\Lambda)\) has dimension one for \(i=0\)
and zero for \(1\le i\le\kappa_0\).

Let \(Y^\circ=Y_{\rm sm}\) and \(S_Y=Y\setminus Y^\circ\)
with reduced structure. Lemma~\ref{lem:geom} gives
\(\dim S_Y\le d-c\); both \(2d-i-1\) and \(2d-i\)
are strictly greater than \(2(d-c)\) since
\[
 2c-\kappa_0-1=M-2h-4s-3\ge7.
\]
The compactly supported cohomology of \(S_Y\) in these
degrees vanishes. Localization induces
\(H_c^{2d-i}(Y^\circ,\Lambda)\simeq H_c^{2d-i}(Y,\Lambda)\).
Apply duality now on \(Y^\circ\), smooth of pure dimension
\(d\), not on the singular cone. We obtain
\begin{equation}\label{eq:smooth-cone}
 H^0(Y^\circ,\Lambda)=\Lambda,\qquad
 H^i(Y^\circ,\Lambda)=0\quad(1\le i\le\kappa_0).
\end{equation}
The degree-zero identification is by the unit.
For \(v\ge2\) the exact coefficient sequence
\[
 0\longrightarrow\Lambda_{v-1}\xrightarrow{\ \ell\ }
 \Lambda_v\longrightarrow\Lambda_1\longrightarrow0
\]
uses multiplication on representatives and reduction.
Inductively both adjacent terms for \(H^i(Y^\circ,\Lambda_v)\)
in the long exact sequence, namely \(H^i(Y^\circ,\Lambda_{v-1})\)
and \(H^i(Y^\circ,\Lambda_1)\), vanish for
\(1\le i\le\kappa_0\). Thus \eqref{eq:smooth-cone} holds for
all \(\Lambda_v\) without demanding degree \(\kappa_0+1\).
Connectedness gives the degree-zero assertion, and twists
do not affect vanishing over the algebraically closed field.

\medskip
\noindent\textbf{Step 6: Gysin and the actual restriction map.}
By Lemma~\ref{lem:geom}, \(Y^\circ\) is the complement of the
zero section of the tautological line bundle \(E=\OO_{X^\circ}(-1)\).
Write \(\rho:E\to X^\circ\) and \(s_0:X^\circ\to E\) for
its projection and zero section. The ordinary cohomology map
\(\rho^*\) is an isomorphism for \(\Lambda_v(m)\), by the
local product charts, the same product theorem with
\(n=\ell^v\), and acyclicity of \(\mathbb A^1\).
The Gysin sequence for the smooth codimension-one pair
\cite[Th.~16.1 and Cor.~16.2]{milne} identifies with
\begin{multline*}
 H^{i-1}(Y^\circ,\Lambda_v(m))\longrightarrow
 H^{i-2}(X^\circ,\Lambda_v(m-1))\\
 \xrightarrow{\ \cup c_1(E)\ }H^i(X^\circ,\Lambda_v(m))
 \longrightarrow H^i(Y^\circ,\Lambda_v(m)).
\end{multline*}
For the middle map, purity gives \(s_{0*}\) followed by
\(s_0^*\) under the identification of total-space cohomology
with base cohomology. The projection formula for this closed
immersion follows by pairing against compactly supported
classes on the total space: adjunction of Gysin and pullback
under duality and naturality of the cup product give
\(s_{0*}(s_0^*x\cup y)=x\cup s_{0*}(y)\) by perfectness.
This argument uses compact supports in the pairing, not
properness of the total space. The class \(s_{0*}(1)\)
is the class of the zero divisor
\cite[\S\S23--24, especially Rem.~24.2]{milne}.
The line bundle of that divisor is \(\rho^*E\), by its
tautological section; normalization of divisor classes
identifies its class with the Kummer first Chern class.
Pulling back gives \(c_1(E)\) as written.

For \(i=1\) the second group is zero by negative degree and
the last is zero by \eqref{eq:smooth-cone}, so \(H^1(X^\circ,
\Lambda_v(m))=0\); no assumption is made of vanishing
\(H^0(Y^\circ)\).
For \(2\le i\le\kappa_0\) both outside groups vanish, including
at the upper endpoint. Thus the middle map is invertible.
Writing \(H=c_1(\OO_{X^\circ}(1))\), we have \(c_1(E)=-H\).
Starting with the unit in \(H^0(X^\circ,\Lambda_v)\),
which is \(\Lambda_v\) by connectedness, iteration shows
that each even degree \(2j\le\kappa_0\), with twist \(j\),
is free of rank one on \(H^j\), and odd degrees are zero.
All other twists follow by tensoring with the corresponding
constant invertible coefficient module. The sign is a unit
also for \(\ell=2\).

The projective bundle theorem \cite[Th.~23.2]{milne} gives
the same generators on \(\mathbb P^{N-1}\) through \(2N-2\);
our bound is within that range since
\(\kappa_0\le2M-4s-6<2N-2\).
The actual inclusion restricts the ambient \(\OO(1)\)
to \(\OO_{X^\circ}(1)\). Naturality of Kummer Chern classes
and cup products carries every ambient power to the indicated
generator, and preserves degree-zero units. Thus restriction
itself is an isomorphism in all asserted degrees and twists.
\end{proof}

Together with Lemma~\ref{lem:geom}, this establishes the
geometric and cohomological hypotheses for the subsequent comparison
of finite primary homotopy types. It uses the simple-factor
condition for the particular parameter scheme of Section~2,
not a blanket assumption on arbitrary regular sequences.
It does not yet assert a comparison of algebraic \(K\)-theory
classes or a universal map out of \(K\)-theory.

\subsection{The tame curve and its pencils}\label{sec:tame}

We now specialize to the nonzero case, where the base contains
the algebraically closed constant field \(\kbar\) of characteristic
\(p>b\ge2\). The auxiliary curves and their Picard varieties are
constructed over \(\kbar\), and their scalar extensions will be used
over the algebraic closure \(\Omega\) of the old centre \(k_0\).
We write \(g_*=(g^{-1})^*\) for transport by a left action.
The curve construction follows \cite[Prop.~5.1 and Lemmas~5.2--5.3]{dc};
we supply the tame ramification and descent arguments here.

Choose a primitive \(b\)-th root \(\zeta\) in \(\kbar\).
In \(\mathbb P^{b-1}\), with coordinates \(p_0,\ldots,p_{b-1}\),
define \(C'\) by the \(b-2\) independent linear relations in the
\(D_j=p_j^b\) which annihilate both \((1)_j\) and \((\zeta^j)_j\).
There are unique degree-\(b\) sections \(z,u\), linear in the \(D_j\),
with \(D_j=z-\zeta^j u\). They do not vanish simultaneously,
and define a map \(C'\to\mathbb P^1_{[z:u]}\).
On the target open \(D_i\ne0\) the preimage has the equations
\[
 (p_j/p_i)^b=(z-\zeta^j u)/(z-\zeta^i u)\quad(j\ne i).
\]
The right sides are regular functions there. The \(b-1\) monic
equations in separate variables give a free algebra of rank
\(b^{b-1}\), with basis the monomials of exponents less than \(b\).
The opens cover the target, so the map is finite locally free.

Write \(s'=u/z\), \(K'=\kbar(s')\) and
\(f_j=(1-\zeta^j s')/(1-s')\), \(1\le j<b\).
We show that the generic algebra is a field, including for
composite \(b\). At \(s'=\zeta^{-i}\) with \(1\le i<b\),
the valuation of \(f_i\) is one and that of each other \(f_j\)
is zero. Inductively suppose the algebra obtained by adjoining
the first \(i-1\) roots is a field. In the completed field at
\(s'=\zeta^{-i}\), all these earlier radicands have \(b\)-th
roots by Hensel's lemma (their residues are nonzero and \(\kbar\)
is algebraically closed). The previous algebra therefore embeds
in the completion by choosing those roots. The restricted
valuation has group \(\mathbb Z\), since it contains the original
uniformizer and takes values in \(\mathbb Z\). The polynomial
\(T^b-f_i\) is Eisenstein there, hence irreducible over the
previous field. This proves the claimed total degree \(b^{b-1}\).
Each chart algebra, free over a domain, embeds in its generic
field and is a domain. They have the same generic point, so the
curve is integral with no additional vertical components.

At a geometric point of \(C'\) at most one \(D_j\) is zero.
If \(Q\) is a full-rank matrix of the defining relations, deleting
any one column leaves its rank \(b-2\): a nonzero row combination
supported at just one column cannot annihilate \((1)_j\).
The Jacobian on the affine cone is
\(Q\operatorname{diag}(b p_j^{b-1})\) and hence has rank \(b-2\)
away from the vertex. On a projective chart \(p_i\ne0\), the radial
vector lies in its kernel by homogeneity, so deleting column \(i\)
does not lower the rank there. The Jacobian criterion gives
smoothness. In particular \(C'\) is already a smooth projective
integral curve, and for \(b=2\) it is simply \(\mathbb P^1\).

The diagonal group \(D_b=\mu_b^b/\mu_b\), with the simultaneous
scalar subgroup divided out, acts faithfully by diagonal phases.
It gives all automorphisms of the extension over \(\kbar(s')\),
by independent multiplication of the \(b-1\) roots. A cyclic
permutation normalizes this group; choose its generator so that
transport acts on coordinates by \(p_j\mapsto p_{j+1}\) (indices
modulo \(b\)), and thus sends \(z\) to \(z\) and \(u\) to \(\zeta u\).
With \(t=(s')^b\), the group
\[
 G=D_b\rtimes C_b,\qquad e=|G|=b^b
\]
acts faithfully on \(C'\) over \(\mathbb P^1_t\). The extension
has degree \(e\) and is separable, so this is its full Galois group.

At each closed point of \(\mathbb P^1_{s'}\), the local complete
field is \(\kbar((\varpi))\), and all units have \(b\)-th roots.
At \(s'=\zeta^{-i}\), \(i\ge1\), just one radicand has a simple zero;
at \(s'=1\) all have a simple pole. In either case each completed
extension is \(\kbar((\varpi^{1/b}))\), of degree \(b\); outside
these places it is trivial. The radicands are units also at
\(s'=0,\infty\). The map \(t=(s')^b\) ramifies only at zero and
infinity, with index \(b\). It follows that \(C'\to\mathbb P^1_t\)
has branch places exactly \(0,1,\infty\), all of index \(b\).

Let \(D_0\) be the normalization of \(\mathbb P^1_t\) in
\[
 \kbar(t)(d_0),\qquad d_0^b=t(t-1)/(t-2).
\]
At the four distinct places \(0,1,2,\infty\), the orders of this
radicand are respectively \(1,1,-1,-1\). Eisenstein, applied to the
inverse root at \(2\), gives degree \(b\), and the extension is
cyclic. It is totally tamely ramified at these four places and
unramified elsewhere. Normalization of the smooth proper base curve
in this finite extension is finite, regular and proper, and smooth
over the perfect field \(\kbar\). Every nontrivial intermediate
extension is ramified at \(2\), since its inertia is the image of
the full cyclic inertia group. Since \(\kbar(C')\) is unramified
there, the two Galois fields intersect in \(\kbar(t)\).
They are linearly disjoint. Let \(C\) normalize \(D_0\) in the
compositum. It is consequently smooth, projective and integral,
and \(f:C\to D_0\) is Galois of degree \(e\) with group \(G\),
while \(C\to C'\) has degree \(b\).

At each common branch place on the \(t\)-line, the completed
local extensions of the two fields are the same subextension
\(\kbar((\varpi^{1/b}))\) of a separable closure of the complete
base field. Indeed unit factors have \(b\)-th roots and the
nontrivial uniformizer powers generate this field. At every other
place the completed extension from \(C'\) is trivial. The completed
fields of the compositum are generated by the corresponding
completed extensions (decomposing tensor products over the
completed base into their local field factors). Thus the relative
completed extension over \(D_0\) is trivial everywhere. In
particular \(f\) has ramification index one and separable residue
extension at every point. It is flat, since its finite local
modules are torsion-free over DVRs, and unramified, hence finite
\'etale. The \(G\)-action is free and transitive on each geometric
fiber, by the trivial decomposition groups at closed points
(and base change of the resulting finite \'etale isomorphism);
the map \(G\times C\to C\times_{D_0}C\) is an isomorphism
since it is one on geometric fibers of finite \'etale covers of
\(C\). In particular this is a genuine torsor. Tame
Riemann--Hurwitz \cite[Tag~0C1F]{stacks} gives
\[
 2g(D_0)-2=-2b+4(b-1),\qquad
 2g(C)-2=e(2g(D_0)-2).
\]
Hence \(g_0=g(D_0)=b-1\) and \(g_C=g(C)=1+e(b-2)\).
For \(b=2\), both genera are one and the \'etale degree is four.

Pull back \(\OO_{C'}(b)\) to the line bundle \(L\) on \(C\).
The monomial matrices before quotienting by the diagonal scalars
give an actual linearization on \(\OO_{C'}(b)\): the scalar group
\(\mu_b\) acts trivially in degree \(b\). It descends to a
\(G\)-linearization, and extends to \(L\) by the equivariant map
\(C\to C'\). The sections \(z,u,v'=\prod_j p_j\) have transported
weights \(1,\chi,\psi\), respectively. Here the generator of the
cycle has \(\chi=\zeta,\psi=1\), and the diagonal group has
\(\chi=1\) and \(\psi\) the product of its phases in the coordinate
transport convention. These are characters: the product is
unchanged by permutation and by simultaneous scalar multiplication.
An individual diagonal phase and the cycle show that
\((\chi,\psi):G\to\mu_b^2\) is surjective.
The identity
\[
 (v')^b=\prod_{j=0}^{b-1}(z-\zeta^j u)=z^b-u^b
\]
shows that \([u:v']\), as well as \([z:u]\), is basepoint-free.
Each pulls back \(\OO(1)\) to \(L\). The latter map has degree
\(b^{b-1}\) on \(C'\), and \(e\) on \(C\). Thus the pencil
\(\pi=[u:v']:C\to\mathbb P^1\) has degree \(e\) as well.
It is finite flat (a nonconstant morphism of smooth proper curves)
and separable because \(p\nmid e\). These data will also be used
in the matrix construction, but no matrix transport identity has
yet been asserted.

\subsection{The free Picard action and the effective phase torsor}
\label{sec:phase}

Let \(\operatorname{Pic}^d(C)\) denote the variety of line-bundle
classes of degree \(d\). Set
\[
\begin{gathered}
 B=(\operatorname{Pic}^0 C)^{M-1},\qquad
 P_{\rm pic}=(\operatorname{Pic}^1 C)^{M-1},\\
 Z=B\times P_{\rm pic},\qquad H=G^{M-1},\qquad e_1=e^{M-1}.
 \end{gathered}
\]
Each degree-one Picard variety is a torsor of its Jacobian and
is identified with it as a variety by choosing a rational
point of \(C\) over \(\kbar\); this identification is not taken
to be equivariant. \(H\) acts by factorwise left transport
on the two products.

The \(G\)-action on \(\operatorname{Pic}^1 C\) is geometrically
free. In fact, suppose over an algebraically closed extension
a nonidentity \(g\) of order \(m\) fixes a degree-one line class
\(J\). Choose an isomorphism \(g_*J\simeq J\). Its \(m\)-fold
transport composite is multiplication by a scalar, since the
curve is proper integral. Rescaling the isomorphism by an
\(m\)-th root of the inverse scalar gives a cyclic linearization.
The free quotient \(C/\langle g\rangle\) exists and the covering
has degree \(m\) \cite[Tag~07S7]{stacks}.
Faithfully flat descent of line bundles
\cite[Tag~023T]{stacks} would make \(J\) the pullback of a line
bundle on that quotient, whose pullback degree is a multiple of
\(m\). This contradicts degree one. This argument uses a cyclic
linearization only, not a simultaneous linearization by all of \(G\).
It excludes every geometric fixed point and hence gives freeness
as a finite constant group action.

Consequently \(H\) acts freely on \(P_{\rm pic}\) and on the
smooth projective geometrically integral variety \(Z\).
For \(S\le H\), the quotient \(V=Z/S\) is a scheme and
\(Z\to V\) a finite \'etale \(S\)-torsor by the free finite
group quotient theorem (Tag~07S7), since \(Z\) is projective
and the action is free. The quotient is smooth by \'etale descent,
and integral by connectedness and smoothness over the algebraically
closed field. It is separated of finite type by the quotient
construction; it is universally closed because closed subsets
after any base change pull back to closed subsets of the proper
cover, with the same image on the base. It is projective: tensor
the transports of an ample line on \(Z\) over all \(s\in S\).
Permutation of factors provides a genuine linearization, so the
tensor bundle descends, and its descent is ample by the finite
surjective criterion \cite[Tag~0B5V]{stacks}. The same reasoning
holds over every algebraically closed extension.

For \(m=2,\ldots,M\), use the two characters \(\chi_m,\psi_m\)
on the corresponding factor of \(H\). Define characters
\begin{equation}\label{eq:phase-chars}
 \lambda_M=1,\quad \lambda_{m-1}=\lambda_m\chi_m,\quad
 \eta_1=\lambda_1,\quad \eta_m=\lambda_m\psi_m\ (m\ge2).
\end{equation}
The actual representation on points of \(U^M\) is
\[
 \rho_H:H\longrightarrow\mu_b^M\subset\operatorname{GL}(U^M),
 \qquad h_1\longmapsto(\eta_1(h_1)^{-1},\ldots,\eta_M(h_1)^{-1}).
\]
The transported coordinate functions have weights \(\eta_m\).
It preserves each equation \(F_i\) of Section~3 because
the block degrees are \(b\). It induces actions on \(X,X^\circ\)
and a genuine ambient tautological linearization of \(\OO_X(-1)\)
and the dual one on \(\OO_X(1)\). No freeness on \(X\), nor
invariance of any particular plane, is required. The action
on \(Z\times X\) is free because of the \(Z\) factor.

For a prime \(\ell\mid e_1\), choose an \(\ell\)-Sylow \(S\le H\).
Let \(A_{\rm ph}=\rho_H(H)\) and \(A=\rho_H(S)\).
The latter is the \(\ell\)-primary component of \(A_{\rm ph}\):
the intersection of \(S\) with the normal kernel of \(\rho_H\)
is a Sylow of the kernel, so its image has order the full
\(\ell\)-part of \(|A_{\rm ph}|\). Since the image is abelian,
this determines that component. Put \(\rho=\rho_H|_S\),
\(K_S=\ker\rho\), and \(R=Z/K_S\).
The free quotients give
\[
 Z\longrightarrow R\longrightarrow V=Z/S.
\]
We use the right-torsor convention \(z\cdot g=g^{-1}z\) for
left actions. The \(A\)-torsor \(R\to V\) is precisely the
extension of structure group of \(Z\to V\) by \(\rho\):
after an \'etale trivialization of the \(S\)-torsor the fibers
are \(S/K_S=A\) and transition functions are the images by \(\rho\).
Choose a decomposition \(A\simeq\prod_{i=1}^{t_A}\mu_{\ell^{c_i}}\),
\(c_i\ge1\). As \(A[\ell]\subseteq\mu_\ell^M\), \(t_A\le M\).
This is a decomposition of the actual linear phase image,
not of its possibly smaller projective image. For trivial \(A\)
all products and torsors of phase groups below are trivial.

\subsection{Algebraic roots of the torsor}\label{sec:torsor-roots}

We now prove the lifting property required in the comparison.
For each \(r\ge0\), set \(G_r=\prod_i\mu_{\ell^{c_i+r}}\)
with transition morphisms the coordinatewise \(\ell\)-th powers,
and \(B_r=\ker(G_r\to A)\), where the map to \(A=G_0\) is the
coordinatewise \(\ell^r\)-th power.

\begin{lemma}[Compatible phase-torsor lifts]\label{lem:torsor-roots}
Over \(V\) (and after base change to \(\Omega\)), the actual
\(A\)-torsor \(R\to V\) admits finite \'etale \(G_r\)-torsors
\(P_r^V\) for every \(r\ge0\), with \(P_0^V=R\), consecutive
equivariant pushout identifications, and \(P_r^V/B_r\simeq R\)
as \(A\)-torsors. No trivialization of the higher lifts on \(Z\)
is required.
\end{lemma}

\begin{proof}
First work with \(f:C\to D_0\).
For a character \(\theta:G\to\mu_n\), \(n=\ell^c\), let
\(L_\theta\) be the line bundle of the character pushout of the
right torsor \(C\to D_0\), via the Kummer map to \(\operatorname{Pic}(D_0)[n]\).
The associated line uses the relation
\((x\cdot g,z)\sim(x,\theta(g)z)\).
It has degree zero, since its \(n\)-th power is trivial.
On \(C\) its tautological frame is \(e_x=[x,1]\).
The identity \(e_{gx}=\theta(g)^{-1}e_x\) shows that the inherited
left equivariance of \(f^*L_\theta\), in this trivial frame, sends
the fiber coordinate \(z\) at \(x\) to \(\theta(g)z\) at \(gx\).
This fixes the sign convention for the actual character line.

Let \(a_D:D\to\operatorname{Pic}^1 D\) send a point to its divisor
class. The norm on degree-one Picard varieties is the morphism
\[
 \operatorname{Nm}:\operatorname{Pic}^1 C\to\operatorname{Pic}^1 D_0,
 \qquad \operatorname{Nm}\,a_C=a_{D_0}f .
\]
Indeed the line norm in families of a finite locally free
map is \(\det f_*J\otimes(\det f_*\OO_C)^{-1}\);
formation commutes with base change \cite[Tag~0BD2]{stacks}. Here after an \'etale
trivialization it is the tensor product of the lines on the
sheets. This description shows multiplicativity, invariance under
permutations by \(G\), and norm of a line from the parameter
base equal to its \(e\)-th power. It therefore induces a morphism
on relative Picard functors and, by representability, on Picard
varieties. The divisor of the norm of a rational section is the
pushforward of its divisor, as is also seen sheetwise.
Over an algebraically closed field the norm preserves the degree,
and the point-divisor formula gives the displayed identity.
The map \(a_C\) is \(G\)-equivariant, and the norm is invariant
under \(G\). These are identities of morphisms, not choices of
translations of Picard varieties.

Abel pullback is the isomorphism
\[
 a_D^*:\operatorname{Pic}^0(\operatorname{Pic}^1 D)
     \xrightarrow{\sim}\operatorname{Pic}^0(D)
\]
for both \(D=C,D_0\), by Jacobian autoduality
\cite[Th.~6.6, Lemma~6.9 and Rem.~6.10(c)]{milnejac}.
Choosing a rational point identifies this with the usual
Abel--Jacobi pullback; translations do not affect the assertion
on \(\operatorname{Pic}^0\).
There is therefore a unique degree-zero Picard class \(M_\theta\)
on \(\operatorname{Pic}^1 D_0\) pulling back to \(L_\theta\);
\(M_\theta^n\) is trivial. Choose a representative.
The line \(N_\theta=\operatorname{Nm}^*M_\theta\) on
\(\operatorname{Pic}^1 C\) is algebraically trivial and
has the equivariance inherited from the invariant norm.
Its Abel pullback, as an equivariant line, is \(f^*L_\theta\).
Since this is ordinarily trivial, injectivity on
\(\operatorname{Pic}^0\) shows that \(N_\theta\) is ordinarily
trivial too. In an ordinary trivialization its linearization
is a character: the multipliers are units on a proper integral
variety, hence constants, and the cocycle identity is the character
identity. Changing the trivialization by a global unit cannot change
it. Pullback by \(a_C\) preserves the character, so the frame
calculation on \(C\) proves that the character is exactly \(\theta\).
Thus the norm pullback is the trivial line with the specified
\emph{equivariant} character, not merely an ordinarily trivial line.

Next let \(a_i:A\to\mu_{\ell^{c_i}}\) be the coordinate projection.
Extend \(a_i\rho\) from \(S\) to \(H\) by projecting the abelian
image \(A_{\rm ph}\) onto its primary component \(A\) and composing
with \(a_i\) and \(\rho_H\). This yields a character
\(\theta_i=\prod_{m=2}^M\theta_{i,m}\), where \(\theta_{i,m}\)
are the restrictions to the \(G\)-factors. This factorization
does not require the groups \(G,S\) themselves to be abelian.
Let \(M_{i,m}=M_{\theta_{i,m}}\) on \(\operatorname{Pic}^1 D_0\).
The maps from \(Z\) to the norm targets of its \(P_{\rm pic}\)
factors are \(H\)-invariant. Thus they descend to morphisms
\(n_m:V\to\operatorname{Pic}^1 D_0\) by the quotient sheaf
property. Define the line on \(V\)
\[
 \mathcal L_{i,0}=\bigotimes_{m=2}^M n_m^*M_{i,m}.
\]
Its pullback to \(Z\) is trivial, with character \(a_i\rho\)
under the left \(S\)-action, by the exact norm character
calculation above. The line of the coordinate pushout of
\(R\to V\) (equivalently of \(Z\to V\) by \(a_i\rho\))
has exactly the same pullback with equivariance, by the frame
formula. Fully faithful fpqc descent of invertible sheaves
now identifies these lines \emph{on \(V\)}.
Comparing just the ordinary pullbacks on \(Z\) would not suffice.

Choose recursively in the abelian variety
\(\operatorname{Pic}^0(\operatorname{Pic}^1 D_0)\) classes
\(M_{i,m,r}\), beginning at \(M_{i,m,0}=M_{i,m}\), such that
\(M_{i,m,r+1}^{\ell}\simeq M_{i,m,r}\).
Multiplication by \(\ell\) on this abelian variety is a finite
locally free map of positive degree (Tag~0BFG), hence surjective
on the points over \(\kbar\). Each class has order dividing
\(\ell^{c_i+r}\). This constructs successive roots over the
constant field, not roots of characters inside a fixed finite group.
The lines
\[
 \mathcal L_{i,r}=\bigotimes_{m=2}^M n_m^* M_{i,m,r}
\]
on \(V\) satisfy
\(\mathcal L_{i,r+1}^{\ell}\simeq\mathcal L_{i,r}\) and
\(\mathcal L_{i,r}^{\ell^{c_i+r}}\simeq\OO_V\).

The Kummer exact sequence \cite[Tag~03PK]{stacks} identifies
\(H^1_{\rm et}(V,\mu_n)\) with \(\operatorname{Pic}(V)[n]\)
for \(n\) prime to \(p\): \(V\) is proper integral over
\(\kbar\), so its global units are \(\kbar^*\), which is
\(n\)-divisible. This also holds over \(\Omega\). The classes
\(\xi_{i,r}\) corresponding to \(\mathcal L_{i,r}\) for
\(n=\ell^{c_i+r}\) are thus uniquely determined.
The map of coefficients \(\mu_{\ell n}\to\mu_n\), taking
the \(\ell\)-th power, corresponds to the \(\ell\)-th tensor
power in Picard groups (by the map of Kummer sequences).
The \(\xi_{i,r}\) are consequently compatible under these
maps. At level zero, injectivity of Kummer and the line
identification on \(V\) show that \(\xi_{i,0}\) is the class
of the coordinate pushout of the actual \(A\)-torsor.

Represent each class by a finite \'etale torsor; their products
over \(V\) give the \(G_r\)-torsors \(P_r^V\). A torsor for a
product of these groups is the product of its coordinate pushouts,
as is checked on a common trivializing cover. Thus equality
of coordinate classes proves the required isomorphism of
actual \(A\)-torsors \(P_r^V/B_r\simeq R\). We take \(P_0^V=R\)
and choose, successively, isomorphisms from the pushout of
\(P_{r+1}^V\) to \(P_r^V\); these exist by the class equalities.
Compositions give identifications between arbitrary levels.
All quotients, norms and pushouts used here commute with
extension to \(\Omega\); no comparison theorem, new division
algebra, or higher trivialization over \(Z\) has been used.
\end{proof}

This establishes the geometric hypotheses for the next comparison.
The choice of representatives and of successive identifications
is not a claim of a canonical classifier. Passage to coherent
classifying maps and the comparison of individual classes
will be proved separately. The matrix transport and index
arguments are likewise not part of this construction.

\section{Primary homotopy comparison}\label{sec:primary}

The comparison used below is formulated in spaces, with homotopy
limits, homotopy fibres and coherent actions throughout. In particular,
a point of a fibre of a map of spaces includes a path in the base.
We use \(\Omega\) for an algebraically closed ground field in this
section and \(\ell\) for a prime invertible in \(\Omega\). Put
\(k_\ell=\mathbb F_\ell\).

\subsection{Finite primary targets and sections}

Let \(\mathcal S\) denote the category of spaces in the
\(\infty\)-categorical sense. Write \(\mathcal C_\ell\) for its full
subcategory of \(\ell\)-finite spaces: a space in this subcategory
is truncated, has a finite set of components and, at every basepoint,
has finite \(\ell\)-groups as its homotopy groups in positive degrees.
Neither connectedness nor abelianness of the fundamental group is
required. This is the primary version of
\cite[Definition~2.4.1]{dagxiii}. The category is essentially small
and closed under finite limits and retracts. Indeed the fibres
of \(D\times_E D'\to D\times D'\) are path spaces in \(E\).
A nonempty such fibre is equivalent to a loop space of \(E\);
it has finitely many components and higher homotopy groups of
\(\ell\)-power order. The exact homotopy sequences give the same
properties for the pullback, using subquotients and extensions
of finite \(\ell\)-groups. Truncation is bounded by the maximum
of the truncation bounds of the three spaces.
The terminal object, products and retracts have the required
properties as well.

For a scheme \(S\) let
\[
 \mathcal X_S=\operatorname{Shv}(S_{\rm et};\mathcal S),
 \qquad S[D]=\Gamma_S\Delta_S D .
\]
Here \(\Delta_S:\mathcal S\to\mathcal X_S\) is the
left-exact constant-object functor, left adjoint to global sections
\(\Gamma_S\). We work with sheaves of spaces, without imposing
hypercompletion. Each truncated object of this topos is hypercomplete,
but no assertion about conservativity of points on arbitrary
objects is needed. A morphism \(f:S'\to S\) gives the actual map
\(S[D]\to S'[D]\) by inverse image, using
\(f^*\Delta_S D\simeq\Delta_{S'}D\). For an \'{e}tale representable
\(V\to S\), its slice topos is \(\mathcal X_V\), and
\(\operatorname{Map}_{\mathcal X_S}(V,\Delta_S D)=V[D]\).
All these assignments preserve the specified functorial compositions.
In particular \(S[-]\) preserves finite limits.

The shape of \(\mathcal X_S\) is represented by \(\Gamma_S\Delta_S\)
\cite[Definition~7.1.6.3]{htt}. Its primary \'{e}tale shape is
the restriction of this left-exact functor \(S[-]|_{\mathcal C_\ell}\), that is, as
an object of the opposite of the category of left-exact
functors \(\mathcal C_\ell\to\mathcal S\)
\cite[Remark~7.1.6.2 and Corollary~5.3.5.4]{htt}. For a pro-object represented by
levels \(Z_i\) this functor is
\(\operatorname*{colim}_i\operatorname{Map}(Z_i,-)\), with a
filtered indexing category for the colimit. Comparisons in this
paper are comparisons of these functors on the indicated finite
targets. If a level presentation is used, truncating each level
at \(m\) represents the restriction to \(m\)-truncated targets,
by the truncation adjunction. Equivalence of the restricted functors
is thus equivalence of the corresponding truncated pro-objects.
No sequential presentation by CW complexes is required.

Write \(K_n=K(k_\ell,n)\) for \(n\ge0\), with its zero point.
The constant-object functor preserves its structure as an
Eilenberg--Mac Lane object. For truncation use the iterated
diagonal criterion and preservation of finite limits; for
connectivity use preservation of effective epimorphisms
(their Cech nerves and realizations are preserved) and the
iterated diagonal criterion for connected morphisms.
It also preserves pointed loop objects, since these are
pullbacks. For \(n>0\) the pointed object \(\Delta_S K_n\)
is therefore \(n\)-truncated and \((n-1)\)-connected,
with successive loop identifications
\(\Omega(\Delta_S K_n)\simeq\Delta_S K_{n-1}\).
Its \(n\)-fold loop object is the discrete abelian group
\(\Delta_S k_\ell\). Thus it is the Eilenberg--Mac Lane
object of the constant coefficient sheaf in degree \(n\);
for \(n=0\) it is the constant discrete group itself.
Consequently there are natural identifications
\begin{equation}\label{eq:em-sections}
 \pi_i(S[K_n],0)=H^{n-i}_{\rm et}(S,k_\ell)\quad (0\le i\le n).
\end{equation}
The homotopy groups above \(n\) vanish; addition translates
the calculation at zero to every component.

The identification with ordinary sheaf cohomology is as in
\cite[Definition~7.2.2.14 and Remark~7.2.2.17]{htt}.
We give the naturality argument explicitly.
Use an injective resolution of \(k_\ell\) in the category
of \emph{abelian} sheaves, truncate cohomologically at \(n\)
with the kernel of the outgoing differential in degree \(n\),
and shift to apply Dold--Kan. This gives the Eilenberg--Mac
Lane object and its section cohomology. On restriction to a
slice, injectives remain injective
\cite[Tag~03F3]{stacks}. More generally \(f^*\) on abelian sheaves
is exact and preserves the kernel in the truncation.
The pulled-back resolution admits a comparison morphism to an
injective resolution of \(f^*k_\ell\), extending its identity;
the two resolutions need not both be injective. The induced
Dold--Kan map gives the canonical map of pointed Eilenberg--Mac
Lane objects (it induces the prescribed coefficient map).
Comparison of resolutions, up to chain homotopy, therefore
identifies the resulting pullback with the ordinary cohomology
pullback. This establishes \eqref{eq:em-sections} for arbitrary
scheme morphisms, not just \'{e}tale ones. In computations using
complexes of \(k_\ell\)-module sheaves we use the natural
comparison of module and abelian sheaf cohomology
\cite[Tag~03FA]{stacks}; an arbitrary abelian injective resolution
is not asserted to consist of \(k_\ell\)-modules.

\begin{lemma}[Detection in a bounded range]\label{lem:primary-range}
Let \(\Phi,\Psi:\mathcal C_\ell\to\mathcal S\) preserve finite
limits, and let \(\alpha:\Phi\to\Psi\) be natural. Suppose the
maps
\[
 \pi_0\Phi(K_j)\longrightarrow\pi_0\Psi(K_j)
\]
are isomorphisms for \(0\le j\le m\) and injective for
\(j=m+1\), where \(m\ge0\). Then \(\alpha_D\) is an
equivalence for every \(m\)-truncated \(D\in\mathcal C_\ell\).
In particular, isomorphisms on the indicated groups in all
degrees detect equivalences on all primary targets.
\end{lemma}

\begin{proof}
Both functors preserve the abelian group objects \(K_j\)
and their loop identifications, so their values are group-like
with the zero point. For \(i\le j\) the homotopy group at zero
is identified with \(\pi_0\) of the value at \(K_{j-i}\), and
for \(i>j\) it vanishes. Thus \(\alpha_{K_j}\) is an equivalence
for \(j\le m\); \(\alpha_{K_{m+1}}\) is a monomorphism of
spaces, since it is injective on components and an isomorphism
on positive homotopy groups at all source basepoints, using
translation. For \(C=K_{j+1}\) and \(1\le j\le m\),
\[
 *\times_{\Psi(C)}\Phi(C)\simeq *
\]
over the zero point, which has its prescribed lift. This holds
even for \(j=m\).

For a connected \(m\)-truncated primary target \(D\), the
principal Postnikov refinement of
\cite[Lemma~2.4.16 and its proof]{dagxiii} gives a finite tower
\[
 D=D_0\longrightarrow D_1\longrightarrow\cdots
 \longrightarrow D_s=*,\qquad
 D_i\simeq D_{i+1}\times_{K_{j_i+1}}*,
 \quad 1\le j_i\le m.
\]
To see the bound in this reference, at a highest nonzero
degree \(j\) the refinement removes a subgroup of order \(\ell\)
fixed under monodromy. For \(j=1\) use the centre of a finite
\(\ell\)-group; for \(j\ge2\) the action of the finite
fundamental \(\ell\)-group on the nonzero \(\ell\)-torsion in
\(\pi_j\) has a nonzero invariant, by the orbit count on that
torsion group. The resulting principal fibre \(K_j\) is
classified in degree \(j+1\); the quotient decreases the
order in degree \(j\), without increasing the truncation
bound. This is the principal-fibration construction of
the cited proof, not an inference from orders of homotopy
groups alone. At a stage \(D_i=Y\times_C *\), if
\(\Phi(Y)\to\Psi(Y)\) is an equivalence, the composition
\[
 \Phi(Y)\times_{\Phi(C)}*
 \simeq \Phi(Y)\times_{\Psi(C)}*
 \simeq \Psi(Y)\times_{\Psi(C)}*
\]
is the natural comparison, by the preceding pointed fibre
identity. Induction proves the claim on connected targets.

The empty space is a pullback of two different zero-dimensional
points in \(K_0\). Every nonempty finite set is a retract of
some finite power of \(K_0\). If the components of a nonempty
target \(D\) are \(D_a\), \(a\in I=\pi_0D\), choose a point
in each. Then \(D\) is a retract of \(I\times\prod_aD_a\):
send a point of \(D_a\) to \(a\) and the tuple with that point
in coordinate \(a\) and the chosen basepoints elsewhere;
retract by choosing coordinate \(a\). Equivalences detected
by a natural transformation of left-exact functors are closed
under finite limits and retracts. This proves the assertion,
including \(m=0\), without using preservation of coproducts.
\end{proof}

Filtered colimits of spaces preserve finite limits
\cite[Proposition~5.3.3.3]{htt}. Hence the lemma applies
also when either comparison functor is a filtered colimit of
mapping or section functors. For a scheme morphism giving
cohomology isomorphisms through \(m\) and an injection in
degree \(m+1\) with \(k_\ell\)-coefficients, the conclusion
applies to its actual restriction on all \(m\)-truncated
primary targets. The extra injection is important: for the
reduction \(BC_{\ell^2}\to BC_\ell\) of cyclic groups,
\(H^0,H^1\) with \(k_\ell\)-coefficients compare isomorphically,
but the identity in
\(\pi_0\operatorname{Map}(BC_{\ell^2},BC_{\ell^2})\)
does not factor through \(BC_\ell\). The nonsplit cyclic
extension class in \(H^2(BC_\ell,k_\ell)\) becomes split
on pullback. This illustrates the necessity of the upper-degree
condition in the general detection statement.

\subsection{Evaluation on an ordinary product}

\begin{proposition}[Natural evaluation on a product]
\label{prop:evaluation}
Let \(U,W\) be separated schemes of finite type over \(\Omega\).
For \(D\in\mathcal C_\ell\) the space \(W[D]\) belongs to
\(\mathcal C_\ell\), and the natural evaluation map
\begin{equation}\label{eq:primary-product}
 U[W[D]]\longrightarrow (U\times_\Omega W)[D]
\end{equation}
is an equivalence. It is contravariantly natural in both
schemes and covariantly natural in \(D\), also for diagrams
with coherent group actions.
\end{proposition}

\begin{proof}
For the projections \(a:U\times W\to U\), \(q:U\times W\to W\),
pull back the counit
\(\Delta_W W[D]\to\Delta_W D\) by \(q\). Adjunction using
\(a^*\dashv a_*\) gives the map
\[
 \beta_D:\Delta_U W[D]\longrightarrow
        a_*\Delta_{U\times W}D .
\]
Its global sections are exactly \eqref{eq:primary-product}.
We prove that this map of sheaves of spaces is an equivalence.

For a geometric point \(\bar x\) of \(U\), the stalk of
\(\beta_{K_n}\) is the coherent map
\[
 W[K_n]\longrightarrow
 \operatorname*{colim}_{(V,\bar v)} (V\times W)[K_n],
\]
where the index consists of pointed affine \'{e}tale
neighbourhoods of \(\bar x\). These are of finite type over
\(\Omega\); they are cofinal for this calculation. Indeed
the inverse image on representable \'{e}tale objects is
base change, and the stalk of a sheaf of spaces is computed
by this filtered colimit. The latter description preserves
finite limits and sends covering relations to equivalences
of stalks, so gives the inverse image of the geometric point.
The displayed map is induced by the projections \(V\times W\to W\)
because \(\beta\) is adjoint to the pulled-back counit.

By \eqref{eq:em-sections} and finite-limit preservation of
filtered colimits, its homotopy groups in degrees \(0\le i\le n\)
are the natural maps
\[
 H^{n-i}(W,k_\ell)\longrightarrow
 \operatorname*{colim}_{(V,\bar v)}
 H^{n-i}(V\times W,k_\ell).
\]
They are isomorphisms by the finite-type external-product
calculation and strictly local consequence proved in
Section~3.2: the maps are \(z\mapsto 1_V\otimes z\) in the
canonical product formula, and over the neighbourhood system
the cohomology of \(V\) has colimit \(k_\ell\) in degree zero
and zero otherwise. This also follows from
\eqref{eq:constant-product}; the stalk argument identifies
the precise restriction maps. No product formula is applied
directly to a non-finite-type strict henselization.
Translation identifies all components, and both stalk spaces
are \(n\)-truncated. Thus \(\beta_{K_n}\) is a stalkwise
equivalence.

To conclude in the uncompleted topos, observe that both of
its objects are \(n\)-truncated, by left exactness of constant
objects and limit preservation of direct image. The points
of the small \'{e}tale site detect isomorphisms on sheaves of sets \cite[Section~59.29, Tag~03PN]{stacks}.
If a map between truncated objects is a stalkwise equivalence,
so are its iterated diagonals. Their zero truncations are
surjective on stalks, hence epimorphisms of sheaves of sets;
each diagonal map, as well as the original map, is therefore
an effective epimorphism. For this criterion in the topos of
sheaves of spaces, one can take the realization of the Cech
nerve first in presheaves: on every object it identifies with
the union of the components of the target hit by the map.
Sheafification preserves finite limits and colimits and thus
sends the inclusion of that union to a monomorphism which is
locally surjective on components. Every section of the target
then locally lifts, with a contractible space of lifts wherever
a lift exists; descent for the resulting sheaf of lifts gives
the equivalence. After finitely many diagonals
the map is a monomorphism, and a monomorphism that is also
an effective epimorphism is an equivalence. Ascend back
through the diagonals. This proves the claim without requiring
points to detect equivalences of arbitrary untruncated sheaves.
For an empty \(U\) the topos is terminal and the assertion
is immediate.

The two functors of \(D\) in \(\beta_D\) are left exact.
The class on which \(\beta_D\) is an equivalence is also
closed under retracts, and contains all \(K_n\). The connected
principal tower and the component retract above (equivalently,
\cite[Lemma~2.5.9]{dagxiii}) extend this to all of
\(\mathcal C_\ell\). Taking sections proves the equivalence.
Neither a product theorem for pro-objects nor any assertion
about a cup product comparison with derived complexes has
been used.

For finiteness of \(W[K_n]\) use the ordinary finiteness
theorem of \'{e}tale cohomology
\cite[Th.~1.9]{illusie}: the base
\(\operatorname{Spec}\Omega\) is regular of dimension zero,
the coefficient ring is finite of order invertible on it,
\(W\) is of finite type, and the constant coefficient sheaf
is constructible. Its cohomology groups are finite
\(k_\ell\)-vector spaces, without properness of \(W\).
Equation~\eqref{eq:em-sections} and translation now give
\(W[K_n]\in\mathcal C_\ell\). Since \(W[-]\) preserves finite
limits and retracts, the same principal tower argument and
component retract give \(W[D]\in\mathcal C_\ell\).
This reasoning includes disconnected or empty \(W\) and \(D\).

Finally the construction by adjunction is natural in both
projections and the target: for \(U'\to U\), \(W'\to W\), the
two ways of applying evaluation and restriction have adjoints
given by the same composite of pullbacks and the counit.
This gives the required naturality of the maps on spaces,
not merely identities on components. To see the coherence for
group actions, regard the topoi and their inverse images as
diagrams over the groupoid \(BA\). For a scheme \(W\) with
an \(A\)-action, the structural inverse image
\(\Delta_W\) and direct image \(\Gamma_W\) form a relative
adjunction over \(BA\): apply
\cite[Remark~7.3.2.4 and Proposition~7.3.2.6]{ha} to the
relative functor \(\Gamma_W\). The associated fibrations
over this groupoid are Cartesian; their locally Cartesian
arrows are equivalences, which \(\Gamma_W\) preserves,
and fibrewise its left adjoint is \(\Delta_W\).
In particular the counit of this relative adjunction is
a coherent natural transformation over \(BA\).
The inverse images along the projections \(a,q\) and their
composition identifications are coherent by functoriality
of inverse image on the corresponding action diagrams.
For a section \(s\), the evaluation is the composite of
\(a^*s\) with the pullback by \(q\) of that counit.
This gives a map of the coherent action diagrams, naturally
in the target as well, including a target with its own
coherent action. In particular, if a finite group
\(A\) acts on the left on \(U,W\), it acts on \(U[W[D]]\)
by restriction along \(a^{-1}\) on \(U\), followed by
application of restriction along \(a^{-1}\) on \(W\).
This corresponds to restriction along the inverse diagonal
action on \(U\times W\). The inverse compensates for the
contravariance of restriction. Restricting the natural
equivalence to the action diagrams proves equivariance,
including its coherence.
\end{proof}

In particular the spaces \(J=R[D]\) and \(N'=L[J]\) for
the finite-type schemes \(R,L\) occurring in the descent
below are primary finite. Here \(R\) is the actual phase
torsor of Section~\ref{sec:phase}, and \(L\) will be a
projective space. If a finite \(\ell\)-group \(A\) acts
coherently on a primary finite space \(J\), the action quotient
\(J//A\) also belongs to \(\mathcal C_\ell\).
Its components are the orbits of components of \(J\), and
in each component its fundamental group is an extension of
a subgroup of \(A\) by a quotient of a fundamental group
of \(J\), by the homotopy sequence over \(BA\).
The higher homotopy groups are those of \(J\); the
truncation bound is \(\max(1,\operatorname{trunc}(J))\).
This argument also applies if \(J\) is empty.

\subsection{Torsor classifiers and their specified fibres}
\label{sec:classifiers}

For a finite \'{e}tale right torsor \(P\to B\) under a
finite constant group \(G\), use the ordered labels of its
\v{C}ech nerve: the tuple of \(d+1\) points is written
\[
 (p,p g_1,p g_1g_2,\ldots,p g_1\cdots g_d).
\]
Thus the nerve has terms \(P\times G^d\), where the
zeroth face moves \(p\) to \(p g_1\), interior faces
multiply consecutive labels, the last face drops the last
label, and degeneracies insert the identity. Its projection
to \(G^d\) is simplicial and hence induces the classifier
\[
 c_P:B\longrightarrow\Delta_B BG .
\]
Indeed the representable torsor map is an epimorphism of
sheaves of sets, since it is an \'{e}tale surjection.
Both objects are zero-truncated, so it is an effective
epimorphism in the topos of spaces by
\cite[Proposition~7.2.1.14]{htt}. Its nerve realizes to \(B\)
\cite[Corollary~6.2.3.5]{htt}, and the constant-object functor
preserves the realization of the bar construction of \(BG\).
The vertex \(P\) gives the path from the restriction of
\(c_P\) to the constant point, and hence a map
\begin{equation}\label{eq:classified-torsor}
 P\longrightarrow B\times_{\Delta_B BG}* .
\end{equation}
Here and below the notation on the right means the fibre
over the constant section of \(\Delta_B BG\) over \(B\)
(the object \(B\) is terminal in \(\mathcal X_B\)).
After pullback along \(P\to B\) the target becomes
\(P\times\Delta_B G\), and the map is the label isomorphism
\(P\times_B P\simeq P\times G\) determined by the oriented
edge from the first point to the second. Detection after an
effective epimorphism
\cite[Lemma~6.2.3.16]{htt} proves
\eqref{eq:classified-torsor} is an equivalence, with its path.
The conventions for loops and torsor labels are fixed by
this orientation.

Let a coherent left action of \(G\) on a space \(J\) be
given, with its Borel space \(J//G\to BG\) and fibre \(J\).
Sections of the corresponding associated object over \(B\)
are the space
\begin{equation}\label{eq:torsor-section-fibre}
 \operatorname{hofib}_{c_P}\bigl(B[J//G]\longrightarrow B[BG]\bigr).
\end{equation}
This follows by applying sections to the pullback along
\(c_P\), which is legitimate since \(\Delta_B\) and
\(\Gamma_B\) preserve finite limits. On \(P\) the vertex
trivialization identifies the pulled-back associated object
with \(P\times\Delta_P J\). Its transport on the nerve is
the action of the increment \(g\): in the right-torsor
convention \((pg,j)\) is identified with \((p,gj)\).
Consequently the section is a coherent equivariant datum
on \(P\), with the relation \(s(pg)=g^{-1}s(p)\) and
all higher compatibilities coming from the bar faces and
degeneracies. Effective descent for the nerve gives
equivalently the homotopy limit of the action diagram on
\(P[J]\). In left-torsor notation one writes \(p\cdot g=g^{-1}p\);
the relation then reads \(s(gp)=g s(p)\). This does not
replace a homotopy limit by fixed components of a set.
The construction is natural in the torsor and in equivariant
maps of the target.

In particular for a diagonal action on a product of the
sort in Proposition~\ref{prop:evaluation}, coherent
equivariance is preserved by the evaluation map. Restriction
along an equivariant diagonal is compatible with the same
nerve, since every face and degeneracy commutes with the
restriction. This compatibility will be used in descent; it does
not assert existence of an equivariant extension of any
specific section.

\subsection{The torus comparison}

Fix \(t\ge0\), integers \(c_i\ge1\) for \(1\le i\le t\), and
write
\[
 T_0=\mathbb G_{m,\Omega}^{t},\qquad
 P_r=\mathbb G_{m,\Omega}^{t},\qquad
 x_i=w_i^{\ell^{c_i+r}},\quad r\ge0.
\]
The displayed equations define \(P_r\to T_0\).
Put \(T=P_0\), \(A=G_0\) and
\[
 G_r=\prod_{i=1}^{t}\mu_{\ell^{c_i+r}}(\Omega),\qquad
 B_r=\ker(G_r\longrightarrow A).
\]
Set \(P_{r+1}\to P_r\) equal to the coordinatewise
\(\ell\)-power map. The group transitions are the
corresponding power maps, and \(P_r\to T\) has coordinatewise
exponent \(\ell^r\). These are finite \'{e}tale torsors for
\(G_r\) and \(B_r\), respectively: the Laurent-coordinate
root presentations are finite free, their defining derivatives
are units, and the distinct roots of unity act simply
transitively on every geometric fibre. We use right actions
by converting any given left multiplication action to
\(w\cdot g=g^{-1}w\). This convention is applied to
\(G_r,B_r,A\) simultaneously, leaving every power transition
and quotient map equivariant. For \(t=0\) all spaces and
groups in this comparison are points and trivial groups.
The letter \(P_r\) in this subsection denotes the torus
cover, not the torsor \(P_r^V\) over \(V\).

Let \(c_r:T_0\to\Delta_{T_0} BG_r\) and
\(b_r:T\to\Delta_T BB_r\) be the classifiers of
Section~\ref{sec:classifiers}. They are compatible with
the transitions by the strict maps of labelled nerves.

\begin{proposition}[Comparison by the torus classifiers]
\label{prop:torus-comparison}
For every \(D\in\mathcal C_\ell\) the actual classifier-induced
maps
\begin{align}
 \operatorname*{colim}_r\operatorname{Map}(BG_r,D)
 &\longrightarrow T_0[D],\label{eq:torus-comparison}\\
 \operatorname*{colim}_r\operatorname{Map}(BB_r,D)
 &\longrightarrow T[D]\label{eq:kernel-torus-comparison}
\end{align}
are equivalences natural in \(D\). Moreover the square
\[
 \begin{array}{ccc}
 T &\xrightarrow{\ b_r\ }&\Delta BB_r\\
 \downarrow&&\downarrow\\
 T_0 &\xrightarrow{\ c_r\ }&\Delta BG_r
 \end{array}
\]
in the topos of \(T_0\) is the square of fibres over
the distinguished point of \(\Delta BA\), with paths
compatible in \(r\). On the top row \(\Delta BB_r\)
is viewed in the topos of \(T_0\).
\end{proposition}

\begin{proof}
We first show that the transition pullback on
\(H^q_{\rm et}(\mathbb G_m^t,k_\ell)\) is zero for
every \(q>0\). In dimension one, Kummer theory identifies
\(H^1(\mathbb G_m,\mu_\ell)\) with the units modulo
\(\ell\)-th powers, since the Laurent polynomial ring
has zero Picard group. This group is generated by the
coordinate; we may identify \(\mu_\ell\) with
\(k_\ell\) over \(\Omega\).
The \(\ell\)-power pullback vanishes, and cohomology in
degrees above one is zero by the affine-curve theorem
\cite[Tags~03PK, 03RR]{stacks}. The canonical ordinary
external-product formula of Section~3.2, which is functorial
for the power maps, gives the vanishing for the torus of
dimension \(t\). In degree zero the connected torus has
\(H^0=k_\ell\) with pullback the identity.

The \v{C}ech nerve \(N_r^\bullet\) of \(P_r\to T_0\)
has \(N_r^d=P_r\times G_r^d\), a finite disjoint
union of connected tori. The transition in these labels
sends \((w,g_1,\ldots,g_d)\) to
\(([\ell]w,\operatorname{red}g_1,\ldots,\operatorname{red}g_d)\).
It follows that in each fixed degree \(d\) the induced
map from level \(r\) to \(r+1\) on
\(H^q_{\rm et}(N_r^d,k_\ell)\) is zero for \(q>0\)
and on \(H^0\) is the pullback of functions on the labels.

\medskip
\noindent\textbf{The map of totalizations.}
For each scheme \(Y\) the pointed spaces \(Y[K_n]\),
\(n\ge0\), and their natural loop equivalences form an
omega spectrum \(\mathcal E(Y)\). It has
\[
 \pi_{-q}\mathcal E(Y)=H^q_{\rm et}(Y,k_\ell)\quad(q\ge0),
 \qquad \pi_j\mathcal E(Y)=0\quad(j>0).
\]
This construction is contravariantly functorial and uses
the actual spaces from \eqref{eq:em-sections}.
Let \(Hk_\ell\) denote the Eilenberg--Mac Lane spectrum.
The projection of the labelled nerve defines the morphism
of cosimplicial spectra
\[
 S_r^\bullet\longrightarrow E_r^\bullet,\qquad
 S_r^d=\prod_{G_r^d}Hk_\ell,\qquad
 E_r^d=\mathcal E(N_r^d).
\]
In each \(n\)-th space it is the ordinary pullback
\(\operatorname{Map}(G_r^d,K_n)\to N_r^d[K_n]\).
All transitions commute with it. Limits of omega spectra
are computed levelwise. The totalization of \(S_r^\bullet\)
has \(n\)-th space \(\operatorname{Map}(BG_r,K_n)\);
the totalization of \(E_r^\bullet\) has \(n\)-th space
\(T_0[K_n]\), by descent for the effective epimorphism.
Under these identifications the totalization map is
precomposition with \(c_r\); the identifications on the
target are compatible with all \(r\).

We use stability and the standard \(t\)-structure on
spectra \cite[Section~1.2.1 and Proposition~1.4.3.6]{ha}.
The cofiber \(Q_r^\bullet\) of the actual cosimplicial
map is taken objectwise. In every degree \(d\),
\(Q_r^d\) is coconnective in degree \(-1\) (all
\(\pi_j=0\) for \(j\ge0\)), because the map on
\(\pi_0\) is an isomorphism. For \(q\ge1\),
\[
 \pi_{-q} Q_r^d=H^q_{\rm et}(N_r^d,k_\ell).
\]
The transitions \(Q_r^\bullet\to Q_{r+1}^\bullet\)
are therefore zero on these homotopy groups componentwise.

For each \(q\ge1\) the functorial truncation fibre sequence
of cosimplicial spectra is
\[
 \Sigma^{-q}H(\pi_{-q}Q_r^\bullet)
 \longrightarrow \tau_{\le -q}Q_r^\bullet
 \longrightarrow \tau_{\le -q-1}Q_r^\bullet.
\]
The left term is a diagram in a shift of the heart of
spectra, equivalent to the ordinary category of abelian
groups. In particular its transition morphisms are zero
as morphisms of cosimplicial diagrams, not just on a list
of homotopy groups: in that category maps and their
naturality have no additional higher ambiguity.
Now put
\[
 F_r^q=\operatorname{Tot}(\tau_{\le-q}Q_r^\bullet),
 \qquad
 M_r^q=\operatorname{Tot}(\Sigma^{-q}H(\pi_{-q}Q_r^\bullet)).
\]
Totalization is a limit functor between stable categories
and is exact; it gives a fibre sequence
\(M_r^q\to F_r^q\to F_r^{q+1}\).
The coconnective part of the standard \(t\)-structure
is closed under limits, so \(F_r^q\) is coconnective
in degree \(-q\). In particular, given \(m\ge1\),
\(\pi_{-m} F_r^{m+1}=0\). Each transition of \(M_r^q\)
is null. Taking the filtered colimit of the long exact
homotopy sequences (filtered colimits of abelian groups
are exact), downward induction for \(q=m,m-1,\ldots,1\)
gives
\[
 \operatorname*{colim}_r\pi_{-m} F_r^1=0.
\]
All nonnegative homotopy groups of \(F_r^1\) vanish already
at each level. As \(F_r^1=\operatorname{Tot}Q_r^\bullet\),
we obtain zero colimit of its homotopy groups in every
degree. This uses a finite number of truncation steps for
each degree; it does not interchange totalization with
an infinite truncation limit or with the filtered colimit.

Exactness of totalization gives the cofiber sequence
\(\operatorname{Tot} S_r^\bullet\to
\operatorname{Tot} E_r^\bullet\to\operatorname{Tot}Q_r^\bullet\).
The middle totalizations identify with the fixed
\(\mathcal E(T_0)\), with identity transitions under the
descent identifications. The long exact sequences now
show that the actual totalization maps induce
isomorphisms from the filtered colimit on every stable
homotopy group. In the \(n\)-th spaces these give the
homotopy group isomorphisms at zero (including \(\pi_0\))
of \eqref{eq:torus-comparison} for \(D=K_n\). Here
filtered colimits of spaces commute with iterated loops
and with \(\pi_0\); translation handles other components.
Thus those classifier maps are equivalences.
This proof does not identify a coherent spectrum diagram
with an arbitrarily chosen diagram of complexes of
\(k_\ell\)-modules.

Both functors in \eqref{eq:torus-comparison} preserve finite
limits, using filteredness on the left. Apply
Lemma~\ref{lem:primary-range} in all degrees, or the
finite-limit and retract generation above, to obtain
\eqref{eq:torus-comparison} for every finite primary target.
The identical calculation with \(P_r\to T\) and labels
\(B_r\), whose transitions are again the \(\ell\)-power
maps on the tori, proves \eqref{eq:kernel-torus-comparison}.
For the latter system \(r=0\) has trivial group and does
not affect the argument. Neither comparison assumes a
\(K(\pi,1)\) statement for tori.

\medskip
\noindent\textbf{Compatibility on fibres.}
The quotient \(G_r\to A\) commutes with the labelled
nerves for \(P_r\to T_0\) and \(T\to T_0\);
on labels it is the componentwise reduction.
It therefore identifies the composite of \(c_r\) with
the map to \(\Delta BA\) with the actual classifier
\(c_0\), with its path from the nerve.
For \(P_r\to T\) the inclusion of its nerve into that
over \(T_0\) includes the \(B_r\) labels in \(G_r\).
Projection of that inclusion onto the nerve of \(T\to T_0\)
is the tuple \((t,\ldots,t)\), hence the iterated degeneracy
of the vertex \(t\). Reduction of its labels in \(A\)
is the identity tuple. Thus the induced trivialization
over \(T\) is exactly the one coming from the vertex
of the \(A\)-torsor on the chosen identity sheet, not a
trivialization of all of the \(G_r\)-torsor on \(T\).

By \eqref{eq:classified-torsor}, in \(\mathcal X_{T_0}\)
the fibre of \(c_0\) over the constant point is \(T\).
The fibre of \(BG_r\to BA\) over its point is \(BB_r\):
the action groupoid on \(A\) via reduction of \(G_r\)
is transitive, with stabilizer of the identity \(B_r\).
The inclusion using that identity object gives the fibre
identification. Apply \(\Delta\), which is left exact.
The nerve maps just constructed are the maps of these
fibres; their path to the distinguished point is induced
by the diagonal degeneracy and the identity label.
All identities commute with the power transitions,
since quotient and identity labels commute with reduction.
This gives the stated square of fibres coherently in \(r\).
\end{proof}

The preceding assertions provide the ordinary product and
torus comparisons, with their actual classification data.
The extension in a cohomological range for a coherent Borel
target and the construction of a common finite level for an
individual class require additional arguments; an unrestricted
map from all classes on a parameter space to classes over
the generic point will not be assumed.

\subsection{Equivariant extension in a cohomological range}
\label{sec:equivariant-extension}

We use the following notation for coherent equivariance. For a
scheme \(B\) with a left \(A\)-action and a space \(J\) with a
coherent left \(A\)-action, \(B[J]^{hA}\) is the homotopy limit
of the action on \(B[J]\) given by inverse pullback on \(B\) and
the action on \(J\). It is a space of sections with coherence
data, not the set of invariant components. When \(B\) is a
torsor over a scheme, this is the relative section space
of \eqref{eq:torsor-section-fibre}.

\begin{lemma}[Lifting through a truncated target]\label{lem:upper-layers}
Let \(B\) be a connected scheme over \(\Omega\), with
\(H^a_{\rm et}(B,k_\ell)=0\) for \(a>d_B\), \(d_B\ge0\).
For \(D\in\mathcal C_\ell\) and \(m\ge\max(1,d_B)\), the map
\[
 B[D]\longrightarrow B[\tau_{\le m}D]
\]
has nonempty connected homotopy fibres. In particular it induces
a bijection on components; a path between the images of two points
can be lifted to a path between those points, projecting to the
given path up to homotopy relative to the endpoints.
\end{lemma}

\begin{proof}
For a finite discrete space \(I\) one has \(B[I]=I\) because
\(B\) is connected and the finite constant sheaf is represented by
the union of \(I\) copies of \(B\).
Taking fibres of \(B[D]\to B[\pi_0D]\) over these points
therefore reduces the proof to the individual connected components
of \(D\). The empty target causes no exception.

Suppose \(D\) is connected. Use the principal refinement
of \cite[Lemma~2.4.16 and its proof]{dagxiii}
used in Lemma~\ref{lem:primary-range}, now stopping as soon as the
target has no homotopy groups above \(m\). At each step with
highest positive degree \(r>m\) (in particular \(r\ge2\)), the
fundamental finite \(\ell\)-group acts on the finite abelian
\(\ell\)-group in that degree. The order of its fixed subgroup
is divisible by \(\ell\) by orbit counting. Choose a subgroup of
order \(\ell\) there. The cited principal-fibration construction
gives
\[
 D_i\simeq D_{i+1}\times_{K_{r+1}}*,
\]
with a quotient by that subgroup on \(\pi_r\) and an isomorphism
on the other homotopy groups. Its classifier has constant
\(k_\ell\)-coefficients. The fundamental group is unchanged at
every such step. The finite sequence of these operations
terminates, and the total map is the truncation map to
\(\tau_{\le m}D\), by its isomorphisms through \(m\) and the
truncation property of the final target.

Applying the left-exact section functor yields, over a point \(x\)
of \(B[D_{i+1}]\), the space of paths from its image to zero in
\(B[K_{r+1}]\). The latter space is connected and simply
connected: by \eqref{eq:em-sections} its component group and
fundamental group at zero are respectively \(H^{r+1}(B,k_\ell)\)
and \(H^r(B,k_\ell)\), both zero. Its path space between any
two prescribed points is then nonempty and connected.
Thus every step has nonempty connected homotopy fibres.
These properties persist under finite composition, by the
fibre sequence for the composite (or by successive path lifting).
For the path assertion, replace the map by a fibration, transport
the first endpoint along the specified path, and join the
resulting endpoint to the second point in the connected fibre.
This produces the asserted path and homotopy in the base.
No claim of contractibility of the lifting fibres or equivalence
of the full spaces is made.
\end{proof}

\begin{proposition}[Equivariant extension and a path of ordinary sections]
\label{prop:equivariant-extension}
Let \(A\) be the finite abelian phase group of
Section~\ref{sec:phase}, acting through its actual linear
representation on the ambient \(\mathbb P=\mathbb P^{N-1}_\Omega\).
Let \(X_*=X^\circ_\Omega\) be the invariant smooth open from
Section~3, with the comparison of Lemma~\ref{lem:etale-range},
and suppose
\[
 N\ge3M,\quad M\ge2h+4s+10,\quad
 0\le j\le h,\quad
 i_j:L_j=\mathbb P^j_\Omega\hookrightarrow X_*
\]
is an ambient linear inclusion. Let \(T\to T_0\) be the
torus torsor of Section~4.4 for the decomposition of \(A\)
into \(t=t_A\le M\) cyclic factors. Give \(T\times L_j\)
the left \(A\)-action on \(T\) only.
For any \(J\in\mathcal C_\ell\) with coherent \(A\)-action and
any \(g\in X_*[J]^{hA}\), there is a section
\[
 s_T\in(T\times L_j)[J]^{hA}
\]
and a path, after forgetting equivariance,
\begin{equation}\label{eq:extension-path}
 s_T\simeq (i_j\operatorname{pr}_{L_j})^*g
 \qquad\text{in }(T\times L_j)[J].
\end{equation}
The action of the ambient linear representation on projective
space need not be faithful. In particular no invariance of \(L_j\)
is assumed.
\end{proposition}

\begin{proof}
Put \(d_T=t+2j\) and \(m_T=d_T+1\). The important range
inequalities, including the extra degree in
Lemma~\ref{lem:primary-range}, are
\begin{align*}
 \kappa_0-(m_T+1)&=M-t+2(h-j)+2\ge2,\\
 2N-2-(m_T+1)&=2N-t-2j-4\\
 &\ge5M-2h-4\ge4M+4s+6\ge0.
\end{align*}
In particular \(m_T\ge1\). Here and below \(T\) and \(T_0\)
are the \emph{same} pair of tori as in Proposition~\ref{prop:torus-comparison},
with \(A\) acting on \(T\) by left multiplication.

\medskip
\noindent\textbf{The ambient quotient and its comparison.}
Write \(\rho_T:T\to\operatorname{GL}_{N,\Omega}\) for the
algebraic representation extending the given one of \(A\).
It exists because the commuting matrices of \(A\) are
simultaneously diagonalizable: each has order invertible in
\(\Omega\) and thus is semisimple. Every diagonal character of \(A\)
is given by exponents modulo the orders of its cyclic factors.
Lift these exponents to integers to obtain characters of \(T\);
in the chosen basis they give the required representation.
This extends the action on points, rather than its dual action
on coordinate functions. The torus need not preserve \(X_*\).

Form the free diagonal quotients
\[
 E=(T\times X_*)/A,\qquad
 E_0=(T\times\mathbb P)/A .
\]
They exist by \cite[Tag~07S7]{stacks}: the schemes are
quasiprojective, the constant group is finite locally free,
and the action is scheme-theoretically free by cancellation
in the \(T\) factor. The quotient maps are finite \'{e}tale
torsors, by faithfully flat descent from their local
trivializations. The projections \(p:E\to T_0\) and
\(p_0:E_0\to T_0\) fit into Cartesian diagrams
\[
 E\times_{T_0}T\simeq T\times X_*,
 \qquad E_0\times_{T_0}T\simeq T\times\mathbb P .
\]
For example, the inverse after passing to such a base
change sends \(([v,x],u)\) to \((u,ax)\) where \(u=av\);
the unique \(a\) is provided by the torsor isomorphism
\(T\times A\simeq T\times_{T_0}T\). This formula descends
on the sheaves and hence gives the scheme isomorphism.
These facts also show that \(p,p_0\) are separated of finite
type by faithfully flat descent. The inclusion \(X_*\hookrightarrow
\mathbb P\) induces \(f:E\to E_0\) over \(T_0\).
There is an actual trivialization of the ambient quotient
\begin{equation}\label{eq:ambient-trivial}
 E_0\xrightarrow{\sim}T_0\times\mathbb P,\qquad
 [u,x]\longmapsto (uA,\rho_T(u)^{-1}x).
\end{equation}
Invariance follows from the representation identity.
Its inverse is represented on \(T\) by
\((u,y)\mapsto[u,\rho_T(u)y]\), independent of the lift
of \(uA\). No corresponding trivialization of \(E\) is assumed.

For a primary finite target \(F\) there is a morphism of
sheaves of spaces on \(T_0\)
\[
 \vartheta_F:p_{0*}\Delta_{E_0}F\longrightarrow p_*\Delta_E F
\]
induced by \(f\); its sections give the actual pullback
\(E_0[F]\to E[F]\). On the \'{e}tale representable
\(T\to T_0\), this morphism is the comparison of ordinary
direct images of the product projections with second factors
\(\mathbb P\) and \(X_*\). Indeed on every \'{e}tale object
\(W\to T\), also \'{e}tale over \(T_0\), their sections
are \((W\times\mathbb P)[F]\) and \((W\times X_*)[F]\).
This is restriction to a slice, using the Cartesian diagrams;
it is not a base-change assertion at a geometric fibre of
a nonproper morphism. The sheaf-level evaluation equivalence
in the proof of Proposition~\ref{prop:evaluation}, natural
in the second factor, identifies the restricted map with
\[
 \Delta_T(\mathbb P[F])\longrightarrow\Delta_T(X_*[F]).
\]
For \(F=K_n\), \(0\le n\le\kappa_0\), it is an equivalence
by \eqref{eq:em-sections} and Lemma~\ref{lem:etale-range}:
all homotopy groups and components compare, since
\(0\le n-i\le\kappa_0\); the group structure translates
from zero to every component. Equivalence of sheaves
can be tested on this \'{e}tale cover, by descent along its
nerve on any object of the site. Taking sections thus gives
\[
 H^a_{\rm et}(E_0,k_\ell)\xrightarrow{\sim}
 H^a_{\rm et}(E,k_\ell),\qquad 0\le a\le\kappa_0 .
\]
This is even an isomorphism in degree \(m_T+1\).
Lemma~\ref{lem:primary-range} now supplies equivalences
\(E_0[F]\simeq E[F]\) for all \(m_T\)-truncated \(F\) in
\(\mathcal C_\ell\).

\medskip
\noindent\textbf{Extension in the slice over \(BA\).}
Set \(J_m=\tau_{\le m_T}J\), using truncation of the target
and its induced action, not truncation of the space of sections.
Let \(g_m\) be the corresponding section. Pullback by the
second projection yields a coherently equivariant section
on \(T\times X_*\). By \eqref{eq:torsor-section-fibre}
it is a point in
\[
 \operatorname{hofib}_{c_E}(E[J_m//A]\longrightarrow E[BA]).
\]
The classifiers \(c_E,c_{E_0}\) are the pullbacks of
\(c_0\in T_0[BA]\) from the same \(T\)-torsor. The map
between them and the identifying path come from the Cartesian
torsor diagrams, in the right-action convention of
Section~\ref{sec:classifiers}. The spaces \(BA\) and
\(J_m//A\) are primary finite and \(m_T\)-truncated: the
latter claim follows from the homotopy groups of the
fibre \(J_m\) over \(BA\), with the fundamental group an
extension by the stabilizer of its component.
The two equivalences of section spaces just proved give
an equivalence of the relative section spaces over the
specified classifiers. Choose a lift and a path to the
given section \emph{in that fibre}. On the cover this gives
\[
 G_m\in(T\times\mathbb P)[J_m]^{hA}
\]
whose restriction to \(T\times X_*\) agrees by a coherent
equivariant path with \(g_m\) pulled back from \(X_*\).

Put \(U_T=T\times L_j\), \(B_T=T_0\times L_j\).
The scheme map
\[
 b_T:U_T\longrightarrow T\times\mathbb P,\qquad
 (u,v)\longmapsto(u,\rho_T(u)i_j(v))
\]
is \(A\)-equivariant, since \(\rho_T(au)=\rho_T(a)\rho_T(u)\).
It descends to \(B_T\to E_0\), which under
\eqref{eq:ambient-trivial} is the product of the identity
of \(T_0\) with \(i_j\) in the ambient projective space.
The induced square of torsors is Cartesian, both being
pullbacks of \(T\to T_0\). Thus \(s_{T,m}=b_T^*G_m\) is a point
in \(U_T[J_m]^{hA}\), equivalently in the fibre over
\(c_{U_T}\) of \(B_T[J_m//A]\to B_T[BA]\).

\medskip
\noindent\textbf{An ordinary path in the doubled ambient space.}
Write \(j_0:\mathbb P^{N-1}\hookrightarrow\mathbb P^{2N-1}\)
for the first block inclusion. The projective bundle
calculation \cite[Th.~23.2]{milne} over the algebraically
closed point gives the usual powers of the hyperplane class
as a basis in even degrees up to \(2N-2\) for
\(\mathbb P^{N-1}\), and zero in positive odd degrees.
Trivialize Tate twists by a common primitive \(\ell\)-th root.
Since \(j_0^*\OO(1)=\OO(1)\), the pullback on the ambient
cohomology is an isomorphism up to \(2N-2\) by naturality
of the Kummer first Chern class and its powers. The canonical
K\"unneth formula (Tag~0F1P) gives the same range for
\((1_T,j_0)\), as all cohomological degrees of the other
factor are nonnegative. By the range inequalities and
Lemma~\ref{lem:primary-range}, the induced pullback on
sections of \(J_m\) is an equivalence. After forgetting
equivariance, we can therefore extend \(G_m\) to an
ordinary \(\widetilde G_m\in(T\times\mathbb P^{2N-1})[J_m]\)
with an identifying path on the first block.

Represent \(i_j\) by an injective linear map
\(I:\Omega^{j+1}\to\Omega^N\). There are scheme morphisms
from \(U_T\times\mathbb A^1\) to \(T\times\mathbb P^{2N-1}\)
which retain \(u\) and have projective coordinate expressions
\begin{equation}\label{eq:double-homotopies}
 [(1-z)\rho_T(u)I v:z I v],\qquad
 [(1-z)I v:z I v].
\end{equation}
Indeed these are maps of the tautological line into the
trivial \(2N\)-bundle, giving a line subbundle: over the
open where \(z\) is invertible use the second block, and
over the open where \(1-z\) is invertible use the first
block, with the injectivity of \(I\) and invertibility of
\(\rho_T(u)\). These opens cover \(\mathbb A^1\).
At \(z=0\) the two maps are the first-block embeddings of
\(b_T\) and \(b_{\rm stat}(u,v)=(u,i_j(v))\); at \(z=1\)
they coincide. They need not be equivariant.

The affine smooth curve computation (Tag~03RR) for
\(\mathbb A^1\) gives \(H^0=k_\ell\) and zero above degree
zero; with K\"unneth, the actual projection
\(U_T\times\mathbb A^1\to U_T\) induces an isomorphism
on all \(k_\ell\)-cohomology, given by product with the unit.
Lemma~\ref{lem:primary-range} gives an equivalence on sections
of \(J_m\). The two restrictions \(z=0,1\) are inverses of
this equivalence and are homotopic as maps of spaces.
Apply this to the two pullbacks of \(\widetilde G_m\) by
\eqref{eq:double-homotopies}, using their common endpoint
at \(z=1\). Together with the identifying path on the first
block and the path restricting \(G_m\) to \(T\times X_*\),
this gives
\[
 s_{T,m}\simeq b_{\rm stat}^*G_m
     \simeq (i_j\operatorname{pr}_{L_j})^*g_m
       \qquad\text{in }U_T[J_m].
\]
The path is ordinary; it has not moved the plane inside
\(X_*\), nor been asserted to descend through an action.

\medskip
\noindent\textbf{Untruncation retaining the classifier.}
The smooth affine curves \(\mathbb G_m\) have cohomology only
in degrees zero and one (Tag~03RR), while \(L_j\) has none
above \(2j\). Hence for the connected schemes \(U_T,B_T\)
the \(k_\ell\)-cohomology vanishes above \(d_T=t+2j\), by
the same product formula.

For \(m_T\ge1\), the map \(J//A\to J_m//A\) is the
absolute \(m_T\)-truncation. To verify this, its target
is \(m_T\)-truncated. The two spaces have the same orbits of
components, and the homotopy groups in degrees \(2,\ldots,m_T\)
are the corresponding groups of the fibre. In degree one
the map compares extensions of the component's fundamental
group of \(J\) by its stabilizer in \(A\); both the kernel
and quotient are unchanged. Thus it is an isomorphism
in all degrees through \(m_T\). The identification of
the truncation is over \(BA\), by the truncation universal
property for the \(1\)-truncated space \(BA\).

Apply Lemma~\ref{lem:upper-layers} with \(B=B_T\) and
\(D=J//A\). The point of the relative section space
corresponding to \(s_{T,m}\) consists of a point
\(u_m\in B_T[J_m//A]\) and a path from its projection to
the fixed \(c_{U_T}\). Choose \(u\in B_T[J//A]\) and
a path from its truncated image to \(u_m\). Project this
path to \(B_T[BA]\) and concatenate with the given path
to \(c_{U_T}\). The pair \(u\) and the concatenated path
is a point over the original classifier in
\(\operatorname{hofib}_{c_{U_T}}(B_T[J//A]\to B_T[BA])\).
By construction its truncation is connected to the specified
point for \(s_{T,m}\) in that fibre: the path of first coordinates,
with the concatenation homotopy, is the required relative path.
It follows by descent that this point gives
\(s_T\in U_T[J]^{hA}\) with truncation agreeing with \(s_{T,m}\)
after forgetting equivariance. Finally apply
Lemma~\ref{lem:upper-layers} with \(B=U_T,D=J\).
The ordinary path already constructed at level \(J_m\) lifts
to a path between \(s_T\) and the given ordinary section
\((i_j\operatorname{pr}_{L_j})^*g\). This is
\eqref{eq:extension-path}. Only the two torus--plane
products have been used as sources of small cohomological
dimension. No lifting of an equivariant path between these
last two sections is required.
\end{proof}

\subsection{Descent of an individual primary class}
\label{sec:descent-by-class}

We return to the geometric setting of Sections~3.3--3.5,
all schemes now over \(\Omega\), the chosen algebraic closure
of the old centre. Fix \(\ell\mid e_1\) and an \(\ell\)-Sylow
\(S\le H\), with \(A=\rho_H(S)\), \(K_S=\ker(\rho_H|_S)\),
\(V=Z/S\) and \(R=Z/K_S\). In particular \(\ell\ne p\).
The action of \(S\) on the smooth open \(X_*\) factors
through the actual linear phase image \(A\). Let \(i_j:L_j\to X_*\)
be as in Lemma~\ref{lem:geom}, \(0\le j\le h\). Define
\begin{equation}\label{eq:descent-schemes}
 \begin{split}
 Q_S&=(Z\times X_*)/S,\qquad Y_S=V\times L_j,\\
 P_{\rm geom}&=Z\times L_j,\qquad P_R=R\times L_j .
 \end{split}
\end{equation}
All groups act on the left on their algebraic schemes,
and \(L_j\) has trivial action in the definitions of
\(P_{\rm geom}\) and \(P_R\). The free quotient theorem
(Tag~07S7) applies since \(Z,R\) are projective and the
products with \(X_*,L_j\) are quasiprojective. Freeness
for the diagonal action is that of \(Z\) or \(R\).
The quotient in two stages yields
\[
 Q_S\simeq(R\times X_*)/A .
\]
Indeed \(K_S\) acts trivially on \(X_*\), so the first
quotient is \(R\times X_*\); invariance under the remaining
group on this quotient is equivalent to \(S\)-invariance
on the original product. This is the universal property of
the quotient sheaves, giving the indicated isomorphism of
schemes. We do not require \(S\) to be abelian.
The quotient maps for the free actions are finite \'{e}tale.
All the quotients used here are separated of finite type
over \(\Omega\): if \(U\to B\) is one of these finite
surjective torsors, the preimage of an affine open of \(B\)
is affine of finite type over \(\Omega\). Its coordinate
algebra is finite and faithfully flat over the algebra of
the open, which embeds into it; the Artin--Tate lemma \cite[Tag~00IS]{stacks} gives
finite type of the latter. Quasi-compactness descends by
surjectivity. The image of the closed diagonal of \(U\)
under the finite map \(U\times U\to B\times B\) is the
diagonal of \(B\); thus the latter is closed, and the
diagonal immersion is a closed immersion. Smoothness over
\(\Omega\) descends along the surjective \'{e}tale maps,
so \(Q_S,Y_S,P_{\rm geom},P_R\) are smooth. The last three
are proper, since \(Z,R,V,L_j\) are projective.

Write \(p_Z:P_{\rm geom}\to P_R\) for the quotient map in
the first factor. The following maps are actual scheme maps:
\begin{equation}\label{eq:descent-maps}
 \begin{array}{ll}
 \pi_R:P_R\to Y_S, & (r,x)\longmapsto(rA,x),\\
 q_R:P_R\to Q_S, & (r,x)\longmapsto[r,i_j(x)],\\
 \pi=\pi_Rp_Z,\qquad q=q_Rp_Z. &
 \end{array}
\end{equation}
In particular \(\pi_R\) and \(\pi\) are finite \'{e}tale
torsors under \(A\) and \(S\), respectively.
The map \(q_R\) need not descend to \(Y_S\).

\begin{lemma}[Descent by class on primary finite targets]
\label{lem:classwise-descent}
For each \(D\in\mathcal C_\ell\) and each point
\(d\in Q_S[D]\), there exists \(d_Y\in Y_S[D]\) with an
ordinary path
\begin{equation}\label{eq:primary-descent}
 \pi_R^*d_Y\simeq q_R^*d\quad\text{in }P_R[D].
\end{equation}
In particular
\(\pi^*d_Y\simeq q^*d\) in \(P_{\rm geom}[D]\).
The existence is for an individual class and target, with
no assertion of a natural map or additive choice of lifts.
\end{lemma}

\begin{proof}
All geometric hypotheses of Proposition~\ref{prop:equivariant-extension}
hold: the real inclusion and range are given by
Lemmas~\ref{lem:geom} and \ref{lem:etale-range},
the action by \eqref{eq:phase-chars} and its point
representation, \(N=Ma\ge3M\) by the inductive datum of
Section~2, and \(t_A\le M\) by Section~\ref{sec:phase}.
We use the actual lifts \(P_r^V\) of
Lemma~\ref{lem:torsor-roots}, with their isomorphisms of
the \(A\)-quotients with \(R\). In fact existence at
cofinal levels suffices for the proof.
If \(A=1\), then \(R=V\), \(Q_S=V\times X_*\),
and \(d_Y=(1_V,i_j)^*d\) already gives the conclusion.
Henceforth take \(A\ne1\).

Set \(J=R[D]\) with the left action by pullback along
\(a^{-1}:R\to R\) for \(a\in A\).
Both \(J\) and \(N'=L_j[J]\) are primary finite by
Proposition~\ref{prop:evaluation}; \(N'\) has the induced
action on \(J\). Effective descent for \(R\times X_*\to Q_S\),
followed by the factor interchange and the natural equivalence
\eqref{eq:primary-product} on action diagrams, turns \(d\)
into a point
\[
 g\in X_*[J]^{hA}.
\]
In fact the restriction of \(d\) to that torsor is the
evaluation of the ordinary section underlying \(g\), after
interchanging the factors. By
Proposition~\ref{prop:equivariant-extension} choose
\(s_T\in(T\times L_j)[J]^{hA}\) with the path
\eqref{eq:extension-path}.

By naturality of the evaluation equivalence for
\(T\to\operatorname{Spec}\Omega\), and its equivariance,
the point \(s_T\) corresponds to
\(n_T\in T[N']^{hA}\) whose underlying ordinary section is
homotopic to the constant section \(y=i_j^*g\in N'\).
Here \((\operatorname{Spec}\Omega)[N']=N'\);
this constant section corresponds under evaluation to
\(\operatorname{pr}_{L_j}^*y\).
The point \(y\) is not asserted to be \(A\)-fixed.
By \eqref{eq:torsor-section-fibre} write \(n_T\) as
a point \(s_{\rm rel}\) in the fibre
\[
 \mathcal F_T=
 T_0[N'//A]\times_{T_0[BA]}\{c_0\}
\]
over the actual \(T\)-torsor classifier.

\medskip
\noindent\textbf{A common finite level.}
For each \(r\ge1\), let \(p_r:BG_r\to BA\) be the map
of the fixed cyclic-factor reductions in Section~4.4.
Consider the spaces
\[
 \mathcal F_r=
 \operatorname{Map}(BG_r,N'//A)
 \times_{\operatorname{Map}(BG_r,BA)}\{p_r\}.
\]
Their transition maps for \(s\ge r\) are by
precomposition with \(BG_s\to BG_r\) over \(BA\).
The point \(p_r\) in the mapping space includes the
prescribed base map; a point of \(\mathcal F_r\) includes
the path of its projection to that map. The two targets
\(N'//A\) and \(BA\) are primary finite. By
Proposition~\ref{prop:torus-comparison} and its classifier
compatibilities, the colimits of the two mapping spaces
are the corresponding \(T_0\)-section spaces, with the
points \(p_r\) mapping to the same \(c_0\) coherently.
Filtered colimits in spaces preserve finite limits
\cite[Prop.~5.3.3.3]{htt}; thus
\begin{equation}\label{eq:relative-colimit}
 \operatorname*{colim}_{r\ge1}\mathcal F_r
 \xrightarrow{\sim}\mathcal F_T .
\end{equation}
Only this finite pullback is passed through a filtered
colimit; no totalization of an infinite nerve is so passed.
Since \(\pi_0\) preserves colimits,
choose \(r\) and \(u_r\in\mathcal F_r\) whose image
has a path to \(s_{\rm rel}\) in \(\mathcal F_T\).

Taking the fibre of a map in the slice over \(BA\) at
its point defines a natural map
\[
 \operatorname{res}_r:\mathcal F_r
     \longrightarrow\operatorname{Map}(BB_r,N').
\]
Here \(BG_r\times_{BA}*\simeq BB_r\) by surjectivity of
\(G_r\to A\); the identification uses the identity
object of its action groupoid, exactly as in the proof of
Proposition~\ref{prop:torus-comparison}. On the other side
the fibre of \(N'//A\to BA\) is \(N'\). This construction
is compatible with transition maps since it is change of
base in the slice and the identity objects are preserved.
Write \(v_r=\operatorname{res}_r(u_r)\).
The diagram of classifier fibres from that proposition gives
a commutative diagram of spaces, with its specified paths,
\[
 \begin{array}{ccc}
 \operatorname*{colim}_r\mathcal F_r
   &\longrightarrow&\operatorname*{colim}_r\operatorname{Map}(BB_r,N')\\
 \downarrow&&\downarrow\\
 \mathcal F_T&\longrightarrow&T[N'] .
 \end{array}
\]
The last horizontal map restricts the relative section
to the cover \(T\), with the vertex trivialization.
The vertical maps are equivalences by
\eqref{eq:relative-colimit} and \eqref{eq:kernel-torus-comparison}.
The square follows from pulling the slice map back to
the distinguished point of \(BA\); in particular the
path included in \(u_r\) is used, not discarded.
It follows that the image of \(v_r\) is homotopic to
\(n_T\), and hence to \(\mathrm{const}_y\), in \(T[N']\).

In the filtered colimit of the sets of components
\(\pi_0\operatorname{Map}(BB_s,N')\), the classes of
\(v_r\) and the constant at \(y\) are thus equal.
Equality in a directed colimit of sets means equality
after passage to some common later index. Consequently
at a level \(s\ge r\), the transition \(u_s\) of the
\emph{same} relative datum \(u_r\) has
\[
 v_s=\operatorname{res}_s(u_s)\simeq\mathrm{const}_y
       \qquad\text{in }\operatorname{Map}(BB_s,N').
\]
The property persists by precomposition at every later
level. Choose a level \(r'\ge s\) admitting the required
geometric lift of \(R\to V\), which exists by
Lemma~\ref{lem:torsor-roots}. We now fix
\(G=G_{r'}\), \(B=B_{r'}\), \(u=u_{r'}\), \(v=v_{r'}\).
There is no a priori numerical bound on this height for
the class, nor any need for one height for all classes.

\medskip
\noindent\textbf{Transport to the geometric torsor.}
The \(G\)-torsor \(P_{r'}^V\to V\) with its chosen
quotient identification \(P_{r'}^V/B\simeq R\) gives
classifiers
\[
 c_G:V\to\Delta_V BG,\qquad
 c_R:V\to\Delta_V BA,\qquad
 b_R:R\to\Delta_R BB ,
\]
where the last classifies the \(B\)-torsor over \(R\).
The quotient identification induces the path from the
reduction of \(c_G\) to \(c_R\) by projection of
labelled nerves. We use throughout the conversion
of left actions to right actions by inverse, for all of
\(G,B,A\) together, as in Sections~\ref{sec:classifiers}
and 4.4. The diagram of nerves for \(P_{r'}^V\to R\to V\)
has the same fibre property as the torus diagram:
a tuple over a point of \(R\) maps to that point's
diagonal tuple in the nerve of \(R\to V\), and all its
reduced labels are the identity. Realizing, we obtain the
square of fibres over the distinguished point of \(\Delta BA\)
\[
 \begin{array}{ccc}
 R&\xrightarrow{b_R}&\Delta BB\\
 \downarrow&&\downarrow\\
 V&\xrightarrow{c_G}&\Delta BG ,
 \end{array}
\]
in the topos of \(V\), where \(b_R\) on the top row
is viewed through the slice over \(R\).
The diagonal supplies exactly the vertex trivialization
of the \(A\)-torsor on its cover. This argument does not
trivialize the higher \(B\)-torsor, and needs no map from
\(V\) to \(T_0\).

Compose \(c_G\) with \(\Delta u\) as a map into
\(\Delta(N'//A)\), and use the path belonging to \(u\)
over \(BA\) followed by the path from the reduction of
\(c_G\) to \(c_R\). This gives a point in the relative
section space over \(c_R\), equivalently
\(n_R\in R[N']^{hA}\). Its underlying ordinary
section is the composite of \(b_R\) with \(\Delta v\),
by taking fibres in the preceding square. The path
\(v\simeq\mathrm{const}_y\) therefore gives
\begin{equation}\label{eq:geometric-constant}
 n_R\simeq\mathrm{const}_y\quad\text{in } R[N'].
\end{equation}
The identity of the quotient torsor, with its specified
path, is essential to this construction.

\medskip
\noindent\textbf{Evaluation on the diagonal, followed by ordinary comparison.}
Let \(\epsilon_{U,W,F}:U[W[F]]\to(U\times W)[F]\)
denote the evaluation map of
Proposition~\ref{prop:evaluation}.
It sends \(n_R\) to \(k\in P_R[J]^{hA}\), by one
application with second factor \(L_j\) and target \(J\).
By \eqref{eq:geometric-constant}, forgetting equivariance
we have a path \(k\simeq k_0\) in \(P_R[J]\), where
\(k_0=f_L^*g\) for \(f_L=i_j\operatorname{pr}_{L_j}:P_R\to X_*\).
A second application, \(\epsilon_{P_R,R,D}\), sends
\(k\) to a coherently equivariant section on
\(R\times L_j\times R\) with diagonal action on the two
\(R\)-factors. The inverse pullback action on \(R[D]\)
is exactly what makes this evaluation equivariant.
The same is true of pullback along the morphism
\[
 \delta:P_R\longrightarrow P_R\times R,\qquad
 (r,x)\longmapsto(r,x,r).
\]
Since \(\pi_R:P_R\to Y_S\) is the \(A\)-torsor, descent
identifies \(Y_S[D]\) with \(P_R[D]^{hA}\) for the trivial
action on \(D\). This follows by totalizing the torsor nerve
with terms \(P_R\times A^n\), whose sections are the finite
products of sections on \(P_R\), and whose faces and
degeneracies give the action diagram. We obtain \(d_Y\)
with ordinary pullback identified by a path with
\(\delta^*\epsilon_{P_R,R,D}(k)\).

We can now use the ordinary path from \(k\) to \(k_0\);
we have not tried to descend this path or \(k_0\).
Let \(p_c:R\times X_*\to Q_S\) be the quotient and
\(\sigma:X_*\times R\to R\times X_*\) the factor interchange.
By the definition of \(g\),
\(\epsilon_{X_*,R,D}(g)\simeq(p_c\sigma)^*d\).
Naturality of evaluation for \(f_L\) gives
\[
 \epsilon_{P_R,R,D}(k_0)
 \simeq(f_L\times1_R)^*\epsilon_{X_*,R,D}(g)
 \simeq(p_c\sigma(f_L\times1_R))^*d .
\]
After composition with \(\delta\), the scheme map on the
right is \(q_R\) by \eqref{eq:descent-maps}. Thus the
ordinary pullbacks compare by the concatenated path
\[
 \pi_R^*d_Y
 \simeq\delta^*\epsilon_{P_R,R,D}(k)
 \simeq\delta^*\epsilon_{P_R,R,D}(k_0)
 \simeq q_R^*d .
\]
These are paths of sections, following the natural maps
of spaces, not pointwise comparisons on geometric points.
Pullback along \(p_Z\) proves the second claim.
\end{proof}

The lemma provides the primary homotopy comparison for the classwise
localized \(K\)-theory comparison below. It applies to each
target satisfying the finiteness conditions and to each
point in the indicated section space. It asserts neither
surjectivity on arbitrary untwisted \(P_{\rm geom}[D]\) nor
a universal comparison morphism between primary shapes.
A numerical divisibility statement will require a separate
comparison for finite-exponent \(K\)-theory and an integral
transfer argument; those do not follow from the preceding
section alone.

\section{Finite-exponent localized \texorpdfstring{\(K\)}{K}-theory}\label{sec:finite-K}

We work over the algebraically closed field \(\Omega\) of
characteristic \(p>0\), fix a prime \(\ell\ne p\), and use
the schemes \(P_{\rm geom},Q_S,Y_S\) and actual maps
\(\pi,q\) of \eqref{eq:descent-schemes}--\eqref{eq:descent-maps}.
They are separated smooth schemes of finite type over \(\Omega\).
The schemes \(P_{\rm geom},Y_S\) are proper and \(\pi\) is
finite \'{e}tale. Neither properness of \(Q_S\) nor flatness of
\(q\) is required. In this section \(K(U)=K(\operatorname{Perf}(U))\)
is nonconnective algebraic \(K\)-theory and
\(K_0(U)=\pi_0 K(U)\). A pullback of perfect complexes is
always the derived pullback.

For an integer \(v\ge1\) set
\[
 M_v=\operatorname{cofib}(\ell^v:\mathbb S\to\mathbb S),
 \qquad
 F_v(U)=\bigl(L_{K(1)_\ell}K(U)\bigr)\wedge M_v .
\]
Here \(\mathbb S\) is the sphere spectrum, \(K(1)_\ell\) is
Morava \(K\)-theory of height one at \(\ell\), and \(L_{K(1)_\ell}\)
is Bousfield localization with respect to it. For a spectrum
\(E\) write \(E/\ell^v=E\wedge M_v\) for this cofiber
reduction, not a quotient of a ring spectrum in a category
of rings. The natural map of spectra \(K(U)\to F_v(U)\)
induces the homomorphism
\[
 c_{v,U}:K_0(U)\longrightarrow\pi_0 F_v(U).
\]
We will prove descent of a single class \(c_{v,Q_S}(\alpha)\)
for \(\alpha\in K_0(Q_S)\). No multiplication between two
Moore-reduced classes will be needed.

\subsection{Moore reduction and the Selmer comparison}
\label{sec:Moore-comparison}

\begin{lemma}[Reduction and completion]\label{lem:Moore-completion}
For any spectrum \(E\), both canonical maps
\[
 E/\ell^v\longrightarrow (E^\wedge_\ell)/\ell^v,
 \qquad
 E/\ell^v\longrightarrow E_{(\ell)}/\ell^v
\]
are equivalences, naturally in \(E\). Here \((\ell)\) is
arithmetic localization, inverting primes other than \(\ell\),
and \({}^\wedge_\ell\) is derived \(\ell\)-completion.
Moreover \(E/\ell^v\) is arithmetically \(\ell\)-local.
\end{lemma}

\begin{proof}
The finite spectrum \(M_v\) is dualizable. Thus smashing
with it is exact and preserves limits as well as colimits.
Take the tower of cofibres \(E/\ell^n\), whose transition maps
are induced by \(\ell\) on the first copy of \(E\) and by
the identity on the second. Its canonical map from \(E\)
has fibre
\[
 \operatorname{fib}\bigl(E\to\lim_n E/\ell^n\bigr)
 \simeq\lim(E\xleftarrow{\ell}E\xleftarrow{\ell}\cdots)
 \simeq\operatorname{map}_{\rm Sp}(\mathbb S[1/\ell],E).
\]
The lower-case \(\operatorname{map}_{\rm Sp}\) denotes the
function spectrum. The last equivalence uses the telescope
description of \(\mathbb S[1/\ell]\).
Multiplication by \(\ell\) on this function spectrum is
invertible, since it is invertible on the source
\(\mathbb S[1/\ell]\). In particular smashing this fibre
with \(M_v\) gives zero. The target \(\lim_n E/\ell^n\) is
derived \(\ell\)-complete: mapping into each \(E/\ell^n\)
from \(\mathbb S[1/\ell]\) gives zero, by applying the exact
function-spectrum functor to the cofiber defining \(E/\ell^n\);
the same holds for the limit. Together with the
\(\ell\)-inverted fibre, this identifies the map with the
derived completion map. Hence the first assertion.

The cofiber sequence also gives for every \(i\) an exact
sequence of ordinary abelian groups
\begin{equation}\label{eq:moore-short-exact}
 0\longrightarrow \pi_i(E)/\ell^v
 \longrightarrow \pi_i(E/\ell^v)
 \longrightarrow \pi_{i-1}(E)[\ell^v]\longrightarrow0 .
\end{equation}
An integer prime to \(\ell\) acts invertibly on each end
term by B\'ezout, hence also on the middle term.
This proves arithmetic \(\ell\)-locality of the reduction.
Arithmetic localization is smashing with the localized
sphere, so reducing the arithmetic localization map of \(E\)
is an equivalence. We have not assumed that the sequence
\eqref{eq:moore-short-exact} splits, or that multiplication
by \(\ell^v\) is the zero endomorphism of the Moore spectrum.
\end{proof}

We give the precise external comparison used in the proof.
References to Clausen--Mathew below are to the numbering in
the published article \cite{cm}, using its arXiv version 3
for the cited statements. The prime denoted \(p\) in that
article is our \(\ell\), not the ground-field characteristic.

For a small stable category \(\mathcal C\), their
Definition~6.1 constructs Selmer \(K\)-theory as the pullback
\[
 K^{\rm Sel}(\mathcal C)
  = L_1K(\mathcal C)\times_{L_1TC(\mathcal C)}TC(\mathcal C),
\]
where \(TC\) is topological cyclic homology and \(L_1\) is
Bousfield localization at complex topological \(K\)-theory
\(KU\). In particular \(L_1\) here is not the localization
at a single Morava theory at a prescribed prime. The pullback
has a natural map from \(K(\mathcal C)\); its projection
to \(L_1K(\mathcal C)\) composes with the former to give
the localization map. We use \(K^{\rm Sel}(U)\) for its
value on \(\operatorname{Perf}(U)\).

The hypothesis of \cite[Ex.~6.3]{cm} is invertibility of
\(\ell\) on the stable category. It holds on perfect complexes
over every \(\Omega\)-scheme considered here, including its
\'{e}tale objects. That example identifies the derived
\(\ell\)-completion of Selmer \(K\)-theory with
\(L_{K(1)_\ell}K\): the terms involving \(TC\) vanish on
\(\ell\)-completion because \(\ell\) is invertible on them.
The construction is natural in exact functors and the
identification respects the structural map from \(K\),
by its construction from the defining pullback. Applying
Lemma~\ref{lem:Moore-completion}, we obtain the natural
equivalences
\begin{equation}\label{eq:selmer-reduced}
 \begin{split}
 K^{\rm Sel}(U)/\ell^v&\xrightarrow{\sim}F_v(U),\\
 K^{\rm Sel}(U)/\ell^v&\xrightarrow{\sim}
                         K^{\rm Sel}(U)_{(\ell)}/\ell^v .
 \end{split}
\end{equation}
The first map is the reduction of the completion map
followed by the comparison of Example~6.3.
In particular its inverse takes \(c_{v,U}\) to the map
from \(K\)-theory through ordinary Selmer \(K\)-theory
and Moore reduction. These are maps of spectra, with
compatibilities in \(U\); they are not separately chosen
isomorphisms of groups. We will apply the \emph{second}
description to hyperdescent and the first one to filtered
colimits on affine \'{e}tale neighbourhoods. We do not
interchange arithmetic localization with an infinite
descent limit.

\subsection{Hyperdescent and internal Postnikov completeness}
\label{sec:K-hyperdescent}

We give the comparison in a slightly general form, for
smooth separated finite-type \(\Omega\)-schemes \(U\) with
\(\dim U\le d_{\rm K}\), where \(d_{\rm K}\ge0\) is a fixed
integer. In its specific application take
\begin{equation}\label{eq:K-range}
 d_{\rm K}=\max(\dim Q_S,\dim P_{\rm geom},\dim Y_S),
 \qquad b_{\rm K}=2d_{\rm K}+2 .
\end{equation}
These are the bounds for theory \(K\), not the bound
\(m_T\) of the torus--plane argument in Section~4.5.
Lemma~\ref{lem:classwise-descent} permits any primary
finite target, with no bound on its truncation degree.

For every point \(x\) of \(U\), the residue field \(\kappa(x)\)
is finitely generated over \(\Omega\) of transcendence
degree at most \(d_{\rm K}\). Its \(\ell\)-primary Galois
cohomological dimension on discrete torsion modules is at
most \(d_{\rm K}\), by the field dimension inequality
\cite[Th.~15.2]{milne}.
The base field is algebraically closed and hence has
Galois cohomological dimension zero. Virtual cohomological
dimension modulo \(\ell\) has the same bound: for \(\ell=2\)
the characteristic differs from two and \(\kappa(x)\)
contains a square root of \(-1\); for other primes the
ordinary and virtual dimensions coincide. In the notation
of \cite[Th.~6.18]{cm}, every point has
\(d_x=\operatorname{vcd}_\ell(\kappa(x))\), since no
residue field has characteristic \(\ell\), and
\(\sup_x d_x\le d_{\rm K}\). The ordinary scheme \(U\)
is included among connective \(E_2\)-spectral algebraic spaces
and has finite Krull dimension. Thus the hypotheses of
\cite[Th.~6.18(2)]{cm} hold.
The conclusion is that \(K^{\rm Sel}(-)_{(\ell)}\) defines
a hypersheaf of spectra on \(U_{\rm et}\). By
\eqref{eq:selmer-reduced} and dualizability of \(M_v\) the
presheaf \(F_v(-)\) also is a hypersheaf of spectra on that
site. We use the small site with the basis of quasi-compact
quasi-separated \'{e}tale neighbourhoods of finite
presentation; affine \'{e}tale neighbourhoods refine it.
In particular none of these assertions requires treating
a strict henselization as finite type over \(\Omega\).

For internal Postnikov completeness we verify the separate
coefficient hypothesis of \cite[Cor.~4.40]{cm}, which
concerns sheaves of localized spectra, not just of spectra
with bounded-exponent homotopy groups. For \(G\) the absolute
Galois group of \(\kappa(x)\), let \(N\) be any discrete
\(\mathbb Z_{(\ell)}\)-module with continuous \(G\)-action.
Write \(N_{\rm tor}\) for its torsion submodule and
\(B=N/N_{\rm tor}\).
Then \(N_{\rm tor}\) is \(\ell\)-primary torsion, and
\[
 0\longrightarrow B\longrightarrow B\otimes\mathbb Q
       \longrightarrow C\longrightarrow0
\]
is an exact sequence of discrete \(G\)-modules with \(C\)
also \(\ell\)-primary torsion: \(B\) is torsion-free and
already admits division by every integer prime to \(\ell\).
Rational discrete \(G\)-modules have vanishing higher
invariants cohomology. For example, the invariants functor
is exact on such modules, since a lift of an invariant
vector is fixed by an open normal subgroup and averaging
over the corresponding finite quotient gives an invariant
lift; equivalently continuous cohomology is computed as
the filtered colimit of the finite-quotient calculations.
The two long exact sequences, for rationalization and for
\(0\to N_{\rm tor}\to N\to B\to0\), now give
\[
 H^i(G,N)=0\qquad(i>d_{\rm K}+1).
\]
This verifies a uniform bound \(d_{\rm K}+1\) for the
\(\mathbb Z_{(\ell)}\)-local (also virtual) Galois
cohomological dimension of the residue fields. In
particular it is not necessary to identify the local
coefficient bound with the smaller torsion bound.
By quasi-compactness, quasi-separatedness and finite
Krull dimension of \(U\), all the hypotheses of
\cite[Cor.~4.40 with \(P=\{\ell\}\)]{cm} hold. This
corollary identifies hypercompletion with internal
Postnikov completion for these sheaves of localized
spectra. The Moore reduction is arithmetically
\(\ell\)-local by Lemma~\ref{lem:Moore-completion}; hence
the hypersheaf \(F_v(-)\) on \(U_{\rm et}\) is
Postnikov complete. No such implication is asserted for
an arbitrary site without the additional hypotheses.

Denote this hypersheaf of spectra by \(\mathcal F_{v,U}\).
Its value at the terminal object of \(U_{\rm et}\) is
\(F_v(U)\), as it is already a sheaf (not merely a
presheaf to be further sheafified). We will use the
internal upper truncations in its category of sheaves
of spectra; write \(\tau_{\le r}^{\rm Sp}\) for them.

\subsection{The structural transformation at geometric points}
\label{sec:K-structural-map}

Set
\[
 E_v=F_v(\operatorname{Spec}\Omega),\qquad
 D_b=\tau_{\le b}\Omega^\infty E_v \quad(b\ge0),
\]
where the latter is the space truncation, not an
Eilenberg--Mac Lane replacement of the infinite loop space.
The structural pullbacks along the maps
\(W\to\operatorname{Spec}\Omega\) for \'{e}tale objects
\(W\to U\) induce, by constant-object adjunction, the map
\begin{equation}\label{eq:K-theta}
 \theta_U:\Delta_U\Omega^\infty E_v\longrightarrow
                      \Omega^\infty\mathcal F_{v,U}.
\end{equation}
The \(\Omega^\infty\) functor is here applied objectwise,
preserves limits, and gives a sheaf of spaces.
Construction \eqref{eq:K-theta} uses the given structural
pullbacks; it is not induced by independent choices at
geometric points.

At a geometric point \(\bar x\), the pointed affine
\'{e}tale neighbourhoods compute the strict henselization
\(\mathcal O_{U,\bar x}^{\rm sh}\) as a filtered colimit
of their coordinate rings. The filtered-colimit theorem
\cite[Th.~6.6(1)]{cm} holds for connective \(E_1\)-rings
and Selmer \(K\)-theory; we use it on these ordinary
commutative rings. Smashing with \(M_v\) preserves the
colimit. Applying the first equivalence of
\eqref{eq:selmer-reduced}, the stalk of
\(\mathcal F_{v,U}\) is therefore naturally
\[
 K^{\rm Sel}(\mathcal O_{U,\bar x}^{\rm sh})/\ell^v
 \simeq F_v(\operatorname{Spec}\mathcal O_{U,\bar x}^{\rm sh}).
\]
The stalk commutes with \(\Omega^\infty\), by commutation
of filtered colimits and finite limits of spaces (use
the loop-spectrum model). We do not assert this stalk
calculation for the unreduced \(K(1)_\ell\)-localization.

Clausen--Mathew's \cite[Th.~6.11(2)]{cm} concerns a
connective \(E_1\)-ring with strictly henselian local
commutative \(\pi_0\) and residue field of characteristic
different from the chosen prime. In the proof of that
statement (the case of residual characteristic different
from the chosen prime, arXiv v3, pp.~71--72), they invoke
Gabber--Suslin rigidity for the completed connective
\(K\)-theory functor on all ring homomorphisms between
strictly henselian local \(\mathbb Z[1/\ell]\)-algebras.
They deduce the corresponding invariance for nonconnective
\(K\)-theory after applying \(L_{K(1)_\ell}\).
The actual structural homomorphism
\(\Omega\to\mathcal O_{U,\bar x}^{\rm sh}\)
is such a homomorphism. This applies to every geometric
point, including one over a nonclosed point: its strict
henselization has separably closed residue field, which
need not be algebraically closed, and no algebraic
closedness of that residue field is required by this
rigidity statement. Thus the structural map induces an
equivalence on the height-one localized spectra, and
smashing with \(M_v\) gives the equivalence on \(F_v\).
The natural stalk identification above then proves that
the stalk of \eqref{eq:K-theta} is an equivalence.
The argument uses the stated invariance on homomorphisms
in the proof of the cited theorem, not the noncanonical
identification of individual stalk spectra with completed
\(KU\).

For the field \(\Omega\) itself, Example~6.3 and
Theorem~6.11(2) identify
\(L_{K(1)_\ell}K(\Omega)\) up to equivalence with
\(\ell\)-completed periodic complex topological \(K\)-theory.
Its homotopy groups are \(\mathbb Z_\ell\) in even degrees
and zero in odd degrees, also in negative degrees.
The exact cofiber sequence gives
\begin{equation}\label{eq:point-K-groups}
 \pi_i E_v =
 \begin{cases}
  \mathbb Z/\ell^v,& i\ \text{even},\\
  0,& i\ \text{odd}.
 \end{cases}
\end{equation}
In degree zero the identification can, in fact, be made
canonically by rank. The first assertion of
\cite[Th.~6.11]{cm} says that the map \(K\to K^{\rm Sel}\)
for such a strictly henselian local ring induces isomorphisms
of (integral) homotopy groups in degrees at least \(-1\).
Over a field, \(K_0(\Omega)=\mathbb Z\) by dimension and
\(K_{-1}(\Omega)=0\) (also covered by the vanishing for
henselian locals used in the proof of that theorem).
Hence \(\pi_0(K^{\rm Sel}(\Omega)/\ell^v)=\mathbb Z/\ell^v\)
by \eqref{eq:moore-short-exact}; under this identification
the map from \(K_0(\Omega)\) is ordinary reduction. The
natural equivalence \eqref{eq:selmer-reduced} preserves
this map. We have thus proved the identification needed
later for the structural map:
\begin{equation}\label{eq:canonical-rank}
 \pi_0 E_v\simeq\mathbb Z/\ell^v,\qquad
 c_{v,\Omega}(n)=n\bmod\ell^v .
\end{equation}
This argument avoids assuming that an arbitrarily chosen
equivalence with completed \(KU\) preserves a chosen generator.
It identifies the point only; a \(K\)-class on a scheme is
not being replaced by its virtual rank.

By \eqref{eq:point-K-groups}, \(D_b\in\mathcal C_\ell\).
Indeed its components form the finite group \(\mathbb Z/\ell^v\),
and every positive homotopy group through degree \(b\)
is finite \(\ell\)-primary or zero. Translation in the
infinite loop space gives the same groups on every
component, and the truncation removes the higher groups.
No description of the higher Postnikov invariants of
\(D_b\) is needed.

For \(b\ge0\) the functor \(\Omega^\infty\) identifies the
upper spectral truncation with the space truncation:
\[
 \Omega^\infty\tau_{\le b}^{\rm Sp}\mathcal F_{v,U}
 \simeq \tau_{\le b}\Omega^\infty\mathcal F_{v,U}.
\]
Indeed the former is \(b\)-truncated, by orthogonality
to the higher suspensions of connective suspension spectra
of objects of the \'{e}tale topos, and the truncation map
induces the same homotopy sheaves in degrees \(0,\ldots,b\).
This characterizes the truncation of spaces, since these
truncated objects are hypercomplete.
The inverse image of a geometric morphism preserves
space truncations (it preserves finite limits and colimits),
in particular for \(\Delta_U\) and for the stalk functors.
Truncate \eqref{eq:K-theta} to obtain the real map
\begin{equation}\label{eq:K-truncated-theta}
 e_{U,b}:\Delta_U D_b\longrightarrow
                       \tau_{\le b}\Omega^\infty\mathcal F_{v,U}.
\end{equation}
Its stalks are equivalences by the rigidity just checked.
The two sides are truncated objects of the \'{e}tale topos.
As in Section~4.2, geometric points detect equivalences
of such objects, by the homotopy sheaves of truncated
spaces or by the diagonal criterion and detection of
effective epimorphisms. Thus \eqref{eq:K-truncated-theta}
is an equivalence. This use of points does not require
conservativity on untruncated objects in a nonhypercomplete
topos.

\subsection{Uniform truncation on components and its naturality}
\label{sec:K-component-comparison}

\begin{proposition}[Comparison on components]\label{prop:K-comparison}
Let \(U\) range over the smooth separated finite-type
\(\Omega\)-schemes of dimension at most \(d_{\rm K}\).
With the common bound \(b_{\rm K}=2d_{\rm K}+2\) and
the common target \(D_{b_{\rm K}}\) above, there is
a bijection
\begin{equation}\label{eq:KCOMP}
 C_U:\pi_0 F_v(U)\xrightarrow{\sim}
                         \pi_0\,U[D_{b_{\rm K}}].
\end{equation}
It is natural for scheme morphisms over \(\Omega\) between
these schemes, using the pullbacks of perfect complexes
on the left. In particular it applies simultaneously to
\(q,\pi\) of \eqref{eq:descent-maps}.
\end{proposition}

\begin{proof}
Put \(c=2d_{\rm K}\) and write
\(A_r(U)=\Gamma(U,\tau_{\le r}^{\rm Sp}\mathcal F_{v,U})\)
for spectra of sections. For \(r\ge1\), the internal
\(t\)-structure gives the fibre sequence
\[
 \Sigma^r H(\pi_r\mathcal F_{v,U})\longrightarrow
  \tau_{\le r}^{\rm Sp}\mathcal F_{v,U}\longrightarrow
  \tau_{\le r-1}^{\rm Sp}\mathcal F_{v,U}.
\]
The notation \(H(\mathcal M)\) denotes the spectrum
of a discrete abelian sheaf \(\mathcal M\), and the
suspension is homotopical, so degree \(i\) of its global
sections after suspension by \(r\) is
\(H^{r-i}_{\rm et}(U,\mathcal M)\) for \(r-i\ge0\)
and zero otherwise. This is the classical sheaf cohomology
comparison for Eilenberg--Mac Lane sheaves of spectra
\cite[Ex.~2.11]{cm}; here the object in the fibre is already
bounded internally. Taking sections preserves fibre
sequences because it preserves limits of stable categories.

By \eqref{eq:K-theta} and
\eqref{eq:K-truncated-theta}, the sheaf
\(\pi_r\mathcal F_{v,U}\) for \(r\ge1\) is constant
\(\mathbb Z/\ell^v\) when \(r\) is even and zero otherwise;
in particular its coefficients are torsion.
The global \'{e}tale cohomological dimension bound
\cite[Th.~15.1]{milne} for varieties over an algebraically
closed field is \(2\dim U\) on torsion coefficients.
We apply it to the components of the smooth finite-type
scheme \(U\), which are regular integral varieties and
finite in number (their connected components are open
and closed). Thus the cohomology groups above vanish
for \(r-i>c\). This is a global bound; we have not
applied an affine estimate to the possibly nonproper
scheme \(Q_S\).

For \(r>b_{\rm K}=c+2\) and
\(i=-1,0,1,2\), the inequality \(r-i>c\) holds.
The homotopy exact sequence of the fibre between sections
therefore gives isomorphisms
\[
 \pi_j A_r(U)\xrightarrow{\sim}\pi_j A_{r-1}(U)
 \qquad(j=0,1;\ r>b_{\rm K}).
\]
Postnikov completeness from Section~\ref{sec:K-hyperdescent}
gives \(F_v(U)\simeq\lim_{r\ge0} A_r(U)\), because
sections preserve limits. We must still justify comparison
on components with a finite stage. The limit of a countable
tower of spectra is the fibre of \(1-\operatorname{shift}\)
on the product of its levels. In homotopy degree zero
the exact sequence of this fibre gives
\[
 0\longrightarrow\lim{}^1_r\pi_1 A_r(U)
 \longrightarrow\pi_0 F_v(U)
 \longrightarrow\lim_r\pi_0 A_r(U)\longrightarrow0 .
\]
In this expression \(\lim^1\) is the cokernel of
\(1-\operatorname{shift}\) on the product of degree-one
groups. The operator is surjective, because the
transitions in degree one are eventually isomorphisms:
for any sequence on the right, choose a value at the
start of the isomorphic tail, solve the recurrence
forward using the inverses of those transitions, and
then solve the preceding finitely many equations
backward using their given transitions. Consequently
\(\lim^1=0\). The compatible sequences in degree zero
are determined, and all are obtained, by their element
at \(b_{\rm K}\); hence the projection to
\(\pi_0 A_{b_{\rm K}}(U)\) is a bijection.
This is by the actual finite truncation map. We have
not interchanged components with an arbitrary infinite
limit, or truncated the spectrum of global sections in
place of using the internal truncations.

Since \(\Omega^\infty\) preserves limits, the identification
of the two upper truncations in Section~\ref{sec:K-structural-map}
and \eqref{eq:K-truncated-theta} give the composite
\[
 \begin{split}
 \pi_0 F_v(U)&\xrightarrow{\sim}\pi_0 A_{b_{\rm K}}(U)\\
 &\simeq\pi_0\Gamma(U,\tau_{\le b_{\rm K}}
                                  \Omega^\infty\mathcal F_{v,U})\\
 &\xleftarrow[\ \sim\ ]{\ e_{U,b_{\rm K}}\ }
     \pi_0 U[D_{b_{\rm K}}].
 \end{split}
\]
Here the final line is the map on components induced by
the indicated sheaf equivalence; its inverse defines
\eqref{eq:KCOMP}. The bound is uniform and the target
always the same point spectrum truncated at that bound.

For naturality, let \(f:U'\to U\) be as in the
statement. On a quasi-compact separated \'{e}tale object
\(W\to U\) use the base changed object \(W'=W\times_U U'\).
The exact derived pullback of perfect complexes
\(\operatorname{Perf}(W)\to\operatorname{Perf}(W')\)
exists for any morphism \(f\); it does not require
flatness. The structural pullbacks from \(\Omega\)
compose naturally with it. Localization and Moore
reduction preserve this functoriality, and the
resulting maps on \'{e}tale objects give
a map of sheaves of spaces
\(f_{\rm et}^*\Omega^\infty\mathcal F_{v,U}\to
  \Omega^\infty\mathcal F_{v,U'}\) by adjunction.
The constant-object functors commute with this inverse
image, so \eqref{eq:K-theta} is compatible with the map.
Truncate to obtain the commutative diagram of sheaves
on \(U'\)
\[
 \begin{array}{ccc}
 f_{\rm et}^*\Delta_U D_b
    &\xrightarrow{f_{\rm et}^*e_{U,b}}&
      f_{\rm et}^*(\tau_{\le b}\Omega^\infty\mathcal F_{v,U})\\
 \downarrow\scriptstyle{\sim}&&\downarrow\\
 \Delta_{U'} D_b&\xrightarrow{e_{U',b}}&
                  \tau_{\le b}\Omega^\infty\mathcal F_{v,U'} .
 \end{array}
\]
Indeed inverse image preserves finite space truncations.
The maps on sections of the untruncated hypersheaf
are the actual pullbacks of reduced localized \(K\)-theory,
by their construction on the terminal objects of the sites.
The projection to the finite stage in the previous
composite is the projection given by space truncation of
that same map. It is consequently compatible with these
pullbacks. Taking sections and components in the
diagram proves the naturality of the composite
\eqref{eq:KCOMP}. In particular inverse image has not
been interchanged with the infinite Postnikov limit.
\end{proof}

\subsection{The localized comparison for one class}
\label{sec:K-by-class}

\begin{corollary}[Classwise lifting]
\label{cor:K-classwise}
For every \(v\ge1\) and \(\alpha\in K_0(Q_S)\), there
exists \(t_\alpha\in\pi_0 F_v(Y_S)\) such that
\begin{equation}\label{eq:classwise-lifting}
             \pi^*t_\alpha=c_{v,P_{\rm geom}}(Lq^*\alpha)
                      \qquad\text{in }\pi_0 F_v(P_{\rm geom}).
\end{equation}
No simultaneous natural or additive choice of these
lifts, and no lift to integral \(K_0(Y_S)\), is asserted.
\end{corollary}

\begin{proof}
Take \(d_{\rm K}\) as in \eqref{eq:K-range}; the preceding
geometrical work verifies the hypotheses for all three
schemes, with the same bound. Choose a representative
\(d\in Q_S[D_{b_{\rm K}}]\) of the component
\(C_{Q_S}(c_{v,Q_S}(\alpha))\).
The target is primary finite by
\eqref{eq:point-K-groups}. Apply
Lemma~\ref{lem:classwise-descent} to \(d\) to obtain
\(d_Y\in Y_S[D_{b_{\rm K}}]\) with an ordinary path
\(\pi^*d_Y\simeq q^*d\) over \(P_{\rm geom}\).
Set \(t_\alpha=C_{Y_S}^{-1}([d_Y])\).
By naturality of \eqref{eq:KCOMP}, the path of sections
and functoriality of the map \(c_v\), we have
\[
 \begin{aligned}
 C_{P_{\rm geom}}(\pi^*t_\alpha)
 &=\pi^*[d_Y]=q^*[d]\\
 &=q^*C_{Q_S}(c_{v,Q_S}(\alpha))\\
 &=C_{P_{\rm geom}}(c_{v,P_{\rm geom}}(Lq^*\alpha)).
 \end{aligned}
\]
Injectivity of \(C_{P_{\rm geom}}\) proves
\eqref{eq:classwise-lifting}. We apply this construction to the
entire class \(\alpha\), including any alternating sum;
no comparison with its virtual rank is substituted.
\end{proof}

For the application in the next sections we record the
passage from a genuinely equivariant class to a class on
the actual quotient. Let \(B_X=Z\times X_*\) and
\(p_X:B_X\to Q_S\) be the free \(S\)-quotient map.
Write \(i=1_Z\times i_j:P_{\rm geom}\to B_X\), so
\(q=p_Xi\). Suppose \(\beta'\) is represented by a
genuinely \(H\)-equivariant virtual perfect complex on
\(B_X\), that is, a finite alternating sum or difference
of actual perfect complexes with coherent group actions.
Restrict the actions to the Sylow \(S\).

\begin{lemma}[The descended integral class]\label{lem:genuine-K-descent}
For such a \(\beta'\), there is \(\alpha\in K_0(Q_S)\)
satisfying
\[
 Lp_X^*\alpha=\beta'_{\rm forg}\quad\text{in }K_0(B_X),
 \qquad
 Lq^*\alpha=Li^*\beta'_{\rm forg}
                \quad\text{in }K_0(P_{\rm geom}),
\]
where \(\beta'_{\rm forg}\) denotes the virtual class
after forgetting the group action.
\end{lemma}

\begin{proof}
For a genuine equivariant perfect complex, each cohomology
sheaf is coherent, and the induced isomorphisms under the
action satisfy the cocycle identity. Indeed pullback along
an automorphism is exact and taking the cohomology sheaf
turns the coherent cocycle homotopies into equalities of
sheaf morphisms. The torsor isomorphism
\(S\times B_X\simeq B_X\times_{Q_S}B_X\) identifies this
datum with ordinary faithfully flat descent data, which
are effective for quasi-coherent sheaves by
\cite[Tag~023T]{stacks} and preserve finite presentation by
\cite[Tag~05B0]{stacks}. The descended sheaves on the
noetherian smooth \(Q_S\) are thus coherent; they are
perfect by its regularity
\cite[Tag~0FDC]{stacks}. There are only finitely many
nonzero cohomology sheaves, since the original complexes
are perfect on a quasi-compact scheme.
For each such complex form the alternating sum of the
classes of these descended sheaves on \(Q_S\), and combine
them with the given signs of the virtual complex to form
\(\alpha\). Pullback along \(p_X\) is exact since the
torsor is flat, and recovers the cohomology sheaves.
On regular \(B_X\) the class of a perfect complex is
the alternating sum of its cohomology sheaves' classes,
by the finite truncation triangles in perfect complexes.
This proves the first equality. Functoriality of
derived pullback for \(p_Xi=q\) gives the second.
We do not require \(i_j(L_j)\) to be invariant under
\(H\) or \(S\).
\end{proof}

This lemma specifies the class to which Corollary~\ref{cor:K-classwise}
applies when an equivariant virtual class has been constructed.
The construction of that class from the division-coefficient
geometry is established in the subsequent sections. In applying
\eqref{eq:classwise-lifting} we use the entire resulting
class \(\alpha\) at once, not independently chosen lifts for
its summands. The next step is the integral transfer and
Euler-characteristic divisibility argument.

\section{Algebraic transfer and integral divisibility}
\label{sec:transfer}

Continue over \(\Omega\) with the actual geometric data of
Sections~3--5. In particular \(H\) has order \(e_1\)
prime to the characteristic, acts freely on \(Z\), and acts on
\(X_*\) through the phase representation. Fix a linear space
\(i_j:L_j\hookrightarrow X_*\) provided by
Lemma~\ref{lem:geom}, with \(0\le j\le h\). Let
\(\beta'\) be a genuinely \(H\)-equivariant virtual perfect
complex on \(Z\times X_*\) as in
Lemma~\ref{lem:genuine-K-descent}. We establish an implication
for such a class; the construction of the class
\(\beta'\) associated to a module over the division-coefficient
algebra is given in Section~9.

For each prime \(\ell\mid e_1\) and Sylow \(S\), write
\(n_S=|S|=\ell^\eta\), where \(\eta=v_\ell(e_1)\).
Use \(P_{\rm geom},Q_S,Y_S,\pi,q\) of
\eqref{eq:descent-schemes}--\eqref{eq:descent-maps}.
The class
\begin{equation}\label{eq:beta-j}
 B_j=L(1_Z\times i_j)^*\beta'_{\rm forg}
       \quad\text{in }K_0(P_{\rm geom})
\end{equation}
is independent of the prime and the Sylow. By
Lemma~\ref{lem:genuine-K-descent} it is \(Lq^*\alpha_S\)
for a class \(\alpha_S\in K_0(Q_S)\).
The line bundle \(\mathcal L_Y=\operatorname{pr}_2^*
\mathcal O_{L_j}(-1)\) on \(Y_S\) pulls back to the same
line bundle \(\mathcal L_P\) on \(P_{\rm geom}\) for all
\(S\). We must prove divisibility of the integer
\begin{equation}\label{eq:chi-j}
 \chi_j=\chi(P_{\rm geom},B_j[\mathcal L_P]).
\end{equation}
For a proper scheme over \(\Omega\), \(\chi\) of a perfect
complex is the alternating dimension of its derived global
sections, extended additively to virtual classes.
In particular \(\chi_j\) is the pushforward of the indicated
class to \(K_0(\Omega)=\mathbb Z\), not its virtual rank
on \(P_{\rm geom}\).

\subsection{The action of ordinary classes and transfer}

We first discuss maps on spectra. For the quasi-compact
quasi-separated schemes used here, the stable category
\(\operatorname{Perf}(U)\) is essentially small and
idempotent complete. Its derived tensor product is symmetric
monoidal and separately exact. Blumberg--Gepner--Tabuada,
\cite[Prop.~5.9 and Cor.~5.10]{bgt}, prove that nonconnective
algebraic \(K\)-theory on small idempotent-complete stable
categories is lax symmetric monoidal. Thus
\(K(U)=K(\operatorname{Perf}(U))\) has a unital multiplication
\(\mu_U:K(U)\wedge K(U)\to K(U)\).
For \(z\in K_0(U)=\pi_0K(U)\), compose a representative
of the class of maps \(z:\mathbb S\to K(U)\) with this
multiplication:
\[
 m_z:K(U)\simeq\mathbb S\wedge K(U)
   \xrightarrow{z\wedge1} K(U)\wedge K(U)
   \xrightarrow{\mu_U}K(U).
\]
We regard this as an endomorphism in the homotopy category
of spectra. Bilinearity of smash and associativity and
unitality of multiplication there give
\begin{equation}\label{eq:ordinary-K-action}
 m_{z+z'}=m_z+m_{z'},\qquad
 m_{zz'}=m_zm_{z'},\qquad m_1=1,\qquad m_0=0.
\end{equation}
The multiplication on \(K_0\) is the ordinary one
induced by derived tensor product. We spell out the
identification of \(m_{[C]}\) for a perfect complex \(C\).
The exact functor from the tensor unit
\(\mathrm{Sp}^{\omega}\) of small stable categories to
\(\operatorname{Perf}(U)\) determined by the object \(C\)
sends the sphere to \(C\). Tensoring this functor with the
identity and then applying tensor product in
\(\operatorname{Perf}(U)\) yields the functor
\(C\otimes^{\mathbf L}-\). The lax monoidal unit
\(\mathbb S\to K(\mathrm{Sp}^{\omega})\) represents the
class of the sphere object. Indeed, the nonconnective
\(K\)-theory functor in \cite[Prop.~5.9]{bgt} is
corepresented by \(U_{\rm loc}(\mathrm{Sp}^{\omega})\),
the tensor unit of the category of localizing motives.
In the lax symmetric monoidal structure obtained there
by right adjunction to tensoring with the corepresenting
unit, the unit map is adjoint to the identity of that unit.
Under corepresentability this gives the class of the sphere
object, the generator of \(K_0(\mathrm{Sp}^{\omega})\).
This is a consequence of the construction in the cited proof.
Naturality of the lax monoidal
structure therefore identifies the map induced by this
tensor functor with \(m_{[C]}\). For virtual classes the
identification of the resulting operators is additive
by \eqref{eq:ordinary-K-action}.

For fixed \(\ell\) and \(v\ge1\), apply the exact functor
of spectra
\[
 J_v(E)=(L_{K(1)_\ell}E)\wedge M_v .
\]
Both stable localization and smash with \(M_v\) are exact,
and hence \(J_v\) induces an additive functor on homotopy
categories. In particular \eqref{eq:ordinary-K-action}
continues to hold for the resulting endomorphisms of
\(F_v(U)=J_v(K(U))\), denoted by the same symbols.
The natural map \(K(U)\to F_v(U)\) commutes with these
operators. For a morphism \(g:U'\to U\), the actual derived
pullback is monoidal, and thus
\begin{equation}\label{eq:action-pullback}
 g^*m_z=m_{Lg^*z}g^*
\end{equation}
also after applying \(J_v\). In particular we have
an action of ordinary \(K_0(U)\) on \(\pi_0 F_v(U)\).
This construction does not use a multiplication between
arbitrary elements of \(\pi_0 F_v(U)\). It works also at
\(\ell=2\) and \(v=1\).

Fix \(S\) and abbreviate \(P=P_{\rm geom}\) and
\(n=n_S\) in this section.
Let \(f:Y_S\to\Spec\Omega\) be the structural map.
The direct images \(R\pi_*,Rf_*,R(f\pi)_*\)
preserve perfect complexes. For \(\pi\) this is local:
on an affine \(\Spec A\) its preimage is \(\Spec B\)
with \(B\) finite locally free over \(A\), so restriction
of a bounded complex of finite projective \(B\)-modules
is perfect over \(A\). For the structural maps, bounded
coherent cohomology and properness over the field give
a bounded complex with finite-dimensional cohomology,
hence a perfect complex over the field. Alternatively
the flat proper finitely presented maps in question
satisfy \cite[Lemmas~36.35.5 and 36.35.10, Tags~0DI4 and 0DJT]{stacks}.
The derived direct images are exact functors and hence
give maps on ordinary \(K\)-spectra and, by \(J_v\),
maps on \(F_v\). The composition of direct images agrees
with the direct image of the composite. These are
algebraic transfers, not transfers postulated on shapes.

Put \(E_S=\pi_*\mathcal O_P\), a bundle of rank \(n\).
For a perfect complex on \(Y_S\) the projection formula
is the natural equivalence of exact functors
\[
 R\pi_*L\pi^*(-)\simeq E_S\otimes^{\mathbf L}(-).
\]
Indeed on an affine of the target the canonical map is
the identity after identifying both sides with tensoring
by the finite locally free algebra. This is also the
perfect-complex case of \cite[Tag~0B54]{stacks}.
Functoriality of \(K\)-theory and the definition of the
operator above give the equality of maps
\begin{equation}\label{eq:transfer-PF}
 \pi_*\pi^*=m_{[E_S]}
 \qquad\text{on }F_v(Y_S)
\end{equation}
in the homotopy category. The same equality holds on
ordinary \(K_0\). In particular the formula on the reduced
spectrum is justified by an equivalence of functors,
not just by an equality on integral classes.

\subsection{Integral torsion in the transfer correction}

\begin{lemma}[Torsion of the transfer correction]
\label{lem:transfer-correction}
For a finite \'{e}tale torsor \(\pi:P\to Y_S\) under a
constant group of order \(n\), with \(Y_S\) regular
separated of finite type over \(\Omega\), put
\(w_S=[E_S]-n[\mathcal O_{Y_S}]\) and
\(d_Y=\dim Y_S\). Then in the integral ring \(K_0(Y_S)\),
\begin{equation}\label{eq:transfer-correction}
 w_S^2=-nw_S,\qquad w_S^{d_Y+1}=0,\qquad n^{d_Y}w_S=0.
\end{equation}
Consequently \(n^{d_Y}m_{w_S}=0\) on \(F_v(Y_S)\) for
every \(v\ge1\).
\end{lemma}

\begin{proof}
Base change for a finite locally free morphism identifies
\(\pi^*E_S\) with the direct image of the structure sheaf
of \(P\times_{Y_S}P\) under the first projection.
The torsor identity identifies this scheme over \(P\)
with \(P\times S\); hence
\(\pi^*E_S\simeq\mathcal O_P^{\oplus n}\).
Thus \(\pi^*w_S=0\), and the ordinary projection
formula gives
\[
 0=\pi_*\pi^*w_S=[E_S]w_S=(n+w_S)w_S.
\]
This proves the first relation without claiming that
\(E_S\) is trivial over \(Y_S\).

For the second relation work integrally with
\(G_0(Y_S)=K_0(\operatorname{Coh}(Y_S))\).
Let \(F_kG_0(Y_S)\) be the subgroup generated by coherent
sheaves whose support has dimension at most \(k\);
set \(F_{-1}=0\). The operator
\[
 W_S[\mathcal F]=[E_S\otimes\mathcal F]-n[\mathcal F]
\]
is defined on this group because tensor by the bundle is
exact, and preserves each \(F_k\). We prove that it
in fact lowers the support filtration by one.

The devissage of coherent sheaves on a noetherian scheme
\cite[Lemma~30.12.3, Tag~01YF]{stacks} provides a finite
filtration of \(\mathcal F\) with subquotients
\(i_*\mathcal I\), where \(i:T\hookrightarrow Y_S\)
is an integral closed subscheme in the support and
\(\mathcal I\) is a nonzero coherent ideal of
\(\mathcal O_T\). If \(\dim\operatorname{Supp}\mathcal F\le k\),
then \(\dim T\le k\). The exact ideal sequence gives
\[
 [i_*\mathcal I]=[i_*\mathcal O_T]
                      -[i_*(\mathcal O_T/\mathcal I)] .
\]
The last summand is supported on a proper closed subset of
\(T\) and has dimension at most \(k-1\)
(or is zero). Its image under \(W_S\) retains this property.

It remains to consider \([i_*\mathcal O_T]\). Apply
\cite[Lemma~30.12.2, Tag~01YE]{stacks} to the rank-\(n\)
bundle \(E_S|_T\) and the generic point of the integral
scheme \(T\). Its generic stalk is a vector space over
the function field, so the hypothesis about annihilation
by the maximal ideal at that point holds. There is a
coherent nonzero ideal \(\mathcal J\subseteq\mathcal O_T\)
and an injection \(\mathcal J^{\oplus n}\to E_S|_T\)
which is an isomorphism near the generic point. If
\(\mathcal C\) denotes its cokernel, the two exact
sequences give, in \(G_0(T)\),
\[
 [E_S|_T]-n[\mathcal O_T]
     =[\mathcal C]-n[\mathcal O_T/\mathcal J].
\]
Both terms on the right have strictly smaller support
dimension. The closed immersion has exact pushforward,
and tensor with \(E_S\) commutes with that pushforward
as is seen on affine opens. Therefore
\(W_S[i_*\mathcal O_T]\in F_{k-1}\).
By the filtration above, \(W_S(F_k)\subseteq F_{k-1}\).
The same reasoning works when \(T\) has dimension zero,
in which case the lower-support terms vanish. No
regularity of the integral support \(T\) was used.

Iterating gives \(W_S^{d_Y+1}=0\) on \(G_0(Y_S)\).
Here \(Y_S\), as opposed to its possibly singular supports,
is regular noetherian. Thus its perfect-complex
\(K_0\) identifies with \(G_0\) by alternating cohomology
classes \cite[Lemma~36.38.4, Tag~0FDI]{stacks}.
Tensor by the bundle corresponds exactly to the action
on coherent sheaves used above. Applying the iterated
operator to \([\mathcal O_{Y_S}]\) yields
\(w_S^{d_Y+1}=0\) integrally. There has been no passage
to rational Chow groups.

The first relation gives by induction
\(w_S^r=(-n)^{r-1}w_S\) for \(r\ge1\).
Taking \(r=d_Y+1\) proves \(n^{d_Y}w_S=0\);
for \(d_Y=0\) this means \(w_S=0\).
Finally \eqref{eq:ordinary-K-action} transports
this equality to \(n^{d_Y}m_{w_S}=0\) in the homotopy
category on the reduced localized spectra, without
any assertion that all their homotopy groups are
annihilated by \(n^{d_Y}\).
\end{proof}

The bound in the lemma is optimal if one uses only the
two displayed relations in an abstract ring. In fact
\(\mathbb Z[T]/(T^2+nT)\) has additive basis \(1,T\)
and \(T^{d_Y+1}=(-n)^{d_Y}T\).
The further quotient by \(T^{d_Y+1}\) has additive
group \(\mathbb Z\oplus\mathbb Z/n^{d_Y}\), with the
second summand generated by the image of \(T\).
This is only a ring-theoretic observation, not an example
of a geometric torsor attaining the bound.

\subsection{Divisibility of the same integer at every Sylow}

\begin{proposition}[Integral Euler divisibility on a plane]
\label{prop:plane-divisibility}
In the geometric setting of Sections~3--5 and for a
genuinely equivariant class \(\beta'\) as above, one has
\[
 e_1\mid\chi(Z\times L_j,
          L(1_Z\times i_j)^*\beta'_{\rm forg}\,
                              [\mathcal L_P])
 \quad(0\le j\le h).
\]
\end{proposition}

\begin{proof}
Fix \(\ell\mid e_1\) and a Sylow of order \(n=\ell^\eta\).
Take \(v\ge\eta(d_Y+1)\), with \(d_Y=\dim Y_S\).
Corollary~\ref{cor:K-classwise} applied to the single
class \(\alpha_S\) gives \(t\in\pi_0F_v(Y_S)\)
with \(\pi^*t=c_{v,P}(B_j)\).
Apply the ordinary action of the line bundle, setting
\(t'=m_{[\mathcal L_Y]}t\). Naturality
\eqref{eq:action-pullback} and compatibility of the
structural map with the action give
\begin{equation}\label{eq:twisted-lift}
 \pi^*t'=m_{[\mathcal L_P]}\pi^*t
                 =c_{v,P}(B_j[\mathcal L_P]).
\end{equation}
Neither \(t\) nor \(t'\) need lift to integral \(K_0(Y_S)\);
no additive or multiplicative choice of the lift from
Corollary~\ref{cor:K-classwise} is involved.

Under the point identification
\eqref{eq:canonical-rank}, composition of the algebraic
pushforwards and \eqref{eq:transfer-PF} give
\begin{align}
 \chi_j\bmod\ell^v
   &=f_*\pi_*c_{v,P}(B_j[\mathcal L_P])\notag\\
   &=f_*\pi_*\pi^*t'=f_*m_{[E_S]}t'\notag\\
   &=n y_v+x_v,\qquad n^{d_Y}x_v=0
           \quad\text{in }\mathbb Z/\ell^v,\label{eq:transfer-congruence}
\end{align}
where \(y_v=f_*t'\) and \(x_v=f_*m_{w_S}t'\).
The first equality uses the natural transformation
\(K\to F_v\) and the canonical rank description at
the point applied to the actual integer Euler
characteristic. The last relation is
Lemma~\ref{lem:transfer-correction} and additivity of
the pushforward, not a claim that \(x_v\) itself
represents a perfect complex.

If \(X_v\in\mathbb Z\) represents \(x_v\), then
\(\ell^v\mid\ell^{\eta d_Y}X_v\). Cancellation in
\(\mathbb Z\) gives
\(\ell^{v-\eta d_Y}\mid X_v\), and
\(v-\eta d_Y\ge\eta\). Thus \(n\mid X_v\), and
also \(n\mid\ell^v\). Taking integer representatives
in \eqref{eq:transfer-congruence} proves \(n\mid\chi_j\).
This step takes place in the integers, not by division
in a finite ring. Only the single adequate exponent
\(v\) is used; compatibility in the exponent is not
required. It includes negative Euler characteristics,
\(d_Y=0\), and \(\ell=2\).

The class \(B_j\), the twist and the structural map
\(P\to\Spec\Omega\) are independent of \(S\) by their
definitions in \eqref{eq:beta-j}--\eqref{eq:chi-j}.
For every Sylow we therefore obtain divisibility of
the \emph{same} integer \(\chi_j\) by
\(\ell^{v_\ell(e_1)}\). These prime powers are
pairwise coprime, and their product is \(e_1\).
When \(e_1=1\) the conclusion is immediate and no
exponent \(v=0\) is introduced.
\end{proof}

The exponent used in this argument cannot be lowered
from the two purely arithmetic conditions in
\eqref{eq:transfer-congruence} alone. If
\(v_0=\eta(d_Y+1)-1\ge1\), take
\(\chi=\ell^{\eta-1}\), \(y_{v_0}=0\) and
\(x_{v_0}=\chi\bmod\ell^{v_0}\).
The displayed congruence and annihilation condition hold
since \(\ell^{\eta d_Y}\chi=\ell^{v_0}\), but
\(\ell^\eta\nmid\chi\).
This is a counterexample to weakening the arithmetic
inference, not to the geometric proposition.

\subsection{Derived restriction to a linear space}

Let \(p_X:Z\times X_*\to X_*\) be the projection and set
\begin{equation}\label{eq:xi-class}
 \xi=Rp_{X*}\beta'_{\rm forg}\in K_0(X_*).
\end{equation}
This map on \(K_0\) is defined by the exact derived
direct image on perfect complexes: \(p_X\) is flat,
proper and of finite presentation, and an absolutely
perfect complex is relatively perfect for this map
(\cite[Lemmas~36.35.5 and 36.35.10, Tags~0DI4 and 0DJT]{stacks}).
For a map \(g:T\to X_*\), with \(T\) proper over
\(\Omega\) in the applications, put
\(p_T:Z\times T\to T\) and \(g_Z=1_Z\times g\).
The square with \(p_X,p_T,g,g_Z\) is Tor independent
because \(p_X\) is flat. The canonical derived
base change map of \cite[Tag~08IB]{stacks} identifies
\[
 Lg^*\xi = Rp_{T*}Lg_Z^*\beta'_{\rm forg}
                       \quad\text{in }K_0(T).
\]
All the pushforwards here preserve perfect complexes
by the same proper flat argument. The projection formula
with a line bundle \(\mathcal O_T(t)\) and composition
of direct images therefore give
\begin{equation}\label{eq:derived-Euler-link}
 \chi(T,Lg^*\xi(t))
   =\chi(Z\times T,Lg_Z^*\beta'_{\rm forg}\,
                              [p_T^*\mathcal O_T(t)]) .
\end{equation}
Here and below \(\mathcal O_T(1)\) is the restriction
of the indicated ambient polarization.
In particular, for \(T=L_j\), \(g=i_j\) and \(t=-1\),
Proposition~\ref{prop:plane-divisibility} yields
\begin{equation}\label{eq:plane-Euler-div}
 e_1\mid\chi(L_j,Li_j^*\xi(-1))
                  \quad(0\le j\le h).
\end{equation}
For \(T=D_h\) the same identity
\eqref{eq:derived-Euler-link} holds, but no such
divisibility for its arbitrary twists follows merely
from the proposition for planes. We will use a separate
global hypothesis for that purpose.

\section{Integral coefficients and the index implication}
\label{sec:index-coefficients}

We retain the parameters \(b,s,h,N\) and the schemes
\(X,X_*\) over \(\Omega\) of Section~3; here
\(X_*=X^\circ\). For each \(j\le h\) choose a plane
\(L_j\) as in Lemma~\ref{lem:geom}, and independently
choose its smooth complete-intersection section \(D_h\).
Write \(\iota_h:D_h\hookrightarrow X_*\) for the latter
inclusion, and \(c_{\mathrm{lin}}=\dim X-h=d-1-h\)
for the number of linear equations defining \(D_h\)
inside \(X\). We make no compatibility assumptions
on the various planes or the section, other than the
stated linear embeddings. Let \(e_0\) denote the
degree of the old division algebra, and \(e_1=|H|\).
The actual choice in Section~2.3 ensures
\begin{equation}\label{eq:index-threshold}
 h\ge v_\ell(e_0)s(\ell^{v_\ell(b)}-1)
           \qquad(\ell\mid e_0).
\end{equation}
In particular it allows \(\ell\mid b\) and allows common
prime divisors of \(e_0,e_1\). This condition is
numerical, fixed without reference to a module chosen
later.

The goal in this section is the following conditional
index implication. Suppose \(\xi\) is as in
\eqref{eq:xi-class}, so that \eqref{eq:plane-Euler-div}
holds, and suppose in addition
\begin{equation}\label{eq:section-Euler-divisibility}
 e_0e_1\mid\chi(D_h,L\iota_h^*\xi(t))
                           \quad(t\in\mathbb Z).
\end{equation}
We will prove \(e_0e_1\mid\operatorname{rk}(\xi)\).
The extra assumption \eqref{eq:section-Euler-divisibility}
will be supplied by a global coherent class with
divisible Euler characteristics; it is not inferred
from the plane divisibility. We establish the exact
sufficient global condition below.

\subsection{A common integral expansion on the planes}

On any scheme in question equipped with its specified
polarization write \(u_T=1-[\mathcal O_T(-1)]\in K_0(T)\).
Only on a projective space will we impose its
nilpotence relation coming from linear equations.

\begin{lemma}[Integral coefficients on all planes]
\label{lem:integral-plane-coeff}
There are integers \(q_0,\ldots,q_h\) such that
\[
 Li_j^*\xi=\sum_{k=0}^j q_k u_{L_j}^k
     \quad\text{in }K_0(L_j),\qquad
 q_0=\operatorname{rk}(\xi),\qquad e_1\mid q_j .
\]
They are uniquely determined by the restriction to
\(L_h\). Put \(\delta=\xi-\sum_{k=0}^h q_k u_{X_*}^k\).
For a suitable auxiliary prime \(\lambda\ne p\),
\(\operatorname{ch}_{\rm et}(\delta)\) vanishes in
degrees \(2k\) for \(0\le k\le h\).
\end{lemma}

\begin{proof}
The projective bundle formula for algebraic \(K\)-theory
\cite[Thms.~4.1 and 7.3]{tt} applied over the field,
whose \(K_0\) is \(\mathbb Z\), gives a basis of
\(K_0(\mathbb P^j)\) consisting of
\([\mathcal O(-k)]\), \(0\le k\le j\).
Replacing this basis by the powers \(u^k\) is integral:
expansion of \((1-[\mathcal O(-1)])^k\)
gives a triangular matrix with diagonal \((-1)^k\).
For \(0\le k\le j\), the Koszul complex of \(k\)
independent hyperplanes represents the class of
\(\mathcal O_{\mathbb P^{j-k}}\) pushed to \(\mathbb P^j\),
and the Koszul complex of \(j+1\) coordinate hyperplanes
is exact since they have empty common zero locus.
Thus
\[
 K_0(\mathbb P^j)=\mathbb Z[u]/(u^{j+1}).
\]
This determines unique integral coefficients of
\(Li_h^*\xi\) on \(L_h\). Its rank is \(q_0\);
since \(X_*\) is connected by Lemma~\ref{lem:geom},
this is the rank of \(\xi\). On \(X_*\), define
\(\delta\) as in the statement without asserting
\(u_{X_*}^{h+1}=0\).

Choose any prime \(\lambda\ne p\), independently of the
factors of \(e_0e_1\). The cohomological range
of Lemma~\ref{lem:etale-range} applies for all finite
coefficients \(\mathbb Z/\lambda^a(k)\), for all \(a\ge1\)
and degrees at most \(2h\). The comparison maps are the
actual pullbacks along the inclusion and commute with
coefficient transition maps. In every degree the finite
coefficient cohomology groups are finite, by the
finiteness theorem of \cite[Th.~1.9]{illusie}
for schemes of finite type over an algebraically closed
field with invertible finite coefficients. Thus each
tower is Mittag--Leffler (images at a fixed level in a
finite group stabilize). In this finite-group case the
vanishing of the first derived limit can also be seen
directly: every finite initial subsystem of the equations
for \(1-\operatorname{shift}\) is solvable by backward
substitution, and the product of the finite groups is
compact, so the closed sets of solutions have nonempty
intersection. The derived inverse-limit
exact sequence for continuous cohomology gives
\[
 H^i(-,\mathbb Z_\lambda(k))
       \simeq\lim_a H^i(-,\mathbb Z/\lambda^a(k)),
\]
since the possible \(\lim^1\) in degree \(i-1\)
vanishes (also for \(i=0\)). Inverting \(\lambda\)
therefore gives, for \(0\le i\le2h\), the actual
isomorphism
\begin{equation}\label{eq:rational-etale-range}
 H^i(\mathbb P^{N-1},\mathbb Q_\lambda(k))
            \xrightarrow{\sim}H^i(X_*,\mathbb Q_\lambda(k)).
\end{equation}
In passing to the limit no extra comparison in degree
\(2h+1\) is required.

The projective space cohomology calculation
\cite[Th.~23.2]{milne} shows that the restriction from
\(\mathbb P^{N-1}\) to \(L_h\) in degree \(2k\) and
twist \(k\), for \(0\le k\le h\), is an isomorphism:
the powers of the hyperplane class restrict to the same
powers. This restriction factors through
\eqref{eq:rational-etale-range}. It follows that
\[
 H^{2k}(X_*,\mathbb Q_\lambda(k))
              \longrightarrow H^{2k}(L_h,\mathbb Q_\lambda(k))
\]
is injective. This is a statement about the real
restriction maps, not just about their dimensions.

Use the rational \'{e}tale Chern character, with
component of index \(k\) in
\(H^{2k}(-,\mathbb Q_\lambda(k))\).
It is defined by the rational Chern polynomials from
the Chern classes of vector bundles; these are natural,
normalized by the Kummer first Chern class, and satisfy
the Whitney formula \cite[Th.~23.3]{milne}.
On the smooth quasi-projective schemes here perfect
classes admit finite vector bundle resolutions, so
the character extends additively to \(K_0\).
Equivalently it is determined on sums of line bundles
by \(\operatorname{ch}(\mathcal L)=\exp(c_1(\mathcal L))\)
and the splitting principle for the rational Chern
polynomials. Since \(Li_h^*\delta=0\), naturality
and the injection just proved show
\(\operatorname{ch}_k(\delta)=0\) for \(0\le k\le h\).

For each \(j\le h\) the same vanishing restricts to
\(L_j\), without needing an inclusion \(L_j\subseteq L_h\).
Write \(Li_j^*\delta=\sum_{k=0}^j a_k u_{L_j}^k\).
Since \(\operatorname{ch}(u_{L_j}^k)=(1-\exp(-H_j))^k\)
with \(H_j=c_1(\mathcal O_{L_j}(1))\), its leading
term is \(H_j^k\) in degree \(2k\).
If a coefficient \(a_k\) were nonzero, the least
such index would give the nonzero term
\(a_kH_j^k\) in \(H^{2k}(L_j,\mathbb Q_\lambda(k))\),
a contradiction. This proves \(Li_j^*\delta=0\)
in integral \(K_0(L_j)\), with terms of index
greater than \(j\) vanishing by the projective space
relation.

Finally, for every integer \(t\),
\[
 \chi(\mathbb P^m,\mathcal O(t))=\binom{t+m}{m},
\]
where the binomial is the polynomial in \(t\),
and the value is \(1\) for \(m=0\).
This follows from the cohomology calculation for all
integer twists \cite[Lemma~30.8.1, Tag~01XS]{stacks}.
Consequently \(\chi(\mathbb P^m,\mathcal O(-1))\)
is zero if \(m>0\), and one if \(m=0\).
Since \(u_{L_j}^k\) is the pushed class of the
linear space of dimension \(j-k\), the Euler
characteristic of its twist by \(-1\) is precisely
zero for \(k<j\) and one for \(k=j\).
It follows that \(\chi(L_j,Li_j^*\xi(-1))=q_j\).
The divisibility assertions now follow from
\eqref{eq:plane-Euler-div}, including \(j=0\).
\end{proof}

\subsection{Euler comparison on the smooth section}

\begin{lemma}[Equality of Euler characteristics on the section]
\label{lem:section-Euler-comparison}
For the coefficients of Lemma~\ref{lem:integral-plane-coeff},
one has
\[
 \chi(D_h,L\iota_h^*\xi(t))=
 \chi\left(D_h,\left(\sum_{k=0}^h q_k u_{D_h}^k\right)(t)\right)
 \qquad(t\in\mathbb Z).
\]
Here Euler characteristic is defined on virtual classes,
and twisting multiplies by \([\mathcal O_{D_h}(t)]\).
\end{lemma}

\begin{proof}
For \(\delta\) of the preceding lemma, naturality gives
\(\operatorname{ch}_{\rm et,k}(L\iota_h^*\delta)=0\)
for \(k\le h\). Let \(D'\) be a connected component
of the smooth projective scheme \(D_h\); it is smooth,
integral and of dimension \(h\) by
Lemma~\ref{lem:geom} and regularity. Put
\(\zeta=\left.L\iota_h^*\delta\right|_{D'}\).
Hirzebruch--Riemann--Roch for a smooth projective
variety over a field \cite[\S1]{fultonHRR} gives, with
classes in Chow groups with rational coefficients,
\[
 \chi(D',\zeta(t))=
 \deg\bigl[\operatorname{ch}_{\rm CH}(\zeta)
           \exp(tH_{\rm CH})\operatorname{td}(T_{D'})\bigr]_h .
\]
Here \(H_{\rm CH}=c_1^{\rm CH}(\mathcal O_{D'}(1))\),
\(T_{D'}\) is the tangent bundle, and brackets indicate
the codimension-\(h\) component. The formula extends
from bundles by additivity in perfect classes and is
algebraic, valid in the ground-field characteristic.

For smooth varieties the rational cycle class map to
\(\bigoplus_k H^{2k}(-,\mathbb Q_\lambda(k))\)
is a ring map, identifies Chern classes of line bundles
by the Kummer normalization, and is compatible with
the Chern classes of bundles
\cite[\S23, Thms.~23.2--23.4]{milne}.
For the last assertion one can use the splitting
principle: pullback to a flag bundle is injective
by the projective bundle formula, and the Whitney
formula reduces to line Chern classes there.
The character is expressed by rational polynomials
in these classes, so its cycle class is exactly the
\'{e}tale character used above. The cycle class of the
integrand in degree \(2h\) therefore vanishes,
independently of the Todd factor. For a smooth integral
projective \(h\)-fold over an algebraically closed
field the trace of the class of a closed point is
one (\cite[Th.~24.1(a)]{milne}, passing through the
compatible finite-coefficient trace maps); by linearity
the trace of a codimension-\(h\) cycle class is its
degree. Thus the Euler characteristic in the formula
has zero image in \(\mathbb Q_\lambda\). As it is an
integer, it is zero. Summing over the finitely many
components proves \(\chi(D_h,L\iota_h^*\delta(t))=0\)
for all \(t\). This proves the claimed equality, with
no assertion that \(L\iota_h^*\delta\) is zero in
\(K_0(D_h)\), or that cycle classes are injective.
For \(h=0\) the same trace calculation is degree of
the zero-dimensional cycle and gives the identical
conclusion.
\end{proof}

\subsection{The two Koszul calculations}

A sufficient global condition for \eqref{eq:section-Euler-divisibility}
can be formulated even when \(X\)
is singular.

\begin{lemma}[Sufficient global Euler condition]
\label{lem:global-Euler-condition}
Suppose there is a class \(\beta'_{\rm glob}\in G_0(Z\times X)\)
whose restriction to \(Z\times X_*\), under the
identification of \(G_0\) and perfect-complex \(K_0\)
on that regular open, is \(\beta'_{\rm forg}\).
Suppose further that
\[
 e_0e_1\mid\chi(Z\times X,\beta'_{\rm glob}(m))
                         \quad(m\in\mathbb Z).
\]
Then \eqref{eq:section-Euler-divisibility} holds.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:geom}, the actual scheme \(D_h\)
is the regular zero locus in \(X\) of
\(c_{\rm lin}\) sections of \(\mathcal O_X(1)\),
and its Koszul complex resolves its structure sheaf.
Its pullback under the flat projection
\(Z\times X\to X\) resolves
\(\mathcal O_{Z\times D_h}\). Off the zero locus
it is contractible locally because one of the
equations is a unit. Thus for any coherent sheaf
on \(Z\times X\), tensoring with this locally free
resolution computes the pushed derived restriction to
\(Z\times D_h\), of bounded coherent cohomology.
Equivalently the alternating Tor groups define a
homomorphism on \(G_0\) for the finite-Tor-dimension
immersion. Its value depends only on the restriction
of the sheaf to the open neighbourhood \(Z\times X_*\)
of the zero locus. On that regular open the class
of the derived restriction is the perfect-class
restriction of \(\beta'_{\rm forg}\).
In particular no global perfectness is required
of \(\beta'_{\rm glob}\), and no ordinary restriction
is substituted for the derived one.

Compute Euler characteristics of the Koszul complex
tensored with a coherent representative, using
additivity and then extending to the full virtual class.
The terms are twists by \(-a\) with multiplicity
\(\binom{c_{\rm lin}}{a}\).
The Euler characteristic of the derived restriction to
\(Z\times D_h\) equals that on \(D_h\) of
\(L\iota_h^*\xi(t)\) by
\eqref{eq:derived-Euler-link}. Consequently
\begin{equation}\label{eq:global-linear-Koszul}
 \chi(D_h,L\iota_h^*\xi(t))=
 \sum_{a=0}^{c_{\rm lin}}(-1)^a\binom{c_{\rm lin}}{a}
         \chi(Z\times X,\beta'_{\rm glob}(t-a)).
\end{equation}
Every summand is a multiple of \(e_0e_1\) by
assumption, proving the lemma.
\end{proof}

For the second Koszul calculation, put
\[
 A_b(u)=\sum_{k=1}^{b}(-1)^{k+1}\binom bk u^{k-1}
       \quad\text{in }\mathbb Z[u],\qquad
 P_0(u)=\sum_{i=0}^h(q_i/e_1)u^i .
\]
By Lemma~\ref{lem:integral-plane-coeff}, \(P_0\) has
integral coefficients. The polynomial identity
\begin{equation}\label{eq:A-b-identity}
 uA_b(u)=1-(1-u)^b
\end{equation}
holds before substituting any nilpotent \(K\)-class.
Assume \eqref{eq:section-Euler-divisibility}. By
Lemma~\ref{lem:section-Euler-comparison}, and cancellation
of the integer factor \(e_1\) in the Euler characteristic,
\[
 e_0\mid\chi(D_h,P_0(u_{D_h})(t))
                              \qquad(t\in\mathbb Z).
\]

In its other ambient space, \(V_h=\mathbb P^{h+s}\),
the smooth section \(D_h\) is a scheme-theoretic
complete intersection of \(s\) equations of degree
\(b\) by Lemma~\ref{lem:geom}. Their Koszul resolution
gives the pushed structure-sheaf class
\((1-[\mathcal O_{V_h}(-b)])^s
  =u_{V_h}^s A_b(u_{V_h})^s\).
Projection formula for the closed immersion then
reduces the last Euler characteristic to one in
the ambient space. Choose any auxiliary linear plane
\(\mathbb P^h\subset V_h\), whose structure sheaf
pushes to \(u_{V_h}^s\). This plane need not be
one of the earlier \(L_j\), or lie in \(X_*\).
A second use of the projection formula yields
\begin{align}
 \chi(D_h,P_0(u_{D_h})(t))
   &=\chi(V_h,u_{V_h}^s A_b(u_{V_h})^s P_0(u_{V_h})(t))
                          \notag\\
   &=\chi(\mathbb P^h,A_b(u_{\mathbb P^h})^s
                              P_0(u_{\mathbb P^h})(t)).
                           \label{eq:complete-int-Koszul}
\end{align}
No division by \(u\) or cancellation of \(u^s\) has
occurred in any \(K\)-ring. In particular for \(h=0\)
the value on the right is \(b^s P_0(0)\),
and for \(s=0\) the factor \(A_b^s\) is one.

\subsection{Unimodularity and the integral polynomial lemma}

Let \(R_h(u)=\sum_{i=0}^h r_i u^i\) denote the
polynomial of degree at most \(h\) obtained by
reducing \(A_b(u)^sP_0(u)\) modulo \(u^{h+1}\).
It is the representative in the integral projective
space ring. Its Euler characteristics on \(\mathbb P^h\)
in every twist are multiples of \(e_0\) by the
preceding comparison. For twists \(t=-a-1\),
\(0\le a\le h\), the coefficient multiplying \(r_i\)
in the corresponding Euler characteristic is
\[
 \chi(\mathbb P^{h-i},\mathcal O(-a-1))
       =(-1)^{h-i}\binom{a}{h-i}.
\]
This follows from the polynomial binomial formula,
also when \(a<h-i\), in which case both expressions
are zero. Order the columns by \(i=h,h-1,\ldots,0\)
and rows by increasing \(a\). The resulting integer
matrix is triangular with diagonal entries \((-1)^a\).
It has determinant a unit, so its inverse has integer
entries. The divisibility of the Euler characteristics
therefore implies that each \(r_i\) is divisible by
\(e_0\). Only these \(h+1\) twists are needed here.
We have obtained
\begin{equation}\label{eq:polynomial-congruence}
 A_b(u)^sP_0(u)\equiv0\pmod{(e_0,u^{h+1})}
                           \quad\text{in }\mathbb Z[u].
\end{equation}

\begin{lemma}[Integral polynomial congruence]
\label{lem:polynomial-congruence}
Let \(b\ge1\), \(s,h\ge0\), \(e_0\ge1\) be integers
satisfying \eqref{eq:index-threshold}, and let
\(P_0\in\mathbb Z[u]\).
If \eqref{eq:polynomial-congruence} holds, then
\(e_0\mid P_0(0)\).
\end{lemma}

\begin{proof}
There is nothing to prove if \(e_0=1\). Fix
\(\ell^{v_0}\Vert e_0\) with \(v_0=v_\ell(e_0)\ge1\).
Put \(B=\ell^{v_\ell(b)}\), \(b=Bb'\), so
\(\ell\nmid b'\), and let \(F=A_b^s\).
In \(\mathbb F_\ell[u]\), Frobenius gives
\[
 1-(1-u)^b=(1-(1-u)^{b'})^B.
\]
The lowest term on the right is
\((b')^B u^B\), since \(b'\) is nonzero in the
field. The identity \eqref{eq:A-b-identity}
is a polynomial identity, so the lowest term of
\(F\) modulo \(\ell\) has degree
\[
 \nu=s(B-1)
\]
and coefficient \((b')^{Bs}\), a unit. This
also holds if \(s=0\), \(b=1\) or \(\ell\nmid b\).

Split the integer polynomial at that degree:
\(F=u^\nu U+R\), with \(R\) consisting exactly of
the terms of degrees less than \(\nu\).
All coefficients of \(R\) are multiples of \(\ell\),
and \(U(0)\) is prime to \(\ell\); if \(\nu=0\)
take \(R=0\). In the commutative ring
\(\mathcal A=(\mathbb Z/\ell^{v_0})[u]/(u^{h+1})\)
the hypothesis gives
\[
 (u^\nu U)P_0=-RP_0 .
\]
Multiplying and using commutativity, induction gives
\((u^\nu U)^rP_0=(-R)^rP_0\) for every \(r\ge1\).
For \(r=v_0\) the right side is zero since
\(R\) has coefficients divisible by \(\ell\).
Hence
\[
 u^{v_0\nu}U^{v_0}P_0=0\quad\text{in }\mathcal A .
\]
By \eqref{eq:index-threshold}, \(h\ge v_0\nu\);
the coefficient at exactly that degree survives in
the truncated polynomial ring. It is
\(U(0)^{v_0}P_0(0)\), zero modulo \(\ell^{v_0}\).
The factor \(U(0)\) is a unit modulo \(\ell^{v_0}\),
so \(\ell^{v_0}\mid P_0(0)\).
Here the power of \(u\) has not been cancelled.
Combine the prime powers by the Chinese remainder
theorem to obtain the assertion.
\end{proof}

The numerical threshold is sharp in a particular
family of purely arithmetic examples. For \(b=\ell\)
and \(s=1\), put \(\nu=\ell-1\),
\(a(u)=(-1)^{\ell+1}u^\nu\), and
\(R=A_\ell-a\). Then \(R(0)=\ell\) and all its
coefficients are multiples of \(\ell\).
For \(v_0\ge1\) take the integral polynomial
\[
 P_0=\sum_{i=0}^{v_0-1}a^{v_0-1-i}(-R)^i.
\]
Multiplication by \(A_\ell=a+R\) telescopes to
\(a^{v_0}-(-R)^{v_0}\), zero modulo
\((\ell^{v_0},u^{v_0\nu})\).
But \(P_0(0)=(-\ell)^{v_0-1}\) is not divisible
by \(\ell^{v_0}\). Thus at \(h=v_0\nu-1\)
the arithmetic assertion would fail. This does not
assert sharpness for every \(b,s\) or exhibit a
geometric counterexample.

\begin{proposition}[Conditional integral index implication]
\label{prop:integral-index}
For the geometric and numerical data above, suppose
\(\beta'\) is a genuinely equivariant virtual perfect
class on \(Z\times X_*\), and \(\xi\) is given by
\eqref{eq:xi-class}. If either
\eqref{eq:section-Euler-divisibility} or the sufficient
global hypotheses of Lemma~\ref{lem:global-Euler-condition}
hold, then
\[
 e_0e_1\mid \operatorname{rk}(\xi).
\]
\end{proposition}

\begin{proof}
If using the global hypothesis, first apply
Lemma~\ref{lem:global-Euler-condition} to get
\eqref{eq:section-Euler-divisibility}. Transfer on the
planes gives \eqref{eq:plane-Euler-div}, and hence
the integral coefficients \(q_i\) of
Lemma~\ref{lem:integral-plane-coeff} satisfy
\(q_0=\operatorname{rk}(\xi)\) and \(e_1\mid q_i\).
Lemma~\ref{lem:section-Euler-comparison} and
\eqref{eq:complete-int-Koszul} then give the congruence
\eqref{eq:polynomial-congruence} for
\(P_0=\sum_i(q_i/e_1)u^i\).
Lemma~\ref{lem:polynomial-congruence} yields
\(e_0\mid P_0(0)\), and therefore
\(e_0e_1\mid q_0\), even when the two factors share primes.
\end{proof}

The assertion is conditional on the stated hypotheses for the class,
not on the induction conclusion. The following
construction must produce, for an arbitrary finite module
over a fixed central simple algebra of degree \(e_0e_1\),
a genuinely equivariant class with an appropriate global
extension satisfying the divisibility hypotheses and
with pushforward rank equal, up to sign, to the reduced
module rank. Neither that construction nor the rank
identity is a consequence of this proposition. Only after
those properties have been established for all modules may
the division conclusion be drawn.

\section{Matrix representations and the fixed central simple algebra}
\label{sec:fixed-CSA}

Return to the nonzero case of Section~2.3 and to the
curve construction of Section~\ref{sec:tame}.
The old centre is \(k_0\supseteq\kbar\), where \(\kbar\)
is algebraically closed of characteristic \(p>b\ge2\).
The old coefficient algebra \(\Delta_0/k_0\) is central
division of degree \(e_0\), as part of the given inductive datum
\(\II_i\). The curve \(C\), its genuine free
\(G\)-action and the line bundle \(L\) from
Section~\ref{sec:tame} are defined over \(\kbar\), with
\[
 e=|G|=b^b,\qquad g_0=b-1,\qquad
 g_C=1+e(b-2),\qquad \deg L=e .
\]
The actual finite locally free pencil
\(\pi_C=[u:v']:C\to\mathbb P^1\) of degree \(e\)
satisfies \(L=\pi_C^*\mathcal O(1)\). We denote the
homogeneous coordinate sections on this projective
line by \(U_1,U_2\), so that
\(\pi_C^*U_1=u\), \(\pi_C^*U_2=v'\).
The third section \(z\) satisfies
\(z^b=u^b+(v')^b\).
Every degree-\(b\) monomial in the coordinates
\(p_j\) of the curve \(C'\) gives an actual section
of \(L\) on \(C\). It is not necessary that these
sections form a basis, nor even that they span all of
\(H^0(C,L)\).

We keep the transport convention of Section~\ref{sec:tame}:
\(g_*=(g^{-1})^*\) on sections, bundles and functions,
using the actual left actions on the respective schemes.
Thus the transported sections have weights
\[
 g_*u=\chi(g)u,\qquad g_*v'=\psi(g)v',
                  \qquad g_*z=z .
\]
The characters take values in the constant field \(\kbar\).
The action on the points of the pencil line has inverse
phases. We will derive the transformation of matrix
coefficients directly from transported sections.
In particular a common phase acting trivially on the
projective line is not discarded from its action
on line-bundle sections.

\subsection{The acyclic open and relative evaluation}
\label{sec:acyclic-evaluation}

Write \(J^0=\operatorname{Pic}^0_{C/\kbar}\) and
\(J^1=\operatorname{Pic}^1_{C/\kbar}\).
Choose a point \(c_0\in C(\kbar)\). A universal of
degree zero, denoted \(\mathcal A\) on
\(C\times J^0\), and one of degree one, denoted
\(\mathcal V\) on \(C\times J^1\), can be rigidified
along \(c_0\). Here we use the representing
Picard scheme for a smooth projective curve over
a separably closed field
\cite[Tags~0B9Z and 0BA0]{stacks}.
The existence of a rational point gives
the description of the Picard functor as line bundles
on \(C\times T\) modulo pullbacks of line bundles on the
parameter scheme \(T\), with the rigidification at
\(c_0\) giving representatives
\cite[Tags~0B9U and 0B9N]{stacks}.
In particular the identity map of the representing
scheme is represented by such a universal family.
This description holds for all parameter schemes
\(T\), not only the geometric points.
The degree components are smooth proper varieties
of dimension \(g_C\); \(J^0\) is the Jacobian,
geometrically integral, and each other degree
component is its translate as a variety by a
fixed degree line bundle. No definition of the
\(G\)-action on \(J^1\) by a presumed equivariant
translation is needed.

\begin{lemma}[Acyclic families and relative evaluation]
\label{lem:acyclic-evaluation}
There is a nonempty dense \(G\)-stable open
\(J_{\rm ac}\subseteq J^0\) such that at every geometric
point \(a_0\) of it the line bundle
\(\mathcal A_{a_0} L^{g_0-1}\) has zero cohomology.
Write
\[
 q_C:C\times J_{\rm ac}\to J_{\rm ac},\qquad
 r_C:\mathbb P^1\times J_{\rm ac}\to J_{\rm ac},
 \qquad\pi_{\rm ac}=\pi_C\times 1 .
\]
There is a vector bundle \(\mathcal E_0\) of rank \(e\)
on \(J_{\rm ac}\), defined by
\(\mathcal E_0=q_{C*}(\mathcal A L^{g_0})\), with
formation commuting with arbitrary base change.
For \(n\in\mathbb Z\) there are canonical isomorphisms
\begin{equation}\label{eq:pencil-relative-evaluation}
 \pi_{{\rm ac}*}(\mathcal A L^{g_0+n})
     \simeq r_C^*\mathcal E_0\otimes\mathcal O(n),
\end{equation}
where \(\mathcal O(n)\) is pulled back from the pencil line.
For \(n=0\) the isomorphism in the opposite direction
is the natural evaluation map. In particular for
\(n\ge0\),
\begin{equation}\label{eq:pencil-section-spaces}
 q_{C*}(\mathcal A L^{g_0+n})
       \simeq \mathcal E_0\otimes_{\kbar}
                          H^0(\mathbb P^1,\mathcal O(n)).
\end{equation}
\end{lemma}

\begin{proof}
The degree of \(L^{g_0-1}\) is \(e(g_0-1)=g_C-1\).
The locus in \(\operatorname{Pic}^{g_C-1} C\) of line
bundles with a nonzero section is the image of the
proper scheme \(\operatorname{Hilb}^{g_C-1}_{C/\kbar}\)
under the effective divisor map
\cite[Tags~0B9I and 0BA0]{stacks}.
Indeed a nonzero section on the smooth integral curve
gives an effective Cartier divisor of this degree,
and conversely its divisor line bundle has a section.
The source is of dimension \(g_C-1\) and the target
of dimension \(g_C\). Thus the image is closed and
proper in the target. For \(g_C=1\) the source is
\(\operatorname{Hilb}^0\), a point, so the same dimension
argument applies. Translating this closed locus by
the inverse of \(L^{g_0-1}\) gives a closed proper
subset of \(J^0\). On its complement \(J_{\rm ac}\)
the degree-\(g_C-1\) line bundles have zero \(H^0\),
and Riemann--Roch on the smooth projective curve
\cite[Tag~0BS6]{stacks} gives Euler characteristic
zero and hence zero \(H^1\). There is no higher
cohomology on a curve. This is proved for every
geometric point because the divisor morphism and
the characterization of effectivity apply after
field extension. The open is dense as \(J^0\) is
integral. It is \(G\)-stable: transportation preserves
cohomology and the actual linearization of \(L\)
identifies its transported power with itself.
We do not claim acyclicity on the full Jacobian.

For the rest of the proof put
\(\mathcal D_C=\mathcal A L^{g_0}\) on
\(C\times J_{\rm ac}\) and
\(\mathcal F_C=\pi_{{\rm ac}*}\mathcal D_C\) on
\(\mathbb P^1\times J_{\rm ac}\).
The pencil is finite locally free of degree \(e\),
as proved in Section~\ref{sec:tame}
(and is preserved by base change).
On an affine of its target the preimage is affine,
with a finite locally free algebra of rank \(e\);
a line bundle corresponds to a finite projective
module of rank one over that algebra. As a module
over the target it is projective, being a direct
summand of a finite power of the algebra.
At a residue field of the target the algebra is
a finite-dimensional algebra of dimension \(e\);
over each of its Artinian local factors the line
module is free of rank one. Thus the dimension
of the resulting vector space is \(e\).
This proves that \(\mathcal F_C\) is locally free of
rank \(e\), including over ramified points of the
pencil. Restriction of scalars on these affine
modules commutes with arbitrary base change, and
the projection formula for the finite morphism gives
\[
 \pi_{{\rm ac}*}(\mathcal D_C\otimes L^n)
            =\mathcal F_C\otimes\mathcal O(n).
\]

In the geometric fiber at \(a_0\in J_{\rm ac}\),
the bundle \(\mathcal F_{C,a_0}(-1)\) on \(\mathbb P^1\)
is acyclic: the finite morphism is affine and its
cohomology equals that of
\(\mathcal A_{a_0}L^{g_0-1}\).
For each geometric point \(x_0\) of that projective
line, use its Cartier divisor exact sequence tensored
by \(\mathcal F_{C,a_0}\):
\[
 0\longrightarrow\mathcal F_{C,a_0}(-x_0)
  \longrightarrow\mathcal F_{C,a_0}
  \longrightarrow (i_{x_0})_*\bigl(\mathcal F_{C,a_0}|_{x_0}\bigr)
  \longrightarrow0 .
\]
Over the algebraically closed residue field
\(\mathcal O(-x_0)\simeq\mathcal O(-1)\), so the first
term has zero \(H^0,H^1\). The exact cohomology sequence
shows that the actual evaluation
\[
 H^0(\mathbb P^1,\mathcal F_{C,a_0})
                 \longrightarrow\mathcal F_{C,a_0}|_{x_0}
\]
is an isomorphism and \(H^1(\mathcal F_{C,a_0})=0\).
Thus the cohomology of \(\mathcal D_C\) in every geometric
fiber of \(q_C\) is concentrated in degree zero
of dimension \(e\).

The projection \(q_C\) is flat, proper and of finite
presentation, and \(\mathcal D_C\) is invertible,
hence relatively perfect and flat over the parameter.
The perfect direct-image and base-change theorem
\cite[Tag~0DJT]{stacks}, together with the locus
of a perfect pushforward being a bundle of given
rank in degree zero \cite[Tag~0B9S]{stacks}, therefore
makes \(Rq_{C*}\mathcal D_C=q_{C*}\mathcal D_C=\mathcal E_0\)
a vector bundle of rank \(e\), with formation
commuting with arbitrary base change. To see the
locus assertion here, every geometric point satisfies
the stated fiber condition, which also descends
to its residue field, so the open of the cited
criterion equals all of \(J_{\rm ac}\).
Since \(r_C\pi_{\rm ac}=q_C\), its ordinary
pushforward description is \(r_{C*}\mathcal F_C=\mathcal E_0\).

The natural map \(r_C^*\mathcal E_0\to\mathcal F_C\)
on the product consists of bundles of rank \(e\);
its maps at all geometric points are the evaluation
isomorphisms just proved, by base change. It is thus
an isomorphism (a determinant is a unit if its image
in the residue field is nonzero). Tensoring with
\(\mathcal O(n)\) and the natural projection formula
then prove \eqref{eq:pencil-relative-evaluation}
for every integer \(n\). Taking direct image under
\(r_C\) yields \eqref{eq:pencil-section-spaces},
by the projective space calculation and projection
formula. In particular the latter identification
is given by multiplying an element of \(\mathcal E_0\)
by the monomials \(u^i(v')^{n-i}\).
All constructions are relative to the parameter;
we have not assumed that \(\mathcal E_0\) is a
trivial bundle on \(J_{\rm ac}\).
\end{proof}

\subsection{Multiplication matrices and homogeneous relations}
\label{sec:section-multiplication}

\begin{lemma}[Representation of section multiplication]
\label{lem:section-multiplication}
There is a unital graded homomorphism
\begin{equation}\label{eq:section-representation}
 \bigoplus_{j\ge0}H^0(C,L^j)
   \longrightarrow
 \Gamma(J_{\rm ac},\mathcal{E}nd(\mathcal E_0))
                      [U_1,U_2],\qquad a'\longmapsto M_{a'},
\end{equation}
where \(\operatorname{deg}U_1=\operatorname{deg}U_2=1\).
In degree one the images are matrix pencils (in any
local frame of \(\mathcal E_0\)), satisfying
\begin{equation}\label{eq:matrix-pencil-relations}
 M_u=U_1 I,\qquad M_{v'}=U_2 I,\qquad
 M_z^b=(U_1^b+U_2^b)I .
\end{equation}
All homogeneous relations of the monomial sections
hold under this representation.
\end{lemma}

\begin{proof}
For \(a'\in H^0(C,L^j)\), multiplication on line
bundles induces
\[
 \mathcal D_C\otimes L^n
     \xrightarrow{a'} \mathcal D_C\otimes L^{n+j}.
\]
At \(n=0\), apply finite direct image and
\eqref{eq:pencil-relative-evaluation} to obtain a map
from \(r_C^*\mathcal E_0\) to
\(r_C^*\mathcal E_0\otimes\mathcal O(j)\).
Its space of maps is the space of global sections of
\(\mathcal{E}nd(\mathcal E_0)\otimes_{\kbar}
H^0(\mathbb P^1,\mathcal O(j))\) on the parameter,
by the projection formula for \(r_C\).
It is therefore represented by a homogeneous polynomial
\(M_{a'}(U_1,U_2)\) of degree \(j\) in ordinary
endomorphisms of the same bundle. For arbitrary \(n\),
the source and target are obtained from those for
\(n=0\) by tensoring with \(\pi_{\rm ac}^*\mathcal O(n)\).
Naturality of the projection formula and evaluation
identifies the resulting direct-image map with tensoring
the same matrix map by \(\mathcal O(n)\).

Multiplication of sections on the line bundle is
additive and associative, with the unit section acting
by the identity. Composition of the maps just described
is consequently ordinary multiplication of matrix
polynomials, giving
\[
 M_{a'b'}=M_{a'}M_{b'}=M_{b'}M_{a'}
\]
and \eqref{eq:section-representation}.
For the two pulled-back coordinate sections, the
projection formula gives the first two identities of
\eqref{eq:matrix-pencil-relations}; the last follows
by applying the homomorphism to \(z^b=u^b+(v')^b\).
All relations satisfied by products of sections, including
the linear and quadratic exchange relations of the
degree-\(b\) monomials, therefore hold as polynomial
matrix identities. This does not imply that individual
matrix coefficients of different pencils commute
with one another, or that the image of a section is
a scalar matrix. No injectivity of the section
representation is required.
\end{proof}

\subsection{The global transport lines}
\label{sec:global-transport-lines}

The universal families of degree zero and of degree one
are not assumed to be genuinely \(G\)-linearized.
The following construction retains their possible
base-line discrepancies, also away from the acyclic open.

\begin{lemma}[Associative transport lines for the two universal families]
\label{lem:universal-transport}
On \(J^0\), with \(q_0:C\times J^0\to J^0\),
there are invertible sheaves
\[
 \mathcal J_g^A=q_{0*}\mathcal H om(g_*\mathcal A,\mathcal A)
                  \qquad(g\in G)
\]
with their evaluation isomorphisms
\begin{equation}\label{eq:A-line-transport}
 q_0^*\mathcal J_g^A\otimes g_*\mathcal A\simeq\mathcal A .
\end{equation}
There are canonical isomorphisms
\begin{equation}\label{eq:A-line-composition}
 \mu_{g,h}^A:\mathcal J_g^A\otimes g_*\mathcal J_h^A
                  \xrightarrow{\sim}\mathcal J_{gh}^A
\end{equation}
compatible with these evaluations, associative and
unital. They commute with arbitrary parameter base
change (using the base-changed universal transport
data). The analogous constructions
\(\mathcal J_g^V,\mu_{g,h}^V\)
hold on the full \(J^1\) for \(\mathcal V\).
\end{lemma}

\begin{proof}
For a morphism \(\varphi:T\to J^0\), consider the
two line classes on \(C\times T\) given by
\(\mathcal A\) and \(g_*\mathcal A\) pulled back
from \(C\times J^0\).
Here the latter transport is by the inverse of the
simultaneous action on the curve and the Jacobian.
Its pulled-back family represents the transported curve
line class of the family over \(g_{J^0}^{-1}\varphi\).
By the definition of the \(G\)-action on the representing
Picard functor, that class corresponds to
\(g_{J^0}g_{J^0}^{-1}\varphi=\varphi\).
This establishes equality of the represented classes
as natural transformations on parameter schemes, not
merely at closed points. It does not assert equality
of specified rigidifications, since \(g(c_0)\) need not
equal \(c_0\).

Apply the Picard exact sequence for the projection
\(q_0\), whose section is induced by \(c_0\)
and whose direct image of the structure sheaf equals
the structure sheaf of the base universally
(\cite[Tags~0B9U and 0B9N]{stacks}).
The line bundle \(\mathcal H om(g_*\mathcal A,\mathcal A)\)
is the pullback of a line from the parameter.
If a line is pulled back in this way, its direct image
under \(q_0\) is precisely the base line by the projection
formula. Thus \(\mathcal J_g^A\) is invertible and
its formation and evaluation are canonical,
giving \eqref{eq:A-line-transport}. The same argument
and universal equality \(q_{T*}\mathcal O=\mathcal O_T\)
give base change for the direct image and evaluation
of the pulled-back line data.

Use the composition of a map \(g_*\mathcal A\to\mathcal A\)
with the \(g_*\)-transport of a map
\(h_*\mathcal A\to\mathcal A\). The natural
identification \(g_*h_*=(gh)_*\) gives a map of Hom
line bundles after pullback from the base. It is
multiplication of invertible Hom maps locally, hence
is an isomorphism. The factors are pulled back from
the parameter, so applying direct image identifies
it with \eqref{eq:A-line-composition}; equivalently,
pullback along \(q_0\), which has a section,
detects isomorphisms of these lines.
Associativity and the unit follow from composition
of actual Hom maps and the natural identifications
of their inverse pullbacks. They are not imposed
by independently chosen scalar identifications.
All of this applies verbatim to the represented
degree-one families, since the transport preserves
their degrees. It yields the separate lines
\(\mathcal J_g^V\) and their coherent compositions
without an equivariant identification of the two
degree components.
\end{proof}

On the stable open \(J_{\rm ac}\) the genuine
linearization of \(L\), combined with
\eqref{eq:A-line-transport}, induces isomorphisms
\begin{equation}\label{eq:section-space-transport}
 \mathcal J_g^A\otimes
 g_*q_{C*}(\mathcal A L^{g_0+n})
 \xrightarrow{\sim}
 q_{C*}(\mathcal A L^{g_0+n})\qquad(n\ge0)
\end{equation}
(we restrict the base line to that open).
Indeed the projection to the base is equivariant
for the simultaneous automorphisms, so its direct
image commutes with these transports, and the
projection formula moves the base line out of the
direct image. It uses precisely the evaluation
of the universal and the genuine line transport
of \(L\). The compositions of
\eqref{eq:section-space-transport} are the compositions
\eqref{eq:A-line-composition} by functoriality and
the genuine composition for \(L\).
In particular both the source and the target
of multiplication by a section acquire the
same line factor. The family of transported
pencils is therefore normalized by conjugation
on coefficients, rather than by a presumed
genuine action on the vector bundle \(\mathcal E_0\).

\subsection{The positive phase transport identity}
\label{sec:matrix-transport}

\begin{lemma}[Transport of polynomial matrices]
\label{lem:matrix-transport}
In local frames of the bundle of sections and the
transport lines, or over the generic field with its
transport action, the image of a section
\(a'\in H^0(C,L^j)\) in
Lemma~\ref{lem:section-multiplication} satisfies
\begin{equation}\label{eq:matrix-phase}
 M_{g_*a'}(U_1,U_2)
     =(g_{\rm coef}M_{a'})(\chi(g)U_1,\psi(g)U_2).
\end{equation}
Here \(g_{\rm coef}\) is the semilinear conjugation
on the endomorphism coefficients induced by the
degree-zero transport in
\eqref{eq:section-space-transport}. In particular
the displayed phases are positive, with the convention
for transported sections above; the formula is independent
of a scalar change of the transport frame.
\end{lemma}

\begin{proof}
For \(n\ge0\) transport the explicit multiplication
identification \eqref{eq:pencil-section-spaces}.
After extracting a frame of \(\mathcal J_g^A\), the maps
on the section spaces have the expression
\begin{equation}\label{eq:section-monomial-transport}
 \begin{split}
 t_{g,n}(v_0\otimes U_1^kU_2^{n-k})
  &=t_{g,0}(v_0)\otimes
       \chi(g)^k\psi(g)^{n-k}U_1^kU_2^{n-k}.
 \end{split}
\end{equation}
The action on any additional coefficients is that
induced by base transport. The identity follows
directly by multiplication by \(u^k(v')^{n-k}\)
and the two identities for the transported sections.
It retains a common phase even when the point
action on the pencil is projectively trivial.

The multiplication square for \(a'\) commutes:
multiplication followed by the transport of the
target equals transport of the source followed
by multiplication by \(g_*a'\).
This is functoriality of the evaluation in
\eqref{eq:A-line-transport} with the genuine
linearization of \(L\).
To write it in a generic frame, denote the
semilinear map on vectors by
\(t_{g,0}(v_0)=T_g g(v_0)\), with \(T_g\) invertible.
If \(j=1\) write \(M_{a'}=A_1U_1+A_2U_2\).
By \eqref{eq:section-monomial-transport} the
multiplication square becomes
\[
 M_{g_*a'}(U_1,U_2)T_g
     =\chi(g)T_g g(A_1)U_1+
                    \psi(g)T_g g(A_2)U_2 .
\]
Multiplication on the right by \(T_g^{-1}\) proves
\eqref{eq:matrix-phase} with
\[
 g_{\rm coef}(A)=T_g g(A)T_g^{-1}.
\]
The identical argument on every monomial of degree
\(j\) proves the homogeneous formula. It also
applies after extension of the parameter fields.

If the frame of the transport line is multiplied
by \(c_g\ne0\), the matrix \(T_g\) is multiplied
by \(c_g\), which cancels in conjugation. A change
of vector frame by an invertible matrix \(B_0\)
changes \(A_i\) to \(B_0^{-1}A_iB_0\) and \(T_g\)
to \(B_0^{-1}T_g g(B_0)\).
Thus the identity respects these frame changes, and
the same calculation can be made in local vector
and line trivializations with the transported
frames. It depends only on the bundle data and
their actual transports.
In particular \(M_{g_*u}=\chi(g)U_1I\),
\(M_{g_*v'}=\psi(g)U_2I\), and
\(M_{g_*z}=M_z\). The inverse phases on points do
not reverse the phase on a transported section
in this formula.
\end{proof}

\subsection{The faithful extension of coefficient fields}
\label{sec:actual-fields}

We now use the schemes over \(k_0\), not over a new
algebraic closure. In particular \(B=(J^0)^{M-1}\)
and \(P_{\rm pic}=(J^1)^{M-1}\) are extended from
\(\kbar\) to \(k_0\), and \(X\) is the parameter
scheme originally defined over \(k_0\) in
Section~2.3. We retain the notation of
Section~\ref{sec:phase} for their actions,
\(Z=B\times P_{\rm pic}\), \(H=G^{M-1}\), and
\(e_1=e^{M-1}\).
For fixed \(m=2,\ldots,M\), let \(\mathcal A_m\)
and \(\mathcal V_m\) be the universal families
pulled back along the corresponding projection
to the degree-zero or degree-one factor.
For \(g\in H\), the lines of
Lemma~\ref{lem:universal-transport} pulled back
to \(B\) and \(P_{\rm pic}\) will be denoted by
\(\mathcal J_{g,m}^{A}\) and \(\mathcal J_{g,m}^{V}\).
They have the evaluations and multiplication
isomorphisms of that lemma globally on these spaces.
Their further pullbacks to products will use
the same notation, with the base specified.

Let \(R_{\rm aux}\) be a faithful linear representation
of the finite group \(H\), regarded as an affine
space over \(k_0\); we may take the regular
representation, with its fixed origin.
Set
\begin{equation}\label{eq:fixed-fields}
 T'=B\times_{k_0}X\times_{k_0}R_{\rm aux},
       \qquad K=k_0(T'),\qquad F=K^H,
\end{equation}
with the product of the specified left actions.
The projective parameter scheme \(X\) is geometrically
integral by Lemma~\ref{lem:geom}, applied to the
base change of its defining equations. Both
\(B\) and \(R_{\rm aux}\) are geometrically integral,
so their nonempty product with \(X\) over the
field is geometrically integral. In particular
\(T'\) is integral noetherian and has the displayed
function field. The action on \(K\) is faithful:
the dominant projection to \(R_{\rm aux}\) embeds
its function field in \(K\), and an element acting
as the identity on \(K\) fixes every linear coordinate
function of \(R_{\rm aux}\), hence is the identity by
faithfulness. This argument needs neither the
projective action on \(X\) to be faithful nor the
action on \(B\times X\) to be free.
Artin's fixed-field theorem
\cite[Tag~09I3]{stacks} gives
\begin{equation}\label{eq:fixed-Galois}
 K/F\text{ finite Galois},\qquad
 \operatorname{Gal}(K/F)=H,\qquad [K:F]=e_1 .
\end{equation}
The action on the field is inverse pullback, as
throughout, and it fixes \(k_0\), which is contained
in \(F\).

The product of the acyclic opens in \(B\), the open
\(D_+(F_\alpha)\subseteq X\), and
\(R_{\rm aux}\) is a dense \(H\)-stable open of
\(T'\): the acyclic opens are nonempty and stable
by Lemma~\ref{lem:acyclic-evaluation}, while the
nonvanishing locus is nonempty by Section~2.3,
dense by Lemma~\ref{lem:geom}, and stable because
each block of the homogeneous expression has degree
\(b\) under the phase action. No particular
plane or smooth section is used to form this
generic point.

Over that generic point define
\begin{equation}\label{eq:generic-E-tensor}
 E=\bigotimes_{m=2}^M E_m\qquad
 E_m=\mathcal E_{0,m}|_{\Spec K},\qquad
 \dim_K E=e^{M-1}=e_1.
\end{equation}
Here \(\mathcal E_{0,m}\) is the bundle of sections
from Lemma~\ref{lem:acyclic-evaluation} pulled
back to the corresponding factor of the acyclic
product and then to \(T'\). This is a tensor
product, not a direct sum. Define the line on
all of \(B\)
\begin{equation}\label{eq:E-transport-line}
 \mathcal J_g^E=\bigotimes_{m=2}^M\mathcal J_{g,m}^A .
\end{equation}
Its pullback to all of \(T'\) has the associative
multiplications
\(\mu_{g,h}^E:\mathcal J_g^E\otimes g_*\mathcal J_h^E
\simeq\mathcal J_{gh}^E\)
obtained by tensoring the maps of
Lemma~\ref{lem:universal-transport}. The lines of
degree one on \(P_{\rm pic}\) are not factors
of \(\mathcal J_g^E\).
Tensor the degree-zero maps of
\eqref{eq:section-space-transport} to obtain, over
the generic point, isomorphisms
\begin{equation}\label{eq:twisted-E-transport}
 \mathcal J_g^E|_{\Spec K}\otimes g_*E
                         \xrightarrow{\sim} E
\end{equation}
compatible with the indicated associative line multiplications.
They use the same coefficient transports as the local
pencils above.

\subsection{Scalar cocycle and genuine algebra action}
\label{sec:actual-CSA-action}

Choose a \(K\)-basis of \(E\) and a nonzero frame
\(j_g\) of each generic line \(\mathcal J_g^E\).
We may take tensor-product frames and normalize
the identity frame to agree with the canonical
unit. The transport \eqref{eq:twisted-E-transport}
has matrix \(T_g\), with the associated semilinear
map \(t_g(v)=T_g g(v)\).
Write \(a_{g,h}\in K^\times\) for the scalar such
that
\[
 \mu^E_{g,h}(j_g\otimes g_*j_h)=a_{g,h}j_{gh}
\]
at the generic point. Compatibility with the
evaluations and associativity of the line
multiplications give
\begin{equation}\label{eq:E-cocycle}
 T_g g(T_h)=a_{g,h}T_{gh},\qquad
 a_{g,h}a_{gh,k}=g(a_{h,k})a_{g,hk}.
\end{equation}
We have \(T_1=I\) with the normalization above.
Replacing \(j_g\) by \(c_gj_g\) replaces \(T_g\) by
\(c_gT_g\) and \(a_{g,h}\) by
\(c_g g(c_h)c_{gh}^{-1}a_{g,h}\).
We do not assert that a choice of these scalars
will trivialize the cocycle. In particular the
semilinear vector transports need not form a
genuine action.

On \(A_E=\operatorname{End}_K(E)\), however, set
\begin{equation}\label{eq:E-adjoint-action}
 C_g(A)=T_g g(A)T_g^{-1}.
\end{equation}
This map is independent of the frame of
\(\mathcal J_g^E\) and is semilinear in \(K\);
it respects addition, multiplication and the
identity. Indeed
\[
 \begin{split}
 C_g(C_h(A))
 &=T_g g(T_h)(gh)(A)g(T_h)^{-1}T_g^{-1}\\
 &=a_{g,h}T_{gh}(gh)(A)T_{gh}^{-1}a_{g,h}^{-1}
  =C_{gh}(A).
 \end{split}
\]
The two outside factors cancel because they
are scalars. Thus the action on the algebra is
genuine. Identify the tensor product of the
endomorphism algebras of the \(E_m\) with \(A_E\)
by the tensor product of the defining actions on
the spaces; in tensor-product vector bases the
products of matrix units form a basis of
\(A_E\), verifying this isomorphism. Under
this identification, conjugation on the
\(m\)-th embedded factor is exactly the
coefficient conjugation in
Lemma~\ref{lem:matrix-transport}, since the
transport on \(E\) is the tensor of the
transports on \(E_m\) and conjugating identity
operators on the other factors leaves them
unchanged. This remains true for other transport
frames, whose scalar changes cancel.
We use no different action on coefficients
for defining the descended algebra.

For clarity, the distinction between the column
and the endomorphism algebra is essential even
in elementary examples. For the quadratic
extension \(\mathbb C/\mathbb R\) with complex
conjugation, the matrix
\(T=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
satisfies \(T\overline T=-I\), so no rescaling by
a complex number \(c\ne0\) can make
\((cT)\overline{(cT)}=I\).
Nevertheless \(A\mapsto T\overline A T^{-1}\)
is an involution of the endomorphism algebra.
This example only illustrates the scalar
defect in a semilinear column action; it is
not the algebra from our geometric construction.

\subsection{Galois descent and the degree of the fixed algebra}
\label{sec:descent-CSA}

We record an elementary descent argument for the
precise semilinear action, including its canonical map.

\begin{lemma}[Finite semilinear descent]\label{lem:finite-semilinear-descent}
Let \(K/F\) be finite Galois with group \(H\) and
let \(V_K\) be a finite-dimensional \(K\)-space
with a genuine semilinear left \(H\)-action.
Then the map
\[
 V_K^H\otimes_F K\longrightarrow V_K\qquad
                   v\otimes c\longmapsto cv
\]
is an isomorphism. If \(V_K\) is a unital
\(K\)-algebra and the action preserves its algebra
operations, this is an isomorphism of algebras.
\end{lemma}

\begin{proof}
Let \(W\subseteq V_K\) be the \(K\)-span of the
invariants. If \(W\ne V_K\), choose a nonzero
\(K\)-linear functional \(f_0\) annihilating \(W\).
For every \(v\in V_K\), \(c\in K\), the sum
\(\sum_{g\in H}g(cv)\) is invariant by the group law
and hence is annihilated by \(f_0\). Semilinearity
then gives
\[
 \sum_{g\in H} g(c) f_0(g(v))=0
                      \qquad(c\in K).
\]
Distinct field automorphisms are linearly independent
over \(K\) as functions on \(K\).
For completeness, in a nontrivial relation with
fewest nonzero coefficients choose an automorphism
\(\sigma_0\) occurring and another distinct one
\(\sigma_1\). Evaluate the relation at \(cx\)
and subtract the relation at \(c\) multiplied by
\(\sigma_0(x)\). Choosing \(x\) with
\(\sigma_1(x)\ne\sigma_0(x)\) eliminates the term
for \(\sigma_0\) while retaining at least one
nonzero coefficient, a contradiction to minimality.
A one-term relation is impossible by evaluation
at one. Applying independence to the last displayed
identity shows \(f_0(g(v))=0\), in particular
\(f_0(v)=0\) for every \(v\), a contradiction.
Therefore invariants span \(V_K\) over \(K\).

Choose a \(K\)-basis among the invariant vectors.
A vector in that basis is invariant exactly when
all its coefficients lie in \(K^H=F\).
Thus this is also an \(F\)-basis of \(V_K^H\),
and the stated canonical map is bijective.
If \(V_K\) is an algebra as specified, the invariant
subspace is a unital \(F\)-subalgebra and the canonical
map respects the given products and units. This
proves the additional assertion.
\end{proof}

\begin{proposition}[The fixed central simple algebra]
\label{prop:fixed-CSA}
For the data of the current nonzero case, let
\[
 \Delta_1=(A_E)^H,\qquad
 \Delta=(\Delta_0\otimes_{k_0} F)\otimes_F\Delta_1
\]
with \(H\) acting on \(A_E\) by
\eqref{eq:E-adjoint-action}. Then \(\Delta_1\) is central
simple over \(F\) of degree \(e_1\),
\(\Delta\) is central simple over \(F\) of degree
\(e_0e_1\), and \(\Delta_0\to\Delta\) is injective.
Moreover
\begin{equation}\label{eq:Delta-scalar-extension}
 \Delta\otimes_F K
       \simeq(\Delta_0\otimes_{k_0}K)\otimes_K A_E,
\end{equation}
under which the descent action of \(H\) is the
identity on \(\Delta_0\), the field action on \(K\)
and \(C_g\) on \(A_E\).
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:finite-semilinear-descent} to
the genuine action on \(A_E\) with the actual Galois
extension \eqref{eq:fixed-Galois}. This gives
\[
 \Delta_1\otimes_F K\simeq A_E\simeq M_{e_1}(K)
\]
canonically by scalar extension (the last matrix
identification depends only on a vector-space basis).
The dimension of \(\Delta_1\) over \(F\) is
\(e_1^2\). A nonzero proper two-sided ideal in
\(\Delta_1\) would extend to a nonzero proper two-sided
ideal in the matrix algebra, by faithful flatness
also applied to its nonzero quotient. This is
impossible. A central element of \(\Delta_1\) becomes
central in \(A_E\), because its extension commutes
with a spanning set of that \(K\)-algebra. It is
therefore a scalar \(c\in K\). Its invariance
forces \(g(c)=c\) for every \(g\), so \(c\in F\).
Conversely \(F\) acts by central scalars. This proves
centrality and simplicity and hence the degree
of \(\Delta_1\) over its exact centre \(F\).

The given \(\Delta_0\) is a finite central simple
algebra over \(k_0\) (indeed division, but we
need only central simplicity here).
Scalar extension preserves central simplicity
\cite[Tag~074H]{stacks}, and tensor product of
finite central simple algebras over a field
preserves it \cite[Tag~074G]{stacks}.
Thus \(\Delta\) is central simple and
\[
 \dim_F\Delta=e_0^2 e_1^2.
\]
The map \(d_0\mapsto(d_0\otimes1)\otimes1\)
is injective: scalar extension of the
\(k_0\)-vector space is faithful, and tensor
product over a field with a nonzero unit
of the second algebra is an injection.
Finally apply the canonical algebra isomorphism
for \(\Delta_1\otimes_F K\) to get
\eqref{eq:Delta-scalar-extension}, and note that
the scalar extension on elements coming from
\(\Delta\) is invariant by the actual descent action.
On the left factor \(\Delta_0\) it fixes every
constant element; on the second factor it is
the semilinear action from which \(\Delta_1\)
was obtained. These identifications prove the
assertion about the action on the tensor product.
\end{proof}

Both \(\Delta_0\otimes_{k_0}F\) and \(\Delta\) are
central simple; neither is asserted to be division.
In particular the splitting of \(\Delta_1\) over
\(K\) does not by itself decide any division
claim. All choices of the curve, Picard schemes,
universal families, group actions, fields, generic
tensor space and the algebra \(\Delta\) above
have been made before choosing a module.
The data \eqref{eq:fixed-fields}--\eqref{eq:Delta-scalar-extension}
remain fixed when varying the later module, a Sylow,
a plane, or the smooth section. In Sections~3--7 the
geometric comparisons used the algebraic closure
\(\Omega\) of \(k_0\); the fields for finite modules
are precisely those in \eqref{eq:fixed-fields},
still over \(k_0\). We will use the given algebra
over \(k_0\) before scalar extension to \(\Omega\) in
the global Euler calculation. No use of the index
implication of Section~\ref{sec:index-coefficients}
was needed in constructing \(\Delta\).

\subsection{Compatibility with the later substitution}
\label{sec:pre-substitution}

For later use the matrix identity has the following
purely algebraic consequence in the actual algebra
\eqref{eq:Delta-scalar-extension}, before any
division assertion.
Fix the \(m\)-th factor, \(2\le m\le M\), and
let \(s'_{m-1},\ell_m\) be elements in the polynomial
algebra with central variables \(x_i\) over the other
tensor factors which commute with one another and
with the entire \(m\)-th endomorphism algebra.
Assume they are transported with weights
\(\lambda_{m-1},\eta_m\) of
\eqref{eq:phase-chars}. The variable substitution
\(U_1=s'_{m-1},U_2=\ell_m\) in matrix polynomials
is a ring homomorphism because the two substituted elements
commute with each other and every coefficient
matrix of that factor. Coefficients within the
factor need not commute individually.
Under the genuine descended action on the tensor
algebra the substitution of a degree-one pencil
therefore transforms by
\begin{align}
 g\bigl(M_{a'}(s'_{m-1},\ell_m)\bigr)
 &= (g_{\rm coef}M_{a'})(\lambda_{m-1}(g)s'_{m-1},
                                         \eta_m(g)\ell_m)\notag\\
 &=\lambda_m(g)(g_{\rm coef}M_{a'})
                          (\chi_m(g)s'_{m-1},\psi_m(g)\ell_m)
                                  \notag\\
 &=\lambda_m(g)M_{(g_m)_*a'}(s'_{m-1},\ell_m).
                                  \label{eq:matrix-substitution}
\end{align}
Here \(g_m\) is the component of \(g\in H\)
corresponding to \(m\), and the last equality is
\eqref{eq:matrix-phase} for that component.
This verifies that the target section has the
prescribed weight, including for \(b>2\);
it does not yet construct the new row or its
presentation. The weights of the substituted elements, substitution
hypotheses and final row will be verified at the
actual inductive transition.

The next construction starts with an arbitrary finite right
\(\Delta\)-module. It must carry \eqref{eq:twisted-E-transport}
to a coherent lattice and use determinant lines to cancel the
actual scalar cocycle, producing the global equivariant class
required by Proposition~\ref{prop:integral-index}.
No such cancellation is built into the definition of \(\Delta\).

\section{Coherent descent, determinants and Euler indices}
\label{sec:coherent-descent}

The construction now starts with an arbitrary finite right
module over the \emph{fixed} central simple algebra of
Proposition~\ref{prop:fixed-CSA}; no assertion that this
algebra is division is required. We retain the Morita,
coherent-extension and determinant strategy of
\cite[Section~6, Proposition~6.2 and Lemmas~6.3--6.6]{dc},
with the descent and Euler calculations for the actual
classes constructed below. Through Section~\ref{sec:global-euler}
everything is formed over \(k_0\). In particular
\(\Delta_0\) is the original central \emph{division} algebra,
of degree \(e_0\), and \(H\) has order \(e_1\).
The fields \(K/F\), \(T'=B\times X\times R_{\rm aux}\),
the tensor space \(E\), and \(A_E=\operatorname{End}_K(E)\)
are those of Section~\ref{sec:fixed-CSA}. The transport
lines \(\mathcal J_g^E\) and their associative compositions
are defined globally on \(B\) and pulled back to \(T'\).
We write \(\mathcal J_g=\mathcal J_g^E\) in this section.

\subsection{The generic Morita column}
\label{sec:Morita-column}

\begin{lemma}[Morita equivalence and twisted transport]
\label{lem:Morita-column}
For every finite right \(\Delta\)-module \(N_F\), put
\[
 r_N=\frac{\dim_F N_F}{e_0e_1},\qquad
 N_K=N_F\otimes_F K,\qquad
 V_K=N_K\otimes_{A_E} E,
\]
where \(E\) is the usual left column for \(A_E\).
Then \(r_N\) is a nonnegative integer, and \(V_K\)
has dimension \(e_0r_N\) over \(K\), with a unital
right action of \(\Delta_0\otimes_{k_0}K\).
There are transport isomorphisms at the generic point
\begin{equation}\label{eq:Morita-twisted}
 \mathcal J_g|_{\Spec K}\otimes g_*V_K\simeq V_K
\end{equation}
commuting with the constant right \(\Delta_0\)-action.
Their compositions are precisely the multiplications
of the lines \(\mathcal J_g\) of
\eqref{eq:E-transport-line}. In the generic frames
of \eqref{eq:E-cocycle}, the corresponding semilinear
maps \(s_g\) satisfy
\[
 s_gs_h=a_{g,h}s_{gh}.
\]
In particular the defect is the scalar of the column
\(E\), not its inverse.
\end{lemma}

\begin{proof}
A finite central simple algebra becomes a matrix
algebra over an algebraic closure, by
\cite[Tags~074H, 074K and 074M]{stacks}.
Over an algebraic closure of \(F\), the algebra
\(\Delta\) becomes matrices of size \(e_0e_1\).
The diagonal idempotents of such an algebra
decompose any finite right module into equal-dimensional
summands, identified by right multiplication by
the matrix units. Its dimension is therefore divisible
by the matrix size. Extension of scalars preserves
dimension over the respective fields, proving the
integrality of \(r_N\). This does not require the
original module to be free or simple over \(\Delta\).

Use the actual identification
\eqref{eq:Delta-scalar-extension}. The \(A_E\)-action
on \(N_K\) commutes with the right
\(\Delta_0\otimes_{k_0}K\)-action. Thus
\((n\otimes v)d=nd\otimes v\) is balanced, since
\((na)d=(nd)a\) for \(a\in A_E\) and
\(d\in\Delta_0\otimes_{k_0}K\); it defines the
claimed unital right action.

Choose a basis \(v_i\) of \(E\), with matrix units
\(P_{ij}\) defined by \(P_{ij}v_k=\delta_{jk}v_i\).
The maps
\[
 N_K\otimes_{A_E}E\longrightarrow N_KP_{11},
 \quad n\otimes v_i\longmapsto nP_{i1},
 \qquad nP_{11}\longmapsto nP_{11}\otimes v_1
\]
are inverse. To check balance it suffices to check
matrix units:
\((nP_{ij})P_{k1}=\delta_{jk}nP_{i1}\), exactly
the image of \(n\otimes P_{ij}v_k\).
The other composite is the identity by
\(P_{i1}v_1=v_i\) and the tensor relation.
Now \(N_K=\bigoplus_iN_KP_{ii}\), and right
multiplication by \(P_{ij}\) identifies the \(i\)-th
summand with the \(j\)-th, with inverse \(P_{ji}\).
There are \(e_1\) summands. Hence
\[
 \dim_K V_K=\frac{\dim_F N_F}{e_1}=e_0r_N.
\]

The genuine field descent on \(N_K\) is
\(g_N(n_0\otimes c)=n_0\otimes g(c)\).
By the descent description in
Proposition~\ref{prop:fixed-CSA}, for \(a\in A_E\)
it satisfies \(g_N(na)=g_N(n)C_g(a)\).
In a frame of \(\mathcal J_g\), the column transport
\(t_g(v)=T_g g(v)\) of
\eqref{eq:twisted-E-transport}
satisfies \(t_g(av)=C_g(a)t_g(v)\).
Consequently
\[
 s_g(n\otimes v)=g_N(n)\otimes t_g(v)
\]
is balanced and \(K\)-semilinear: moving a scalar from
one tensor factor to the other moves the same transported
scalar \(g(c)\). It commutes with right multiplication
by \(\Delta_0\), since field descent fixes this constant
algebra. Composition uses the genuine group law
on \(N_K\) and the actual law on \(E\), so
\[
 s_gs_h(n\otimes v)
    =g_{N,gh}(n)\otimes a_{g,h}t_{gh}(v)
    =a_{g,h}s_{gh}(n\otimes v).
\]
Taking \(h=g^{-1}\), and also reversing the order,
shows invertibility. In the first factor there is
no projective scalar which could supply an inverse
defect. Scaling the frame of \(\mathcal J_g\) scales
\(s_g\) by the same scalar as \(t_g\).
Thus the formula assembles into
\eqref{eq:Morita-twisted}; the calculation of the
composition is exactly the one coming from the
associative multiplications of the lines in
\eqref{eq:E-cocycle}. All the assertions include the
zero module, in which case \(r_N=0\) and \(V_K=0\).
\end{proof}

\subsection{Coherent lattices on the full parameter scheme}
\label{sec:coherent-lattice}

Write \(j_K:\Spec K\to T'\) for the generic-point map
and \(\mathcal R_K=j_{K*}V_K\) for the rational sheaf.
On each nonempty affine \(\Spec A\subset T'\) its
sections are \(V_K\) considered as an \(A\)-module
via \(A\subset K\). This is quasi-coherent: on any
nonempty principal open its sections identify with the
localization of that module, because the element
localized at is already invertible over \(K\).
The zero sections on the empty open give the same rule.
No normality of \(T'\) is needed.

For an automorphism \(g\) of \(T'\), the generic
point is preserved and \(g_*\mathcal R_K\) is the
rational sheaf of the transported generic space.
Tensoring with a line commutes with this rational
direct image, as can be checked in local frames.
Thus the maps \eqref{eq:Morita-twisted} extend to
isomorphisms of rational sheaves on all of \(T'\):
\begin{equation}\label{eq:rational-transport}
 \rho_g:\mathcal J_g\otimes g_*\mathcal R_K
                        \xrightarrow{\sim}\mathcal R_K .
\end{equation}
Their compositions still use the same multiplication
of the lines: locally they are precisely the
generic identities of Lemma~\ref{lem:Morita-column}.

\begin{lemma}[Stable coherent lattice]
\label{lem:stable-lattice}
There is a coherent subsheaf
\(\mathcal L\subseteq\mathcal R_K\) of generic rank
\(e_0r_N\), with a unital right \(\Delta_0\)-action,
such that \eqref{eq:rational-transport} restricts to
isomorphisms
\begin{equation}\label{eq:lattice-transport}
 \mathcal J_g\otimes g_*\mathcal L\simeq\mathcal L
\end{equation}
with the same associative transport law, commuting
with right \(\Delta_0\). The construction is on
the entire integral noetherian \(T'\), rather than
only where the column of sections was a vector bundle.
\end{lemma}

\begin{proof}
Choose a \(K\)-basis \(w_i\) of \(V_K\) and a
\(k_0\)-basis \(d_j\) of \(\Delta_0\).
Let \(\mathcal L_0\) be the submodule of the rational
sheaf generated by the global rational sections
\(w_i d_j\). Its restrictions to affine charts
are finite modules over noetherian rings, hence
coherent, with compatible restrictions obtained by
localization. Its generic fiber is \(V_K\): multiplication
by the identity of \(\Delta_0\) is a \(k_0\)-linear
combination of the listed right multiplications.
It is stable by right \(\Delta_0\), because its
multiplication structure constants are in \(k_0\),
hence are globally regular scalar functions.

Define the sum inside \(\mathcal R_K\)
\begin{equation}\label{eq:lattice-sum}
 \mathcal L=\sum_{g\in H}
     \rho_g(\mathcal J_g\otimes g_*\mathcal L_0).
\end{equation}
Each summand is coherent, by exactness of tensoring
with a line and pullback along an automorphism and
the rational isomorphism \eqref{eq:rational-transport}.
Their sum is a finite sum of coherent submodules on
a noetherian scheme and is coherent. It contains
\(\mathcal L_0\) via the identity element and has full
generic fiber. Every summand is stable by the right
\(\Delta_0\)-action, which therefore restricts to
a unital action on \(\mathcal L\).

For \(a\in H\), use the associativity of the
multiplications \(\mu_{a,g}^E\) and the compatibility
in \eqref{eq:Morita-twisted}. In the rational sheaf
this gives the equality of submodules
\[
 \begin{aligned}
 \rho_a(\mathcal J_a\otimes a_*\mathcal L)
   &=\sum_{g\in H}
       \rho_{ag}(\mathcal J_{ag}\otimes(ag)_*\mathcal L_0)\\
   &=\mathcal L.
 \end{aligned}
\]
Here taking the image of the sum commutes with the
exact transport and line tensor, and \(g\mapsto ag\)
permutes the indexing group. No group commutativity is
needed. The restricted rational isomorphism is
therefore the isomorphism \eqref{eq:lattice-transport}.
The composition identities hold on it as restrictions
of the identities on \(\mathcal R_K\).
This argument does not assert local freeness of
\(\mathcal L\), even on a neighborhood of the
origin of the auxiliary representation. When
\(V_K=0\), all these sheaves are zero.
\end{proof}

Put
\[
 Y=Z\times X\qquad
 \widetilde Y=Z\times X\times R_{\rm aux},
 \qquad Z=B\times P_{\rm pic}.
\]
The projection \(\widetilde Y\to T'\) is equivariant
and flat (a product projection with the variety
\(P_{\rm pic}\) over a field). Pull back \(\mathcal L\)
to \(\mathcal L'\) along it, preserving the coherent
sheaf, the right action and the exact transport
isomorphisms \eqref{eq:lattice-transport} and their
compositions. We need make no identification of the
pullback of the rational sheaf with all rational
sections on this new base.

\subsection{The determinant correction}
\label{sec:determinant-correction}

Let \(q_Z:C\times Z\to Z\). Recall the universal
lines \(\mathcal A_m,\mathcal V_m\), pulled back
from the degree-zero and degree-one Picard factors
respectively. For any one of these lines or its
tensor product with the other, write
\[
        \lambda(\mathcal W)=\det Rq_{Z*}\mathcal W.
\]
The morphism \(q_Z\) is flat, proper and of finite
presentation, and \(\mathcal W\) is invertible,
hence relatively perfect. Thus its derived
direct image is perfect and commutes with arbitrary
base change, compatibly with the canonical maps
\cite[Tag~0DJT]{stacks}. In particular the derived
fibers are the cohomology complexes of the
actual line bundles on the proper smooth curve.
We use the determinant functor on perfect
complexes and their isomorphisms, with natural
compatibility for derived pullbacks and their
compositions \cite[Definition~4 and Theorem~2,
pp.~40--42]{km}. This does not require a separate
determinant identity for arbitrary distinguished
triangles, nor that the individual cohomology
sheaves of a varying line family be locally free.

By Riemann--Roch on each fiber,
\begin{equation}\label{eq:determinant-Eulers}
 \chi(\mathcal A_m)=1-g_C,\qquad
 \chi(\mathcal V_m)=\chi(\mathcal A_m\mathcal V_m)=2-g_C .
\end{equation}
These are fiber Euler characteristics; here the
product of line bundles is their tensor product.
For the following expression fix the tensor order
both within each factor and among the factors:
\begin{equation}\label{eq:corrector-D}
 D_m=\lambda(\mathcal A_m\mathcal V_m)^{-1}
            \otimes\lambda(\mathcal A_m)
            \otimes\lambda(\mathcal V_m),\qquad
 D=\bigotimes_{m=2}^M D_m .
\end{equation}
We use the underlying ordinary line of the graded
determinant expression; the isomorphisms initially
formed with determinants preserve their graded degrees.
No graded factors are permuted in the calculation
and no factor is deleted before group actions are
forgotten.

\begin{lemma}[Exact determinant weights]
\label{lem:corrector-weights}
The line \(D\) has an inverse twisted transport
\begin{equation}\label{eq:D-transport}
        g_*D\xrightarrow{\sim}\mathcal J_g\otimes D
\end{equation}
on all of \(Z\). The base lines on the right are
pulled back from \(B\). In any local frames of the
transport lines of the universal families, the induced maps
\(\delta_g:g_*D\to D\) have composition defect
the inverse of the one in \eqref{eq:lattice-transport}.
More precisely the weight on the degree-zero
universal frame is \(-1\) per factor and the weight
on the degree-one universal frame is zero.
The isomorphisms \eqref{eq:D-transport} are compatible
with the actual multiplication maps of
\(\mathcal J_g\).
\end{lemma}

\begin{proof}
We first determine the action of a base unit. Locally
a perfect complex is represented by a bounded complex
of finite free modules. Multiplication by a unit
\(u\) on that complex acts on its alternating
determinant by \(u^{\sum_i(-1)^i\operatorname{rk}P^i}\).
For the complex \(Rq_{Z*}\mathcal W\) the exponent
is the Euler characteristic of its derived fiber,
by derived base change. Consequently changing a
frame of a base line \(Q\) by \(u\) changes the
determinant comparison of \(\mathcal W\otimes q_Z^*Q\)
by \(u^{\chi(\mathcal W)}\). In particular
\[
 \lambda(\mathcal W\otimes q_Z^*Q)
     \simeq\lambda(\mathcal W)\otimes Q^{\chi(\mathcal W)}
\]
as follows by using the projection formula in a
local trivialization of \(Q\) and gluing with the
calculated weights. This calculation is valid also
where the dimensions of the individual cohomology
groups jump. For an isomorphism of lines \(f\), the
induced covariant isomorphism on their inverses is
\((f^{-1})^\vee\); its scalar weight is the inverse.

Choose local frames \(j_{g,m}\) of
\(\mathcal J_{g,m}^A\) and \(k_{g,m}\) of
\(\mathcal J_{g,m}^V\). The evaluations of
Lemma~\ref{lem:universal-transport} give local
isomorphisms \(f_g^A:g_*\mathcal A_m\to\mathcal A_m\)
and \(f_g^V:g_*\mathcal V_m\to\mathcal V_m\)
over their common framed open in the target.
Use them and the tensor map \(f_g^A\otimes f_g^V\)
to form the three determinant maps in
\eqref{eq:corrector-D}, using the covariant inverse
map on its first factor. Equivariance of \(q_Z\)
for the simultaneous automorphisms identifies
the transported derived direct image with that
of the transported line, by the natural derived
base change isomorphism. The result is a local
isomorphism \(\delta_{g,m}:g_*D_m\to D_m\).
Under the frame changes \(j_{g,m}\mapsto u j_{g,m}\),
\(k_{g,m}\mapsto v k_{g,m}\) its scalar multiplication is
\begin{equation}\label{eq:corrector-weights}
 (uv)^{-(2-g_C)}u^{1-g_C}v^{2-g_C}
                         =u^{-1}v^0 .
\end{equation}
The determinant degree of \(D_m\) is \(1-g_C\);
we tensor these degree-preserving maps in
the fixed order, so no additional permutation
sign appears.

On a common open with the frames for \(g,h,gh\)
and with the transported frames for \(h\) defined,
denote the units in the composition of the degree
zero and one transports by \(a^A_{g,h,m}\) and
\(a^V_{g,h,m}\). Thus, for example,
\(\mu^A_{g,h,m}(j_{g,m}\otimes g_*j_{h,m})
=a^A_{g,h,m}j_{gh,m}\).
Composition of the actual evaluations on the
universal lines gives exactly these scalars.
Functoriality of the determinant, coherence of
the base change and \eqref{eq:corrector-weights}
give
\[
 \delta_{g,m}\,g_*\delta_{h,m}
          =(a^A_{g,h,m})^{-1}\delta_{gh,m}.
\]
The second universal has no remaining weight,
but its determinant line has not been omitted
from \(D_m\).
Take the tensor product of these maps:
\(\delta_g=\bigotimes_m\delta_{g,m}\).
For the product frame \(j_g=\bigotimes_m j_{g,m}\)
of \(\mathcal J_g\), the product
\(a_{g,h}=\prod_m a^A_{g,h,m}\) is the scalar of
the actual line-composition map in
\eqref{eq:E-cocycle}, interpreted here as a
local unit. Therefore
\begin{equation}\label{eq:D-inverse-cocycle}
 \delta_g\,g_*\delta_h=a_{g,h}^{-1}\delta_{gh}.
\end{equation}
The same formula holds in any frames, with
transport of all base units included.
The local map \(x\mapsto j_g\otimes\delta_g(x)\)
does not depend on these frames by
\eqref{eq:corrector-weights}. These maps glue
to \eqref{eq:D-transport}. The last displayed
composition formula shows precisely that the
glued maps respect the multiplication
\(\mu^E_{g,h}\): on a composed transport its
frame contributes \(a_{g,h}\), which cancels
the inverse scalar in the determinant. The identity
map uses the canonical unit frame.
All this takes place on the full Picard product
over \(k_0\), not just on the generic locus.
\end{proof}

\begin{proposition}[Genuine coherent equivariance]
\label{prop:genuine-corrected-lattice}
The coherent sheaf
\begin{equation}\label{eq:corrected-lattice}
       \mathcal W=\mathcal L'\otimes D
                         \quad\text{on }\widetilde Y
\end{equation}
(where \(D\) is pulled back from \(Z\)) is
genuinely \(H\)-equivariant, with its unitary
right \(\Delta_0\)-action commuting with the action.
\end{proposition}
\begin{proof}
Use \eqref{eq:D-transport} and the pullback of
\eqref{eq:lattice-transport} to form the global
isomorphism
\[
 g_*\mathcal W\simeq
     g_*\mathcal L'\otimes\mathcal J_g\otimes D
       \simeq (\mathcal J_g\otimes g_*\mathcal L')\otimes D
       \simeq\mathcal W.
\]
The symmetry here is between ordinary modules and a
base line; it does not permute the ordered graded
determinant factors. In local frames these maps
are the lattice transport and \(\delta_g\)
tensored together. Their defects are
\(a_{g,h}\) and \(a_{g,h}^{-1}\), by the same
line multiplications, so the compositions satisfy
the group law with the identity as unit.
They commute with right \(\Delta_0\), since the
lattice transport does and \(D\) contributes only
base scalars. No scalar cocycle has been required
to be a coboundary on the generic point or on the
base. In particular neither \(\mathcal L'\) nor
\(D\) is asserted to be genuinely equivariant in
isolation.
\end{proof}

\subsection{Derived restriction to the auxiliary origin}
\label{sec:aux-origin}

Let \(W_{\rm aux}\) denote the vector space of
points of \(R_{\rm aux}\), with dimension
\(n_{\rm aux}\). The zero section
\(i_0:Y\hookrightarrow\widetilde Y\) is invariant,
as the origin of the linear representation is
fixed. Its ideal is generated by the linear
functions forming the dual representation
\(W_{\rm aux}^{\vee}\).

\begin{lemma}[The global equivariant Tor class]
\label{lem:global-Tor}
The coherent sheaves
\[
 \mathcal T_u=\operatorname{Tor}^{\mathcal O_{\widetilde Y}}_u
                    (\mathcal W,\mathcal O_Y)
             \qquad(0\le u\le n_{\rm aux})
\]
are canonically sheaves on \(Y\), genuinely
\(H\)-equivariant with a commuting right
\(\Delta_0\)-action. All other homological
degrees vanish. In particular
\begin{equation}\label{eq:beta-over-k0}
 \beta=\sum_{u=0}^{n_{\rm aux}}(-1)^u[\mathcal T_u]
                                  \in G_0^H(Y).
\end{equation}
Here \(G_0^H\) is the Grothendieck group of
genuinely equivariant coherent sheaves,
using exact-sequence relations.
After forgetting actions, if \(s_0:B\times X\to T'\)
is the auxiliary zero section and
\(\eta_0=[Ls_0^*\mathcal L]\in G_0(B\times X)\)
denotes its alternating Tor class, then
\begin{equation}\label{eq:beta-unprojected-product}
 \beta_{\rm forg}=\operatorname{pr}_{B\times X}^*\eta_0\,
                          [D]\qquad\text{in }G_0(Y).
\end{equation}
\end{lemma}
\begin{proof}
Over an affine of \(Y\), with ring \(A\), the ideal
of the origin in \(A[x_1,\ldots,x_{n_{\rm aux}}]\)
is generated by the coordinate variables. They
form a regular sequence in this polynomial ring:
after quotienting by the preceding variables, the
next variable is a nonzerodivisor in the remaining
polynomial ring over \(A\). This does not require
\(A\) to be reduced or regular. Thus the Koszul
complex on these functions resolves
\(i_{0*}\mathcal O_Y\)
\cite[Tag~062F]{stacks}. Its coordinate-free
terms are
\(\mathcal O_{\widetilde Y}\otimes_{k_0}
\bigwedge^u W_{\rm aux}^{\vee}\) with the
Koszul differential of the linear-function map.
The function action is inverse pullback, precisely the
dual representation, and the differential and
augmentation are equivariant. This construction
does not require the chosen coordinates individually
to be eigenvectors of \(H\).

Tensoring the finite locally free resolution with
\(\mathcal W\) computes the indicated Tor sheaves.
No regularity of the coordinate sequence on
\(\mathcal W\) is claimed. Locally multiplication by
\(x_j\) on the Koszul complex is chain homotopic to
zero, with homotopy exterior multiplication by
the \(j\)-th degree-one generator; the identity
\(d h_j+h_j d=x_j\operatorname{id}\) follows from
the Koszul differential. Thus its homology is
annihilated by the defining ideal, not just
set-theoretically supported at the origin.
It is coherent on \(Y\) by noetherianity.
The tensor complex bears the genuine group action
of Proposition~\ref{prop:genuine-corrected-lattice}
and the dual exterior action on the Koszul
generators. The function differentials commute
with the constant right \(\Delta_0\)-action.
Both actions descend to homology and commute there.
This proves the assertion about the actual
representatives of \eqref{eq:beta-over-k0}.

For the product assertion, the projection
\(Y\to B\times X\) and its version before zero
restriction are flat, and the Koszul resolution
on \(\widetilde Y\) is pulled back from that
for \(s_0\). The tensor with the line \(D\) is
exact and the line is pulled back independently
of the auxiliary coordinates. Hence the Tor
sheaves are, after forgetting equivariance, the
pullbacks of the Tor sheaves for \(\mathcal L\)
tensored with \(D\). Taking the alternating
classes proves \eqref{eq:beta-unprojected-product}.
Here \(G_0\) is used even if \(X\) is singular;
there is no replacement by ordinary restriction
or by a global perfect class.
\end{proof}

For instance, on the affine plane over a field, the
ideal \(I=(x,y)\) is a torsion-free module of rank one
with the free resolution
\[
 0\longrightarrow A\xrightarrow{(-y,x)}
 A^2\xrightarrow{(x,y)} I\longrightarrow0,
 \qquad A=k[x,y].
\]
Exactness follows from the coprimality of \(x,y\).
Restriction to the origin kills the first displayed
map, so the derived fiber has dimensions two and one
in homological degrees zero and one. The ordinary
fiber has dimension two, whereas the virtual rank
is one. This illustrates why torsion-freeness of
a lattice is not sufficient to use an ordinary
restriction in \eqref{eq:beta-over-k0}.

\subsection{Global Euler divisibility over the original centre}
\label{sec:global-euler}

The diagonal action on \(Y=Z\times X\) is free
because the action on \(Z\) is free
(Section~\ref{sec:phase}); no freeness on \(X\)
alone is needed. The scheme \(Y\) is projective
over \(k_0\). The quotient by the finite constant
group exists as a scheme and
\[
       \delta:Y\longrightarrow Y'=Y/H
\]
is an \(H\)-torsor finite \'etale of degree \(e_1\),
by \cite[Tag~07S7]{stacks}. The target is of finite type over \(k_0\) by finite
faithfully flat descent. Its diagonal pulls back
along \(Y\times Y\to Y'\times Y'\) to the disjoint
graphs of the group automorphisms, a closed subscheme;
separatedness follows by fpqc descent of closed
immersions. After any base change, a closed subset
of the quotient pulls back to a closed subset of
the proper source with the same image in the new
base. Thus the quotient is universally closed and
proper. It is also projective: the tensor of all
translates of an ample line on \(Y\) has the ordinary
permutation linearization and descends by the torsor;
ampleness descends along a finite surjection
\cite[Tag~0B5V]{stacks}. All schemes here are noetherian
of finite dimension; they need not be regular.

The line \(\mathcal O_X(1)\) has its actual phase
linearization from Section~\ref{sec:phase}.
For each integer \(t\) and \(u\), effective fpqc
descent of quasi-coherent modules and finite
presentation \cite[Tags~023T and 05B0]{stacks}
descends \(\mathcal T_u(t)\) to a coherent sheaf
\(\mathcal M_{u,t}\) on \(Y'\), with its right
\(\Delta_0\)-action. Indeed every right multiplication
map is equivariant and \(\mathcal O_Y\)-linear, so
descends by full faithfulness, and the identities
of a module action descend by faithful pullback.
In particular
\(\delta^*\mathcal M_{u,t}\simeq\mathcal T_u(t)\)
as sheaves with right action. This uses the genuine
action on the Tor representatives, not merely
equality of classes on the torsor.

\begin{lemma}[Euler of coherent pullbacks along the torsor]
\label{lem:global-torsor-Euler}
For every coherent sheaf \(\mathcal M\) on \(Y'\),
one has the integer equality
\[
         \chi(Y,\delta^*\mathcal M)
                   =e_1\chi(Y',\mathcal M).
\]
Then for the class \eqref{eq:beta-over-k0},
\begin{equation}\label{eq:global-Euler-k0}
       e_0^2 e_1\mid\chi(Y,\beta(t))
                            \qquad(t\in\mathbb Z).
\end{equation}
\end{lemma}

\begin{proof}
Write \(n=e_1\), \(A_\delta=\delta_*\mathcal O_Y\).
It is a vector bundle of rank \(n\) and the
torsor identity gives
\(\delta^*A_\delta\simeq\mathcal O_Y^{\oplus n}\).
By the finite projection formula,
\(A_\delta\otimes A_\delta\simeq
A_\delta^{\oplus n}\).
On \(G_0(Y')\) set
\[
    W_\delta[\mathcal F]=[A_\delta\otimes\mathcal F]
                                     -n[\mathcal F].
\]
The tensor formula implies \(W_\delta^2=-nW_\delta\).
The support-filtration portion of the proof of
Lemma~\ref{lem:transfer-correction} applies to this
operator on the noetherian \(Y'\) without regularity:
generic devissage reduces to coherent ideals on
integral closed supports; on each support the
bundle is generically trivial and its difference
from the trivial rank-\(n\) bundle in \(G_0\) is
supported on lower-dimensional sets.
Specifically the two exact sequences using a
nonzero ideal \(\mathcal J\) and injection
\(\mathcal J^{\oplus n}\to A_\delta|_T\)
from that proof give this difference as
\([\operatorname{coker}]-n[\mathcal O_T/\mathcal J]\).
Tensor and finite pushforward from a closed support
are exact. Thus \(W_\delta\) lowers the support
filtration by one. For \(d'=\dim Y'\),
\[
       W_\delta^{d'+1}=0,\qquad n^{d'}W_\delta=0
                         \quad\text{on }G_0(Y').
\]
The second assertion follows by iterating the first
quadratic relation, including the case \(d'=0\).
We have not used the regularity-dependent conclusion
of Lemma~\ref{lem:transfer-correction} about the
ring \(K_0\); in particular \(G_0(Y')\) need not
equal \(K_0(Y')\).

The Euler characteristic on the proper scheme
\(Y'\) is an additive homomorphism
\(G_0(Y')\to\mathbb Z\); cohomology of a coherent
sheaf is finite-dimensional over \(k_0\)
\cite[Tag~02O6]{stacks} and vanishes in sufficiently
high degree. The above torsion relation therefore
gives \(\chi(Y',W_\delta m)=0\).
Finite pushforward is exact and the finite
projection formula gives
\[
 \begin{aligned}
 \chi(Y,\delta^*\mathcal M)
  &=\chi(Y',A_\delta\otimes\mathcal M)\\
  &=n\chi(Y',\mathcal M).
 \end{aligned}
\]
This is an equality of Euler characteristics, not
a claim about individual cohomology dimensions.

Now apply this to the descended \(\mathcal M_{u,t}\).
Each cohomology space of \(\mathcal M_{u,t}\) is a
finite-dimensional \(k_0\)-space with a unital
right \(\Delta_0\)-action, induced by the
right multiplication maps on the sheaf: their
compositions, with the right action convention,
remain the compositions after applying cohomology.
Since \(\Delta_0\) is division of dimension \(e_0^2\)
over \(k_0\), every such finite right vector space
has central dimension a multiple of \(e_0^2\).
The same is true of its alternating Euler sum.
Multiplying by \(e_1\) using the preceding equality
and summing with coefficients \((-1)^u\) proves
\eqref{eq:global-Euler-k0}. This includes arbitrary
negative twists and negative Euler characteristics,
and the zero module.
\end{proof}

\subsection{Scalar extension and projection by a fixed idempotent}
\label{sec:matrix-projection}

Only now extend the base to the algebraic closure
\(\Omega\) of \(k_0\) used in Sections~3--7.
Over it, fix one identification
\(\Delta_0\otimes_{k_0}\Omega\simeq M_{e_0}(\Omega)\)
and one primitive diagonal idempotent \(p_0=P_{11}\)
of this matrix algebra. This is possible by the
central simple algebra results already used in
Lemma~\ref{lem:Morita-column}. All projected sheaves
use this same choice. In particular it is not
changed when passing to Sylows or twisting.

\begin{lemma}[Exact matrix projection and the global condition]
\label{lem:matrix-projection}
The class
\begin{equation}\label{eq:beta-projected-global}
 \beta'_{\rm glob}=\sum_{u=0}^{n_{\rm aux}}(-1)^u
             [(\mathcal T_u\otimes_{k_0}\Omega)p_0]
                 \in G_0^H(Y_\Omega)
\end{equation}
is represented by genuinely equivariant coherent
sheaves. Its forgetful class satisfies
\begin{equation}\label{eq:global-Euler-projected}
 e_0e_1\mid\chi(Y_\Omega,\beta'_{\rm glob}(t))
                                   \quad(t\in\mathbb Z).
\end{equation}
Projection by \(p_0\) is exact and commutes with the
derived auxiliary-origin restriction and the
twists used above.
\end{lemma}

\begin{proof}
For any sheaf \(\mathcal M\) with a right constant
matrix action, the decomposition
\(\mathcal M=\bigoplus_{i=1}^{e_0}\mathcal M P_{ii}\)
is a decomposition into \(\mathcal O\)-modules.
Right multiplication by \(P_{ij}\) identifies
\(\mathcal M P_{ii}\) with \(\mathcal M P_{jj}\),
with inverse \(P_{ji}\).
It is functorial for maps commuting with the right
action. The exactness of
\(\mathcal M\mapsto\mathcal M p_0\) follows from the
direct-sum decomposition; explicitly any lift of
a section in the idempotent component of a target
can be multiplied by \(p_0\) to give a lift in the
component of the source. It retains the scalar
corner \(p_0 M_{e_0}(\Omega)p_0\simeq\Omega\), not
a unital action of the entire matrix algebra.
Indeed the full module is recovered by the
multiplication isomorphism
\[
 (\mathcal M p_0)\otimes_{\Omega}
                p_0 M_{e_0}(\Omega)\xrightarrow{\sim}\mathcal M ,
 \qquad
 m\longmapsto\sum_i (mP_{i1})\otimes P_{1i}
\]
for its inverse, as checked by the matrix-unit
identities.

Field extension is flat and commutes with the
Koszul restriction, including all its homology
sheaves. The extended group action acts trivially
on the new field \(\Omega\) and commutes with every
constant matrix. The components obtained by
projection are therefore genuinely equivariant
coherent sheaves. Also the Koszul differentials
are \(\mathcal O\)-linear and commute with
the constant matrix action, so the tensor complex
splits into its diagonal components; taking their
homology commutes with projection. The same
exact projection commutes with tensoring by the
line bundles in the construction and twisting
by \(\mathcal O_X(t)\). This proves the claimed
compatibilities without assuming flatness of the
coherent lattice at the origin.

Flat field base change for the quasi-compact
separated proper \(Y\) preserves coherent
cohomology dimensions \cite[Tag~02KH]{stacks}.
The \(e_0\) diagonal summands of the scalar-extended
Tor sheaves are isomorphic after projection and
remain isomorphic after twisting. Hence
\[
 \begin{aligned}
 \chi(Y,\beta(t))&=\chi(Y_\Omega,\beta_\Omega(t))\\
       &=e_0\chi(Y_\Omega,\beta'_{\rm glob}(t)).
 \end{aligned}
\]
Now \eqref{eq:global-Euler-k0} gives
\eqref{eq:global-Euler-projected} by division
of integers by the positive integer \(e_0\).
This step retains common prime factors of
\(e_0\) and \(e_1\). It is not division of a class
in a Grothendieck group and would not follow
by applying the old division-algebra argument
to a projected component over \(\Omega\).
\end{proof}

\subsection{The perfect class on the smooth open subscheme}
\label{sec:actual-class}

From now on in this section omit the subscript
\(\Omega\) on geometric schemes and on \(D\).
Use exactly the smooth open \(U=X_* = X^\circ\)
of Sections~3--7. In particular \(B\times U\times
R_{\rm aux}\) is smooth, integral and noetherian over
\(\Omega\) by Lemma~\ref{lem:geom} and the
geometric integrality of the Picard factors.
The original \(\mathcal L\) is generically free of
rank \(e_0r_N\): a finite module over a domain
becomes free on some nonempty open when its generic
fiber has this dimension. For example choose elements
giving a generic basis and localize to kill the
finite kernel and cokernel of the resulting map.
The open of freedom survives extension to \(\Omega\)
and intersects the smooth locus; hence
\(\mathcal L_\Omega\) retains this generic rank.

Let \(s_R:B\times U\hookrightarrow B\times U\times
R_{\rm aux}\) denote the auxiliary zero section
over this field. Introduce the perfect class
\begin{equation}\label{eq:eta-projected}
 \eta_{\rm lat}=[Ls_R^*(\mathcal L_\Omega p_0)]
                  \in K_0(B\times U),
\end{equation}
where in this expression the projected coherent
lattice on the smooth ambient open is used.
The notation \(L s_R^*\) is the derived pullback,
not the lattice itself. Let \(\beta'\) be the
restriction of \eqref{eq:beta-projected-global}
to \(Z\times U\). On this regular open the coherent
representatives are perfect
\cite[Tag~0FDC]{stacks}, so the alternating
class is a genuine equivariant virtual perfect
class in the sense required by
Lemma~\ref{lem:genuine-K-descent}.

\begin{lemma}[Virtual rank and the ordinary product identity]
\label{lem:eta-rank-product}
The class \eqref{eq:eta-projected} has virtual rank
\(r_N\). After forgetting equivariance, the actual
class on the smooth open satisfies
\begin{equation}\label{eq:beta-product}
   \beta'_{\rm forg}
       =\operatorname{pr}_{B\times U}^*\eta_{\rm lat}
                    \,[D]\quad\text{in }K_0(Z\times U).
\end{equation}
\end{lemma}
\begin{proof}
The \(e_0\) diagonal components of the lattice after
scalar extension have the same generic rank, by
the matrix-unit isomorphisms in
Lemma~\ref{lem:matrix-projection}. The component
\(\mathcal L_\Omega p_0\) therefore has generic
rank \(r_N\). The ambient smooth open is connected
and regular, so its coherent sheaf is perfect.
The virtual rank of a perfect complex is the
alternating sum of the dimensions of the derived
fibers, a locally constant integer function
\cite[Tag~0BDJ]{stacks}. Its generic value thus
equals its value everywhere. Derived pullback
preserves that function by pulling back a local
finite free complex term by term. In particular
\(\operatorname{rk}\eta_{\rm lat}=r_N\) even if an
ordinary fiber at the auxiliary origin jumps.

The proof of \eqref{eq:beta-unprojected-product},
now combined with the exact base change and
projection compatibilities of
Lemma~\ref{lem:matrix-projection}, computes the
actual alternating Tor classes on \(Z\times U\).
The projection to \(B\times U\) is flat and
the Koszul resolution is pulled back from the
auxiliary zero section there, with tensor by
\(D\) exact and independent of the auxiliary
coordinate. Thus the projected Tor class is
the product in \eqref{eq:beta-product}. On the
regular schemes in this assertion the usual
identification of \(G_0\) with perfect-complex
\(K_0\) by alternating cohomology is applicable.
No group action on \(\eta_{\rm lat}\) alone is
asserted to be genuine. No normalization of
\(D\) has been substituted in the equivariant
construction.
\end{proof}

The remaining descent is to each Sylow quotient,
now on the smooth open. For a Sylow \(S\subset H\)
put \(Q_S=(Z\times U)/S\) and write
\(\pi_X:Z\times U\to Q_S\) for the torsor
map (the \(p_X\) of Lemma~\ref{lem:genuine-K-descent},
not the proper projection in \eqref{eq:xi-class}).
It is finite \'etale; the quotient is smooth by
\'etale-locality of smoothness. Descend the
actual sheaves \((\mathcal T_u\otimes\Omega)p_0\)
restricted to \(Z\times U\) along this torsor,
using the restriction of their genuine action
to \(S\). This gives coherent sheaves
\(\mathcal M_{u,S}\) on the smooth quotient, hence
perfect objects. Define
\[
       \alpha_S=\sum_u(-1)^u[\mathcal M_{u,S}]
                                                \in K_0(Q_S).
\]
The original representatives are recovered by
flat pullback. For \(i=1_Z\times i_j\) and
\(q_S=\pi_X i\) the identities in ordinary \(K_0\) are
\begin{equation}\label{eq:actual-Sylow-descent}
 L\pi_X^*\alpha_S=\beta'_{\rm forg},\qquad
 Lq_S^*\alpha_S=Li^*\beta'_{\rm forg}=B_j .
\end{equation}
The second equality is functoriality of derived
pullback of perfect classes. Neither the plane
nor its inclusion is required to be invariant,
and the class \(B_j\) and the twist
\([\mathcal L_P]\) of \eqref{eq:chi-j} are the same
for every \(S\). In particular the classwise
comparison of Sections~4--5 has precisely its
required class \(\alpha_S\), and one does not
replace it by another class of the same rank.

\subsection{Application of the integral index implication}
\label{sec:actual-index-rank}

\begin{proposition}[Integral divisibility for classes associated with finite modules]
\label{prop:actual-index-rank}
For each finite right \(\Delta\)-module \(N_F\),
the classes constructed in this section give the
two hypotheses of Proposition~\ref{prop:integral-index}.
If
\[
  \xi=Rp_{X*}\beta'_{\rm forg}\in K_0(U),
        \qquad p_X:Z\times U\to U ,
\]
then
\begin{equation}\label{eq:actual-index-rank}
       e_0e_1\mid\operatorname{rk}(\xi).
\end{equation}
\end{proposition}
\begin{proof}
The projection \(p_X\) is flat, proper and of
finite presentation, with smooth proper factor
\(Z\), so the proper perfect pushforward and
derived base-change statements of Section~\ref{sec:transfer}
apply. For every \(L_j\) the descent identity
\eqref{eq:actual-Sylow-descent} allows application
of Proposition~\ref{prop:plane-divisibility}.
It gives
\[
  e_1\mid\chi(Z\times L_j,B_j[\mathcal L_P])
           =\chi(L_j,Li_j^*\xi(-1))
\]
where the last equality is the derived Euler
comparison \eqref{eq:derived-Euler-link}.
This uses a single integer defined by the
same class for all Sylows, not the Euler
characteristics of different classes.

The global forgetful class of
\eqref{eq:beta-projected-global} restricts to
\(\beta'_{\rm forg}\) by construction and satisfies
\eqref{eq:global-Euler-projected}. Thus
Lemma~\ref{lem:global-Euler-condition} applies,
giving the required Euler divisibility for
the smooth section:
\[
 \begin{split}
 \chi(D_h,L\iota_h^*\xi(t))
  ={}&\sum_{a=0}^{c_{\mathrm{lin}}}(-1)^a
       \binom{c_{\mathrm{lin}}}{a}
       \chi(Z\times X,\beta'_{\rm glob}(t-a)).
 \end{split}
\]
Every summand is a multiple of \(e_0e_1\).
The first Koszul resolution on the possibly
singular global space is the one already
proved in that lemma. It is not a restriction
by ordinary fibers and is independent of the
second complete-intersection Koszul calculation
in Section~\ref{sec:index-coefficients}.
The geometric range and numerical threshold
are the fixed ones of Section~3; there has
been no extra choice of those parameters
depending on \(N_F\). Proposition~\ref{prop:integral-index}
therefore proves \eqref{eq:actual-index-rank}.
\end{proof}

The distinction between the last result and
divisibility of \(r_N\) is important.
Lemma~\ref{lem:eta-rank-product} computes the
rank of the class on \(B\times U\), not the
rank of its determinant-corrected proper pushforward
to \(U\). The required identity
\(\operatorname{rk}(\xi)=(-1)^{\dim B}r_N\)
will be established separately, after forgetting
equivariance, by identifying the ordinary
determinant kernel and computing its derived
pushforward to \(B\). Only then can
\eqref{eq:actual-index-rank} imply division of
the fixed \(\Delta\). The origin of the Picard
variety in that calculation is different from the
auxiliary origin of \eqref{eq:eta-projected}.

\section{The ordinary kernel, signed rank and division}
\label{sec:ordinary-kernel-division}

We retain the fixed central simple algebra \(\Delta/F\)
of Proposition~\ref{prop:fixed-CSA}, its degree
\(e=e_0e_1\), and the class constructed from an arbitrary
finite right \(\Delta\)-module \(N_F\) in
Section~\ref{sec:coherent-descent}. The reduced rank of the
module is \(r_N=\dim_F(N_F)/e\). In the geometric
calculation that follows all schemes are over \(\Omega\),
the algebraic closure of \(k_0\) used in that section,
and \(U=X_* = X^\circ\).
Recall
\[
 J=\operatorname{Pic}^0(C),\qquad
 J^1=\operatorname{Pic}^1(C),\qquad
 B=J^{M-1},\quad P_{\rm pic}=(J^1)^{M-1},\quad
 Z=B\times P_{\rm pic}.
\]
Write \(g_B=\dim B=(M-1)g_C\), distinguishing it from
the genus \(g_C\) of \(C\).
The class \(\eta_{\rm lat}\) of \eqref{eq:eta-projected}
has a perfect representative \(\mathcal E_{\rm lat}\) on
\(B\times U\): by definition it is the derived
restriction at the auxiliary origin of the projected
coherent lattice, on the regular open. Its virtual
rank is \(r_N\), by Lemma~\ref{lem:eta-rank-product}.
The determinant line \(D\) is the very line of
\eqref{eq:corrector-D}, and
\eqref{eq:beta-product} identifies the forgetful class
of the genuinely equivariant \(\beta'\) with the
product of the pullback of \([\mathcal E_{\rm lat}]\) and \([D]\).
Proposition~\ref{prop:actual-index-rank} proves
\(e\mid\operatorname{rk}(\xi)\) for
\(\xi=Rp_{X*}\beta'_{\rm forg}\).

We now identify the ordinary kernel and compute the
rank of its pushforward. All identifications of
determinant kernels in this section are made
\emph{after forgetting equivariance}. In particular
none of the global representatives, the genuine
group transports, or the Sylow descents is changed.

\subsection{The determinant ratio on the Abel curve}
\label{sec:determinant-Abel-ratio}

Fix one factor \(J_A\times J^1_V\) of \(Z\);
the subscripts record the two independent Picard
variables. Use the same degree-zero and degree-one
universal families \(\mathcal A,\mathcal V\) as in
Section~\ref{sec:determinant-correction}, pulled back
to the product with the curve. Denote the one-factor
line of \eqref{eq:corrector-D} by
\[
 D_{AV}=\lambda(\mathcal A\mathcal V)^{-1}
                      \otimes\lambda(\mathcal A)
                      \otimes\lambda(\mathcal V).
\]
For an ordinary line on the parameterized curve,
\(\lambda\) denotes its determinant of cohomology
over the parameter. Write
\(L_C=\det R\Gamma(C,\mathcal O_C)\), a
one-dimensional \(\Omega\)-vector space.
Choose the rigidifying point \(c_0\in C(\Omega)\)
for \(\mathcal A\); the map
\[
 \tau:J_V\longrightarrow J^1_V,\quad
 Q\longmapsto Q\otimes\mathcal O_C(c_0)
\]
is an isomorphism of varieties with inverse tensoring by
\(\mathcal O_C(-c_0)\). Here \(J_V\) is a second copy
of \(J\) with its designated origin. The Abel map is
\(f:C\to J_V\), \(x\mapsto\mathcal O_C(x-c_0)\).

\begin{lemma}[An ordinary normalized determinant]
\label{lem:ordinary-det-normalization}
Let \(\widehat D=(1\times\tau)^*D_{AV}\) on
\(J_A\times J_V\). Its restrictions to both axes
\(J_A\times\{0\}\) and \(\{0\}\times J_V\)
are the constant line \(L_C\).
Define the ordinary line
\[
                  D^{\mathrm{nor}}=\widehat D\otimes L_C^{-1}.
\]
Then its pullback by \(1\times f\) is, on
\(J_A\times C\),
\begin{equation}\label{eq:normal-det-Abel}
               (1\times f)^* D^{\mathrm{nor}}
                    \simeq \mathcal A_x^{-1}
                                \otimes\mathcal A_{c_0}.
\end{equation}
Here \(\mathcal A_x\) denotes restriction of the
universal to the graph of the variable \(x\), and
\(\mathcal A_{c_0}\) is pulled back from \(J_A\)
and is trivial by rigidification.
\end{lemma}

\begin{proof}
Consider the curve with parameter \(J_A\times C\).
The diagonal of the smooth curve in its square
is an effective Cartier divisor, relative of degree
one for the projection onto the variable \(x\).
Pull it to the parameterized curve, writing \(\Gamma\)
for this graph. Its projection to the parameter is
an isomorphism. The restriction
\(\mathcal O(\Gamma)|_\Gamma\) corresponds to
a line \(N_\Gamma\) on the parameter.
The two exact divisor sequences are
\[
 \begin{split}
 0&\longrightarrow \mathcal A
       \longrightarrow\mathcal A(\Gamma)
       \longrightarrow\mathcal A(\Gamma)|_\Gamma
       \longrightarrow0,\\
 0&\longrightarrow \mathcal O
       \longrightarrow\mathcal O(\Gamma)
       \longrightarrow\mathcal O(\Gamma)|_\Gamma
       \longrightarrow0 .
 \end{split}
\]
They are exact sequences of sheaves flat over the parameter:
the first two terms in each sequence are invertible
and the curve projection is flat, and the graph term
is a line on a section. Their derived direct images
are perfect; for the graph term this is the direct
image along the graph isomorphism. The determinant
of cohomology is multiplicative for these exact
sequences by the determinant functor of
\cite[Definition~4 and Theorem~2]{km}.
This is its additivity on the perfect complexes
associated to the exact divisor sequences, not an
assumption of additivity with arbitrary choices of
isomorphisms of distinguished triangles.
Taking determinants gives
\[
 \begin{split}
 \lambda(\mathcal A(\Gamma))
       &\simeq\lambda(\mathcal A)\otimes\mathcal A_x
                                \otimes N_\Gamma,\\
 \lambda(\mathcal O(\Gamma))
       &\simeq L_C\otimes N_\Gamma.
 \end{split}
\]
The second equality uses base change for the
constant family \(\mathcal O_C\).
Thus the ordinary determinant expression with
\(\mathcal V=\mathcal O(\Gamma)\) is
\begin{equation}\label{eq:det-graph-calculation}
 \lambda(\mathcal A(\Gamma))^{-1}
         \otimes\lambda(\mathcal A)
         \otimes\lambda(\mathcal O(\Gamma))
                      \simeq L_C\otimes\mathcal A_x^{-1}.
\end{equation}
All factors here are ordinary lines; in particular
the normal-line contribution cancels exactly.

The universal of degree one, pulled back by
\(x\mapsto\mathcal O_C(x)\), represents the
same relative Picard point as \(\mathcal O(\Gamma)\).
It can differ from this latter line by the pullback
of a line on the parameter. Such a twist of
\(\mathcal V\) contributes the exponent
\(\chi(\mathcal V)-\chi(\mathcal A\mathcal V)=0\)
to \(D_{AV}\) by the base-line determinant rule
in Lemma~\ref{lem:corrector-weights}. This rule
holds in families, so \eqref{eq:det-graph-calculation}
is the pullback of the actual determinant from the
degree-one universal. The same calculation for
the constant divisor \(c_0\) gives
\(L_C\otimes\mathcal A_{c_0}^{-1}\), which is constant
by the rigidification. At the degree-zero origin,
\(\mathcal A\) represents \(\mathcal O_C\)
and the two determinants involving \(\mathcal V\)
cancel, leaving \(L_C\).
The two restrictions therefore agree as ordinary
constant lines, and their normalization gives
\eqref{eq:normal-det-Abel}. A trivialization of the
constant factor is allowed only at this ordinary-line
stage: no character of the genuine actions is discarded.
\end{proof}

\subsection{Autoduality and exact identification of the kernel}
\label{sec:inverse-Poincare}

Let \(J_V^\vee\) be the dual abelian variety of \(J_V\).
Write \(\mathcal P_V\) for the normalized Poincar\'e
line on \(J_V^\vee\times J_V\), with the dual
parameter as its first factor. It is the usual
Poincar\'e line with the factors interchanged.

\begin{lemma}[The inverse kernel via Abel autoduality]
\label{lem:inverse-Poincare}
The map
\[
         f^\vee:J_V^\vee\longrightarrow J_A
\]
induced by pullback of degree-zero lines under the
Abel map \(f\) is an isomorphism.
For \(\iota=(f^\vee)^{-1}:J_A\to J_V^\vee\),
the normalized determinant of
Lemma~\ref{lem:ordinary-det-normalization} satisfies
\begin{equation}\label{eq:inverse-Poincare}
 D^{\mathrm{nor}}\simeq
       (\iota\times1)^*\mathcal P_V^{-1}.
\end{equation}
The translation and this isomorphism are assertions
about ordinary lines and varieties, not equivariant
normalizations.
\end{lemma}

\begin{proof}
The normalized determinant gives a family of lines
on \(J_V\) parameterized by \(J_A\), with a trivial
line at \(0\in J_A\). Since \(J_A\) is connected and
the family contains the trivial line, all its fibers
are algebraically equivalent to zero. On an abelian
variety these are exactly the lines of \(\operatorname{Pic}^0\)
\cite[Section~9, Remark~9.3]{milneav}.
The trivialization along the origin in \(J_V\) is
provided by Lemma~\ref{lem:ordinary-det-normalization}.
The universal property in
\cite[Section~9, definition of the dual variety,
condition (b)]{milneav} gives a morphism
\(\phi:J_A\to J_V^\vee\) such that
\(D^{\mathrm{nor}}\simeq(\phi\times1)^*\mathcal P_V\).

Pull back the line represented by \(\phi(A)\) to \(C\)
along \(f\). By \eqref{eq:normal-det-Abel}, its
class in \(\operatorname{Pic}^0(C)\) is \(A^{-1}\).
The same equality holds as an identity of the
represented families; alternatively equality on
\(\Omega\)-points suffices since the source is
reduced of finite type over the algebraically closed
field and the target separated. Hence
\begin{equation}\label{eq:Abel-dual-sign}
                     f^\vee\phi=[-1]_{J_A}.
\end{equation}
Abel autoduality in
\cite[Theorem~6.6 and Lemma~6.9]{milnejac}
identifies \(f^\vee\) as an isomorphism of abelian
varieties; its proof identifies the pullback map
on the dual itself, rather than a map with a
possibly nontrivial isogeny kernel. This result is
valid over the algebraically closed field in
the present characteristic. Equation
\eqref{eq:Abel-dual-sign} fixes the sign independently
of a convention for a principal polarization:
\(\phi=\iota\circ[-1]_{J_A}=[-1]_{J_V^\vee}\circ\iota\).
Inverting the parameter of a normalized Poincar\'e
line gives its dual line, by the same universal
property (each line represents the inverse class).
This proves \eqref{eq:inverse-Poincare}. All
normalizations have been made on the ordinary
determinant only. In particular no new choice of
the determinant correction or the class entering
Proposition~\ref{prop:actual-index-rank} has been made.
\end{proof}

\subsection{The reduced-origin computation}
\label{sec:reduced-origin}

We recall the precise form of Mukai's calculation.
For any abelian variety \(A\) of dimension \(d_A\)
over an algebraically closed field, write
\(A^\vee\) for the dual, \(\mathcal P_A\) for
the normalized Poincar\'e line on \(A^\vee\times A\)
and \(\pi_A:A^\vee\times A\to A^\vee\) for the
projection.

\begin{lemma}[Mukai's reduced-origin formula]
\label{lem:Mukai-origin}
There is an isomorphism in the bounded coherent
derived category of \(A^\vee\)
\begin{equation}\label{eq:Mukai-origin}
 R\pi_{A*}\mathcal P_A\simeq
                            \mathcal O_{\{0\}}[-d_A].
\end{equation}
The origin in this formula is the reduced
scheme-theoretic point. A choice of basis of the
one-dimensional space at the origin is immaterial.
\end{lemma}
\begin{proof}
The calculation appears explicitly in the proof
of \cite[Theorem~2.2, p.~156]{mukai}: the higher
direct-image sheaves of the normalized kernel,
for projection to the first abelian variety, are
zero outside degree the dimension of that variety,
and in that degree are the residue field at the
origin. Take the first abelian variety to be
\(A^\vee\), using the dual identification and the
normalized kernel. The hypotheses of that paper
(p.~154) are those of an algebraically closed
base field, with no characteristic restriction.
A complex with just that cohomology sheaf is
isomorphic to the indicated shift of it.
Thus this use is of the actual direct-image
calculation in the proof, not an inference
of the multiplicity merely from Fourier--Mukai
equivalence.

For the inverse kernel, inverse pullback by the
automorphism \([-1]\) on the dual variable carries
the same residual sheaf to itself. Flat derived base
change along this automorphism, or the residue sheaf
description directly, therefore gives
\eqref{eq:Mukai-origin} also for \(\mathcal P_A^{-1}\).
\end{proof}

We give in addition the local verification of
multiplicity one, as in the alternative argument
of the revision. It uses only the abelian-variety
and coherent-cohomology facts indicated below,
not the equivalence of derived categories. For
the acyclicity step we use translation invariance
and the full coherent K\"unneth formula directly;
this avoids any appeal to positivity of intersection
numbers for degree-zero divisor classes.

\begin{lemma}[Local verification of the reduced origin]
\label{lem:local-Mukai-origin}
The normalized kernel in Lemma~\ref{lem:Mukai-origin}
has derived direct image supported in degree
\(d_A\) at the origin, with stalk of length one
there. This follows by the following independent
local argument.
\end{lemma}
\begin{proof}
If \(d_A=0\), both abelian varieties are points and
the assertion is immediate. Suppose \(d_A\geq1\).
Write \(k\) for the algebraically closed base field
of this argument.

\emph{Acyclicity off the origin.}
Let \(M\) be a nontrivial element of \(\operatorname{Pic}^0(A)\).
For the addition map \(m:A\times A\to A\)
one has \(m^*M\simeq M\boxtimes M\), since \(M\) is
translation invariant and the seesaw principle gives
this identity
\cite[Proposition~9.2]{milneav}.
Define polynomials with integer coefficients
\[
      P_M(t)=\sum_i\dim_k H^i(A,M)t^i,\qquad
      P_{\mathcal O}(t)=\sum_i\dim_k H^i(A,\mathcal O_A)t^i .
\]
These sums are finite by properness and the cohomological
dimension bound for coherent sheaves.
The automorphism \((x,y)\mapsto(x+y,y)\) pulls
\(\operatorname{pr}_1^*M\) to \(m^*M\). By the
coherent K\"unneth formula over a field
\cite[Lemma~33.29.1, Tag~0BEC]{stacks},
applied to the external tensor products on this
proper product, one obtains the polynomial identity
\[
                        P_M(t)^2=P_M(t)P_{\mathcal O}(t).
\]
If \(P_M\neq0\), the domain \(\mathbb Z[t]\)
implies \(P_M=P_{\mathcal O}\), so \(h^0(A,M)=1\)
since the proper integral variety \(A\) has only
constant functions. In that case a nonzero section
of \(M\) spans its section space. Translation by
any \(k\)-point preserves the isomorphism class
of \(M\) and therefore sends this one-dimensional
space to itself under any line isomorphism.
In particular its zero set is invariant under
all translations. If it contains a closed point,
transitivity of the translations on the closed
points implies it contains all of them. Density
of closed points on the integral variety then
contradicts nonvanishing of the section at the
generic point. Thus it has no zero at any closed
point, hence is nowhere vanishing and trivializes
\(M\), a contradiction. This proves \(P_M=0\),
i.e., every cohomology group vanishes.

Put \(\mathcal C=R\pi_{A*}\mathcal P_A\).
The projection is flat, proper and of finite
presentation and its line is relatively perfect.
Hence \(\mathcal C\) is perfect, with derived
base change \cite[Tag~0DJT]{stacks}.
The derived fiber at a closed point of \(A^\vee\)
is the coherent cohomology complex of the
line it represents on \(A\). At every closed
point other than the origin it is acyclic by
the preceding calculation. A perfect complex
over a local ring can be represented by a bounded
finite free complex which is minimal (all differential
entries lie in the maximal ideal). Indeed a unit
entry can be isolated by row and column operations
as an identity between direct rank-one summands;
the identities that successive differentials multiply
to zero isolate that pair as a contractible summand.
Repeating terminates by the finite total rank.
The fiber of a minimal complex has zero differentials.
This proves the derived form of Nakayama needed here:
if the fiber is acyclic, the complex is acyclic
over that local ring. The supports of the finitely
many coherent cohomology sheaves of \(\mathcal C\)
are closed, and closed points are dense in every
closed subset of \(A^\vee\). The supports are therefore
contained in the origin. This conclusion by itself
does not determine the length at the origin.

\emph{Concentration in degree \(d_A\).}
Let \(R=\mathcal O_{A^\vee,0}\), with maximal ideal
\(\mathfrak m\). It is regular local of dimension
\(d_A\).
Represent the stalk complex \(\mathcal C_0\) by a
minimal finite free complex \(F^\bullet\) as above.
Derived base change identifies its reduced fiber
with \(R\Gamma(A,\mathcal O_A)\).
Minimality means that the rank of \(F^i\) equals
the dimension of the associated fiber cohomology.
Thus the free complex is concentrated in
cohomological degrees \(0,\ldots,d_A\).
The canonical bundle of an abelian variety is trivial:
translation identifies the cotangent fibers with
the cotangent space at the identity, and its exterior
top is therefore trivialized by a nonzero invariant
top form. By Serre duality,
\(\dim_k H^{d_A}(A,\mathcal O_A)=1\);
in particular \(F^{d_A}\simeq R\).
All its cohomology modules have finite length by
the support statement and finite generation over
the noetherian local ring.

For a finite-length module, local cohomology at
\(\mathfrak m\) is that module in degree zero
and zero otherwise, as every localization at a
parameter kills it in the augmented \v{C}ech
complex. By the corresponding hypercohomology
spectral sequence for the bounded complex,
\(R\Gamma_{\mathfrak m}F^\bullet\) has the same
cohomology as \(F^\bullet\). On the other hand
\(H^j_{\mathfrak m}(R)=0\) for \(j\ne d_A\):
choose a regular system of parameters; their powers
are again regular sequences, so their cohomological
Koszul complexes have cohomology concentrated
in top degree (by regular-sequence exactness and
Koszul duality). The augmented \v{C}ech complex of
localizations is the filtered direct limit of these
cochain complexes; exactness of filtered direct
limits gives the asserted vanishing. The same holds
for finite free modules. Applying the augmented
\v{C}ech complex term by term to \(F^\bullet\), the
spectral sequence taking local cohomology of
its free terms first is therefore concentrated
in vertical degree \(d_A\), with horizontal
degrees at least zero. Consequently it has no
total cohomology in degrees less than \(d_A\).
Together with the original cohomological amplitude
of \(F^\bullet\), this proves
\[
 H^i(F^\bullet)=0\quad(i\ne d_A),\qquad
 H^{d_A}(F^\bullet)=R/I,
\]
where \(I\subseteq\mathfrak m\) is the ideal generated
by the entries of the last differential into
\(F^{d_A}\simeq R\). We must still show \(I=\mathfrak m\).

\emph{First-order calculation of the scheme-theoretic length.}
If the images of these entries do not generate
\(\mathfrak m/\mathfrak m^2\), choose a nonzero
linear functional \(v:\mathfrak m/\mathfrak m^2\to k\)
annihilating all of them. It defines an infinitesimal
point \(\operatorname{Spec}k[\epsilon]/(\epsilon^2)
\to A^\vee\) based at \(0\). Put
\(k_\epsilon=k[\epsilon]/(\epsilon^2)\).
By derived base change the cohomology complex of
the pulled-back universal on \(A\times\operatorname{Spec}k_\epsilon\)
is represented by \(F^\bullet\otimes_R k_\epsilon\).
All reduced differentials are zero by minimality,
and the last differential in the pullback is
zero by the choice of \(v\), since its entries
are of the form \(\epsilon\) times their values
under \(v\). The connecting map in degrees
\(d_A-1,d_A\) for the sequence of complexes
obtained by inclusion via \(\epsilon\) and reduction
modulo \(\epsilon\) is precisely the first-order
part of that last differential: the differential
of any representative lifted from the reduced
complex is \(\epsilon\) times this first-order
map. Thus the connecting map is zero.

In contrast, the pulled-back universal line gives
an extension of \(\mathcal O_A\) by \(\mathcal O_A\)
with extension class equal to the tangent vector
\(v\) under the canonical identification
\[
 T_0 A^\vee\simeq H^1(A,\mathcal O_A)
      =\operatorname{Ext}^1_A(\mathcal O_A,\mathcal O_A),
\]
cf. \cite[Remark~9.4(c)]{milneav}.
Indeed the universal property for the dual applied
to the dual numbers identifies infinitesimal
deformations of the trivial line with such tangent
vectors. With a trivialization of its reduction,
the transition functions of the deformed line
are \(1+\epsilon a_{ij}\); the additive cocycle
\((a_{ij})\) gives both the tangent class and the
extension class. The normalization at one point
does not change that class, since base lines on the
local Artinian parameter are trivial.
The connecting homomorphism in coherent cohomology
of the extension is cup product with that class,
up to the irrelevant choice of sign (equivalently,
Yoneda composition with the extension).
These are the same connecting homomorphisms as
those of the finite free complex: the line is flat
over the dual numbers, and tensoring it with
\(0\to k\xrightarrow{\epsilon} k_\epsilon\to k\to0\)
is exact. Applying derived pushforward and using
the natural derived base change identifies the
resulting triangle with that of the freely
represented complex tensored with this short exact
sequence of base modules. In particular its
connecting map is the map computed from the
first-order differential above.

However, Serre duality for the smooth proper
abelian variety and triviality of its canonical
bundle give the perfect pairing
\[
 H^1(A,\mathcal O_A)\times H^{d_A-1}(A,\mathcal O_A)
                      \longrightarrow H^{d_A}(A,\mathcal O_A)
                      \simeq k
\]
\cite[Tag~0FW4, with p=0 and q=1]{stacks}.
The nonzero tangent class cannot induce the
zero connecting homomorphism. This contradiction
proves \(I+\mathfrak m^2=\mathfrak m\).
Applying Nakayama to the finite module
\(\mathfrak m/I\) gives \(I=\mathfrak m\).
The remaining cohomology sheaf is therefore
the residual origin of length one. The argument
uses neither an exterior-algebra description of
coherent cohomology nor division by two; it applies
also in characteristic two.
\end{proof}

In particular the weaker statement that the
cohomology sheaves are supported set-theoretically
at the origin would not suffice. For instance
in a regular local ring with parameters
\(x_1,\ldots,x_d\), the finite quotient by
\((x_1^2,\ldots,x_d^2)\) has length \(2^d\);
the generators of this ideal have zero image in
the cotangent space. A mere support statement
cannot exclude such a multiplicity, whereas
Lemma~\ref{lem:Mukai-origin} and the preceding
first-order argument do.

\subsection{Proper pushforward of the determinant product}
\label{sec:determinant-product-pushforward}

For the factor \(J_A\times J^1_V\) above, identify
\(J^1_V\) with \(J_V\) by \(\tau\). Lemmas
\ref{lem:ordinary-det-normalization} and
\ref{lem:inverse-Poincare} identify its determinant
with the inverse normalized Poincar\'e line pulled
back along the isomorphism \(\iota\), tensored
by the constant line \(L_C\). Using
Lemma~\ref{lem:Mukai-origin} (or its local verification)
and base change by that isomorphism, the projection
toward \(J_A\) has derived direct image
\[
 R\operatorname{pr}_{J_A*} D_{AV}
        \simeq (i_{0,J})_* L_C[-g_C].
\]
Here \(i_{0,J}:\operatorname{Spec}\Omega\to J_A\)
is the reduced origin. The pullback of the origin
in the dual is precisely this reduced scheme,
because \(\iota\) is an isomorphism fixing zero.
Inversion of the kernel changes neither its length
nor its shift. We have kept the constant factor
on the right; any choice of a basis for a
one-dimensional cohomology space in the reduced-origin
formula is absorbed in this constant line notation.

Let \(q_B:Z\to B\) be the product projection.
Recall that \(D\) is the external tensor product
of the single-factor determinant lines, in the
independent Picard variables. The derived pushforward
of this external product is the external product
of their direct images. To see the required
two-factor rule explicitly, for maps
\(p_i:A_i\to B_i\) of our proper flat kind and
perfect complexes \(E_i\) on \(A_i\), push
\(\operatorname{pr}_1^*E_1\otimes^L\operatorname{pr}_2^*E_2\)
first along \(p_1\times1_{A_2}\). By flat derived
base change from \(p_1\) and the projection formula
with the pulled-back perfect \(E_2\), this is
the external tensor of \(Rp_{1*}E_1\) and \(E_2\)
on \(B_1\times A_2\). Pushing along
\(1_{B_1}\times p_2\) gives, by the same argument,
\(Rp_{1*}E_1\boxtimes^L Rp_{2*}E_2\).
The perfectness of the direct images and these
base change and projection formulas apply to
the present proper flat morphisms
\cite[Tags~0DJT, 08IB and 0B54]{stacks}.
Iteration gives the stated product rule.

The tensor product of the residual sheaves in
this rule is \emph{external over the field} in
distinct factors. It is thus the residual
sheaf on their product at the reduced origin,
with no additional Tor groups. In particular
one is not tensoring multiple copies of the
same skyscraper over a local ring. Their
cohomological shifts add to \(-g_B\). With
\(L_B\) a one-dimensional \(\Omega\)-space
(the tensor of the indicated constant lines)
we obtain
\begin{equation}\label{eq:pushforward-D-to-B}
        Rq_{B*}D\simeq (i_{0,B})_*L_B[-g_B],
\end{equation}
where \(i_{0,B}:\operatorname{Spec}\Omega\hookrightarrow B\)
is the origin. All these projective Picard-factor
projections are flat proper and of finite presentation.
If a product is empty its base is a point, its
line is the unit line and the shift is zero,
in agreement with \eqref{eq:pushforward-D-to-B}.

\subsection{The signed rank and the fixed division algebra}
\label{sec:signed-rank-division}

Use the maps
\[
 q:Z\times U\to B\times U,\qquad
 p_U:B\times U\to U,\qquad
 j_B:U\hookrightarrow B\times U,\quad u\mapsto(0_B,u).
\]
Then \(p_X=p_Uq\) and \(p_Uj_B=1_U\).
The map \(j_B\) is the zero section in the Picard
factor, \emph{not} the auxiliary zero section
\(s_R\) used in \eqref{eq:eta-projected}. By flat
base change of \eqref{eq:pushforward-D-to-B}
along the product with \(U\), the direct image of
the pulled-back determinant is
\begin{equation}\label{eq:pushforward-D-over-U}
          Rq_*D\simeq (j_B)_*(L_B\otimes_\Omega
                                       \mathcal O_U)[-g_B].
\end{equation}

\begin{proposition}[Signed rank of the same class]
\label{prop:signed-rank}
For the arbitrary finite right module \(N_F\) used in
Section~\ref{sec:coherent-descent}, one has the ordinary
\(K_0(U)\)-identity
\begin{equation}\label{eq:signed-rank-class}
          \xi=(-1)^{g_B}Lj_B^*\eta_{\rm lat},
          \qquad \operatorname{rk}(\xi)=(-1)^{g_B}r_N .
\end{equation}
Consequently \(e_0e_1\mid r_N\).
\end{proposition}

\begin{proof}
The actual ordinary product identity
\eqref{eq:beta-product} expresses \(\beta'_{\rm forg}\)
as the class of \(Lq^*\mathcal E_{\rm lat}\otimes D\).
Here \(\mathcal E_{\rm lat}\) is the perfect representative
of \(\eta_{\rm lat}\) introduced at the beginning
of the section, not the generic column of
Section~\ref{sec:Morita-column}. All proper
pushforwards in the calculation are the corresponding
maps on perfect complexes, as established for
\(p_X,q,p_U\); the projection formula with a
perfect tensor factor also applies to the
closed immersion \(j_B\).
Using composition of derived direct images,
\eqref{eq:pushforward-D-over-U} and the projection
formula gives
\[
 \begin{aligned}
 Rp_{X*}(Lq^*\mathcal E_{\rm lat}\otimes D)
    &\simeq Rp_{U*}(\mathcal E_{\rm lat}\otimes^L Rq_*D)\\
    &\simeq Rp_{U*}(j_B)_*
           (Lj_B^*\mathcal E_{\rm lat}\otimes_\Omega L_B)[-g_B]\\
    &\simeq (Lj_B^*\mathcal E_{\rm lat}\otimes_\Omega L_B)[-g_B].
 \end{aligned}
\]
The second equality uses the projection formula
for \(j_B\) with \(\mathcal E_{\rm lat}\) perfect: \((j_B)_*\)
is exact for the closed immersion. The third uses
\(p_Uj_B=1_U\), not a claim that \(j_B\) is flat.
After forgetting all group actions, tensoring by
the one-dimensional constant space \(L_B\) does
not change the ordinary \(K_0\)-class (choose
a basis). A shift by \(-g_B\) multiplies the class
by \((-1)^{g_B}\). This gives the first identity
of \eqref{eq:signed-rank-class}.
Derived pullback of a perfect complex preserves
its virtual rank function by the alternating rank
of a local finite free representative, and
Lemma~\ref{lem:eta-rank-product} gives rank \(r_N\)
on all of \(B\times U\).
The second identity follows. This calculation
does not equate ordinary fiber dimension with
virtual rank; neither the original auxiliary
restriction nor this Picard-origin restriction
was taken under a flatness assumption on the
lattice. Nor has the determinant line been
normalized in the equivariant construction.
Finally \eqref{eq:actual-index-rank} applied to
this very \(\xi\) implies the divisibility of
\(r_N\), since the sign is a unit in the integers.
\end{proof}

\begin{proposition}[The fixed algebra is a division algebra]
\label{prop:actual-division}
Under the stated hypotheses of the nonzero case of
the inductive data, the algebra \(\Delta\) of
Proposition~\ref{prop:fixed-CSA} is a central division
algebra of degree \(e_0e_1\) over its original
centre \(F\), and the inclusion of \(\Delta_0\)
is the same inclusion constructed there.
\end{proposition}

\begin{proof}
The algebra \(\Delta\) was fixed before choosing a
module, and is known to be central simple and
finite-dimensional over \(F\), of degree \(e_\Delta=e_0e_1\).
For \emph{every} finite right \(\Delta\)-module
\(N_F\), Proposition~\ref{prop:signed-rank} has
proved
\[
                  e_\Delta\mid \frac{\dim_F N_F}{e_\Delta}.
\]
Only now use Artin--Wedderburn
\cite[Theorem~11.3.3, Tag~0747, and Tag~0753]{stacks}
to write
\(\Delta\simeq M_c(D')\) over \(F\) with
\(D'\) a finite division algebra central over \(F\).
The centrality follows also because the centre
of matrices over \(D'\) is its centre and the
centre of \(\Delta\) is \(F\). Write
\(\dim_F D'=d'^2\), with \(d'\) a positive integer;
this dimension formula follows from splitting
the central simple algebra \(D'\) over an algebraic
closure, by \cite[Tag~0753]{stacks}. Comparing
dimensions gives
\[
            e_\Delta^2=c^2 d'^2,\qquad e_\Delta=c d'.
\]
Take the nonzero right row module
\(N_F=(D')^{1\times c}\) over this matrix algebra.
It is simple: for a nonzero row \(v\), choose
a nonzero coordinate \(v_j\). To obtain any
row \(w\), use the matrix with \(j\)-th row
\((v_j^{-1}w_i)_i\) and all other rows zero;
then \(v\) times that matrix is \(w\).
In particular this is a finite right module
over the same \(\Delta\). It has \(F\)-dimension
\(c d'^2\), hence reduced rank \(d'\).
The universal divisibility for modules gives
\[
                        c d'\mid d'.
\]
Since \(d'>0\), this implies \(c=1\).
Thus \(\Delta\) is division of degree \(e_0e_1\)
and its centre remains \(F\). The previously
constructed inclusion of \(\Delta_0\) respects
\(k_0\subset F\) by
Proposition~\ref{prop:fixed-CSA}; it has not
been replaced by an inclusion after a further
extension of the centre.

It is necessary that the divisibility was proved
for arbitrary finite modules before making this
choice: the regular module \(\Delta\) alone
always has reduced rank \(e_\Delta\), even for a
nondivision matrix algebra.
All module-dependent lattices and classes in
Section~\ref{sec:coherent-descent} were constructed
after fixing the one algebra. The primary comparison
and its finite-exponent \(K\)-theoretic application
were for the actual descended class on each Sylow;
they did not require a universal comparison map
for all classes at once. The geometric comparison,
Morita construction, global Euler divisibility and
the signed rank calculation therefore did not
assume this division conclusion at any stage.
\end{proof}

The following section uses this division algebra to construct the
next row and verify preservation of the inductive datum.

\section{The descended row and the triangular inductive data}
\label{sec:inductive-transition}

We complete the transition from an arbitrary inductive datum \(\II_i\), not only
from an inductive datum obtained by the construction of Section~2. Throughout
\(1\le i\le n\), \(b=d_i\), and the fixed original sequence is maximal
homogeneous regular. The case \(W=0\) was completed in Section~2.3.
In the remaining case use exactly the parameter scheme \(X\), characters
\eqref{eq:phase-chars}, fields \(K/F\) of \eqref{eq:fixed-Galois},
and the algebra \(\Delta/F\) of Proposition~\ref{prop:fixed-CSA}.
Proposition~\ref{prop:actual-division} proves that this algebra is
division of degree \(e_0e_1\), where \(e_1=b^{b(M-1)}\).
For the presentation and evaluation below, only the scalar extension
identification \eqref{eq:Delta-scalar-extension} and genuine descent
action are needed; division will be used in the verification of the
new inductive datum. In particular neither the new row nor its presentation
enters the proof of that proposition.

\subsection{The invariant generic frame and the nonzero coefficient}
\label{sec:generic-frame}

\begin{lemma}[Descent of the sum of powers]
\label{lem:row-coefficient}
There are forms \(\ell_m\in U_K\), for \(1\le m\le M\), with transported
weights \(\eta_m\) and
\begin{equation}\label{eq:row-sum}
 \Sigma_b:=\sum_{m=1}^M\ell_m^b
   =c_i f_i+q+\sum_{l<i} B_{il}f_l+\sum_{j>i}C_{ij}t_j
                    \quad\text{in }\Sym_F^b U_F ,
\end{equation}
where \(c_i\in F^\times\), \(q\in Q_b\otimes_{k_0} F\), and the
multipliers have degrees \(b-d_l\) and \(b-1\). Here \(U_F=U\otimes_{k_0}F\);
the old \(t_j\) and \(x_j\) in this polynomial identity are their
chosen degree-one lifts.
\end{lemma}

\begin{proof}
Pull back the tautological line \(\OO_X(-1)\) to the generic point
over \(K\) used in Section~\ref{sec:actual-fields}. It is a
one-dimensional \(K\)-vector space with the genuine semilinear action
described in Section~\ref{sec:phase}. The generic point maps to the
generic point of \(X\), by dominance of the projection of the product
defining \(K\). The tautological action comes from the actual linear
action on the ambient space, not from a projective transport on a
matrix column. By Lemma~\ref{lem:finite-semilinear-descent} choose a
nonzero invariant vector \(v\) in that line. The proof of the lemma
uses independence of field automorphisms, so no division by the group
order is needed for this choice.

In a \(k_0\)-basis of \(U\) write the coordinates of \(v\) in its
\(M\) blocks as forms \(\ell_m\in U_K\). The ambient vector action
on block \(m\) is multiplication by \(\eta_m(g)^{-1}\), combined
with the field action on its coefficients. The invariance of \(v\)
says precisely
\[
                 g(\ell_m)=\eta_m(g)\ell_m .
\]
Here the action on \(U_K\) alone is the action on coefficients in
a fixed basis over \(k_0\); it is not the action on ambient points.
Equivalently, the transported coordinates have positive weights in
the invariant dual frame. The root-of-unity characters take values
in \(\kbar\), fixed by \(H\). In particular \(\ell_m^b\) and
\(\Sigma_b\) have invariant coefficients.

By the actual scheme equations \(F_w(v)=0\), and the
polarization identification with \(\jb^\perp\) in Section~2,
\(\Sigma_b\in\jb\otimes_{k_0}K\).
Because \(X\) is geometrically integral and \(D_+(F_\alpha)\)
is nonempty, its generic point belongs to this open.
Evaluation of the degree-\(b\) section \(F_\alpha\) on the
chosen nonzero frame gives
\[
             c_i=\alpha(\Sigma_b)\ne0 .
\]
This is a nonvanishing assertion on the same generic point used for
the coefficient field, not a point chosen independently after scalar
extension. Since \(\alpha\) is defined over \(k_0\) and
\(\Sigma_b\) is invariant, \(c_i\in F\).
Changing the invariant frame multiplies \(c_i\) by a nonzero
\(b\)-th power in \(F\) and cannot change its nonvanishing.

The direct sum \(\jb=V_b\oplus k_0 f_i\) is defined over \(k_0\).
Its scalar extension and semilinear descent give
\(\Sigma_b-c_i f_i\in V_b\otimes_{k_0}F\).
The definition of \(V_b\) is a sum of images of finite-dimensional
linear multiplication maps with coefficients over \(k_0\).
These images and their sum commute with field extension.
Consequently the expression in \eqref{eq:row-sum} can be chosen
with every multiplier over \(F\), regardless of whether a
particular expression initially chosen over \(K\) is invariant.
This proves the assertion before any new quotient is formed or
any new form is evaluated.
\end{proof}

\subsection{A finite presentation using only linear and quadratic relations}
\label{sec:row-presentation}

Use \(A^{(1)}=A_K\), with \(s'_1=\ell_1\) in its degree-one part.
For each \(2\le m\le M\) let \(W_m\) be the free \(K\)-space with
basis \(T_{m,\nu}\) indexed by \(\nu=(\nu_0,\ldots,\nu_{b-1})\)
of nonnegative integers with \(\sum_j\nu_j=b\).
These are formal degree-one symbols, one for each monomial,
irrespective of linear relations between the corresponding
sections of \(L\) on the curve. Use the notation below within a
single link, omitting the index \(m\) on the symbols. Let \(e_j'\)
be the \(j\)-th coordinate vector in \(\mathbb Z^b\) and set
\[
 D_j=T_{b e'_j},\qquad z_T=b^{-1}\sum_jD_j,\qquad
 u_T=-b^{-1}\sum_j\zeta^{-j}D_j,\qquad
 v_T=T_{(1,\ldots,1)} .
\]
Here \(\zeta\in\kbar\) has order exactly \(b\); \(b\) is invertible
since \(p>b\). In particular \(z_T,u_T,v_T\) are elements of the
free symbol space, not independent additional variables.
In \(A^{(m-1)}[T_\nu]\) impose the linear relations
\begin{equation}\label{eq:row-linear}
 D_j-z_T+\zeta^j u_T=0\ (0\le j<b),\qquad
 u_T-s'_{m-1}=0,\qquad v_T-\ell_m=0 ,
\end{equation}
and the quadratic relations
\begin{equation}\label{eq:row-quadratic}
 T_\nu T_\mu-T_\gamma T_\delta=0
        \quad\text{if }\nu+\mu=\gamma+\delta .
\end{equation}
The quotient is \(A^{(m)}\); the element \(s'_m\) is the class
of \(z_T\). The substituted elements and the preceding expressions are mapped
along the quotient maps. No injectivity of these maps is stipulated.

\begin{lemma}[Exchanges of monomial symbols]
\label{lem:row-exchanges}
Under the quadratic relations \eqref{eq:row-quadratic}, two products
of the same number of symbols with the same sum of multiindices
are equal. In particular, in the formal quotient,
\begin{equation}\label{eq:row-Veronese}
                         T_\nu^b=\prod_{j=0}^{b-1}D_j^{\nu_j}.
\end{equation}
\end{lemma}

\begin{proof}
Represent two such products of length \(L_0\) by two lists of
\(L_0\) rows, each a composition of \(b\) into \(b\) entries.
Their column sums agree. Correct the first list one row at a time
to the second list. Once the earlier rows agree, if the current
row has a deficit in column \(j\), it has an excess in some
column \(k\). Equality of total column sums forces a later row
to have a positive entry in column \(j\): the total of that
column in the later first-list rows is strictly greater than
the total in the later target rows. Add one in column \(j\) and
subtract one in column \(k\) in the current row, and perform
the opposite change in the chosen later row. Nonnegativity
and the sum of each row are preserved, as are all column sums.
The distance from the current row to its target measured by
the sum of absolute differences decreases by two. Thus finitely
many exchanges correct it. The last row is forced by the
column sums. Every exchange is a relation
\eqref{eq:row-quadratic}, multiplied by the product of the other
symbols, so proves an equality in the quotient even if some
symbols are zero or zero divisors.

For the special identity use the list of \(b\) copies of \(\nu\)
and the list with \(\nu_j\) copies of \(b e'_j\) for each \(j\).
Both lists have length \(b\) and column sums \(b\nu\), proving
\eqref{eq:row-Veronese}. No monomial was cancelled or inverted.
\end{proof}

\begin{lemma}[The link identity and module finiteness]
\label{lem:row-finiteness}
In \(A^{(m)}\) one has
\begin{equation}\label{eq:row-link}
                       (s'_m)^b=(s'_{m-1})^b+\ell_m^b.
\end{equation}
The algebra \(A^{(m)}\) is finite as an \(A^{(m-1)}\)-module.
Consequently the final algebra is finite over \(A_K\) and \(K[x]\),
and in it
\begin{equation}\label{eq:row-telescope}
                           (s'_M)^b=\Sigma_b .
\end{equation}
Its ideal of relations in the polynomial algebra on all old and
new symbols is generated in degrees one and two.
\end{lemma}

\begin{proof}
By \eqref{eq:row-Veronese} with \(\nu=(1,\ldots,1)\),
\[
 v_T^b=\prod_jD_j=\prod_j(z_T-\zeta^j u_T)=z_T^b-u_T^b .
\]
The last equality is the polynomial factorization with all
\(b\)-th roots of unity and hence holds in any commutative
algebra with these scalars. Applying the two substitution relations
gives \eqref{eq:row-link}. Iteration proves
\eqref{eq:row-telescope}, using only the homomorphisms between
the quotients.

The image of \(A^{(m-1)}\) together with \(z_T\) generates
a finite algebra over \(A^{(m-1)}\), since \eqref{eq:row-link}
is monic in \(z_T\). All \(D_j=z_T-\zeta^j s'_{m-1}\)
belong to it. Each of the finitely many remaining symbols
satisfies the monic equation \eqref{eq:row-Veronese} over
that subalgebra. Explicitly one may generate the successive
extensions as modules using powers of the adjoined symbol
of exponents less than \(b\). Their finite products
generate the composite as a module. This argument works
even when the previous ring has a kernel in the new ring
or has zero divisors. Composing with the known module
finiteness of \(A_K\) over \(K[x]\) proves the claim.
There are \(\binom{2b-1}{b}\) new symbols in each link.
The presentation imposes only the old relations in degrees
one and two and \eqref{eq:row-linear}--\eqref{eq:row-quadratic}
at the links; \eqref{eq:row-link} and \eqref{eq:row-telescope}
are consequences, not added relations of degree \(b\).
\end{proof}

\subsection{Evaluation in the tensor algebra}
\label{sec:row-evaluation}

\begin{lemma}[Evaluation of the formal presentation]
\label{lem:row-evaluation}
There is a graded unital homomorphism
\begin{equation}\label{eq:row-evaluation-K}
 A^{(M)}\longrightarrow
 \left((\Delta_0\otimes_{k_0}K)\otimes_K
           \bigotimes_{m=2}^M\operatorname{End}_K E_m\right)[x]
       =\Delta_K[x].
\end{equation}
It fixes \(K[x]\) and sends all degree-one symbols to pairwise
commuting homogeneous linear forms in the central variables.
In particular the map \(K[x]\to A^{(M)}\) is injective.
\end{lemma}

\begin{proof}
Start with the old evaluation tensored with \(K\) and inserted
into the first factor of the target. For a link \(m\) assume
that the evaluation constructed so far takes values in the
tensor of the first factor and the factors numbered less than
\(m\), with central variables \(x\). Its image is commutative,
and it fixes \(K[x]\). Denote by \(S_m,T_m\) the images of
\(s'_{m-1},\ell_m\), respectively. They commute with one another
and with the entire new endomorphism algebra, since tensor
factors commute. In particular they centralize every coefficient
matrix of that factor. For \(A_{ab}\in\operatorname{End}_K E_m\)
the rule
\[
 \sum_{a,c} A_{ac}U_1^aU_2^c
          \longmapsto\sum_{a,c} A_{ac}S_m^aT_m^c
\]
is a unital ring homomorphism: multiplying monomials uses
precisely the commutation of the two substituted elements and their
centralization of the coefficients. No commutation of the
coefficient matrices with one another is required.

The section representation of Lemma~\ref{lem:section-multiplication},
restricted to the actual generic point for the \(m\)-th factor,
represents multiplication of all homogeneous sections of powers
of \(L\) by multiplication of polynomials in the two pencil
variables. Evaluate
\[
                       T_\nu\longmapsto M_{p^\nu}(S_m,T_m),
 \qquad p^\nu=\prod_{j=0}^{b-1}p_j^{\nu_j}.
\]
Each \(p^\nu\) is a section of \(L\), with \(p_j\)
interpreted on \(C'\) and the monomial pulled back to \(C\).
The equations of the phase curve give
\(p_j^b=z-\zeta^j u\) and \(\prod_jp_j=v'\).
In the sums defining \(z_T,u_T\) use
\(\sum_j\zeta^j=\sum_j\zeta^{-j}=0\).
The respective evaluated expressions are then
\(M_z(S_m,T_m)\), \(S_m\), and \(T_m\), by
\eqref{eq:matrix-pencil-relations}. The linear relations
are respected. Equal sums of multiindices yield equal
products of sections, so the quadratic relations are
also respected. The new evaluated symbols commute with
one another because the section multiplication is commutative
and substitution is a homomorphism. They commute with every
old image because the new factor centralizes it and the
pair of substituted elements lies in the old commutative image. Moreover
each section in degree one has a linear pencil, and both
substituted elements are homogeneous linear forms in \(x\), so all
new evaluated symbols have degree one in \(x\). This is
the formal degree of the generators, not the degree of
the monomials in the coordinates \(p_j\).

Thus the map from the polynomial algebra of the enlarged
presentation takes the relation ideal to zero and induces
the required map on \(A^{(m)}\). Induction gives
\eqref{eq:row-evaluation-K}. Since the composition of
\(K[x]\to A^{(M)}\) with this evaluation is the usual central
polynomial inclusion into \(\Delta_K[x]\), the former is
injective. In particular the quotient is nonzero and its
degree-zero part is \(K\). This argument does not assert
that the old algebra or the entire new algebra embeds
by evaluation, and it would work in the central simple
algebra before the division conclusion.
\end{proof}

\subsection{Transport of the symbols and of the evaluation}
\label{sec:row-action}

\begin{lemma}[Genuine action on the formal relation ideal]
\label{lem:row-action}
Set
\[
 U_{\rm new,K}=U_K\oplus\bigoplus_{m=2}^M W_m,\qquad
 A^{(M)}=\Sym_K U_{\rm new,K}/\widetilde Q_K .
\]
There is a genuine semilinear \(H\)-action on \(U_{\rm new,K}\) extending
the scalar action on \(U_K\). It preserves the ideal
\(\widetilde Q_K\) (and its full homogeneous parts of degrees
one and two), fixes the final expression in \(U_{\rm new,K}\),
and makes \eqref{eq:row-evaluation-K} equivariant for the
actual descent action on \(\Delta_K[x]\).
\end{lemma}

\begin{proof}
In factor \(m\), start with the monomial representation of the
lifted group \(\mu_b^b\rtimes C_b\) on the \(b\)-dimensional
free coordinate space, take homogeneous monomials of degree
\(b\), and identify the resulting monomial basis with the
free symbols of \(W_m\). The simultaneous diagonal scalar
\(\mu_b\) acts trivially in degree \(b\), so this is a genuine
representation of \(G\) on the free space, not just on the
image of the monomials as actual curve sections. Twist
by the character \(\lambda_m\) of the entire group \(H\)
and combine with its field action on coefficients.
The characters and monomial phases are fixed scalars in
\(\kbar\), so the group law holds. With the convention
of Section~\ref{sec:phase}, if the \(m\)-th group component
transports \(p_j\) to \(\rho_j p_{j+r'}\), then the
transport on the free symbols multiplies by
\(\lambda_m\prod_j\rho_j^{\nu_j}\) and permutes the
multiindex by that same shift. In particular
\begin{equation}\label{eq:row-weight}
 \begin{aligned}
 g(D_j)&=\lambda_m(g)D_{j+r'},&
 g(z_T)&=\lambda_m(g)z_T,\\
 g(u_T)&=\lambda_m(g)\chi_m(g)u_T,&
 g(v_T)&=\lambda_m(g)\psi_m(g)v_T .
 \end{aligned}
\end{equation}
Indeed \(\rho_j^b=1\); replacing \(j\) by \(j+r'\) in
the weighted sum for \(u_T\) introduces the factor
\(\zeta^{r'}=\chi_m(g)\), not its inverse. For \(v_T\)
the product of phases is \(\psi_m(g)\).

The diagonal relation with index \(j\) is transported to
\(\lambda_m(g)\) times the one with index \(j+r'\).
In a quadratic relation the two phase products agree
because the sums of multiindices agree, and the two
permuted sums also agree. Each substitution relation is
transported by a single common weight: for the first
relation use \(\lambda_{m-1}=\lambda_m\chi_m\), using
\(\eta_1=\lambda_1\) for the initial \(s'_1\);
for the second use \(\eta_m=\lambda_m\psi_m\)
and Lemma~\ref{lem:row-coefficient}. The expressions for
the intermediate expressions are precisely the preceding
\(z_T\), even in the free generator space for all links.
The old relation ideal is defined over \(k_0\) and hence
stable. Thus the ideal generated by all the indicated
relations is stable, and the action descends to the
quotient. Since \(\lambda_M=1\), the final
expression \(z_T\) of link \(M\) is invariant already
in \(U_{\rm new,K}\).

To verify equivariance of evaluation, start with the
old evaluation and note that \(\Delta_0\) and the
variables \(x\) are fixed in the target action, which
is semilinear on coefficients. Assume equivariance of
all earlier generators; in particular the two substituted
images at the current link have weights
\(\lambda_{m-1}\), \(\eta_m\), respectively.
The transport on the new endomorphism factor is
conjugation as in Section~\ref{sec:actual-CSA-action},
which is a genuine action regardless of the scalar
defect in a chosen frame of \(E_m\). Equation
\eqref{eq:matrix-substitution}, applied to the
actual section \(p^\nu\), gives
\[
 g\bigl(M_{p^\nu}(S_m,T_m)\bigr)
   =\lambda_m(g) M_{(g_m)_*p^\nu}(S_m,T_m).
\]
The equality uses the weights established above,
centralization of the new factor, and homogeneity of
the pencil of degree one; it uses the positive phase
transport identity \eqref{eq:matrix-phase}.
This is exactly the image of the specified transport
on \(T_\nu\), including its monomial phase and twisted
character. Induction proves equivariance for all
generators and hence the whole homomorphism. The
evaluation is thus compatible with the very same
algebra \(\Delta/F\), not merely with a split tensor
algebra equipped with another action.
\end{proof}

\subsection{Descent of the presentation, finiteness and evaluation}
\label{sec:row-descent}

\begin{lemma}[The descended finite algebra]
\label{lem:row-descent}
There is a standard graded \(F\)-algebra
\[
 A_{\rm new}=\Sym_F U_{\rm new,F}/(R_1,R_2),\qquad U_{\rm new,F}=U_{\rm new,K}^H ,
\]
with \(\dim_F U_{\rm new,F}=\dim_K U_{\rm new,K}\ge3\), such that
\(A_{\rm new}\otimes_F K\simeq A^{(M)}\).
It receives a graded map from \(A_F=A\otimes_{k_0}F\),
is finite over \(F[x]\), contains \(F[x]\) injectively,
and admits a graded unital evaluation in \(\Delta[x]\)
fixing that polynomial subalgebra and taking its
degree-one generators to commuting linear forms.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:finite-semilinear-descent} the
canonical map \(U_{\rm new,F}\otimes_F K\to U_{\rm new,K}\) is an isomorphism,
and the action on \(\Sym_K U_{\rm new,K}\) in the invariant
basis is the scalar action. Let
\[
 R_d=(\widetilde Q_K\cap\Sym_K^d U_{\rm new,K})^H
                        \quad (d=1,2).
\]
These spaces identify with subspaces of \(\Sym_F^d U_{\rm new,F}\);
by the same descent lemma their extensions are exactly
the respective homogeneous parts of the old relation
ideal. The ideal they generate in \(\Sym_F U_{\rm new,F}\) extends
to \(\widetilde Q_K\): multiplication commutes with
extension of scalars and the latter ideal was generated
in degrees one and two. This deduction uses the full
stable homogeneous parts, not a demand that each member
of the originally displayed generator lists descend
individually. Flatness of \(F\to K\) now gives the claimed
identification of the quotients. The dimension bound
on \(U_{\rm new,F}\) follows from the inclusion of \(U_K\);
it concerns the space of formal generators, not the
dimension of the quotient in degree one.

The old subspace \(U_F\) embeds into \(U_{\rm new,F}\), and its
old relations vanish in \(A_{\rm new}\) since they
vanish after the faithful extension to \(K\). This
gives the map \(A_F\to A_{\rm new}\).
The same reasoning preserves all identities of the old
rows and their homogeneous multipliers, without implying
that this map is injective. The invariant identification
of the quotient follows directly from its scalar
extension: for any \(F\)-vector space, its tensor with
\(K\) has exactly the original space as scalar invariants
(write an element in a finite part of an \(F\)-basis).
Thus \(A_{\rm new}\) identifies with the invariant
algebra of \(A^{(M)}\), with its grading.

Equivariance of \eqref{eq:row-evaluation-K} sends exactly
these invariant elements to the invariants of
\(\Delta_K[x]\). By \eqref{eq:Delta-scalar-extension}
and the actual Galois descent action these latter
invariants are \(\Delta[x]\), as is also seen
coefficientwise in an \(F\)-basis of \(\Delta\).
The evaluation therefore descends, preserves degree
and unit, fixes \(F[x]\), and has commuting images
of the degree-one generators. It follows that
\(F[x]\to A_{\rm new}\) is injective: its composition
with evaluation is the usual inclusion of central
polynomials. Since \(A_{\rm new}\otimes_F K\) has
degree-zero part \(K\), the degree-zero part before
extension is \(F\).

It remains to establish finiteness as a module. Over \(K\),
Lemma~\ref{lem:row-finiteness} shows that
\(A_{\rm new}\otimes_F K\) is finite as module over
\(A_F\otimes_F K\). Take a finite system of module
generators after extension, and express each as a
finite sum of elements of \(A_{\rm new}\) tensored
with scalars of \(K\). All the finitely many original
elements so obtained generate an \(A_F\)-submodule.
Its quotient in \(A_{\rm new}\) becomes zero after
tensoring over \(F\) with \(K\), because its extension
contains all the module generators. Faithful flatness
makes the quotient zero before extension. This
proves finiteness over \(A_F\) and then over \(F[x]\).
It assumes neither flatness nor injectivity of
\(A_F\to A_{\rm new}\).
\end{proof}

\subsection{Persistence of the geometric exclusion}
\label{sec:row-persistence}

\begin{lemma}[Universal persistence]
\label{lem:row-persistence}
For every algebraically closed extension \(\Omega'/F\),
\(\Proj(A_{\rm new}\otimes_F\Omega')\) contains no integral
closed curve of degree at most \(\Dcurv\), with respect to its
degree-one line bundle.
\end{lemma}

\begin{proof}
Fix an arbitrary such field; it contains \(k_0\), but need
not contain \(K\). The old-to-new map over \(F\) found in
Lemma~\ref{lem:row-descent} base changes to a finite
degree-preserving map of standard graded algebras \(R\to S\),
where \(R=A\otimes_{k_0}\Omega'\) and
\(S=A_{\rm new}\otimes_F\Omega'\).
The finite graded morphism argument in the proof of
Lemma~\ref{lem:curve} applies to this map. In detail the
finite-dimensional graded algebra \(S/R_+S\) has nilpotent
positive ideal, so the standard opens of \(\Proj S\)
defined by images of generators of \(R_1\) cover.
The canonical morphism of projective schemes is thus defined
everywhere (\cite[Section 27.11, Tag~01MX]{stacks}).
For a degree-one generator \(a\) and homogeneous module
generators \(s_l\) of degrees \(d_l\), the fractions
\(s_l/a^{d_l}\) generate the degree-zero localization at
\(a\) over that of \(R\): divide any expression for a
homogeneous numerator by its power of \(a\), adjusting
degrees in the localized coefficients. This works even
when localization kills elements. Hence the morphism
\(\pi:\Proj S\to\Proj R\) is finite. The trivializations
by each \(a\) on the source and target charts and their
ratios on overlaps identify
\(\pi^*\OO_{\Proj R}(1)\simeq\OO_{\Proj S}(1)\)
(\cite[Tag~01MT]{stacks}). No Veronese change of the
polarization is made.

If an integral curve \(T\) in the new projective scheme
has degree at most \(\Dcurv\), its image with reduced
structure is closed and integral. It is a curve \(T_0\):
a finite map has zero-dimensional fibres and cannot
contract a curve to a point. The map factors through
\(T_0\) because \(T\) is reduced; the resulting finite
dominant morphism of proper integral curves has total
function-field degree \(d_{T/T_0}\ge1\).
By the degree formula (\cite[Tag~0AYZ]{stacks}),
\[
                     \deg T=d_{T/T_0}\deg T_0\ge\deg T_0>0 .
\]
No separability restriction is imposed. Thus \(T_0\)
would be an integral curve of degree at most \(\Dcurv\)
in \(\Proj R\), contradicting the preceding datum's
exclusion for the present extension \(\Omega'/k_0\).
The argument proves the universal statement and does not
use the exclusion for the new inductive datum as a premise.
The initial exclusion was independently established in
Section~2.1, rather than inferred from persistence.
\end{proof}

\subsection{The new row and descending induction}
\label{sec:row-induction}

\begin{proposition}[The inductive step]
\label{prop:row-transition}
For each \(1\le i\le n\), every inductive datum \(\II_i\)
as defined in Section~2.2 yields an inductive datum \(\II_{i-1}\).
The construction uses no ideal containing the fixed
regular sequence.
\end{proposition}

\begin{proof}
In the zero case take the row and unchanged data already
constructed in Section~2.3. In the nonzero case,
Lemma~\ref{lem:row-action} makes the final symbol expression
\(s'_M\) invariant. Its image in the descended
algebra \(A_{\rm new}\) is a degree-one element \(t_i\).
By \eqref{eq:row-telescope} and faithful scalar extension,
\(t_i^b=\Sigma_b\) in \(A_{\rm new}\) via the old algebra.
Insert \eqref{eq:row-sum}; the term \(q\) is zero by
the old relations, giving literally
\[
 t_i^{d_i}=c_i f_i+\sum_{l<i} B_{il} f_l+
                   \sum_{j>i} C_{ij}t_j,\qquad c_i\in F^\times.
\]
The multipliers are images of the degree-appropriate
polynomials in the old symbols. No additional defining
relation of degree \(d_i\) is imposed.

We establish the conditions of Section~2.2 for the same tuple
\((F,\Delta,U_{\rm new,F},A_{\rm new},\ev_{\rm new})\).
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \(F\supseteq k_0\supseteq\kbar\) is the fixed field
      constructed in Section~\ref{sec:actual-fields}; the
      original regular sequence and its ordering persist
      by field extension.
\item Proposition~\ref{prop:actual-division} gives the
      central division algebra \(\Delta/F\) of degree
      \(e_0e_1\). The old degree was prime to \(p\),
      and \(e_1=b^{b(M-1)}\) is prime to \(p\) because
      \(b<p\), independently of divisibility of \(M\).
\item The generator space \(U_{\rm new,F}\) is finite-dimensional
      with dimension at least three, by
      Lemma~\ref{lem:row-descent}.
\item The same lemma gives a standard graded presentation
      with defining ideal generated in degrees one and two.
\item It gives the actual polynomial-ring injection
      \(F[x]\subseteq A_{\rm new}\) and module finiteness
      over it.
\item Lemma~\ref{lem:row-persistence} gives the geometric
      exclusion over every algebraically closed extension
      of the new centre.
\item The descended evaluation of
      Lemma~\ref{lem:row-descent} is graded and unital, fixes
      the central polynomials, and its degree-one images
      commute pairwise.
\item Its old-to-new algebra map transports all previous
      rows as literal identities with nonzero coefficients
      still nonzero. The displayed new identity supplies the
      missing row of index \(i\).
\item All these verifications concern the one presentation,
      centre and evaluation descended from the actual
      semilinear action. No change of coefficient field after
      descent or independent splitting of \(\Delta\) is
      needed to assert them simultaneously.
\end{enumerate}
This verifies the complete inductive datum \(\II_{i-1}\).
\end{proof}

\begin{theorem}[Existence of the triangular inductive data]\label{prop:triangular-data}
Let \(k\) be a field of characteristic \(p>\max_j d_j\).
Let \(f_1,\ldots,f_n\) be a maximal homogeneous regular
sequence in \(k[x_1,\ldots,x_n]\), with \(n\ge2\) and
\(d_j\ge2\). After the allowed extensions of the
coefficient field and ordering by degree, there exist
the full data \(\II_0\) of Section~2.2, with no additional
hypotheses on the regular sequence.
\end{theorem}

\begin{proof}
Extend to an algebraic closure \(\kbar\) and order by degree
as in Section~1. Regularity and maximal length persist.
The initial construction of Section~2.1, including
Lemma~\ref{lem:curve} on the exclusion for all algebraically
closed extensions of the current centre, supplies \(\II_n\)
with no prior rows. Section~2.2 verifies the components of the inductive datum
 directly for that algebra. This uses neither
the primary comparison nor any transition.

Induct downwards from \(i=n\). In the zero case the
pure-power argument needs only the current inductive datum.
In the nonzero case the simple-factor condition,
parameter geometry and cohomological range of Sections~2
and~3 are constructed from that inductive datum. The tame cover,
actual phase action and its torsor roots provide the
classifiers of Section~\ref{sec:primary}. The descent
in Lemma~\ref{lem:classwise-descent} and
Corollary~\ref{cor:K-classwise} gives the comparison
for each prescribed class, with its specified pullbacks.
The integral implication of Proposition~\ref{prop:integral-index}
is applied to that class produced from each arbitrary
finite module over the one central simple algebra of
Proposition~\ref{prop:fixed-CSA}; the construction
of Section~\ref{sec:coherent-descent} does not suppose
that algebra to be division. The ordinary kernel and
signed-rank identities of Section~\ref{sec:ordinary-kernel-division}
identify the reduced rank of the module, so that
Proposition~\ref{prop:actual-division} gives division.
Only at this point do we use the division conclusion in
Proposition~\ref{prop:row-transition}, which constructs and
verifies the next inductive datum. No part of this transition
uses \(\II_{i-1}\) as a hypothesis.

This is precisely the comparison by individual classes;
one does not choose a universal natural lifting of all
classes at once. The geometric exclusion is proved in the
base and transported at each step. The argument for
every inductive datum uses no condition on an ideal \(J\) containing
the given sequence. There are exactly \(n\) transitions,
and so the result is \(\II_0\), with every triangular row
and all the simultaneous conditions on the inductive datum.
\end{proof}

The next section extracts the homological data from
Theorem~\ref{prop:triangular-data}.

\section{Extraction of triangular coordinates and Betti transfer}
\label{sec:betti-transfer}

We now distinguish the algebraic consequences of the final inductive datum from
its existence. Throughout this section no geometric hypothesis is used
beyond the data supplied by Theorem~\ref{prop:triangular-data}.
In particular the ideal to which the comparison will be applied plays
no role in constructing that inductive datum.

\subsection{The evaluated coordinates form a polynomial module basis}

Write \(F\) for the final centre, \(\Delta\) for its finite-dimensional
central division algebra, \(\nu=\dim_F \Delta\), and
\(S=F[x_1,\ldots,x_n]\). Let \(V=\Delta[x_1,\ldots,x_n]\), with the
variables central and the usual grading, and let \(A'=\ev(A)\subset V\)
be the commutative evaluated algebra of the final inductive datum. We use the
same symbols for the evaluated rows and their coefficients.
The right action of \(A'\) on \(V\) is multiplication in \(V\);
the left action of \(\Delta\) commutes with it. In general the elements
\(t_i\) are not central in \(V\).

\begin{lemma}[Extraction of the evaluated basis]
\label{lem:evaluated-basis}
The ordered family \(t_1,\ldots,t_n\) is a regular sequence on the
graded right \(A'\)-module \(V\). For each \(q\ge0\), the family
\[
  \{t^\alpha=t_1^{\alpha_1}\cdots t_n^{\alpha_n}:|\alpha|=q\}
\]
is a left \(\Delta\)-basis of \(V_q\). Consequently, if
\(P_y=F[y_1,\ldots,y_n]\) acts by right multiplication by
\(t_i\) for \(y_i\), then \(V\) is a graded free right
\(P_y\)-module of rank \(\nu\), with basis in degree zero.
\end{lemma}

\begin{proof}
The unital evaluation fixes \(S\), so \(S\to A'\) is injective
and finite (the latter because \(A'\) is a quotient of the finite
\(S\)-module \(A\)). Both algebras are connected and nonnegatively
graded. Since \(V\) is free of rank \(\nu\) over \(S\), it is also a
finite \(A'\)-module. It is faithful because the action on the
element \(1\) is faithful.

Put \(\mathfrak m=A'_+\). The algebra \(A'/(x_1,\ldots,x_n)A'\)
is finite-dimensional, connected and graded over \(F\); its
positive-degree ideal is nilpotent, and its only prime ideal is
the image of \(\mathfrak m\). Hence \(\mathfrak m\) is the
unique prime of \(A'\) above \((x_1,\ldots,x_n)\). By going-up
applied to a chain of length \(n\) in \(S\) ending at this ideal,
and incomparability for integral extensions,
\(\dim A'_{\mathfrak m}=n\). The finite faithful module
\(V_{\mathfrak m}\) has full support: an element annihilating the
localized module annihilates finitely many generators after clearing
denominators, and faithfulness then gives zero in the local ring.
Thus its support dimension is \(n\).

The central variables \(x_1,\ldots,x_n\) form a regular
sequence on the free graded \(S\)-module \(V\), and the
multiplication maps remain exact after localization over \(A'\).
The final quotient is \(\Delta\), on which every element of
\(A'\setminus\mathfrak m\) acts through its nonzero constant
term, so the localized quotient is nonzero. Therefore
\(V_{\mathfrak m}\) has depth \(n\), and is Cohen--Macaulay
of dimension \(n\).

Let \(\mathfrak t=(t_1,\ldots,t_n)A'\). Reducing the evaluated
relations~\eqref{eq:rows} modulo \(\mathfrak t\), and using induction on
\(j\) in increasing order and \(c_j\ne0\), gives \(f_j\in \mathfrak t\)
for every \(j\). Consequently \(A'/\mathfrak t\) is finite over
\(S/(f_1,\ldots,f_n)\). The latter is finite-dimensional, by
maximality of the homogeneous regular sequence (equivalently by
its Hilbert series). The nonzero finite graded module \(V/V\mathfrak t\)
is therefore finite-dimensional over \(F\). Its localization at
\(\mathfrak m\) is nonzero since its degree-zero quotient \(\Delta\)
localizes to itself. It has support dimension zero over
\(A'_{\mathfrak m}\). By the regular-sequence criterion for a
finite Cohen--Macaulay module over a Noetherian local ring
\cite[Tag~00N6, Proposition~10.103.4]{stacks}, the \(n\)
elements \(t_1,\ldots,t_n\) form a regular sequence on
\(V_{\mathfrak m}\).

For a graded quotient \(M=V/\sum_{j<i}Vt_j\), localization at
\(\mathfrak m\) cannot kill a nonzero homogeneous vector \(u\):
if \(s\notin\mathfrak m\), the lowest-degree part of \(us\)
is \(us_0\ne0\). Since every kernel of multiplication by
\(t_i\) is graded, injectivity after localization implies
injectivity before localization. The final quotient is nonzero
in degree zero. Hence the sequence is regular on \(V\).

The resulting exact sequences for multiplication by degree-one
elements give, with \(z\) a series variable,
\[
  H_{V/V\mathfrak t}(z)=(1-z)^n H_V(z)=\nu.
\]
Thus every element of positive degree \(q\) is a sum
\(\sum_i v_i t_i\), with \(v_i\in V_{q-1}\). Induction
and commutativity of the \(t_i\)'s give spanning over \(\Delta\)
by the monomials of degree \(q\). There are
\(\binom{n+q-1}{n-1}\) such monomials, exactly the left
\(\Delta\)-dimension of \(V_q\), since the \(x_i\)'s are central
indeterminates. Hence this is a basis over the division ring.
Choosing an \(F\)-basis of \(\Delta\) now gives the asserted graded
right \(P_y\)-basis. This identifies modules, not multiplication
of two arbitrary elements of \(V\).
\end{proof}

\subsection{An initial ideal and the graded Betti inequality}

The following argument is independent of the existence theorem.
It separates the two commuting polynomial actions from the choice
of a filtration. It is the transfer argument of Section~12.1 of v1,
with its graded homological comparison made explicit.

\begin{lemma}[Homological transfer]
\label{lem:homological-transfer}
Let \(F\) be a field, \(\Delta/F\) a finite-dimensional central
division algebra of dimension \(\nu\), and
\(V=\Delta[x_1,\ldots,x_e]\) with central variables. Suppose pairwise
commuting elements \(t_1,\ldots,t_e\in V_1\) have the property
that the \(t^\alpha\) form a graded left \(\Delta\)-basis.
Set \(S=F[x_1,\ldots,x_e]\), \(P_y=F[y_1,\ldots,y_e]\),
and let \(\mathfrak J\subseteq S\) be any homogeneous ideal.
Choose a total order on the exponent vectors of each fixed weight,
compatible with addition of arbitrary nonnegative exponent vectors.
For every nonzero homogeneous element of \(V\mathfrak J\), take its least
exponent in the \(t\)-basis, and let \(I\subseteq P_y\) be the
monomial ideal generated by the corresponding monomials.
Then
\[
 H_{S/\mathfrak J}=H_{P_y/I},\qquad
 \beta^S_{a,b}(S/\mathfrak J)\le \beta^{P_y}_{a,b}(P_y/I)
 \quad\text{for all }a,b.
\]
Here \(\beta^R_{a,b}(M)=\dim_F\operatorname{Tor}^R_a(M,F)_b\).
The same ideal \(I\) works simultaneously for every \((a,b)\).
\end{lemma}

\begin{proof}
Set \(W=V\mathfrak J\) and \(Q=V/W\). The centrality of \(S\)
ensures that \(W\) is stable under the right actions of both
\(S\) and \(P_y\) and the left action of \(\Delta\). The two right
actions commute. The \(t\)-basis and the central-variable basis
give graded free modules of rank \(\nu\) over \(P_y\) and \(S\),
respectively, both with the same chosen degree-zero basis of \(\Delta\).
In particular
\[
 H_Q=\nu H_{S/\mathfrak J}.
\]

Choose a minimal graded free \(S\)-resolution \(G_\bullet\)
of \(S/\mathfrak J\). Such a resolution is obtained by repeatedly choosing
homogeneous lifts of a basis of a finite graded module modulo
\(S_+\), using graded Nakayama and Noetherianity. If \(\mathfrak J=S\),
take the zero resolution. Since \(V\) is free over \(S\),
\(V\otimes_S G_\bullet\) resolves \(Q\).
The commuting right \(P_y\)-action gives a complex of graded free
\(P_y\)-modules; a summand \(S(-b)\) of \(G_a\) gives
\(P_y(-b)^\nu\). A nonzero matrix entry of a minimal
differential over \(S\) is homogeneous of positive degree.
The associated multiplication map on \(V\), expressed in the
degree-zero \(P_y\)-basis, therefore has all entries of the same
positive degree. Thus the transported resolution is also minimal,
as is seen by tensoring with \(F=P_y/(P_y)_+\). It follows that
\begin{equation}
 \label{eq:scaled-betti}
 \beta^{P_y}_{a,b}(Q)=\nu\,\beta^S_{a,b}(S/\mathfrak J).
\end{equation}

Write \(E\) for the set of least exponents of nonzero homogeneous
elements of \(W\). Multiplication by \(t^\gamma\) adds
\(\gamma\) to every exponent without changing its left
coefficient; compatibility of the order implies
\(E+\mathbb N^e\subseteq E\). Thus the exponent set of \(I\)
is exactly \(E\).

For each degree \(q\), give \(V_q\) the finite decreasing
filtration
\[
 F_{\ge\alpha}V_q=\bigoplus_{\substack{|\gamma|=q\\
                                      \gamma\ge\alpha}}Dt^\gamma
 \qquad(|\alpha|=q)
\]
with induced filtration on \(W_q\) and quotient filtration on
\(Q_q\). Denote by \(F_{>\alpha}\) the strict counterpart.
The coefficient of \(t^\alpha\) identifies
\(F_{\ge\alpha}V_q/F_{>\alpha}V_q\) with \(\Delta\).
The image of \(W_q\cap F_{\ge\alpha}V_q\) in this piece is
a left \(\Delta\)-subspace of \(\Delta\), hence is either zero
or all of \(\Delta\); the latter occurs precisely when
\(\alpha\in E\). The induced quotient at \(\alpha\) is
therefore \(\Delta\) for \(\alpha\notin E\) and zero otherwise.
Right multiplication by \(y_i\) shifts the index by the
\(i\)-th unit vector \(\epsilon_i\), and acts on the coefficient
by the identity when the target piece survives. This describes the
associated graded module, with those shifts, as
\[
 \operatorname{gr}Q\simeq \Delta\otimes_F P_y/I .
\]
This is an identification of graded modules with exponent-indexed
pieces; it does not assert an algebra structure on \(Q\).
Taking dimensions gives \(H_Q=\nu H_{P_y/I}\), proving the first
equality of the lemma by dividing integer dimensions by \(\nu>0\).

For the second assertion use the Koszul complex of the variables
\(y_1,\ldots,y_e\), a graded free resolution of \(F\) over
\(P_y\) since these variables form a regular sequence
\cite[Tag~062F]{stacks}. In internal degree \(b\) the
complex computing \(\operatorname{Tor}^{P_y}(Q,F)_b\) has
chain groups
\[
 K_{a,b}(Q)=\bigoplus_{|U|=a}Q_{b-a}e_U ,
 \qquad
 d(qe_U)=\sum_{i\in U}(-1)^{\operatorname{pos}(i,U)-1}
          (qy_i)e_{U\setminus\{i\}} .
\]
Here \(U\) is an increasing subset of \(\{1,\ldots,e\}\).
Put \(\epsilon_U=\sum_{i\in U}\epsilon_i\).
Filter these finite-dimensional chain groups by all exponents
\(\lambda\) of weight \(b\), where a piece of the summand
\(Q_{b-a}e_U\) of exponent \(\alpha\) is assigned index
\(\alpha+\epsilon_U\). Equivalently, the threshold
\(\lambda\) retains the images of monomials with
\(\alpha+\epsilon_U\ge\lambda\). Each component of the
differential preserves this filtration because the two indices
before and after multiplication agree:
\[
 (\alpha+\epsilon_i)+\epsilon_{U\setminus\{i\}}
    =\alpha+\epsilon_U.
\]
The associated graded differential is exactly the Koszul
differential on \(\Delta\otimes_F P_y/I\), with the same assignment
of indices. This statement also covers vanished target pieces,
where multiplication gives zero in the associated graded.
For \(b<0\) all chain groups are zero.

For completeness, in a finite filtered vector-space map
\(L:E_1\to E_2\) preserving a common ordered filtration,
\(\operatorname{rank}(\operatorname{gr}L)\le
\operatorname{rank}L\). Indeed, lift a basis of the image
of the graded map in every filtration piece to images under \(L\);
these lifted images are linearly independent by looking at the
least index of a putative nonzero relation. In a finite-dimensional
complex the dimension of homology in degree \(a\) is
\(\dim K_a-\operatorname{rank}d_a-\operatorname{rank}d_{a+1}\).
The filtration preserves the chain dimensions, and the rank
inequalities thus give
\[
 \beta^{P_y}_{a,b}(Q)\le
 \dim_F H_a(K_{\bullet,b}(\Delta\otimes_F P_y/I))
 =\nu\,\beta^{P_y}_{a,b}(P_y/I).
\]
Combining with~\eqref{eq:scaled-betti} and cancelling the
positive integer \(\nu\) proves the assertion. This cancellation
is in dimension counts over the integers and does not require
\(\nu\) to be invertible in \(F\).
\end{proof}

The extraction lemma provides the basis required in the transfer
lemma without an additional freeness hypothesis on the final inductive datum.
The further use of its triangular rows to force the pure powers
into the same initial ideal, and the scalar descent required to
return to the original coefficient field, will be treated separately.

\subsection{Containment of the prescribed pure powers}
\label{sec:pure-power-containment}

We now apply the two preceding lemmas to the final triangular datum.
The conclusion will be over the original coefficient field, including
when that field is not algebraically closed.

\begin{proposition}[Monomial comparison for triangular data]
\label{prop:monomial-comparison}
Let \(k\) have characteristic \(p>0\), and let
\(R=k[x_1,\ldots,x_n]\) with a homogeneous maximal regular
sequence \(f_1,\ldots,f_n\) of degrees
\(2\le d_1\le\cdots\le d_n<p\), \(n\ge2\).
Assume the final inductive datum \(\II_0\) of
Theorem~\ref{prop:triangular-data} exists for this sequence.
For every homogeneous ideal \(J\subseteq R\) containing
\((f_1,\ldots,f_n)\), there is a monomial ideal \(M\subseteq R\)
such that
\[
 (x_1^{d_1},\ldots,x_n^{d_n})\subseteq M,\qquad
 H_{R/J}=H_{R/M},\qquad
 \beta^R_{a,b}(R/J)\le\beta^R_{a,b}(R/M)
 \quad\text{for all }a,b.
\]
The ideal \(M\) is the same in all these comparisons.
\end{proposition}

\begin{proof}
If \(J=R\), take \(M=R\). Hence suppose \(J\) proper.
Take the single final inductive datum for the given sequence, with its field
extension \(F/k\), central division algebra \(\Delta/F\) and evaluated
algebra \(A'\subseteq V=\Delta[x]\), as in
Lemma~\ref{lem:evaluated-basis}. We continue to write \(f_i\)
and \(t_i\) for their evaluated elements. Let
\[
 S=F[x_1,\ldots,x_n],\quad
 \mathfrak J=JS,\quad W=V\mathfrak J,\quad P_y=F[y_1,\ldots,y_n].
\]
The homogeneous ideal \(\mathfrak J\) is proper because tensoring the
nonzero degree-zero part of \(R/J\) with \(F\) preserves it.
The \(t^\alpha\) form the graded left \(\Delta\)-basis supplied
by Lemma~\ref{lem:evaluated-basis}; it is independent of \(J\).
The right action of \(y_i\) on \(V\) is multiplication by
\(t_i\).

For exponent vectors of a fixed weight use the increasing
lexicographic order on the reversed tuples
\[
 (\alpha_n,\alpha_{n-1},\ldots,\alpha_1).
\]
This order is compatible with addition: adding the same vector to two
distinct vectors preserves their last differing coordinate and the sign
of the comparison there. It is an order for taking \emph{least}
exponents, not the descending lex order defining lex-plus-powers in
Section~1. With this fixed order, let \(E\subseteq\mathbb N^n\)
be the set of least exponents of all nonzero homogeneous elements of
\(W\), and let \(I\subseteq P_y\) be the monomial ideal defined by
\(E\). By Lemma~\ref{lem:homological-transfer}, \(E\) is upward
closed, \(H_{S/\mathfrak J}=H_{P_y/I}\), and the corresponding graded Betti
inequalities hold simultaneously.

The evaluated triangular row~\eqref{eq:rows} for index \(i\)
gives the homogeneous element of degree \(d_i\)
\begin{equation}
\label{eq:triangular-relation-transfer}
 R_i=t_i^{d_i}-\sum_{j>i}\ev(C_{ij})t_j
     =c_i f_i+\sum_{l<i}\ev(B_{il})f_l\in W.
\end{equation}
The membership follows because the \(f_l\) lie in the central ideal
\(\mathfrak J\) of \(S\), even when their evaluated multipliers do not
lie in \(S\). In particular no commutation of left \(\Delta\)-coefficients
past any \(t_j\) is needed. The last row has an empty sum on the
left.

Each evaluated coefficient \(\ev(C_{ij})\) is homogeneous of
degree \(d_i-1\) and therefore has a unique expansion
\[
 \ev(C_{ij})=\sum_{|\alpha|=d_i-1}u_{ij,\alpha}t^\alpha,
 \qquad u_{ij,\alpha}\in \Delta .
\]
Right multiplication by \(t_j\), using the pairwise commutativity
of the \(t\)'s, sends each term to
\(u_{ij,\alpha}t^{\alpha+\epsilon_j}\).
If \(j>i\), the vector \(\alpha+\epsilon_j\) has a positive
coordinate with index greater than \(i\).
Taking the greatest such index shows that it follows
\(d_i\epsilon_i\) strictly in the reversed-coordinate order.
All coefficients of the latter monomial in the tail are thus zero.
Combining terms or cancelling coefficients within the tails cannot
introduce a new exponent. The coefficient of \(t_i^{d_i}\) in
\(R_i\) is precisely \(1_\Delta\neq 0\). In particular the row is
nonzero in \(V\), and its least exponent is \(d_i\epsilon_i\).

Every row lies in the same \(W\) and uses the same order and the
same basis. Thus
\[
 d_i\epsilon_i\in E\quad(1\le i\le n),\qquad
 (y_1^{d_1},\ldots,y_n^{d_n})\subseteq I.
\]
There is no choice of a different initial ideal for different rows
or different Tor degrees.

Define \(M\) over \(k\) by the exponent set itself:
\[
 M=\bigoplus_{\alpha\in E} kx^\alpha\subseteq R .
\]
Upward closure makes it an ideal. Its extension to \(S\)
is the ideal generated by the same monomials with coefficients in
\(F\); under \(S\simeq P_y\), \(x_i\mapsto y_i\), this is
exactly \(I\). Conversely, its contraction is \(M\) since
membership in an extended monomial ideal is determined by the
support, and \(k\to F\) is injective. Accordingly its pure
powers are already in \(R\). This step is not descent of a
noncommutative algebra or a claim that the coordinates \(t_i\)
are defined over \(k\).

To make the numerical descent explicit, for any homogeneous ideal
\(U\subseteq R\) there is a canonical graded isomorphism
\[
 F\otimes_k(R/U)\simeq S/US.
\]
For each degree this identifies a basis over \(k\) with a basis
over \(F\). The degree-\(b\) variable Koszul complex over \(R\)
with coefficients in \(R/U\) tensors over \(k\) to the
corresponding complex over \(S\) with coefficients in \(S/US\).
Flatness of the field extension preserves the kernels and images of
its differentials and their quotient. Hence
\[
 H_{S/US}=H_{R/U},\qquad
 \beta^S_{a,b}(S/US)=\beta^R_{a,b}(R/U).
\]
These identities concern dimensions as integers, not their images
in a coefficient field. They do not require a finite or separable
extension, and no assertion about scalar extension of \(\Delta\) is used.

Apply them to \(U=J\) and \(U=M\), and transport the latter
extended module by the variable renaming \(S\simeq P_y\).
The Hilbert series and Betti inequalities of
Lemma~\ref{lem:homological-transfer} now give
\[
 H_{R/J}=H_{S/\mathfrak J}=H_{P_y/I}=H_{R/M},\qquad
 \beta^R_{a,b}(R/J)=\beta^S_{a,b}(S/\mathfrak J)
 \le\beta^{P_y}_{a,b}(P_y/I)=\beta^R_{a,b}(R/M).
\]
This proves the claim.
\end{proof}

\paragraph{Scope and choice of order.}
The assertion is a single monomial comparison, not uniqueness of
\(M\) among all such models, nor equality of Betti numbers. It uses
no condition on the characteristic other than those required to
obtain the final inductive datum. The order used in its proof is essential:
already for scalar coefficients, the rows
\(t_1^2=f_1+t_2^2\), \(t_2^3=f_2\), with
\(t_1=x_1,t_2=x_2,f_1=x_1^2-x_2^2,f_2=x_2^3\),
have the required least powers in the specified order. Taking least
exponents by the first coordinate instead gives \(x_2^2\) rather
than \(x_1^2\) in the first row. The sequence in the example is
regular: \(f_1\) is nonzero and the quotient by it is free of
rank two over \(k[x_2]\), so multiplication by \(x_2^3\) is
injective. Thus even for actual regular sequences the direction
cannot be reversed without another argument.

\section{Lex-plus-powers and the maximal-length bound}
\label{sec:artinian-bound}

The intermediate comparison requires the triangular datum, but the
remaining step in maximal length is a theorem for ordinary
polynomial rings and pure powers. We use Mermin--Murai
\cite[Theorem~8.1, arXiv version 1]{mm} directly: over an arbitrary
field, a homogeneous ideal containing a monomial regular sequence
of nondecreasing degrees at least two admits a lex-plus-powers
model with the same Hilbert function and with componentwise
dominating graded Betti numbers of the ideals. The relevant
specialization here is the sequence of pure powers
\(x_1^{d_1},\ldots,x_n^{d_n}\) in the model \(M\), not the
original sequence \(f_1,\ldots,f_n\) in \(J\).
In particular no characteristic-zero-only deformation argument is
being invoked. The intermediate comparison is of the type asked for
in \cite[Conjecture~10.2]{mm}; the theorem of Mermin--Murai
does not by itself construct it for the original regular sequence.

\begin{lemma}[Conversion between ideal and quotient Betti numbers]
\label{lem:ideal-quotient-betti}
For a proper homogeneous ideal \(U\subseteq R=k[x_1,\ldots,x_n]\),
\[
 \beta^R_{a+1,b}(R/U)=\beta^R_{a,b}(U)\quad(a\ge0),
 \qquad
 \beta^R_{0,b}(R/U)=
 \begin{cases}1&b=0,\\0&b\ne0.\end{cases}
\]
Also \(H_{R/U}=H_R-H_U\).
\end{lemma}

\begin{proof}
Use the homogeneous exact sequence
\(0\to U\to R\to R/U\to0\).
For \(a\ge1\) the two adjoining groups of positive Tor degree of
the free module \(R\) vanish, giving the desired graded isomorphism.
For \(a=0\), the induced map \(U/R_+U\to R/R_+=k\)
is zero because the proper homogeneous ideal \(U\) is contained in
\(R_+\). Exactness gives the Tor isomorphism also in this case
and \((R/U)\otimes_R k\simeq k\). The Hilbert assertion follows
by dimensions in each degree. This includes \(U=0\).
\end{proof}

\begin{proposition}[Artinian Betti bound from the triangular data]
\label{prop:artinian-betti}
The conclusion of Theorem~\ref{thm:betti} holds in the case \(r=n\),
for every homogeneous ideal \(J\) containing the sequence.
The lex-plus-powers ideal is unique for the given Hilbert function
and the prescribed powers, and it gives the inequality in every
bidegree.
\end{proposition}

\begin{proof}
If \(J=R\), the only possible model with zero quotient is \(R\),
which is lex-plus-powers. In one variable every nonzero proper
homogeneous ideal is generated by a pure power; if it contains
\(f_1\) of degree \(d_1\), it contains \(x_1^{d_1}\)
and is lex-plus-powers. Thus take \(L=J\) in this case.
Suppose \(n\ge2\) and \(J\) proper.
Proposition~\ref{prop:monomial-comparison} supplies the monomial
model \(M\) containing
\(P_d=(x_1^{d_1},\ldots,x_n^{d_n})\).
It is proper by equality of the degree-zero Hilbert functions.

The degrees are in nondecreasing order, the pure powers form
a regular sequence in \(R\), and \(k\) is a field.
Apply Mermin--Murai to \(M\) with these prescribed powers,
obtaining a lex-plus-\(P_d\) ideal \(L\) such that
\[
 H_L=H_M,\qquad
 \beta^R_{a,b}(M)\le\beta^R_{a,b}(L)
 \quad\text{for every }a,b .
\]
This ideal is proper by its Hilbert function.
Lemma~\ref{lem:ideal-quotient-betti} and
Proposition~\ref{prop:monomial-comparison} give
\[
 H_{R/J}=H_{R/M}=H_{R/L},\qquad
 \beta^R_{a,b}(R/J)\le\beta^R_{a,b}(R/M)
            \le\beta^R_{a,b}(R/L).
\]
In particular the ideal-quotient shift has not dropped the
homological degree zero or changed the internal degree.

Uniqueness follows from the graded segment description in Section~1:
in degree \(q\), the number of monomials of \(L\) outside
\(P_d\) is prescribed by \(\dim_k L_q-\dim_k(P_d)_q\).
The descending lexicographic segment of that length among the
monomials outside \(P_d\) is unique. This determines all graded
pieces, hence \(L\). Existence of an ideal having these segments
has already been supplied by Mermin--Murai; it is not assumed
from the counts alone.
\end{proof}

The universality in \(J\) for a fixed maximal regular sequence
permits the reduction to shorter regular sequences.

\subsection{Extension to shorter regular sequences}
\label{sec:shorter-sequences}

The maximal-length comparison of
Proposition~\ref{prop:artinian-betti} is universal in the
containing ideal. The passage to arbitrary length uses that
universality for a fixed regular section, as in Caviglia--Kummini
\cite[Theorem~4.1]{ckbetti}. The choice of section depends only
on the regular sequence, not on the ideal whose Betti numbers
are to be bounded.

\begin{lemma}[A regular linear section]
\label{lem:fixed-linear-section}
Let \(K\) be an infinite field, \(S=K[x_1,\ldots,x_n]\),
and let \(g_1,\ldots,g_r\) be a homogeneous regular sequence
of positive degrees, \(1\le r\le n\). There are
\(n-r\) linearly independent linear forms
\(\ell_{r+1},\ldots,\ell_n\) such that
\[
 g_1,\ldots,g_r,\ell_{r+1},\ldots,\ell_n
\]
is a maximal homogeneous regular sequence. After making the
linear forms the last variables, the images
\(\bar g_1,\ldots,\bar g_r\) in the polynomial ring in the
first \(r\) variables form a maximal homogeneous regular
sequence of the same degrees.
\end{lemma}

\begin{proof}
Put \(\mathfrak m=S_+\).
The local ring \(S_{\mathfrak m}\) is regular and
Cohen--Macaulay of dimension \(n\). Localizing the given
sequence preserves regularity (including nonvanishing of the
last quotient, since all its elements lie in \(\mathfrak m\)).
Its local quotient is Cohen--Macaulay of dimension \(n-r\)
by the regular-sequence criterion for Cohen--Macaulay local rings
\cite[Tag~02JN, Lemma~10.104.2]{stacks}.
If this dimension is positive, the local quotient has
positive depth, so its maximal ideal is not an associated
prime. The zero divisors are the union of finitely many
associated primes. Pulling these primes back to \(S\)
gives proper subideals of \(\mathfrak m\), none of which can
contain all of \(S_1\), since \(S_1\) generates
\(\mathfrak m\). Their intersections with \(S_1\) are
proper \(K\)-linear subspaces. No finite union of proper
linear subspaces covers \(S_1\) over an infinite field
(for example, take a nonzero product of linear functionals
vanishing on them). Choose \(\ell\in S_1\) outside this
union. Multiplication by \(\ell\) is injective on the current
localized quotient.

For any current graded quotient \(S/U\), a nonzero homogeneous
class cannot be killed by localization at \(\mathfrak m\):
multiplication by a polynomial outside \(\mathfrak m\) has
lowest-degree term a nonzero scalar times that class.
The kernel of multiplication by the homogeneous element
\(\ell\) is graded, hence injectivity holds already on \(S/U\).
The new graded quotient is nonzero in degree zero, and its
localization is Cohen--Macaulay of dimension one less by the
same criterion. Repeat until the local dimension is zero.
Every new linear form is independent of the preceding linear
forms, because otherwise its class on the preceding nonzero
quotient would vanish, contradicting injectivity.

Complete the chosen independent linear forms to a basis of
\(S_1\) and use that basis as coordinates. Denote the new
last variables by \(z_{r+1},\ldots,z_n\).
The quotient by all the elements of the resulting maximal
sequence has local dimension zero. Hence the same elements,
in the order
\[
 z_{r+1},\ldots,z_n,g_1,\ldots,g_r ,
\]
are regular at \(\mathfrak m\) by the dimension criterion
in the Cohen--Macaulay local ring \(S_{\mathfrak m}\).
The same graded localization argument, now for the
successive quotients in this order, proves global regularity.
Consequently the images of the \(g_i\) in
\(S/(z_{r+1},\ldots,z_n)\) form a regular sequence of
length \(r\). None of these images is zero, since a
regular element acts injectively on a nonzero quotient.
As projection is graded, each image therefore retains the
original degree. The case \(r=n\) uses no cutting forms.
\end{proof}

\paragraph{Hilbert functions of a fixed section.}
We record the Hilbert-function mechanism of Caviglia--Maclagan
\cite[Proposition~10]{cavigliamaclagan} in the one-variable
step. In particular it does not demand that the cutting
variable be regular on the chosen ideal quotient.
Write \(S=A[z]\), where \(A=K[x_1,\ldots,x_{m-1}]\),
and suppose the images \(\widetilde g_i\) of a regular
sequence \(g_i\) modulo \(z\) form a regular sequence
in \(A\). For a homogeneous ideal \(J\subseteq S\)
containing all \(g_i\), put
\[
 U_j=((J:z^j)+(z))/(z)\subseteq A\qquad(j\ge0).
\]
Each \(U_j\) contains all \(\widetilde g_i\) since
\(z^j g_i\in J\), and the sequence of ideals is increasing.
For \(Q=S/J\) the graded factors of the \(z\)-adic
filtration satisfy
\[
 z^jQ/z^{j+1}Q\simeq(A/U_j)(-j).
\]
Indeed, send \(a\in A\) to the class of \(z^j a\);
its kernel consists of the \(a\) for which
\(z^j a\in J+z^{j+1}S\), equivalently those in \(U_j\).
The map is surjective because terms with a further factor
\(z\) vanish in that factor. In any fixed internal degree
only finitely many factors contribute. Thus
\[
 H_{S/J}(T)=\sum_{j\ge0}T^j H_{A/U_j}(T).
\]
If the fixed sequence in \(A\) has the lex-plus-powers
Hilbert-function property for all containing ideals, each
\(U_j\) has a corresponding lex-plus-powers model \(L_j\)
with the given powers in the first \(r\) variables.
The models are nested: the inclusions among the \(U_j\)
give weakly increasing dimensions of the ideal pieces, and
the lex segments outside the prescribed powers are nested
whenever their lengths are. The direct sum
\(\bigoplus_{j\ge0} L_j z^j\) is a monomial ideal of
\(S\) (multiplication by \(A\) stays in each slice and
multiplication by \(z\) goes to the next), contains the
same pure powers, and has the displayed Hilbert series for
its quotient. The convention for a unit slice is \(L_j=A\).
This verifies the fixed-section Hilbert comparison in one
step. The lex replacement in the larger ring is provided
by Clements--Lindstr\"om, as used in
\cite[Section~4]{ckbetti}.
This Hilbert series argument alone makes no assertion about
Betti numbers.

\begin{proposition}[Reduction of the Betti bound to maximal length]
\label{prop:length-reduction}
Fix a field \(k\) and a nondecreasing list of degrees
\(d_1,\ldots,d_r\) at least two.
Suppose that, over every infinite extension field of \(k\),
every maximal homogeneous regular sequence of these degrees in
\(r\) variables has the lex-plus-powers Hilbert-function and
graded quotient-Betti bounds for every containing homogeneous
ideal. Then the same bounds hold over \(k\) for every
homogeneous regular sequence of those degrees in any \(n\ge r\)
variables. The lex-plus-powers ideal is unique for the given
Hilbert function, ordered variables and prescribed powers.
\end{proposition}

\begin{proof}
Let \(R=k[x_1,\ldots,x_n]\), let \(f_1,\ldots,f_r\)
be the given regular sequence, and let \(J\) contain it.
The unit ideal case is immediate. Extend \(k\) to an
infinite field \(K\) (take \(K=k\) if \(k\) is infinite
and \(K=k(v)\) for a transcendental \(v\) otherwise).
By faithful flatness the sequence remains regular in \(K[x]\).
In this extension ring use Lemma~\ref{lem:fixed-linear-section}
to make a regular linear section, and choose coordinates
\(z_1,\ldots,z_n\) with these cutting forms as the last variables.
Write \(S=K[z_1,\ldots,z_n]\), \(g_i\) for the corresponding
forms, and \(J'\) for the ideal in these coordinates.
This coordinate identification is a graded polynomial-ring
isomorphism, so preserves Hilbert series and all ambient
graded Betti numbers (transport a graded free resolution).
Set
\[
 A=K[z_1,\ldots,z_r],\qquad
 \bar g_i=g_i\bmod(z_{r+1},\ldots,z_n).
\]
The fixed section is a maximal homogeneous regular sequence
in \(A\), with degrees \(d_i\).

By hypothesis, \emph{every} homogeneous ideal of \(A\)
containing this particular sequence has a lex-plus-powers model
with equal Hilbert function and dominating graded quotient Betti
numbers. Thus the fixed sequence satisfies both the Hilbert
(Eisenbud--Green--Harris) assertion and the lex-plus-powers
Betti assertion. The ideal version of the latter follows from
Lemma~\ref{lem:ideal-quotient-betti}; the unit ideal satisfies it
trivially. No requirement about intersections of the cutting
forms with \(J'\), such as regularity on \(S/J'\), is made.

Apply Caviglia--Kummini \cite[Theorem~4.1]{ckbetti},
in the notation of their Section~4: the regular coordinate
section in \(r\) variables satisfies both conjectures for
all ideals containing it, and the original sequence extends
with the last variables to a maximal regular sequence.
The theorem gives both properties for the original sequence.
In particular, for \(J'\) there is one lex-plus-powers
ideal \(L'\subseteq S\) with prescribed powers
\(z_i^{d_i}\) for \(1\le i\le r\), same Hilbert function
and dominating Betti numbers of ideals over \(S\).
The Hilbert part is the reduction of Caviglia--Maclagan
discussed above; the additional homological argument is the
content of Caviglia--Kummini, not a consequence of Hilbert
functions alone. All degrees are in the required sorted order,
and no restriction to characteristic zero is present in
Theorem~4.1. Lemma~\ref{lem:ideal-quotient-betti} converts
its conclusion to the quotient convention, in all bidegrees.

Finally define \(L\subseteq R\) by the exponent set of \(L'\)
using the original ordered variables \(x_1,\ldots,x_n\).
The monomial ideal is defined over \(k\), has the prescribed
powers and is lex-plus-powers (the identification of monomials
preserves the lex ordering). Its scalar extension to \(K\),
after variable renaming, is \(L'\). This is not the image of
\(L'\) under the inverse linear coordinate change, which might
not be monomial. The scalar-extension identities established in
Section~\ref{sec:pure-power-containment}, together with the graded coordinate
isomorphism for \(J\), now give
\[
 H_{R/J}=H_{R/L},\qquad
 \beta^R_{a,b}(R/J)\le\beta^R_{a,b}(R/L)\quad\text{for all }a,b.
\]
The same argument covers \(n=r\) without cutting forms and
\(r=1\) using the one-variable Artinian property. Uniqueness
is the graded lex-segment argument of Section~1, which did not
require that the powers involve every variable.
\end{proof}

\begin{corollary}[Positive-characteristic bound]
\label{cor:positive-characteristic-bound}
The conclusion of Theorem~\ref{thm:betti} holds for
all \(1\le r\le n\) and all fields of characteristic
\(p>\max_i d_i\), with the corresponding
Eisenbud--Green--Harris Hilbert-function conclusion.
\end{corollary}

\begin{proof}
The same degree list and characteristic persist in any field
extension. Proposition~\ref{prop:artinian-betti} proves the
required Artinian premise for every infinite extension field;
the triangular-data result is universal for maximal regular
sequences in its range. Apply
Proposition~\ref{prop:length-reduction}.
Discarding the Betti inequalities gives the Hilbert-function
consequence. No result in characteristic zero is needed.
\end{proof}

This completes the proof of Theorem~\ref{thm:betti}.

\section{Characteristic zero by specialization}
\label{sec:char-zero}

We prove the specialization implication independently of the
construction of the triangular datum. The characteristic-zero
lex-plus-powers conclusion has also been asserted in
\cite[Corollary~1.2]{art}; no priority claim for it is made here.
The argument below uses two good prime characteristics: the
first identifies a fixed monomial model, and the second avoids
the exceptional primes of that particular model.

\begin{lemma}[Finite constant-rank localization]
\label{lem:constant-rank}
Let \(A\) be a domain embedded in a field \(k\).
For a finite family of matrices over \(A\) there is a localization
\(A'=A[1/u]\), for some nonzero \(u\in A\), such that
each matrix over \(A'\) is equivalent by invertible row and
column transformations to an identity block and a zero block,
with the size of the identity equal to its rank over \(k\).
In particular its image and cokernel are free, and its rank
is the same after every field-valued base change of \(A'\).
\end{lemma}

\begin{proof}
For one matrix of rank \(m>0\) over \(k\), choose a nonzero
\(m\)-minor. All higher minors vanish in \(A\) because
\(A\hookrightarrow k\). After inverting the chosen minor and
permuting rows and columns, write the matrix in blocks
\[
 \begin{pmatrix}B&C\\D&E\end{pmatrix},\qquad
 B\in \operatorname{GL}_m(A').
\]
Elimination with invertible block matrices gives the identity
block and the Schur complement \(E-DB^{-1}C\).
The latter entries vanish: multiplying each by \(\det B\)
gives the corresponding bordered \((m+1)\)-minor, which
is zero. This also covers rectangular matrices with one
empty complementary direction. If \(m=0\), every entry
already vanishes, including the case of an empty matrix.
Take the product of the finitely many selected nonzero minors
for \(u\). The normal forms give the claimed freeness and
remain normal forms after every map to a field. In particular
the cokernel presentation commutes with such base change.
\end{proof}

\begin{proposition}[Specialization of the Artinian bound]
\label{prop:char-zero-artinian}
Fix \(n\ge1\) and degrees \(2\le d_1\le\cdots\le d_n\).
Suppose the maximal-length lex-plus-powers Betti bound
holds for these degrees over every field of characteristic
\(p>\max_i d_i\), for every homogeneous ideal containing
such a regular sequence. Then it holds for these degrees
over every field of characteristic zero, with the same
lex-plus-powers ideal in all bidegrees.
\end{proposition}

\begin{proof}
Let \(R=k[x_1,\ldots,x_n]\) with \(k\) of characteristic
zero, and let \(J\) be a homogeneous ideal containing a
maximal homogeneous regular sequence \(f_1,\ldots,f_n\)
of the specified degrees. The unit ideal case is immediate,
so suppose \(J\) is proper. Set
\[
 s_0=\sum_{i=1}^{n}(d_i-1).
\]
The successive exact sequences for multiplication by the regular
forms give
\[
 H_{R/(f_1,\ldots,f_n)}(T)
 =\prod_{i=1}^n(1+T+\cdots+T^{d_i-1}).
\]
In particular \((R/J)_q=0\) for \(q>s_0\).

\emph{Spread out the ideals and the regular sequence.}
Choose a finite homogeneous generating set for \(J\) including
the \(f_i\). Let \(A\subseteq k\) be a finitely generated
\(\mathbb Z\)-subalgebra containing their coefficients, and
let \(R_A=A[x_1,\ldots,x_n]\).
Use those polynomials in \(R_A\) to define the ideals
\(F_A=(f_1,\ldots,f_n)\) and \(J_A\).
The ring \(A\) is a characteristic-zero domain.
In each degree \(0\le q\le s_0+1\) write, in the standard
monomial basis of \((R_A)_q\), the coefficient matrix of
all monomial multiples of the generators of \(F_A\) of total
degree \(q\), and the analogous matrix for \(J_A\).
Their images are exactly the degree-\(q\) pieces of the
respective ideals. Lemma~\ref{lem:constant-rank} applied to
this finite family (and replacing \(A\) by the localization)
makes the quotient pieces free and of the ranks calculated
over \(k\). The same presentations describe their fibers for
any ring map \(A\to K\) to a field. No flatness of this ring
map is required.

The degree-\(s_0+1\) matrix for \(F_A\) is surjective,
since its rank over \(k\) equals the full number of monomials
in that degree. Therefore both quotients vanish in degree
\(s_0+1\) and all higher degrees, over \(A\) and in every
field fiber: all higher-degree monomials are products of
degree-\(s_0+1\) monomials and further variables.
Both ideals are generated by positive-degree polynomials,
so the degree-zero quotient in every field fiber is that
field.

For any such field \(K\), the specialized \(f_i\) generate
a proper ideal in \(K[x]\) with radical the homogeneous
maximal ideal, since it contains every monomial of degree
\(s_0+1\). Localizing at this maximal ideal gives a
Cohen--Macaulay local ring of dimension \(n\) and a quotient
of dimension zero by these \(n\) elements of its maximal
ideal. The parameter criterion
\cite[Tag~02JN, Lemma~10.104.2]{stacks} gives a regular sequence
in the specified order. Regularity descends from this
localization to the graded polynomial ring: a nonzero homogeneous
class in any successive quotient cannot be annihilated by
an element outside the homogeneous maximal ideal, by its
nonzero constant term. The kernels of multiplication by
the homogeneous forms are graded. The quotients are nonzero
in degree zero. Thus the specialized forms are globally regular.
None can be zero, and because they are homogeneous
in the original degrees, those degrees are preserved.
The specialized \(J_K\) is proper and contains these forms.

\emph{Preserve every graded Betti number of the given quotient.}
Choose free \(A\)-bases of the pieces
\[
 Q_q=(R_A/J_A)_q\qquad(0\le q\le s_0).
\]
Set the other pieces to zero. The variable multiplications
in these bases have entries in \(A\).
For internal degree \(b\) and homological degree \(a\),
the variable Koszul complex of the quotient has chain module
\[
 C_{a,b}=Q_{b-a}\otimes_A\bigwedge^a A^n.
\]
The exterior basis elements have internal degree one per
factor. Every chain module outside
\(0\le a\le n\), \(0\le b\le s_0+n\) vanishes,
and the boundary maps into and out of zero are included
in the finite family of matrices. These matrices specialize
to the variable Koszul differentials for the quotient
over any field fiber, since the free quotient-piece bases
remain bases and the variable multiplications specialize.
Apply Lemma~\ref{lem:constant-rank} again to all these
differential matrices, using their ranks over \(k\).
After this further finite localization, every chain dimension
and every differential rank equals the corresponding one
over \(k\). For a finite-dimensional complex over a field,
\[
 \dim H_a(C_{\bullet,b})
 =\dim C_{a,b}-\operatorname{rank}d_{a,b}
                 -\operatorname{rank}d_{a+1,b}.
\]
Since the variable Koszul complex resolves the residue field in
a polynomial ring, this is the desired Tor dimension. Hence
for every field fiber
\begin{equation}
 \label{eq:J-specialization}
 H_{K[x]/J_K}=H_{R/J},\qquad
 \beta^{K[x]}_{a,b}(K[x]/J_K)=\beta^R_{a,b}(R/J)
 \quad\text{for all }a,b.
\end{equation}
This includes homological degree zero and all internal degrees.
We have compared dimensions and ranks over fields, not assumed
that homology commutes with a nonflat reduction modulo a prime.

\emph{Availability of good prime characteristics.}
The resulting \(A\) is still a nonzero characteristic-zero
domain of finite type over \(\mathbb Z\), since only finitely
many inverses have been adjoined. Its spectrum is affine
and its morphism to \(\operatorname{Spec}\mathbb Z\)
is quasi-compact and of finite presentation (the base is
Noetherian). Chevalley's theorem
\cite[Tag~054K, Theorem~29.23.3]{stacks} makes its image
constructible in the affine Noetherian base.
It contains the generic point \((0)\), the contraction
of the zero prime of \(A\). A constructible set containing
that point contains a nonempty open subset: among a finite
union of locally closed sets a term containing the generic
point has closure equal to the whole base. Such an open
subset contains all but finitely many closed primes.
Thus there are fibers of \(A\) in arbitrarily large prime
characteristics. We do not require \(k\) itself to be
finitely generated or algebraic over \(\mathbb Q\).

\emph{First good prime: determine the model.}
Choose a prime \(p_1>\max_i d_i\) in this open subset and a
point of \(\operatorname{Spec}A\) over it, with residue
field \(k_1\). The specialized regular sequence over \(k_1\)
has the same degrees and the quotient by \(J_{k_1}\)
has the Hilbert function and Betti table in
\eqref{eq:J-specialization}.
The positive-characteristic premise gives a lex-plus-powers
model \(L_1\subseteq k_1[x_1,\ldots,x_n]\) containing
\(x_i^{d_i}\), with the same Hilbert function and the Betti
inequalities in that fiber. Let
\(L_{\mathbb Z}\subseteq\mathbb Z[x_1,\ldots,x_n]\)
be the ideal spanned by exactly the monomials of \(L_1\),
with integer coefficients. Its quotient is free over
\(\mathbb Z\) in the basis of standard monomials, and
the exponent set and the Hilbert function of its extension
to every field are the same. In particular
\(L=L_{\mathbb Z}k[x]\) is lex-plus-powers with the desired
Hilbert function. For fixed prescribed powers the ordered
lex segments outside the powers are determined by the
Hilbert function in each degree (Section~1). Consequently
any lex-plus-powers model with these data, over any field,
must have this same exponent set. At this stage the
desired characteristic-zero Betti inequality is not yet established.

\emph{Second good prime: preserve the Betti numbers of the fixed model.}
For \(L_{\mathbb Z}\) all surviving monomials have total
degree at most \(s_0\), since the ideal contains each
\(x_i^{d_i}\). Compute its variable Koszul differential
matrices in standard monomial and exterior bases over
\(\mathbb Z\). Their entries are \(0,1,-1\), and
only the finite range \(0\le a\le n\),
\(0\le b\le s_0+n\) can contribute. For each matrix
of positive rational rank choose one nonzero integer minor
of that rank. All higher minors are zero integers.
Exclude the prime divisors of the product of the selected
nonzero integers (take the product to be one for an
empty family). Rank-zero matrices are already zero.
Outside this finite set every differential has the same
rank over any residue field as over \(\mathbb Q\)
and over \(k\): the selected minor remains nonzero and
larger ones vanish. Chain dimensions are field-independent
by monomial counting. The homology dimension formula therefore
preserves the full Betti table of this fixed quotient.
This argument does not assert characteristic-independence
of the Betti table of a general monomial ideal.

Choose another prime \(p_2>\max_i d_i\) in the open
subset for \(A\), different from \(p_1\) and outside
the finite exceptional set for \(L_{\mathbb Z}\).
Let \(k_2\) be the residue field of a point over it.
Apply the positive-characteristic premise to the specialized
sequence and \(J_{k_2}\). The resulting lex-plus-powers ideal
must be \(L_{\mathbb Z}k_2[x]\), by the common Hilbert
function and uniqueness of the exponent set.
Both relevant Betti tables are now equal to their
characteristic-zero tables, by \eqref{eq:J-specialization}
and the exclusion of primes for the fixed monomial model.
The inequalities in this second fiber give
\[
 \beta^R_{a,b}(R/J)
 =\beta^{k_2[x]}_{a,b}(k_2[x]/J_{k_2})
 \le\beta^{k_2[x]}_{a,b}(k_2[x]/L_{\mathbb Z}k_2[x])
 =\beta^R_{a,b}(R/L).
\]
The Hilbert equality was obtained at the first prime.
This proves the assertion simultaneously in every bidegree.
\end{proof}

\begin{corollary}[Characteristic-zero bound]
\label{cor:characteristic-zero-bound}
The lex-plus-powers Betti bound holds
in characteristic zero for all homogeneous regular sequences
of degrees \(2\le d_1\le\cdots\le d_r\), \(1\le r\le n\).
\end{corollary}

\begin{proof}
Proposition~\ref{prop:artinian-betti} provides the
positive-characteristic Artinian premise of
Proposition~\ref{prop:char-zero-artinian} for every degree
list. Specialization gives the Artinian bound over every
field of characteristic zero. In particular it holds
over every infinite extension field of any given
characteristic-zero field. Apply
Proposition~\ref{prop:length-reduction}
with that premise. This proves the conclusion stated
in Corollary~\ref{cor:zero}. It does not use a
characteristic-zero comparison to supply the
positive-characteristic existence result.
\end{proof}

The specialization and the fixed-section reduction do not
require the construction of any division algebra in
characteristic zero.

\noindent\textbf{Licensing and attribution.} This manuscript adapts mathematical constructions from the cited OpenAI preprints. The applicable Apache License 2.0 and third-party attribution notices are provided in the accompanying repository.

\noindent\textbf{Contributions and independence.} Carlos Gonz\'alez initiated and coordinated this independent project, organizing the investigative process and requesting successive investigations, reviews and verification procedures. All newly proposed mathematical arguments and the manuscript text were generated by ChatGPT, which also performed the AI-based mathematical analysis, testing, internal review and revision. Previously published mathematical results and methods are attributed to their respective sources. No claim is made that Carlos Gonz\'alez personally developed the proofs or that they have been independently verified by human specialists. The project is independent of OpenAI; no institutional affiliation or endorsement is claimed. Mathematical corrections are welcome through the repository's issue tracker, if enabled.

\noindent Claude (Anthropic) was used as a tool for cross-checking, adversarial examination and AI-based verification of the mathematical arguments, not for developing the proofs. The project is also independent of Anthropic; no institutional affiliation or endorsement is claimed.


\begingroup\small
\begin{thebibliography}{26}
\bibitem{dc}
OpenAI, \emph{Commuting Division-Coefficient Forms and the Artinian
Eisenbud--Green--Harris Conjecture}, preprint, 23 September 2026,
especially Sections 2--9. OpenAI Math Release, Git commit adc7f1241b42 (6 October 2026).
\bibitem{egh}
D. Eisenbud, M. Green and J. Harris, Higher Castelnuovo theory,
\emph{Ast\'erisque} 218 (1993), 187--202, Section 4.
\bibitem{cavigliamaclagan}
G. Caviglia and D. Maclagan, Some cases of the Eisenbud--Green--Harris
conjecture, \emph{Math. Res. Lett.} 15 (2008), 427--433,
Proposition~10, p.~430.
\url{https://www.math.purdue.edu/~gcavigli/Articles-PDF/[4].pdf}.
\bibitem{cm}
D. Clausen and A. Mathew, Hyperdescent and \'etale \(K\)-theory,
\emph{Invent. Math.} 225 (2021), 981--1076.
Citations use the numbering of arXiv:1905.06611v3,
18 March 2021, \url{https://arxiv.org/abs/1905.06611v3}.
\bibitem{SGA45}
P. Deligne, \emph{Cohomologie \'etale (SGA \(4\frac12\))},
LNM 569, Springer, 1977, finiteness theorems, Th.~1.1.
\bibitem{illusie}
L. Illusie, \emph{Old and new in \'etale cohomology}, Wolfson lectures,
Manchester (2006), Theorem~1.9 (statement of Deligne's finiteness theorem).
\url{https://www.imo.universite-paris-saclay.fr/~luc.illusie/wolfson2.pdf}.
\bibitem{SGA4}
M. Artin, A. Grothendieck and J.-L. Verdier (eds.),
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas},
SGA 4, Tome 3, LNM 305, Springer, 1973,
Exp.~XVIII (P. Deligne), Th.~2.9 and Rem.~2.10.1.
\bibitem{milne}
J. S. Milne, \emph{Lectures on Etale Cohomology}, version 2.10,
20 May 2008, Sections 15--16 and 23--24,
\url{https://www.jmilne.org/math/CourseNotes/LEC210.pdf}.
\bibitem{stacks}
The Stacks Project, \url{https://stacks.math.columbia.edu/},
Tags \href{https://stacks.math.columbia.edu/tag/0AYZ}{0AYZ}
(degree of a pulled-back line bundle on proper curves),
\href{https://stacks.math.columbia.edu/tag/01MX}{01MX}
(functoriality of Proj), \href{https://stacks.math.columbia.edu/tag/01MT}{01MT}
(invertible twists on standard graded Proj),
\href{https://stacks.math.columbia.edu/tag/0AYY}{0AYY}
(degree formula for a cut),
\href{https://stacks.math.columbia.edu/tag/020I}{020I}
(geometric reducedness over a perfect field),
\href{https://stacks.math.columbia.edu/tag/01WN}{01WN}
(affine proper morphisms),
\href{https://stacks.math.columbia.edu/tag/0G4F}{0G4F}
(geometric Bertini), and
\href{https://stacks.math.columbia.edu/tag/00KD}{00KD}
(generalized principal ideal theorem),
\href{https://stacks.math.columbia.edu/tag/00P0}{00P0}
(dimension and transcendence degree),
\href{https://stacks.math.columbia.edu/tag/00T7}{00T7}
(standard smooth presentations),
\href{https://stacks.math.columbia.edu/tag/02JN}{02JN}
(regular sequences in Cohen--Macaulay local rings),
\href{https://stacks.math.columbia.edu/tag/031R}{031R}
(reducedness criterion), and
\href{https://stacks.math.columbia.edu/tag/031S}{031S}
(Serre's normality criterion). Further tags for \'etale cohomology:
\href{https://stacks.math.columbia.edu/tag/0F1N}{0F1N} (relative product with a constant factor),
\href{https://stacks.math.columbia.edu/tag/0F1P}{0F1P} (absolute derived product),
\href{https://stacks.math.columbia.edu/tag/0F1E}{0F1E} (canonical relative product map),
\href{https://stacks.math.columbia.edu/tag/0F12}{0F12} (constant-complex projection formula),
\href{https://stacks.math.columbia.edu/tag/0F10}{0F10} (finite cohomological dimension, Lemma~59.96.2),
\href{https://stacks.math.columbia.edu/tag/03F3}{03F3} (site locality),
\href{https://stacks.math.columbia.edu/tag/03FA}{03FA} (module cohomology),
\href{https://stacks.math.columbia.edu/tag/03Q9}{03Q9} (strictly local stalks),
\href{https://stacks.math.columbia.edu/tag/0GKL}{0GKL} (localization triangle),
\href{https://stacks.math.columbia.edu/tag/03RR}{03RR} (affine curves),
\href{https://stacks.math.columbia.edu/tag/03PK}{03PK} (Kummer),
\href{https://stacks.math.columbia.edu/tag/09EV}{09EV} (roots of a uniformizer),
\href{https://stacks.math.columbia.edu/tag/0BUA}{0BUA} (inertia),
\href{https://stacks.math.columbia.edu/tag/03QU}{03QU} (Galois cohomology),
\href{https://stacks.math.columbia.edu/tag/03OW}{03OW} (Cech-to-cohomology),
\href{https://stacks.math.columbia.edu/tag/0GK0}{0GK0} (compact-support stalks).
\href{https://stacks.math.columbia.edu/tag/03PN}{03PN} (geometric points). \href{https://stacks.math.columbia.edu/tag/00IS}{00IS} (Artin--Tate lemma). Further tags for the torsor construction:
\href{https://stacks.math.columbia.edu/tag/0C1F}{0C1F} (Riemann--Hurwitz),
\href{https://stacks.math.columbia.edu/tag/07S7}{07S7} (free finite quotients),
\href{https://stacks.math.columbia.edu/tag/023T}{023T} (fpqc descent),
\href{https://stacks.math.columbia.edu/tag/0B5V}{0B5V} (descent of ampleness),
\href{https://stacks.math.columbia.edu/tag/0BD2}{0BD2} (base change of norms),
\href{https://stacks.math.columbia.edu/tag/0BFG}{0BFG} (abelian multiplication),
\href{https://stacks.math.columbia.edu/tag/05B0}{05B0} (descent of finite presentation)
and \href{https://stacks.math.columbia.edu/tag/0FDC}{0FDC} (bounded coherent complexes on regular schemes).
Further tags for the transfer and index calculations:
\href{https://stacks.math.columbia.edu/tag/01YE}{01YE} (devissage, Lemma~30.12.2),
\href{https://stacks.math.columbia.edu/tag/01YF}{01YF} (devissage, Lemma~30.12.3),
\href{https://stacks.math.columbia.edu/tag/0FDI}{0FDI} (\(K_0\) and \(G_0\) on regular schemes, Lemma~36.38.4),
\href{https://stacks.math.columbia.edu/tag/0DI4}{0DI4} (relative perfectness),
\href{https://stacks.math.columbia.edu/tag/0DJT}{0DJT} (proper pushforward),
\href{https://stacks.math.columbia.edu/tag/0B54}{0B54} (perfect projection formula),
\href{https://stacks.math.columbia.edu/tag/08IB}{08IB} (Tor-independent derived base change),
and \href{https://stacks.math.columbia.edu/tag/01XS}{01XS} (projective space twists).
Further tags for the matrix and fixed-algebra construction:
\href{https://stacks.math.columbia.edu/tag/0B9U}{0B9U} (Picard functor and a section),
\href{https://stacks.math.columbia.edu/tag/0B9N}{0B9N} (curves and the Picard functor),
\href{https://stacks.math.columbia.edu/tag/0B9Z}{0B9Z} (representability),
\href{https://stacks.math.columbia.edu/tag/0BA0}{0BA0} (Picard components),
\href{https://stacks.math.columbia.edu/tag/0B9I}{0B9I} (Hilbert scheme of points on a curve),
\href{https://stacks.math.columbia.edu/tag/0BS6}{0BS6} (Riemann--Roch),
\href{https://stacks.math.columbia.edu/tag/0B9S}{0B9S} (cohomology of families of invertible sheaves),
\href{https://stacks.math.columbia.edu/tag/09I3}{09I3} (fixed fields),
\href{https://stacks.math.columbia.edu/tag/074H}{074H} (base extension of central simple algebras),
and \href{https://stacks.math.columbia.edu/tag/074G}{074G} (tensor products of central simple algebras).
Further tags for coherent descent and the Euler indices:
\href{https://stacks.math.columbia.edu/tag/074K}{074K} (central skew field representatives),
\href{https://stacks.math.columbia.edu/tag/074M}{074M} (splitting over an algebraically closed field),
\href{https://stacks.math.columbia.edu/tag/054K}{054K} (Chevalley),
\href{https://stacks.math.columbia.edu/tag/00N6}{00N6} (Cohen--Macaulay module criterion),
\href{https://stacks.math.columbia.edu/tag/062F}{062F} (regular sequences and Koszul complexes),
\href{https://stacks.math.columbia.edu/tag/02O6}{02O6} (finite coherent cohomology under properness),
\href{https://stacks.math.columbia.edu/tag/02KH}{02KH} (flat cohomological base change),
and \href{https://stacks.math.columbia.edu/tag/0BDJ}{0BDJ} (local constancy of virtual rank).
Further tags for the ordinary kernel and division:
\href{https://stacks.math.columbia.edu/tag/0BEC}{0BEC} (coherent K\"unneth formula over a field),
\href{https://stacks.math.columbia.edu/tag/0FW4}{0FW4} (Serre duality pairing),
\href{https://stacks.math.columbia.edu/tag/0747}{0747} (Wedderburn's theorem),
and \href{https://stacks.math.columbia.edu/tag/0753}{0753} (central simple algebras and splitting).



\bibitem{htt}
J. Lurie, \emph{Higher Topos Theory}, Ann. Math. Studies 170,
Princeton University Press, 2009, Sections 5.3.3, 5.3.5, 6.2.3,
7.1.6, 7.2.1--7.2.2, \url{https://people.math.harvard.edu/~lurie/papers/HTT.pdf}.
\bibitem{dagxiii}
J. Lurie, \emph{Derived Algebraic Geometry XIII: Rational and
\(p\)-adic Homotopy Theory}, preprint, 15 December 2011,
Def.~2.4.1, Lemmas~2.4.16 and 2.5.9,
\url{https://people.math.harvard.edu/~lurie/papers/DAG-XIII.pdf}.
\bibitem{tt}
R. W. Thomason and T. Trobaugh, Higher algebraic K-theory
of schemes and of derived categories, in
\emph{The Grothendieck Festschrift}, vol.~III,
Birkh\"auser, 1990, 247--435, Thms.~4.1 and 7.3.
Available at \url{https://stacks.math.columbia.edu/bibliography/TT}.
\bibitem{mukai}
S. Mukai, Duality between \(D(X)\) and \(D(\widehat X)\)
with its application to Picard sheaves,
\emph{Nagoya Math. J.} 81 (1981), 153--175,
Theorem~2.2 and proof, p.~156.
\url{https://doi.org/10.1017/S002776300001922X}.
\bibitem{kollarChow}
J. Koll\'ar, \emph{Families of varieties of general type}, author
draft of 20 July 2017, Sect.~3.1, pp.~116--118, in particular
3.16, 3.17 and 3.18.1.
\url{https://web.math.princeton.edu/~kollar/book/modbook20170720.pdf}.
\bibitem{fultonHRR}
W. Fulton, A Hirzebruch--Riemann--Roch formula for analytic
spaces and non-projective algebraic varieties,
\emph{Compositio Math.} 34 (1977), 279--283, \S1.
\url{https://www.numdam.org/item/CM_1977__34_3_279_0.pdf}.
\bibitem{mm}
J. Mermin and S. Murai, The lex-plus-powers conjecture holds for
pure powers, \emph{Adv. Math.} 226 (2011), 3511--3539.
Citations use the numbering of arXiv:0801.0391v1,
2 January 2008 (Theorem~8.1 and Conjecture~10.2):
\url{https://arxiv.org/abs/0801.0391v1}.
\bibitem{ckbetti}
G. Caviglia and M. Kummini, Poset embeddings of Hilbert functions
and Betti numbers, \emph{J. Algebra} 410 (2014), 244--257,
Section~4, Theorem~4.1 (author version).
\url{https://www.math.purdue.edu/~gcavigli/Articles-PDF/[M13].pdf}.
\bibitem{art}
OpenAI, \emph{The Artinian Lex-Plus-Powers Betti Theorem},
preprint, 23 September 2026. OpenAI Math Release, Git commit adc7f1241b42 (6 October 2026).
\bibitem{milnejac}
J. S. Milne, \emph{Jacobian Varieties}, author revision of 12 June
2021 of the chapter in \emph{Arithmetic Geometry}, Springer, 1986,
pp.~167--212, \url{https://www.jmilne.org/math/xnotes/JVs.pdf}.
\bibitem{milneav}
J. S. Milne, \emph{Abelian Varieties}, author revision of
2 January 2022 of the chapter in \emph{Arithmetic Geometry},
Springer, 1986, pp.~103--150, Sections~9--10,
\url{https://www.jmilne.org/math/xnotes/AVs.pdf}.
\bibitem{km}
F. F. Knudsen and D. Mumford, The projectivity of the moduli space of
stable curves I: Preliminaries on det and Div,
\emph{Math. Scand.} 39 (1976), 19--55, Definition~4 and
Theorem~2, pp.~40--42.
\url{https://doi.org/10.7146/math.scand.a-11642}.
\bibitem{ha}
J. Lurie, \emph{Higher Algebra}, preprint, 18 September 2017,
Section~1.2.1, Prop.~1.4.3.6 and Section~7.3.2,
\url{https://people.math.harvard.edu/~lurie/papers/HA.pdf}.
\bibitem{bgt}
A. J. Blumberg, D. Gepner and G. Tabuada,
\emph{Uniqueness of the multiplicative cyclotomic trace},
arXiv:1103.3923v3, 1 July 2015, Prop.~5.9 and Cor.~5.10.
\url{https://arxiv.org/abs/1103.3923v3}.
\bibitem{fr}
C. A. Francisco and B. P. Richert, Lex-plus-powers ideals,
in \emph{Syzygies and Hilbert Functions}, Lecture Notes in Pure and
Applied Mathematics 254 (2007), 113--144.
\bibitem{cs}
G. Caviglia and A. Sammartano, On the lex-plus-powers conjecture,
\emph{Adv. Math.} 340 (2018), 284--299.
\bibitem{cds}
G. Caviglia and A. De Stefani, The Eisenbud--Green--Harris conjecture
for fast-growing degree sequences,
\emph{Ann. Sc. Norm. Super. Pisa (5)} 25 (2024), 1753--1762.
\end{thebibliography}
\endgroup
\end{document}